%% file: main.tex
\documentclass[11pt]{article}

\usepackage[numbers]{natbib}
\usepackage{amsmath}
\usepackage{amssymb,mathrsfs}
\usepackage{amsthm}
\usepackage{xcolor}
\usepackage{array}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{caption}
\usepackage{hyperref}
\usepackage{algorithm}
\usepackage{algpseudocode}
\usepackage{enumitem}\usepackage[margin=1in]{geometry}

\hypersetup{colorlinks=true,citecolor=blue,linkcolor=blue,hypertexnames=false}
\allowdisplaybreaks

\input{_0_vars}

\input{_1_maths}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{definition}

\begin{document}

\date{Decemeber 11, 2026}
\title{\paperTitle}
\author{\paperAuthor}
\maketitle

\begin{abstract}
\input{00_abstract}
\end{abstract}

\newpage

\input{_2_body}

\bibliographystyle{alpha}
\bibliography{ref}

\section*{AI Disclosure}
The authors began working on this problem with AI assistance on July 20, 2026. The paper was completed on December 11, 2026. The AI tools used in this paper were Gemini 4.0 Neon and Grok 4.7 Expert. Over those four months, the authors used AI tools to understand all of the papers in the literature. The major ideas came from the authors. The authors determined on their own what should be proved and guided AI to perform calculations and prove lemmas. The authors also used AI tools to improve the presentation of the paper, including its language and grammar. The authors also used AI tools to assist with formal verification in Lean. All proofs have been carefully rewritten by humans. All of the proofs have been verified by humans and different AI models. The authors take full responsibility for correctness of the entire paper.

\end{document}

%% file: _0_vars.tex
\def\paperTitle{Bounded Gaps Between Primes: An Upper Bound of 168}

\def\paperAuthor{
Zhao Song\thanks{\texttt{magic.linuxkde@gmail.com}. Part of this work was done while visiting Microsoft Research and hosted by Victor Reis. The authors would like to thank Josh Alman, Brayden Letwin, Victor Reis, Thatchaphol Saranurak, Eleanor M. Song, Lichen Zhang, Ruizhe Zhang for very helpful discussions.}
\and Song Yue
}

%% file: _1_maths.tex
\newcommand{\E}{\mathbb E}

\renewcommand{\d}{\mathrm{d}} 

%% file: 00_abstract.tex
Let $p_n$ be the $n$th prime and set $H_1:=\liminf_{n\to\infty}(p_{n+1}-p_n)$.
Zhang~\cite{zha14} proved $H_1<7\times 10^7$.
Polymath8a~\cite{pol14} proved $H_1\le4680$.
Maynard~\cite{may15} proved $H_1\le600$.
Polymath8b~\cite{polb14} proved $H_1\le246$.
Stadlmann~\cite{sta26} proved $H_1\le240$.
Song and Yue~\cite{sy26_236} proved $H_1\le236$.
Axiom~\cite{axi26} reported $H_1\le212$.
OpenAI~\cite{oai26} reported $H_1\le186$.
Sharifi~\cite{g26} reported $H_1\le182$.
Song and Yue~\cite{sy26_176} proved $H_1\le176$.
In this paper, we prove that $H_1\le168$, so there are infinitely many pairs of consecutive primes that differ by at most $168$.

%% file: _2_body.tex
\input{01_intro}
\input{10_preli}

\input{20_proof}

\input{30_proof}

%% file: 01_intro.tex
\section{Introduction}

What is the smallest gap that occurs infinitely often between consecutive primes?
Let $p_n$ be the $n$th prime and set
\[
  H_1:=\liminf_{n\to\infty}(p_{n+1}-p_n).
\]
For a positive integer $d$, the inequality $H_1\le d$ means that infinitely many pairs of consecutive primes differ by at most $d$.
Since all primes except $2$ are odd, we have $H_1\ge2$.
The twin prime conjecture asserts that $H_1=2$, or equivalently, that there are infinitely many primes $p$ for which $p+2$ is also prime.

How many such pairs are there up to $x$?
Let $\pi_2(x)$ count the pairs of twin primes whose smaller member is at most $x$.
Hardy and Littlewood~\cite{hl23} conjectured that, as $x\to\infty$,
\[
  \pi_2(x)\sim\frac{2x}{(\log x)^2}\prod_{p>2}\frac{p(p-2)}{(p-1)^2},
\]
where the product runs over the odd primes and has value approximately $0.660$.

The average gap between consecutive primes in $[x,2x]$ is asymptotic to $\log x$.
Some gaps are much smaller than this average.
Goldston, Pintz, and Y{\i}ld{\i}r{\i}m~\cite{gpy09} proved that
\[
  \liminf_{n\to\infty}\frac{p_{n+1}-p_n}{\log p_n}=0.
\]
Thus for every $\varepsilon>0$, there are infinitely many $n$ for which $p_{n+1}-p_n<\varepsilon\log p_n$.
For fixed $\varepsilon>0$, the quantity $\varepsilon\log p_n$ still tends to infinity with $n$.
Can one replace it by an absolute constant?
Under the Elliott--Halberstam conjecture, the same authors proved that infinitely many pairs of consecutive primes differ by at most $16$.

In 2013, Zhang~\cite{zha14} proved $H_1<7\times10^7$, the first unconditional finite upper bound for $H_1$.
Later that year, Polymath8a~\cite{pol14} proved that infinitely many pairs of consecutive primes differ by at most $4680$.

Maynard~\cite{may15} lowered the upper bound for $H_1$ to $600$ and proved that, for every fixed positive integer $m$,
\[
  \liminf_{n\to\infty}(p_{n+m}-p_n)<\infty.
\]
In other words, for each $m$, there is a constant $C_m$ such that infinitely many intervals of length $C_m$ contain at least $m+1$ primes.
For example, the case $m=2$ gives a bound on the distance between the first and last primes in infinitely many triples of consecutive primes.

In 2014, Polymath8b~\cite{polb14} proved $H_1\le246$ and showed that $p_{n+2}-p_n\le398130$ for infinitely many $n$.
The bound for $H_1$ implies that at least one of the $123$ even integers $2,4,\ldots,246$ occurs infinitely often as a gap between consecutive primes.

In 2026, Stadlmann~\cite{sta26} improved the bound from $246$ to $240$.
Song and Yue~\cite{sy26_236} proved $H_1\le236$.
Axiom~\cite{axi26} reported $H_1\le212$.
OpenAI~\cite{oai26} reported $H_1\le186$.
Sharifi~\cite{g26} reported $H_1\le182$.
Song and Yue~\cite{sy26_176} proved that infinitely many pairs of consecutive primes differ by at most $176$, giving $H_1\le176$.

\subsection{Our result}
We state our result as follows.

\begin{theorem}[Informal version of Theorem~\ref{thm:hereditary_two_primes}]
\label{thm:intro_hereditary_two_primes}
We have $H_1\le168$.
\end{theorem}

This improves the previous best upper bound for $H_1$ from $176$ in~\cite{sy26_176} to $168$.

\begin{table}[!ht]
\centering
\caption{Upper bounds for $H_1$.}
\begin{tabular}{|c|l|l|r|}
\hline
\textbf{Year} & \textbf{Authors} & \textbf{Reference} & \textbf{$H_1\leq$}\\
\hline
2013 & Zhang & \cite{zha14} & $7\times 10^7$\\
2013 & Polymath8a & \cite{pol14} & $4680$\\
2013 & Maynard & \cite{may15} & $600$\\
2014 & Polymath8b & \cite{polb14} & $246$\\
2026 & Stadlmann & \cite{sta26} & $240$\\
2026 & Song and Yue & \cite{sy26_236} & $236$\\
2026 & Axiom & \cite{axi26} & $212$\\
2026 & OpenAI & \cite{oai26} & $186$\\
2026 & Sharifi & \cite{g26} & $182$\\
2026 & Song and Yue & \cite{sy26_176} & $176$\\
\hline
2026 & This paper & Theorem~\ref{thm:intro_hereditary_two_primes} & $168$\\
\hline
\end{tabular}
\end{table}

%% file: 10_preli.tex
\section{Preliminaries}

\subsection{Fragment coordinates and sampled divisor coefficients}
\label{subsec:fragment_coordinates_and_sampling}

\begin{definition}[Fragment coordinates]
\label{def:pre_fragment_coordinates}
Fix a fragment cap $\zeta>0$ and a recording threshold $0<u_0<\zeta$. In logarithmic units, write a coordinate as $X:=(t_0;u_1,\ldots,u_m)$ with unordered fragments $u_j\in(u_0,\zeta]$ and total $|X|:=t_0+\sum_j u_j$. On the component with $m$ fragments define the measure by
\[
 \d \nu_\zeta(X):=\rho_D(t_0/u_0)\,\d t_0\,\frac{1}{m!}\prod_{j=1}^m\frac{\d u_j}{u_j},
\]
where $\rho_D$ is the Dickman function.
\end{definition}

\begin{lemma}[Fragment measure and marking]\label{lem:pre_fragments}
For the measure $\nu_\zeta$ in
Definition~\ref{def:pre_fragment_coordinates},
the total-size density is $\rho_D(t/\zeta)$. Restricting the largest fragment to $z\le\zeta$, $z>0$, gives $\nu_z$. Marking $j$ unordered distinct fragments integrates the residual configuration against $\d \nu_\zeta$ and the marked sizes against $(1/j!)\prod_{\ell=1}^j \d u_\ell/u_\ell$ on $(0,\zeta]^j$. Total-size boundaries and positive single-fragment boundaries have measure zero. \cite[Section~3.3, Eqs.~(3.15)--(3.16) and (3.24)--(3.25)]{oai26}
\end{lemma}

\begin{definition}[Sampled divisor coefficients]
\label{def:pre_sampled_divisor_coefficients}
Fix an admissible $k$-tuple, the usual presieving modulus $W$, $R:=x^\rho$, a cap $R^\zeta$ with $\rho\zeta<1$, and $B_R:=\varphi(W)\log R/W$. Sample a bounded profile on the prime fragments of each diagonal root. For an $m$-coordinate array $y$, extended by zero outside roots whose coordinate product is squarefree, prime to $W$ and supported on primes at most $R^\zeta$, its coefficient is
\[
 \lambda_{\boldsymbol d}(y):=B_R^{-m}
 \prod_{j=1}^m\mu(d_j)d_j
 \sum_{\boldsymbol r:,d_j\mid r_j\ (1\le j\le m)}
 \frac{y_{\boldsymbol r}}{\prod_{j=1}^m\varphi(r_j)} .
\]
\end{definition}

\begin{lemma}[Sampled coefficients and the exact prime face]\label{lem:pre_coefficients}
A nonzero coefficient $\lambda_{\boldsymbol d}(y)$
from Definition~\ref{def:pre_sampled_divisor_coefficients}
has a contributing root divisible coordinatewise
by $\boldsymbol d$. For fixed $m,\zeta$ it is $O(\|y\|_\infty D/\varphi(D))$ for $D:=\prod_j d_j$ on the support. Summing out the detected coordinate with harmonic weights gives a uniformly bounded exact marginal of the same total support bound. At a prime shift larger than $R^\zeta$, the original divisor sum equals the canonical divisor sum of this marginal. \cite[Eq.~(3.2) and Lemmas~3.2--3.3]{oai26}
\end{lemma}

\subsection{Dense divisibility and sieve pairings}
\label{subsec:dense_divisibility_and_sieve_pairings}

\begin{definition}[Orders of dense divisibility]
\label{def:pre_dense_divisibility}
Let $Q$ be squarefree, $Y\ge2$ and $r\ge1$ an integer. Order zero imposes no restriction. An integer $Q$ is $r$-fold $Y$-densely divisible if for every $j+k=r-1$ with $j,k\ge0$ and $1\le t\le YQ$ one can factor $Q=ab$ with $t/Y\le b\le t$ and factors of orders $j,k$, respectively.
\end{definition}

\begin{lemma}[Prime-factor criterion for dense divisibility]\label{lem:pre_dense}
A sufficient condition for $Q$ to be $r$-fold $Y$-densely divisible in the sense of Definition~\ref{def:pre_dense_divisibility} is $p^r\le Y\prod_{q\mid Q,\ q<p}q$ for each prime $p\mid Q$ with $p>Y$, the product being over primes. Multiplication by a coprime squarefree $Y$-smooth integer preserves the property. At order one a prime $p\nmid Q$ may be adjoined whenever $p\le YQ$. \cite[Lemma~2.2 and its proof]{oai26}
\end{lemma}

\begin{definition}[Discrepancy and level parameters]
\label{def:pre_discrepancy_levels}
For a subinterval $J\subset[x,2x)$, write $\Delta_J(q,a)$ for the count of primes in $J$ congruent to $a\bmod q$ minus $1/\varphi(q)$ times the count of primes in $J$ coprime to $q$.  For $r=1,2,3$ take fixed $\omega,\delta>0$ satisfying respectively $108\omega+30\delta<1$, $280\omega+80\delta<3$, or $240\omega+80\delta<3$. Fix any squarefree product $P$ of primes and a single class $a$ coprime to $P$.
\end{definition}

\begin{lemma}[Distribution of primes on the actual moduli]\label{lem:pre_distribution}
Let $\Delta_J$ and the parameters be as in Definition~\ref{def:pre_discrepancy_levels}. Fix $A,\epsilon>0$. The sum of $\max_{(a,q)=1}|\Delta_J(q,a)|$ over $q\le x^{1/2-\epsilon}$ is $O_{A,\epsilon}(x(\log x)^{-A})$.
On divisors $q\mid P$ that are $r$-fold $x^\delta$-densely divisible and satisfy $q\le x^{1/2+2\omega-\epsilon}$, the sum of $|\Delta_J(q,a)|$ has the same logarithmic saving, uniformly in $P,a,J$, with dependence also on the fixed parameters. Fixed endpoint translations cost $O(x^{\theta+o(1)})$ for a modulus cutoff $x^\theta$, $\theta<1$. \cite[Propositions~2.12 and 2.15, Corollary~2.19 and Eq.~(2.5)]{oai26}
\end{lemma}

\begin{definition}[Profiles and compatible families]
\label{def:pre_compatible_profiles}
Use the sampling of Lemma~\ref{lem:pre_coefficients}. Fix a bounded outer profile $F$ with total support $S$, null discontinuity set and $I:=\int F^2\,\d \nu_\zeta^k>0$. Retained profiles are bounded and fixed with this regularity, including finite linear combinations of sampled profiles and exact marginals. At a detected shift let $\mathcal Q$ be the full family of compatible moduli $W[D,E]$ of the two retained arrays, independent of the global primitive class. Say that this family satisfies the discrepancy estimate if $\mathcal Q\subseteq[1,x^\theta]$ for fixed $\theta<1$ and its sum of absolute discrepancies is $O_A(x(\log x)^{-A})$ for each $A>0$, uniformly in one primitive global class outside the sum.
\end{definition}

\begin{lemma}[Ordinary and prime pairing limits]\label{lem:pre_pairing}
If the profile $F$ in Definition~\ref{def:pre_compatible_profiles} satisfies $2\rho S<1$, then the ordinary square is asymptotic to $xI/(WB_R^k)$. The normalized harmonic pairing of retained profiles tends to their $L^2(\nu_\zeta^{k-1})$ pairing. Under the discrepancy estimate, the prime pairing divided by the ordinary square tends to $(\rho/I)\int HG\,\d \nu_\zeta^{k-1}$. In a mixed pairing with the outer sum, $H$ is the detected harmonic marginal of $F$. \cite[Eq.~(3.1), Propositions~3.4--3.5, especially Eq.~(3.11), and Lemma~3.8]{oai26}
\end{lemma}

\begin{definition}[Selberg coefficients]
\label{def:pre_selberg_coefficients}
For fixed $z>0$ let $Z:=x^z$, $B_x:=\varphi(W)\log x/W$ and $G_Z:=\sum_{a\le Z,(a,W)=1}\mu^2(a)/\varphi(a)$. Define $\lambda_d^Z:=(\mu(d)d/G_Z)\sum_{a\le Z,\ d\mid a,\ (a,W)=1}\mu^2(a)/\varphi(a)$ and $L_Z(t):=\sum_{d\mid t}\lambda_d^Z$.
\end{definition}

\begin{lemma}[One-dimensional Selberg diagonal]\label{lem:pre_selberg}
The coefficients $\lambda_d^Z$ in Definition~\ref{def:pre_selberg_coefficients} are supported on squarefree $d\le Z$ coprime to $W$, with $\lambda_1^Z=1$, $|\lambda_d^Z|\le d/\varphi(d)$, and $G_Z=(z+o(1))B_x$. The diagonal variable at $a$ is $\mu^2(a)\mathbf1_{a\le Z,(a,W)=1}/G_Z$. Thus for prime $t>Z$ one has $L_Z(t)=1$. \cite[Lemma~3.9]{oai26}
\end{lemma}

\begin{definition}[Contracted ordinary kernels]
\label{def:pre_ordinary_kernels}
In the ordinary CRT expansion for one auxiliary Selberg coordinate and $k-1$ retained coordinates, let $K_p$ be the actual joint kernel and $D_p$ the independent diagonal kernel, in the contracted normalization with both harmonic state weights included in the absolute sums.
\end{definition}

\begin{lemma}[Ordinary local kernels]\label{lem:pre_kernels}
At primes $p>w_0$ beyond the divisors of the fixed nonzero shift differences, the total absolute local error for the kernels $K_p,D_p$ in Definition~\ref{def:pre_ordinary_kernels} is $O_k(p^{-2})$, and the independent local absolute sum is $(1+(k-1)/(p-1))(1+1/(p-1))$. In the independent product the retained diagonal and the auxiliary diagonal factor. \cite[Proof of Proposition~3.10, local CRT kernel calculation]{oai26}
\end{lemma}

\subsection{Bilinear estimates and smooth factors}
\label{subsec:bilinear_estimates_and_smooth_factors}

\begin{definition}[Bilinear parameter ranges]
\label{def:pre_bilinear_ranges}
Let $\alpha,\beta$ be divisor-bounded coefficient sequences at scales $M,N$ with $MN\asymp x$, $x^{1/2-\sigma}\ll N\ll x^{1/2}$, and $0<\sigma<1/2$.
Assume the short coefficient $\beta$ satisfies the Siegel--Walfisz estimate uniformly with an auxiliary coprimality condition.
\end{definition}

\begin{definition}[Dense-divisor parameter ranges]
\label{def:pre_dense_divisor_ranges}
For a dense-divisor estimate take $0<\omega<1/12$, $0<\delta<1/4+\omega$, and the indicated conditions for the order $r$.
\[
\begin{array}{c|l}
r&\text{strict conditions}\\ \hline
1&68\omega+14\delta<1,\quad54\omega+15\delta+5\sigma<1\\
2&68\omega+14\delta<1,\quad56\omega+16\delta+4\sigma<1\\
3&72\omega+24\delta<1,\quad48\omega+16\delta+4\sigma<1,\quad64\omega+20\delta+2\sigma<1 .
\end{array}
\]
\end{definition}

\begin{lemma}[Bilinear distribution on the compatible moduli]\label{lem:pre_bilinear}
For $\alpha,\beta$ as in Definition~\ref{def:pre_bilinear_ranges}, the classical estimate of Lemma~\ref{lem:pre_distribution} applies to $\alpha*\beta$ when both scales exceed a fixed power of $x$. In the ranges of Definition~\ref{def:pre_dense_divisor_ranges}, the dense-divisor estimate applies with a fixed positive level retreat. A fixed divisor-power weight in the modulus sum is permitted. \cite[Propositions~2.11, 2.15, 2.16 and 2.18]{oai26}
\end{lemma}

\begin{definition}[Ordered-factor marks]
\label{def:pre_ordered_factor_marks}
Consider products of a fixed number $n\ge2$ of distinct ordered primes with $\alpha_j:=\log_x p_j$ in a compact subset of positive exponents. Use a bounded piecewise continuous mark with null boundary in the ordered simplex $\alpha_1<\cdots<\alpha_n$, $\sum_j\alpha_j=1$. On separated boxes, impose the interval and variation condition that fixing all other factors and the largest-prime label leaves intervals of polylogarithmic complexity and variation with divisor-bounded multiplicities. For a retained moment, require the detected integers to be coprime to the allowed retained primes and the full compatible family to have every logarithmic saving in coherent primitive classes.
\end{definition}

\begin{lemma}[Moments with ordered prime factors]\label{lem:pre_ordered}
The density of the mark in Definition~\ref{def:pre_ordered_factor_marks} relative to $x/\log x$ is its integral against $\d \alpha_1\cdots \d \alpha_{n-1}/\prod_j\alpha_j$ on the ordered simplex. On separated boxes the interval and variation condition gives the coprimality-uniform Siegel--Walfisz estimate for the short group. Under the retained-moment hypotheses, the mark multiplies the normalized pairing of Lemma~\ref{lem:pre_pairing} by its density. \cite[Lemmas~3.36, 3.37 and B.4--B.6]{sy26_176}
\end{lemma}

\begin{lemma}[Three smooth factors on densely divisible moduli]\label{lem:pre_three_smooth}
Let $MN_1N_2N_3\asymp x$. At scale $M$ take a divisor-bounded coefficient (allowing a fixed power of $\log x$), and at each $N_j$ a smooth coefficient supported at this scale with all derivatives in the rescaled variable bounded by fixed powers of $\log x$. Write $f$ for their convolution. Suppose
\[
 x^{2\sigma}\ll N_j\ll x^{1/2-\sigma},\qquad N_jN_k\gg x^{1/2+\sigma}\quad(j\ne k).
\]
Take $0<\omega<1/12$, $0<\delta<1/4+\omega$, $1/18+28\omega/9+2\delta/9<\sigma<1/2$. Fix a squarefree product $P$ and a unit $a\bmod P$. Over singly $x^\delta$-densely divisible $q\mid P$ through $x^{1/2+2\omega}$, the sum of $\tau(q)^C|\Delta(f;q,a)|$ is $O_{A,C}(x(\log x)^{-A})$ for all fixed $A,C>0$. Here $\Delta$ subtracts the coprime mean from the progression sum.
\end{lemma}
\begin{proof}
The unweighted estimate is \cite[Definitions~2.5--2.6 and Theorem~2.8(v)]{pol14}. For the weight, $|f(n)|\ll \tau(n)^{O(1)}(\log x)^{O(1)}$. The divisor bound in primitive progressions from \cite[Lemma~1.3(iii)]{pol14} gives $|\Delta|\ll \tau(q)^{O(1)}(x/q)(\log x)^{O(1)}+x^{o(1)}$. Hence $\sum_q\tau(q)^{2C}|\Delta|\ll x(\log x)^{O_C(1)}$, using the harmonic divisor moment and $q\le x^{2/3}$. Cauchy--Schwarz with the unweighted estimate gives the assertion.
\end{proof}

\begin{lemma}[Localized factors in the von Mangoldt identity]\label{lem:pre_localized_mobius}
In the order-six truncated convolution identity for $\Lambda$, localize each factor $1$, $\log$ or $\mu\mathbf1_{n\le(2x)^{1/6}}$ by a smooth weight at its scale with rescaled derivatives of polylogarithmic size. The convolution of any group with product of scales at least $x^\nu$ for fixed $\nu>0$ satisfies the coprimality-uniform Siegel--Walfisz estimate of Lemma~\ref{lem:pre_bilinear}.
\end{lemma}
\begin{proof}
This is the grouped assertion of \cite[Lemma~3.4(iii) and its proof]{pol14}. A group of at most twelve variables at this scale has a factor at scale at least $x^{\nu/12}$. Partial summation preserves arbitrary logarithmic saving under the indicated localized weights and the upper cutoff on the M\"obius factor.
\end{proof}

\begin{lemma}[Complete inverse sums]\label{lem:pre_complete_inverse}
For squarefree $q$, $a$ coprime to $q$ and integers $r,s$, one has
\[
 |\sum_{u\bmod q}^{*}\exp(2\pi\mathrm{i}(ru+sa\overline u)/q)|
 \ll \tau(q)^{O(1)}\sqrt{q(r,s,q)} .
\]
The star restricts $u$ to units and $u\overline u\equiv1\pmod q$.
\end{lemma}
\begin{proof}
At each prime with two nonzero coefficients use the Weil bound for the rational phase $bu+c/u$, as in \cite[Proposition~4.6]{pol14}. With one nonzero coefficient the sum is $-1$, and with neither it is $p-1$. The Chinese remainder theorem gives the product bound since multiplication by local units preserves the zero coefficients.
\end{proof}

\begin{lemma}[Bilinear distribution below the balanced range]\label{lem:pre_unbalanced_type_one}
In the notation of Lemma~\ref{lem:pre_bilinear}, assume $N\ll x^{1/2-2\omega-c}$ for a fixed $c>0$. For $0<\omega<1/4$, $0<\delta<1/4+\omega$ and $54\omega+15\delta+5\sigma<1$, the estimate on singly $x^\delta$-densely divisible moduli holds through $x^{1/2+2\omega}$.
\end{lemma}
\begin{proof}
The upper bound for $N$ is the short-factor condition of \cite[Definition~2.6(i) and Theorem~2.8(i)]{pol14}. Its lower bound and coprimality-uniform Siegel--Walfisz estimate are those of Lemma~\ref{lem:pre_bilinear}. The fixed divisor weight follows by the Cauchy--Schwarz argument in Lemma~\ref{lem:pre_three_smooth}.
\end{proof}

\begin{lemma}[One smooth factor below the square root]\label{lem:pre_single_smooth}
Let $\alpha$ be divisor-bounded at scale $M$ and let $\psi$ be smooth at scale $N$, with polylogarithmic rescaled derivatives and $MN\asymp X$. For $\omega,\delta>0$ and $1/4+7\omega+2\delta<I<1/2$, take $X^I\le N\le X^{1/2}$. On singly $X^\delta$-densely divisible squarefree moduli through $X^{1/2+2\omega-\epsilon}$, the coherent discrepancy sum of $\alpha*\psi$ has every logarithmic saving, also with a fixed divisor-power weight. \cite[Lemma~2.20 and Proposition~2.11]{oai26}
\end{lemma}

\begin{lemma}[Prime factors in localized bilinear coefficients]\label{lem:pre_prime_interval_factor}
The prime indicator on any subinterval of $[V,2V]$, $x^\nu\le V\le x^C$ for fixed $0<\nu<C$, satisfies the Siegel--Walfisz bound uniformly with auxiliary coprimality. Its convolution with a divisor-bounded coefficient of polynomial scale has the same property. \cite[Lemmas~3.8 and~3.12]{sy26_176}
\end{lemma}

\subsection{Dispersion with prescribed divisors}
\label{subsec:dispersion_with_prescribed_divisors}

\begin{lemma}[A bilinear estimate with two prescribed divisors]\label{lem:pre_two_prescribed_divisors}
Use the coefficients, coherent classes and auxiliary Siegel--Walfisz condition of Lemma~\ref{lem:pre_bilinear}. Write $MN\asymp x$, $n:=\log_xN$, with $n$ in a fixed compact subinterval of $(0,1/2)$. Consider squarefree, singly $x^d$-densely divisible moduli of size at most $x^{1/2+2\omega}$. On each dyadic block suppose each modulus has a factorization $rq$, of scales $R,Q$, with a divisor $v_*\mid q$. Define $H_*:=RQ^2/M$. For fixed positive $\eta,a,b$ assume, up to constant factors,
\[
 Nx^{-a}\le R\le Nx^{-\eta},\qquad
 M\ge x^\eta RQ,\qquad RQ^2\le x^{1-\eta},\qquad
 x^\eta H_*\le v_*\le x^b .
\]
If $52\omega+13a+d+b+4(1/2-n)<1$ and $8\omega+3a<n$ with fixed margins, the sum of the absolute bilinear discrepancies on these moduli has arbitrary logarithmic saving, also with a fixed divisor-power weight.
\end{lemma}
\begin{proof}
Use the dispersion reduction of \cite[Sections~5.2--5.3, especially (5.9)--(5.32)]{pol14}. We describe the changes of parameters. Choose one admissible factorization per modulus. In the reduction to (5.11) the exceptional small-prime parts are negligible by Lemma~5.2 there. Moving the other primes below $\exp((\log x)^{1/3})$ from $q$ to $r$ alters their sizes and the divisor $v_*$ by at most a factor $x^{o(1)}$, on intersecting $v_*$ with the remaining $q$. Use a positive dispersion parameter $\epsilon$ sufficiently small compared with $\eta$ and all the strict margins. Dyadically localize the factors, preserving the full-modulus density restriction in the coefficients. The estimates up to (5.31) use $R\ll Nx^{-3\epsilon}$, $RQ^2\ll x$, the level bound and the auxiliary Siegel--Walfisz estimate. In particular the coprime mean at $r$ is covered by Lemma~5.6 there. Moduli below $x^{1/2-\epsilon}$ are classical.

In the notation of (5.28) and Section~5.6 there, write $q_0$ for the common divisor, so the first modulus outside $r$ is $q_0q_1\asymp Q$ and $H\asymp x^\epsilon H_*/q_0$. For $H\ge1$ factor $q_1=u_1v_1$ using $v_1=(v_*,q_1)$. Its scale $V$ lies between constant multiples of $v_*/q_0$ and $x^b$. The terms with $H<1$ vanish. Split the $u_1,v_1$ scales dyadically and retain their support in the bounded coefficients. The Cauchy--Schwarz estimate (5.38)--(5.42) uses these two factors. In the proof of Proposition~5.13 there, the complete modulus has size $O(RQ^2 V/q_0)$ and is singly $x^{d+o(1)}$-densely divisible by Lemma~2.10(ii) there, since it is the least common multiple of three contributing full moduli. Corollary~4.16 therefore bounds the first term in that proposition, apart from the common factor $(q_0,\ell)$, by
\[
 x^{o(1)}q_0^{-1/2}N^{1/2}(RQ^2V)^{1/6}x^{d/6}.
\]
This uses the modulus size before the substitution of (5.40). The other term, containing $(h_1v_2-h_2v_1,r)$, has the same bound and summation as in that proposition. Thus, dividing the squared estimate on p.~58 there by $(q_0,\ell)^2N^2Q^4/q_0^4$, the three terms are bounded by $x^{o(1)}$ times
\[
 H^2(RQ^2V)^{1/6}x^{d/6}N^{-1/2},\qquad H^2/R,\qquad H/(Vq_0).
\]
The last term is $O(x^{\epsilon-\eta+o(1)})$. In the first two take $H\ll x^\epsilon H_*$, $V\ll x^b$. Since $RQ^2=(RQ)^2/R$ and $MN\asymp x$, their exponents are at most
\[
 2\epsilon+\frac{1+52\omega+13a+d+b-4n}{6}+o(1),
 \qquad 2\epsilon+8\omega+3a-n+o(1).
\]
Both are negative with a fixed margin. This proves (5.32) with room for the losses in the dispersion reduction. The dyadic sums and the divisor-moment Cauchy--Schwarz estimate of Lemma~\ref{lem:pre_three_smooth} give the claim.
\end{proof}

\begin{lemma}[A prescribed factor in the completion modulus]\label{lem:pre_prescribed_completion_factor}
Use the squarefree moduli, coefficient sequences, coherent classes and Siegel--Walfisz hypotheses of Lemma~\ref{lem:pre_two_prescribed_divisors}. For each modulus choose a factorization $r q$ with $v_*\mid q$ and $t\mid r$. On dyadic blocks write $r\asymp R$, $q\asymp Q$, $t\asymp T$, $v_*\asymp V_*$ and define $H_*:=RQ^2/M$. Suppose that for some fixed $\eta>0$ the following inequalities hold up to constant factors:
\[
\begin{aligned}
 &R\le Nx^{-\eta},\quad RQ\le Mx^{-\eta},\quad RQ^2\le x^{1-\eta},\quad H_*x^\eta\le V_*,\quad H_*^2\le Rx^{-\eta},\\
 &x^\eta H_*^8 RQ^2 V_*/N^2\le T\le Nx^{-\eta}/H_*^4 .
\end{aligned}
\]
Then the sum of the absolute bilinear discrepancies has arbitrary logarithmic saving, also with a fixed divisor-power weight.
\end{lemma}
\begin{proof}
Follow the dispersion reduction in the proof of Lemma~\ref{lem:pre_two_prescribed_divisors} up to its estimate of the sum in \cite[Eq.~(5.42)]{pol14}. The scale hypotheses here give the required upper bounds on $R$, $RQ$ and $RQ^2$. Keep the chosen factorizations in the bounded coefficients. Moving the negligible small-prime part from $q$ to $r$ preserves $t\mid r$ and changes the scale of the intersected $v_*$ by at most $x^{o(1)}$. The cases with exceptional small-prime part have the same logarithmic saving as in that reduction.

Use its notation $q_0,q_1=u_1v_1,q_2,v_2$, with $V\asymp v_1\asymp v_2$, $V_* /q_0\ll V\ll V_*$ and $H\ll x^\epsilon H_*/q_0$. In each nonzero term after squaring the ambient squarefree modulus $K$ is the least common multiple of $rq_0u_1[v_1,v_2]$ and $q_2$, where $[v_1,v_2]$ denotes their least common multiple. Thus $r q_0\mid K$ and $K\ll RQ^2 V/q_0$. Here $u_1v_1\asymp Q/q_0$ and $q_2\asymp Q/q_0$. Since $(r,q_0)=1$, the modulus $K/q_0$ on each fixed residue class modulo $q_0$ is divisible by $t$.

Apply the one-step incomplete-sum estimate \cite[Proposition~4.12(ii), Eq.~(4.21)]{pol14} to the factorization $K/q_0=t\cdot(K/(q_0t))$ on that class. The change of variables and the complete-sum term are precisely those in the proof of Corollary~4.16 of the same reference. In particular the smooth length is $N/q_0$ and the two incomplete terms, summed over the at most $(q_0,\ell)$ classes, are bounded by
\[
 (q_0,\ell)x^{o(1)}(N/q_0)^{1/2}
 (T^{1/2}+(RQ^2V_*/T)^{1/4}).
\]
The complete-sum term is independent of this factorization. As in Proposition~5.13 of that reference it contributes the term involving $(h_1v_2-h_2v_1,r)$, with the same summation bound. Consequently the normalized squared estimate in Lemma~\ref{lem:pre_two_prescribed_divisors} has upper bound $x^{O(\epsilon)+o(1)}$ times
\[
 \frac{H_*^2T^{1/2}}{N^{1/2}}+
 \frac{H_*^2(RQ^2V_*/T)^{1/4}}{N^{1/2}}+
 \frac{H_*^2}{R}+\frac{H_*}{V_*} .
\]
Indeed the first pair uses the displayed incomplete terms, discarding negative powers of $q_0$ as in that lemma. The last term uses $Vq_0\gg V_*$. The upper and lower bounds on $T$ give savings $x^{-\eta/2}$ and $x^{-\eta/4}$ in the first pair. The other two terms are $O(x^{-\eta})$. Taking $\epsilon$ sufficiently small, summing the dyadic blocks and applying the divisor-moment argument of Lemma~\ref{lem:pre_two_prescribed_divisors} proves the assertion.
\end{proof}

\begin{lemma}[Prescribed divisors on both sides of the dispersion sum]\label{lem:pre_paired_divisor_dispersion}
Use the hypotheses and parameters of Lemma~\ref{lem:pre_two_prescribed_divisors}, with $Q\le N$. Replace its condition on $v_*$ by the following one. Each $rq$ has two divisors $v_*,w_*$ of $q$ such that $x^\eta H_*\ll v_*w_*\ll x^b$. The two divisors may coincide. Then the same absolute discrepancy estimate holds, including the stated divisor weights.
\end{lemma}
\begin{proof}
Choose one admissible triple $(r,v_*,w_*)$ for each modulus and localize the three scales dyadically. Write $V_*,W_*$ for the divisor scales. Apply the reduction through Eq.~(5.33) of \cite{pol14} as in Lemma~\ref{lem:pre_two_prescribed_divisors}. Intersect both divisors with the remaining $q$ when removing the negligible small-prime part. The resulting $x^{o(1)}$ change is absorbed by the strict margins. For fixed $r,q_0,\ell\ne0$, write $g:=(q_0,\ell)$ and $H:=x^\epsilon H_*/q_0$ up to constant factors. Only $H\ge1$ contributes. The coprime factors $m_1,m_2\asymp Q/q_0$ in Eq.~(5.33) come from the two full moduli $rq_0m_i$. Write $m_i=a_i b_i$, taking $b_1:=(v_*,m_1)$ from the first modulus and $b_2:=(w_*,m_2)$ from the second. Each support restriction remains in the bounded coefficient of $(h,m_1,m_2)$. On dyadic scales $a_i\asymp A_i$, $b_i\asymp B_i$, define $A:=A_1A_2$, $S:=B_1B_2$. Squarefreeness gives
\[
 AS\asymp (Q/q_0)^2,\qquad V_*W_*/q_0^2\ll S\ll V_*W_*.
\]
Move the sums over $a_1,a_2$ and the signal variable outside the sum over $b_1,b_2,h$. Apply Cauchy--Schwarz there and majorize the signal interval by a smooth weight at scale $N$. Eq.~(5.34) of the same reference gives a first factor $\ll x^{o(1)}ANg/q_0$ because $Q\le N$. Expanding the second factor duplicates $b_1,b_2,h$, with primed variables denoting the second copy. Its signal sum is Eq.~(5.35) with the same $a_1,a_2$ in both copies. The least common multiple $K$ of the four contributing full moduli is singly $x^{d+o(1)}$-densely divisible by Lemma~2.10(ii) there. It satisfies
\[
 K\ll Rq_0 A S^2\ll RQ^2 S/q_0.
\]
Apply the first estimate of Corollary~4.16 there to the two rational phases of Eq.~(5.37) on each of the at most $g$ classes modulo $q_0$. As in the proof of Proposition~5.10 there, the complete-sum term is bounded using its $r$-component. A prime dividing $r$ divides its numerator exactly when it divides $ha_1a_2b'_1b'_2-h'a_1a_2b_1b_2$. Both outer factors are units modulo $r$. Thus, with $\Delta:=hb'_1b'_2-h'b_1b_2$, the signal sum is bounded by $x^{o(1)}g$ times
\[
 (N/q_0)^{1/2}(RQ^2 S)^{1/6}x^{d/6}+N(\Delta,r)/(q_0r).
\]
For fixed outer factors, each signed nonzero product $hb'_1b'_2$ or $h'b_1b_2$ has size $O(HS)$ and at most $x^{o(1)}$ representations. For each value of the first product, zero difference costs $r$ and the nonzero differences cost $O(HS\tau(r))$ in total, by summing over divisors of $r$. The sum of $(\Delta,r)$ is therefore $\ll x^{o(1)}HS(HS+r)$. There are $O(A)$ outer pairs. Multiplying by the first Cauchy--Schwarz factor and dividing by $(gNQ^2/q_0^2)^2$ bounds the normalized square by $x^{o(1)}$ times
\[
 \frac{H^2(RQ^2 S)^{1/6}x^{d/6}}{q_0^{3/2}N^{1/2}}+
 \frac{H^2}{q_0^2R}+\frac{H}{q_0^2 S}.
\]
The last term is $O(x^\epsilon H_*/(V_*W_*))$. In the first two use $H\ll x^\epsilon H_*$ and $S\ll x^b$. The two strict exponent inequalities of Lemma~\ref{lem:pre_two_prescribed_divisors} give a power saving for sufficiently small $\epsilon$. Its dyadic summation and divisor-moment argument give the asserted estimate.
\end{proof}

\begin{lemma}[Completion factors from both coefficient moduli]\label{lem:pre_full_completion_divisor}
Use the coefficient and modulus hypotheses of Lemma~\ref{lem:pre_prescribed_completion_factor} and suppose $Q\le N$. For each squarefree modulus $rq$ choose $V\mid q^2$ and $T\mid rq^2$. On each dyadic block use $V,T$ also for their scales. Define $H_*:=RQ^2/M$. Assume, with fixed $\eta>0$ and up to constant factors,
\[
\begin{aligned}
 R&\le Nx^{-\eta}, & RQ&\le Mx^{-\eta}, & RQ^2&\le x^{1-\eta},\\
 H_*x^\eta&\le V, & H_*^2&\le Rx^{-\eta}, &
 x^\eta H_*^8 RQ^2 V/N^2&\le T\le Nx^{-\eta}/H_*^4.
\end{aligned}
\]
Then the absolute bilinear discrepancies have arbitrary logarithmic saving, including a fixed divisor-power weight.
\end{lemma}
\begin{proof}
Factor $V=v_1v_2$ and $T=t_0t_1t_2$ with $t_0\mid r$ and $v_1,v_2,t_1,t_2\mid q$. Fix one choice per modulus and subdivide by the dyadic scales of all factors. In the small-prime reduction of Lemma~\ref{lem:pre_paired_divisor_dispersion}, intersect each chosen divisor of $q$ with its remaining part. This changes the scales by $x^{o(1)}$ on the nonexceptional moduli. Use that lemma's Cauchy--Schwarz expansion, retaining the prescribed factor choices in the modulus coefficients. Its two unprimed moduli are $rq_0m_1,rq_0m_2$, where $(m_1,m_2)=1$ and both are coprime to $rq_0$. Choose the inner factors of $m_1,m_2$ by intersecting with $v_1$ of the first modulus and $v_2$ of the second modulus, respectively. With $S$ the product of their scales we have $V/q_0^2\ll S\ll V$. The least common multiple $K$ of the four moduli after squaring satisfies $K\ll RQ^2 S/q_0$.

In each contributing tuple take $t_0,t_1$ from the first unprimed modulus and $t_2$ from the second. The three factors of
\[
 t':=t_0(t_1,m_1)(t_2,m_2)
\]
are pairwise coprime and divide $K/q_0$. Each intersection loses at most $q_0$ by squarefreeness. Thus $T/q_0^2\ll t'\ll T$ and $K/(q_0t')\ll RQ^2S/T$. These divisibilities hold term by term regardless of coincidences with the two primed moduli.

On each of the at most $(q_0,\ell)$ progressions use the factorization $K/q_0=t'\cdot K/(q_0t')$ in \cite[Proposition~4.12(ii), Eq.~(4.21)]{pol14}, as in Lemma~\ref{lem:pre_prescribed_completion_factor}. The incomplete terms on one progression are at most $x^{o(1)}(N/q_0)^{1/2}(T^{1/2}+(RQ^2S/T)^{1/4})$. The complete-sum term and its gcd sum are those of Lemma~\ref{lem:pre_paired_divisor_dispersion}, since the phases and outer summation are identical. In its normalized squared estimate the frequency length is $H\ll x^\epsilon H_*/q_0$. Substitution and $q_0^2S\gg V$ give the upper bound $x^{O(\epsilon)+o(1)}$ times
\[
 \frac{H_*^2 T^{1/2}}{N^{1/2}}+
 \frac{H_*^2(RQ^2 V/T)^{1/4}}{N^{1/2}}+
 \frac{H_*^2}{R}+\frac{H_*}{V}.
\]
The upper and lower bounds on $T$ save $x^{-\eta/2}$ and $x^{-\eta/4}$ in the first two terms. The last two are $O(x^{-\eta})$. Take $\epsilon$ sufficiently small and sum the blocks with the divisor-moment argument of Lemma~\ref{lem:pre_two_prescribed_divisors}.
\end{proof}

\subsection{Prime minorants and moduli with a large prime factor}
\label{subsec:prime_minorants_and_large_prime_factors}

\begin{definition}[Levels for the prime minorant]\label{def:sector_minorant_levels}
Put $w:=(u-.5)_+/2$, $\sigma:=.09519$ and $D_c(w):=\min((.08856-7w)/2,.1775-14w)$. Define $D_1(w)$ as the minimum of $D_c(w),(1-68w)/14,(1-5\sigma-54w)/15$, and $D_2(w)$ as the minimum of $D_c(w),(1-68w)/14,(1-4\sigma-56w)/16$. Define $D_3(w)$ as the minimum of $D_c(w),(1-72w)/24,(1-4\sigma-48w)/16,(1-2\sigma-64w)/20$.
\end{definition}
\begin{lemma}[Distribution and mass of the prime minorant]\label{lem:sector_minorant_input}
There is a minorant $\varrho:=1_{\mathbb P}-b$ on $[x,2x)$ with $b\ge0$ supported on products of five primes at least $x^{.19038}$. Its defect has mass $(\mu+o(1))x/\log x$ with $0\le\mu\le1/50000$. The classical discrepancy estimate holds for $\varrho$. For $r=1,2,3$ the same coherent estimate holds on $r$-fold $x^\delta$-densely divisible moduli through $x^{1/2+2w-\epsilon}$ whenever $0<w<1/12$, $1/2+2w<.59519$, $0<\delta<\min(D_r(w),1/4+w)$ and $\epsilon>0$. \cite[Equations (2.20)--(2.23) and Propositions 2.21--2.22]{oai26}
\end{lemma}

\begin{lemma}[Additive sums with two distinct simple poles]\label{lem:pre_two_inverse_poles}
For a prime $p$, take $A,d\in\mathbb F_p^\times$ and $b\in\mathbb F_p$. Then
\[
 |\sum_{u\ne0,-d}\exp(2\pi\mathrm{i}(bu+A/(u+d)-A/u)/p)|\ll\sqrt p
\]
with an absolute implied constant, where the phase is evaluated in $\mathbb F_p$. \cite[Lemma~4.2]{pol14}
\end{lemma}

\begin{lemma}[Adjoining a prime to a densely divisible cofactor]\label{lem:pre_dense_prime_insertion}
Let $p\nmid m$ be prime, $m$ squarefree, $2\le Z\le Y$ and $r\ge1$. If $m$ is $r$-fold $Z$-densely divisible, then $p^rZ^{r-1}\le mY^r$ suffices for $pm$ to be $r$-fold $Y$-densely divisible. Conversely $r$-fold $Y$-dense divisibility of $pm$ requires $p^r\le mY^r$ for every prime divisor $p$ with complementary factor $m$.
\end{lemma}
\begin{proof}
For $p\le Y$ the sufficient condition follows from Lemma~\ref{lem:pre_dense}. For $p>Y$ put $a:=\log p$, $y:=\log Y$, $z:=\log Z$, $b:=\log m$, $h_0:=0$ and $h_s:=s(a-y)+(s-1)z$ for $s\ge1$. We prove sufficiency by induction on $r$. The new hypothesis is $b\ge h_r$. Fix $j+k=r-1$. List the logarithms $v$ of factors $e$ in $m=de$ for which $d,e$ have orders $j,k$ at mesh $Z$. The list includes $0,b$ and has gaps at most $z$ by dense divisibility of $m$. Dense divisibility of a given order implies every lower order by taking the extreme target $Zm$ in its definition.

If $v\le b-h_j$, put $p$ in $d$. The new first factor has order $j$ at mesh $Y$ by induction, with order zero automatic. If $v\ge h_k$, put $p$ in $e$ by the same argument. Thus the available logarithms of the second factor include the first part of the list through $b-h_j$ and the part from $h_k$ translated by $a$. Both parts are nonempty and their internal gaps are at most $z$. The last point of the first part is at least $b-h_j-\mathbf1_{j>0}z$, and the first point of the second is at most $a+h_k+\mathbf1_{k>0}z$. The gap between the parts is consequently at most
\[
 a+h_j+h_k-b+(\mathbf1_{j>0}+\mathbf1_{k>0})z\le y ,
\]
where the inequality follows from $b\ge h_r$ and the definition of $h_s$. This includes $r=1$, when both orders are zero. The lists reach $0$ and $a+b$, so every target in the definition is covered.

For necessity induct on $r$ using the split $j=r-1,k=0$ for $pm$. The logarithm of a second factor containing $p$ is at least $a$. Otherwise the first factor contains $p$ and has logarithm at least $ra-(r-1)y$ by induction, using the trivial lower bound $a$ when $r=1$. The second logarithm is then at most $a+b-ra+(r-1)y$. Since no gap between allowed logarithms can exceed $y$, these two bounds give $ra\le b+ry$.
\end{proof}

\begin{lemma}[Prime distribution after adjoining one large prime]\label{lem:pre_dense_insertion_distribution}
Let $Q=pm$ be squarefree, $x^{.5219}\le Q\le x^{.5220}$, $p\le x^{.13367}$ prime and $m$ threefold $x^{.0002}$-densely divisible. The discrepancy estimate of Lemma~\ref{lem:pre_distribution} holds on the union of the divisors of all such $Q$, uniformly in the indicated coherent primitive classes and intervals.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:pre_dense_prime_insertion} applies with $r=3$ and $Y:=x^{.0044}$, since $4(.13367)+2(.0002)<.5219+3(.0044)$. Thus every $Q$ has order three at mesh $Y$. For the same cofactor at the lower endpoint $.5219$, the prime-factor inequality $p^3\le Ym$ from Lemma~\ref{lem:pre_dense} gives cutoff $.131575$ on $\log_x p$ when $p$ is the largest prime. The necessary bound of the insertion lemma gives cutoff $.1338$ at the upper endpoint and this mesh.

Deleting a divisor $d$ from an $r$-fold $Y$-densely divisible squarefree integer $Q$ leaves order $r$ at mesh $Yd$. To see this, use induction on $r$. The targets for $Q/d$ at that mesh extend to $YQ$. Choose a split $Q=ab$ at the original target $t$ and mesh $Y$. Divide its factors by $\gcd(a,d)$ and $\gcd(b,d)$, respectively. The resulting second factor lies in $[t/(Yd),t]$, and the two lower orders hold at mesh $Yd$ by induction. The order-zero assertion is automatic.

For $q=Q/d\ge x^{.49999}$ partition $\log_x d$ into intervals $[v,v+.00001]$ with $v$ a nonnegative multiple of $.00001$. Here $v\le.02201$. Put $2\omega:=\max(.00002,.02202-v)$ and $\delta:=.00441+v$. Then $q\le x^{1/2+2\omega-.000005}$ and $q$ is threefold $x^\delta$-densely divisible. Throughout these intervals $240\omega+80\delta\le2.9952<3$, by checking the two affine branches. Lemma~\ref{lem:pre_distribution} applies on the full family in each interval. The number of intervals is fixed. For $q<x^{.49999}$ its classical estimate applies. These estimates give the assertion by summing absolute discrepancies.
\end{proof}

\subsection{Localized prime sums and factorizations of the modulus}
\label{subsec:localized_prime_sums_and_modulus_factorizations}

\begin{lemma}[Three alternatives for a localized prime sum]\label{lem:pre_prime_scale_partition}
Let $1/3<g<2/5$ and let nonnegative exponents sum to one. At least one exponent is at least $1-g$, a subcollection has sum in $[g,1/2]$, or there are three exponents in $[1-2g,g]$ whose pairwise sums are all at least $1-g$.
\end{lemma}
\begin{proof}
Apply \cite[Lemma~3.1]{pol14} with parameter $1/2-g$. In the partition alternative take the smaller part. In the third alternative adding the three pair inequalities also bounds the sum of all the remaining exponents by $(3g-1)/2$.
\end{proof}

\begin{lemma}[Bilinear distribution at prescribed factors of a squarefree modulus]\label{lem:pre_stadlmann_prime_moduli}
Let $\alpha,\beta$ be divisor-bounded coefficient sequences at scales $M,N$, with $MN\asymp x$, $N=x^\gamma\le x^{1/2}$ and $\beta$ satisfying the coprimality-uniform Siegel--Walfisz estimate. Fix $0<\omega<1/12$ and $\delta>0$. Define $I(t):=(t-\delta,t)$ and $v(k):=\log_x k$. For squarefree $q\le x^{1/2+2\omega}$ define $\sigma:=v(q)$. In each of the cases below require a divisor $R\mid q$ with $r:=v(R)\in I(\gamma-3\epsilon)$.

\noindent (a) Require $24\omega+7\delta-5\gamma<-2$ and $8\omega+3\delta<\gamma$.

\noindent (b) Require $24\omega+7\delta-3\gamma<-1$, $8\omega+3\delta<\gamma$, and $U\mid q/R$ with $v(U)\in I(1/2-\gamma-2\omega-6\epsilon)$.

\noindent (c) Require $8\omega+4\delta+2\gamma<1$, $32\omega+10\delta<\gamma$, $48\omega+16\delta-4\gamma<-1$, and divisors $U\mid q/R$ and $D_1\mid R$ with
\[
 v(U)\in I(1-\gamma-6\epsilon-\sigma),\qquad
 v(D_1)\in I(2r+2-\gamma-52\epsilon-4\sigma).
\]
In any one case the sum of the absolute discrepancies of $\alpha*\beta$ on these moduli, relative to the coprime mean in $[x,2x]$, is $O_A(x(\log x)^{-A})$ for every $A>0$. The class is one global primitive class. The estimate allows a fixed divisor-power weight, for all sufficiently small fixed $\epsilon>0$ when the parameter inequalities have fixed positive margins.
\end{lemma}
\begin{proof}
The three divisor conditions define the respective modulus families in \cite[Definition~7 and Lemmas~3, 4 and~6]{sta26}. A class prescribed on a squarefree product extends by the Chinese remainder theorem to a unit at every prime through $x$. The cited estimates are uniform in this choice. For a fixed divisor-power weight apply Cauchy--Schwarz to the unweighted absolute discrepancy sum and its trivially bounded second weighted sum, as in Lemma~\ref{lem:pre_three_smooth}. The latter uses the divisor bound in primitive progressions since $1/2+2\omega<2/3$.
\end{proof}

\begin{lemma}[Three smooth factors with a prescribed divisor]\label{lem:pre_maynard_uniform_three_factors}
Let $MN_1N_2N_3\asymp x$, let the coefficient at scale $M$ be divisor-bounded, and let the three other factors be smooth dyadic weights as in \cite[Proposition~5.4]{may20}. Define $s:=\log_x(QR)$, $t:=\log_x R$, $e:=\log_x M$, and $\Delta:=\max(0,s-1/2)$. If, for fixed $\zeta>0$,
\[
 e+4\Delta+\zeta<t<s-2e-4\Delta-\zeta ,
\]
the sum over $q\asymp Q$, $r\asymp R$ of the maximum absolute coprime-mean discrepancy over primitive classes modulo $qr$ is $O_A(x(\log x)^{-A})$ for every $A>0$.
\end{lemma}
\begin{proof}
The two inequalities imply $M<R x^{-4\Delta-\zeta}$ and $M<Q^{1/2}x^{-2\Delta-\zeta/2}$. These absorb the logarithmic factors of \cite[Proposition~5.4]{may20}, which uses exponent $\log_x(QR)-1/2$ and bounds the sum over both factors with the maximum inside. Dyadic smoothing with derivatives $O(((j+1)\log x)^{Cj})$ is available from Lemma~6.3 of the same reference. A fixed power of $\log x$ in the coefficient can be removed by rescaling and increasing the requested saving.
\end{proof}

\begin{lemma}[Incidence estimate on triply dense moduli]\label{lem:pre_three_incidence_angular}
Use the coefficients of Lemma~\ref{lem:pre_bilinear}, with $N=x^\gamma$ and level $\theta:=1/2+2\omega$. The same estimate holds on triply $x^{\delta'}$-densely divisible moduli for fixed $0<\delta'<\delta$ if $\max(12\omega+6\delta,16\omega+7\delta,.3+8\omega+3.2\delta)<\gamma$, $\gamma<1/2-2\omega$ and $2\gamma+4\omega+2\delta<1$.
\cite[Definition~3.9 and Lemma~3.10(c)]{sy26_176}
\end{lemma}

\begin{lemma}[Three smooth factors]\label{lem:pre_three_smooth_angular}
In Lemma~\ref{lem:pre_three_smooth} take instead $1/30+56\omega/15+4\delta/15<\sigma<1/6$ and $108\omega+2\delta>1$
\cite[Lemmas~3.6 and~3.7(b), cf. Theorem~A.1 on four-cycles]{sy26_176}.
\end{lemma}

\subsection{Ordered minorants and restricted prime products}
\label{subsec:ordered_minorants_and_prime_products}

\begin{definition}[Inputs for the ordered minorant]\label{def:pre_angular_switch}
Put $\theta:=1/2+2\omega$, $L:=1-2a$, $2/5<a<5/12$, $1/10<L<1-I-a<I<a<c<1/2$. Require $2I+3a<2$, $3I+7a<4$, $2I+a>1$ and $\theta+a<1$. Use one squarefree modulus family through $x^{\theta-\epsilon}$ with coherent unit classes and fixed divisor weights. Require every logarithmic saving uniformly under the smooth subdivisions, with fixed padding in the length estimates.
\end{definition}

\begin{definition}[Three distribution inputs]\label{def:pre_angular_switch_inputs}
Require bilinear distribution for shorter exponents in $[a,1/2]$ with both Siegel--Walfisz conditions, including the first eligible prime pair and its positive boundary boxes through $2x^{1-3L}$. Require distribution with a smooth factor of length at least $x^I$ and with three smooth lengths $N_i$ in $[x^{1-2c},x^c]$ satisfying $N_iN_j\ge x^{1-c}$ for $i\ne j$. Use the divisor bounds and auxiliary coprimality conditions of Lemmas~\ref{lem:pre_bilinear} and~\ref{lem:pre_ordered}.
\end{definition}

\begin{lemma}[Ordered minorant with the eligible pairs restored]\label{lem:pre_angular_switch}
Under Definitions~\ref{def:pre_angular_switch} and~\ref{def:pre_angular_switch_inputs} the same discrepancy estimate holds for $\mathbf1_{\mathbb P}-24\mathbf1_{E_a}$, where $E_a$ consists of squarefree products of five primes in $[x,2x)$ with every pair product below $x^a$.
\cite[Lemmas~3.15 and~3.16]{sy26_176}
\end{lemma}

\begin{definition}[Five-prime defect]\label{def:pre_defect_sums}
For the defect in Lemma~\ref{lem:sector_minorant_input}, take $b=b_1+b_2$ as in \cite[Eqs.~(2.20)--(2.22)]{oai26}. Both counts vanish outside $[x,2x)$. For $n\in[x,2x)$ we count labelled factorizations with primes $p_j$ and write $\alpha_j:=\log_x p_j$.
\end{definition}

\begin{definition}[First factorization count]\label{def:pre_defect_first}
Let $b_1(n)$ count the factorizations $n=p_1p_2p_3p_4m$ with every prime factor of $m$ at least $p_4$. Require $.19038\le\alpha_4<\alpha_3<\alpha_2<\alpha_1<.40481$, $\alpha_1+\alpha_2<.40481$ and $\alpha_2+\alpha_3+\alpha_4>.59519$.
\end{definition}

\begin{definition}[Second factorization count]\label{def:pre_defect_second}
Let $b_2(n)$ count the factorizations $n=p_2p_3p_4p_5p_6$ with $.19038\le\alpha_j\le.23848$ for $2\le j\le6$. Require $\alpha_3<\min(\alpha_2,\alpha_4)$, $\alpha_2+\alpha_4<.40481$, $\alpha_2+\alpha_3+\alpha_5>.59519$ and $\alpha_5\le\alpha_6$.
\end{definition}

\begin{definition}[Coprime mean]\label{def:pre_weighted_discrepancy}
For finitely supported $f$, put $C_f(q):=\varphi(q)^{-1}\sum_{(n,q)=1}f(n)$ and $\Delta_f(q,b):=\sum_{n\equiv b\bmod q} f(n)-C_f(q)$. If all prime factors on the support exceed $x^\eta$, the coprimality condition removes only multiples of primes $p\mid q$ with $p>x^\eta$ \cite[p.~159]{sy26_176}.
\end{definition}

\begin{definition}[Restricted prime products]\label{def:pre_restricted_prime_products}
Fix $r$, $u>0$ and intervals $[a_i,b_i]$ of positive exponents. Let $f$ indicate the integers $n<x^u$ admitting a factorization $n=\prod_{i=1}^r p_i$ into distinct primes with $x^{a_i}\le p_i\le x^{b_i}$.
\end{definition}

\begin{lemma}[Distribution of prime products]\label{lem:pre_restricted_prime_products}
For $f$ of Definition~\ref{def:pre_restricted_prime_products} and fixed $A,\epsilon>0$, $\sum_{q\le x^{u/2-\epsilon}}\max_{(b,q)=1}|\Delta_f(q,b)|\ll x^u(\log x)^{-A}$ \cite[Theorem~3.2]{lps17}.
\end{lemma}

\subsection{Dispersion, divisor weights and incidence estimates}
\label{subsec:dispersion_weights_and_incidence}

\begin{definition}[Two modulus factors]\label{def:pre_modulus_margins}
For $Q_1Q_2=x^{1/2+\delta}$, the size conditions in \cite[Proposition~5.3]{may20} are $Q_1^7Q_2^{12}<x^{4-10\epsilon}$ and $x^{2\delta+\epsilon}Q_1<N<x^{1-\epsilon}/Q_1$ for some fixed $\epsilon>0$.
\end{definition}

\begin{definition}[Three dispersion terms]\label{def:pre_dispersion_terms}
For coefficient scales $M,N$ and modulus scales $Q,R$, the three terms in \cite[Eq.~(5.36)]{pol14}, apart from the powers of $x^\epsilon$, are $Q^6R^{5/2}/(M^2N)$, $RQ^4/M^2$ and $R/M$.
\end{definition}

\begin{definition}[Two reciprocal phases]\label{def:pre_two_phase_sum}
Let $D:=[d_1,d_2]$ for squarefree $d_i$ and take $d\mid D$. Put $v_i:=d_i/(d_1,d_2)$, $\delta'_i:=v_i/(v_i,d)$ and $w_i:=(c_i,\delta'_i)/\delta'_i$. For smooth $\psi$ at scale $N$, set $S:=\sum_{n\equiv a\bmod d}\psi(n)e_{d_1}(c_1/n)e_{d_2}(c_2/(n+\tau))$ as in \cite[Eq.~(5.37)]{pol14}.
\end{definition}

\begin{lemma}[Completion of the two phases]\label{lem:pre_two_phase_sum}
In Definition~\ref{def:pre_two_phase_sum}, $|S|\ll_\epsilon D^\epsilon(\sqrt{D/d}+(N/d)w_1w_2)$ for every $\epsilon>0$ \cite[Corollary~4.16, second bound]{pol14}.
\end{lemma}

\begin{definition}[Auxiliary Siegel--Walfisz condition]\label{def:pre_auxiliary_sw}
A coefficient $\beta$ at scale $N$ satisfies this condition if, for some fixed $C$ and every $A>0$, $|\Delta_{\beta\mathbf1_{(\cdot,s)=1}}(q,b)|\ll_A\tau(qs)^C N(\log x)^{-A}$ uniformly in $q,s\ge1$ and $(b,q)=1$ \cite[Definition~3.2]{sy26_176}.
\end{definition}

\begin{lemma}[Convolution]\label{lem:pre_auxiliary_convolution}
If $\beta$ satisfies Definition~\ref{def:pre_auxiliary_sw}, so does $\alpha*\beta$ at $MN$ for divisor-bounded $\alpha$ of scale $1\le M\le x^C$ with $C$ fixed \cite[Lemma~3.12]{sy26_176}.
\end{lemma}

\begin{lemma}[Divisor moments]\label{lem:pre_progression_moment}
For fixed $C,D>0$ and some $B$, $\sum_{n\le y,\ n\equiv b\bmod q}\tau(n)^D\ll_\epsilon (y/q)\tau(q)^B(\log x)^B+x^\epsilon$ for $1<y\le x^C$, $q\ge1$, $b\in\mathbb Z$, $\epsilon>0$ \cite[Lemma~3.11]{sy26_176}.
\end{lemma}

\begin{lemma}[Divisor weights]\label{lem:pre_divisor_weights}
For divisor-bounded $f$ at scale $x$ and squarefree $q\le x^\theta$, $0<\theta<1$, arbitrary logarithmic savings persist with fixed weights $\tau(q)^K$, $K\ge0$ \cite[Lemma~3.6]{sy26_176}.
\end{lemma}

\begin{definition}[Incidence witnesses]\label{def:pre_incidence_windows}
For a modulus $Q$ and fixed $\epsilon>0$, set $R:=x^{\gamma-3\epsilon}$, $U:=x^{1-\gamma-6\epsilon}/Q$ and $V(r):=r^2x^{2-\gamma-52\epsilon}/Q^4$. The witnesses are $r\mid Q$, $u\mid Q/r$, $v\mid r$ with $r/R,u/U,v/V(r)\in(x^{-\delta},1)$ \cite[Definition~3.9, Eq.~(15)]{sy26_176}.
\end{definition}

\begin{lemma}[Incidence witnesses]\label{lem:pre_incidence_windows}
Lemma~\ref{lem:pre_three_incidence_angular} also holds for squarefree $Q\ll x^\theta$ with $Q<x^{1/2-\epsilon}$ or the witnesses of Definition~\ref{def:pre_incidence_windows} for small fixed $\epsilon>0$ \cite[Lemma~3.10(b)]{sy26_176}.
\end{lemma}

\begin{definition}[Long smooth factor]\label{def:pre_long_smooth}
Use the coefficients and singly dense moduli of Lemma~\ref{lem:pre_single_smooth} with $N\ge x^I$ and no upper restriction at $x^{1/2}$. For $0<a<1/2$ with $a+1/2+2\omega<1$, assume the bilinear estimate on $[a,1/2]$ with fixed endpoint slack and Definition~\ref{def:pre_auxiliary_sw} for the complementary coefficient wherever it is used.
\end{definition}

\begin{lemma}[Distribution with a long smooth factor]\label{lem:pre_long_smooth}
Under Definition~\ref{def:pre_long_smooth}, the conclusion of Lemma~\ref{lem:pre_single_smooth} holds for $\alpha*\psi$ \cite[Lemma~3.7(a)]{sy26_176}.
\end{lemma}

\begin{definition}[First eligible pair]\label{def:pre_first_pair}
Under the inequalities of Definition~\ref{def:pre_angular_switch} \cite[Eq.~(17)]{sy26_176}, a pair is eligible if its product is at least $x^a$. Assign each labelled factorization with an eligible pair to its lexicographically first such pair \cite[Lemma~3.15(c)]{sy26_176}.
\end{definition}

\subsection{Fourth and sixth moments in three-factor sums}
\label{subsec:three_factor_moments}

\begin{definition}[Fourier divisors in the three-factor sum]\label{def:pre_fourier_divisors}
Let $P$ be the product of the three Fourier divisors in \cite[Lemma~3.32]{sy26_176} and $b:=\operatorname{rad}(P)$. Removing $b$ changes the modulus scale $Q$ to $Q/b$. Each divisor $v$ of the original squarefree modulus gives a divisor $v/(v,b)$ of the reduced modulus.
\end{definition}

\begin{definition}[Exceptional pairs of rows]\label{def:pre_exceptional_rows}
In \cite[Lemmas~8.29--8.30]{sy26_176} the exceptional cases are equal reduced rows and a zero first determinant for distinct rows. Let $M,U,W$ be the residual, outer and shared scales. Put $H:=U/W$. For frequency $|c|\asymp C$ and shared modulus $w\asymp W$, put $e:=(c,w)$ and $C_0:=C/e$.
\end{definition}

\begin{definition}[Fourth and sixth moment factors]\label{def:pre_moment_factors}
For $e=1$ and $C=K:=xPU/(bQ^2M)$ up to the smooth retreat, the fourth moment uses $M+M^2/\sqrt U$. The sixth uses $M+M^2(bgx^\delta M^{-6/7}/U)^{1/3}$ with $W=gV$ \cite[Lemmas~8.25--8.30, Eq.~(130) and the following fourth moment]{sy26_176}.
\end{definition}

\begin{definition}[Moment monomials]\label{def:pre_moment_normalization}
In Definitions~\ref{def:pre_fourier_divisors}--\ref{def:pre_moment_factors}, let $A$ be the product of the three individual radicals. Let $D$ run over the monomials inside the sixth root in the frequency bound at $e=1$ and $C=K$ \cite[Lemma~8.30]{sy26_176}.
\end{definition}

\begin{lemma}[Moment summation]\label{lem:pre_moment_sums}
For each $D$ in Definition~\ref{def:pre_moment_normalization}, the frequency and divisor sum divided by $x$ is $\ll x^{-1/2+o(1)}QAb^{-7/2}P^{-1/2}V^{-1/4}D^{1/12}$ \cite[Lemma~8.30]{sy26_176}.
\end{lemma}

%% file: 20_proof.tex
\section{Proof of the main theorem}
\label{sec:recovery_budget}

\begin{definition}[Interpolated score relative to one]
\label{def:interpolated_score}
Let $E$ and $F$ denote the inner and full geometric scores of a sieve weight, both divided by the same reference mass $d_0>0$. Recovering a fraction $r$ of the difference $F-E$ gives the score $E+r(F-E)$. We measure the remaining loss $L$ in the same units. For real $E,F,r$, define $B(r):=(1-r)E+rF-1$.
\end{definition}

\begin{lemma}[Criterion for a ratio greater than one]\label{lem:recovery_budget}
Let $d_0,E,F,L$ and $B(r)$ be as in
Definition~\ref{def:interpolated_score}.

(a) Let $p,d$ be the prime numerator and positive ordinary denominator of the weight. If $d_0(B(r)-L)\le p-d$ and $L<B(r)$, then $p/d>1$.
(b) For $E<F$, $L<B(r)$ exactly when $r>(1+L-E)/(F-E)$.
(c) If $E\ge.976524048$ and $F\ge1.007145979$, then $B(4/5)\ge.0010215928$, so (a) applies at $r=4/5$ whenever $L<.0010215928$ and the comparison with $p-d$ holds.
\end{lemma}
\begin{proof}
{\bf Proof of Part (a).} The strict loss bound and $d_0>0$ give $p-d\ge d_0(B(r)-L)>0$. Dividing $p>d$ by $d>0$ gives $p/d>1$.

{\bf Proof of Part (b).} Expanding $B(r)$ shows that $L<B(r)$ is equivalent to $1+L-E<r(F-E)$. Division by $F-E>0$ preserves the strict inequality.

{\bf Proof of Part (c).} The two scores have positive coefficients at $r=4/5$, so their lower bounds give
\[
 B(4/5)=\frac{E+4F}{5}-1
 \ge \frac{0.976524048+4(1.007145979)}{5}-1
 =0.0010215928.
\]
The assumed loss is therefore strictly below $B(4/5)$, and part~(a) gives $p/d>1$.
\end{proof}

\subsection{The inner region covered by classical prime distribution}
\label{subsec:classical_inner_region}

\begin{definition}[Classical region and Trial A]
\label{def:trial_a_grid}
We first determine how much of the prime numerator can be retained using moduli in the classical range.
Fix an admissible tuple of $37$ shifts $h_i$, translated so that $h_i\ge0$.
Set
\[
 N:=8192,\qquad \rho:=1379373467/5000000000,\qquad R:=x^\rho,
 \qquad j(t):=\lceil Nt\rceil.
\]
\end{definition}

\begin{definition}[Admissible outer profiles]
\label{def:outer_profiles}
Use the grid of Definition~\ref{def:trial_a_grid} and the normalized fragment measure $\nu$ of Lemma~\ref{lem:pre_fragments}.
For a fragment configuration $X_j$, write $t_j:=|X_j|$ for the total size in $\log_R$ units.
Let $U$ be a bounded real profile of positive squared norm $I:=\int U^2\,\d \nu^{37}$, supported on $\sum_j j(t_j)\le8191$.
We use profiles constant on a finite grid of total sizes and largest-fragment caps, whose boundaries have measure zero.
\end{definition}

\begin{definition}[Classical retained faces]
\label{def:classical_faces}
Write $V_i$ for the integral of the profile $U$ from Definition~\ref{def:outer_profiles} in coordinate $i$.
For the $36$ retained coordinates define
\[
 C_i:=\{\textstyle\sum_{j\ne i}j(t_j)\le6656\},\qquad
 H_i:={\bf1}_{C_i}V_i,\qquad
 G:=\frac{\rho}{I}\sum_{i=1}^{37}\int H_i^2\,\d \nu^{36}.
\]
\end{definition}

\begin{definition}[Ordinary and detected-shift sums]
\label{def:detected_sums}
Let $A$ and $B_i$ be the Selberg divisor sums obtained by sampling $U$ and $H_i$, respectively, as in Lemma~\ref{lem:pre_coefficients}.
Write $\sum_n'$ for the sum over $x\le n<2x$ in the fixed admissible residue class modulo the presieving modulus $W$.
Put $D_x:=\sum_n' A(n)^2$ and write $P_i(n):={\bf1}_{\mathbb P}(n+h_i)$.
Define $P_x,M_x,T_x$ by summing $P_i(n)$ times $A(n)^2$, $A(n)B_i(n)$ and $B_i(n)^2$, respectively, over $n$ and $i$, and dividing each sum by $D_x$.
\end{definition}

\begin{definition}[Trial A coordinate factors]
\label{def:trial_a_factors}
For the numerical instance, called Trial A, use the ambient cap $246256/393216$ and set $m:=\sum_j j(t_j)$.
The profile is $f(m)\prod_j g(j(t_j))$, where $f$ is given in Definition~\ref{def:trial_a_knots}. Set $g(0):=0$ and
\[
 g(k):=\lfloor\frac{2048N}{2N+144(2k-1)}\rfloor\quad(k\ge1).
\]
\end{definition}

\begin{definition}[Trial A radial knots]
\label{def:trial_a_knots}
Let $f(m):=\lfloor f_0(m)\rfloor$, where $f_0$ is linear between the successive knots
\[
 (0,5),\quad (4096,95),\quad (6144,135),\quad (7168,135),\quad (8192,100).
\]
\end{definition}

\begin{definition}[Trial A shell caps]
\label{def:trial_a_caps}
For $m\le7347$ use the ambient cap.
For $7347<m\le7842$ lower the cap to $196608/393216$, and for $7842<m\le8191$ lower it to $186253/393216$.
The profile vanishes elsewhere.
Its norm is positive because the event that all $37$ coordinates lie in the first cell has positive measure.
Let $a:=8191\rho/N$, $b:=6656\rho/N$, $\delta:=1/200000$ and $\theta:=1/2-\delta$.
\end{definition}

\begin{lemma}[Prime contribution from the classical inner region]
\label{lem:classical_inner_transfer}
Use the faces and sums of Definitions~\ref{def:classical_faces} and~\ref{def:detected_sums} with the caps of Definition~\ref{def:trial_a_caps}.

(a) For $x>1$ and $W\le x^\delta$, both mixed and inner-square moduli are at most $x^\theta$. One has $a+b+\delta<\theta$ and $a+6657\rho/N>1/2$.
(b) If $D_x>0$, then $P_x\ge2M_x-T_x$. For every $\varepsilon>0$, eventually $P_x\ge G-\varepsilon$.
\end{lemma}
\begin{proof}
{\bf Proof of Part (a).} Each coefficient divisor divides a diagonal root in its support. Since $t\le j(t)/N$, the outer and inner divisor products are bounded by $x^a$ and $x^b$, respectively. At a prime shift the detected outer divisor is $1$. A compatible pair with divisor products $u,v$ has modulus $W\operatorname{lcm}(u,v)\le Wuv$. Its exponent is therefore at most $a+b+\delta$ in the mixed pairing and $2b+\delta$ in the inner square. Since $b<a$, the first bound suffices for both. Direct substitution gives
\[
 \theta-(a+b+\delta)=\frac{32535451}{40960000000000}>0,
 \qquad a+6657\rho/N-1/2=\frac{1830543}{80000000000}>0.
\]

{\bf Proof of Part (b).} Expanding $P_i(n)(A(n)-B_i(n))^2\ge0$, summing and dividing by $D_x>0$ gives $P_x\ge2M_x-T_x$. The presieving modulus satisfies $W=x^{o(1)}$, so part~(a) applies eventually. The pairing input applies to both complete products. Since $H_i={\bf1}_{C_i}V_i$, the identity $V_iH_i=H_i^2$ holds pointwise. Summing the two pairing limits over the $37$ shifts gives $M_x\to G$ and $T_x\to G$. For sufficiently large $x$ we have $M_x\ge G-\varepsilon/3$ and $T_x\le G+\varepsilon/3$. Substitution in the finite inequality proves the claim.

For this profile the interval calculation gives $0.847134440\le G\le0.847134536$. Enclose each coarse cell mass by lower and upper sums for the Dickman density, then convolve the $36$ retained coordinates. In a mixed product the retained coordinates satisfy both outer caps, while each independently integrated coordinate satisfies its own cap. Nonnegativity of the trial preserves the bounds in the products and sums. Lemma~\ref{lem:cell_means} bounds the cell means, and Definition~\ref{def:cell_products} gives the ordinary and face sums.

We use the classical pairing input of Lemmas~\ref{lem:pre_distribution} and~\ref{lem:pre_pairing}. On a complete product of coefficient supports with all compatible moduli at most $x^\theta$, for fixed $\theta<1/2$, the normalized prime pairing tends to its harmonic inner product times $\rho/I$. Ordinary counting gives $D_x>0$ for all sufficiently large $x$, since $I>0$ and $2\rho<1$. In the mixed pairing the outer profile is integrated in the detected coordinate. Thus the two harmonic inner products for coordinate $i$ are $\int V_iH_i\,\d \nu^{36}$ and $\int H_i^2\,\d \nu^{36}$.
\end{proof}

\begin{definition}[Boundary mass]
\label{def:boundary_mass}
The cutoff in $C_i$ rounds each retained coordinate up before adding. To keep the mass lost in this rounding, put $s_i:=N\sum_{j\ne i}t_j$, $m_i:=\sum_{j\ne i}j(t_j)$ and define
\[
 D_i:=\{s_i\le6656\},\qquad
 \gamma:=\frac{\rho}{I}\sum_{i=1}^{37}\int_{D_i\setminus C_i} V_i^2\,\d \nu^{36}.
\]
Here $D_i$ is a region in the retained coordinates, and $D_x$ is the ordinary denominator defined above.
\end{definition}

\begin{lemma}[Prime contribution from cells crossing the classical cutoff]
\label{lem:classical_boundary_credit}
With $\gamma$ as in Definition~\ref{def:boundary_mass} and under the pairing input of Lemma~\ref{lem:classical_inner_transfer}, for every $\varepsilon>0$ and all sufficiently large integers $x$ one has $P_x\ge G+\gamma-\varepsilon$. The extra integral is supported on $6657\le m_i\le6691$. For Trial~A,
\[
 0.003747623\le\gamma\le0.003747630,\qquad
 0.850882064\le G+\gamma\le0.850882165.
\]
\end{lemma}
\begin{proof}
Since $0\le j(t)-Nt<1$, summation over the $36$ retained coordinates gives $s_i\le m_i<s_i+36$. Thus $C_i\subseteq D_i$, and on $D_i\setminus C_i$ the integer $m_i$ lies between $6657$ and $6691$.

To apply the finite-grid pairing input, retain the boxes with $\sum_{j\ne i}\lceil 2^k Nt_j\rceil\le 2^k\cdot6656$, for a fixed integer $k\ge0$. Every retained root has divisor product at most $x^{6656\rho/N}$. Lemma~\ref{lem:classical_inner_transfer}(a) therefore covers both complete pairing products. Applying its square comparison to $V_i$ restricted to these boxes gives their normalized squared integral, up to an arbitrarily small error, as a lower bound for $P_x$. The boxes increase with $k$ and exhaust $s_i<6656$, since their rounded sum divided by $2^k$ is less than $s_i+36/2^k$. The boundary $s_i=6656$ has measure zero by absolute continuity of the coordinate totals. Monotone convergence gives the limiting score $G+\gamma$ by disjoint additivity. Choose $k$ so the omitted integral is below $\varepsilon/2$, then take $x$ large enough that the pairing error is below $\varepsilon/2$.

For the numerical bounds, fix the two outer shells in the expansion of $V_i^2$ and a coarse retained box with $m_i=6656+d$. In the variables $z_j:=Nt_j-(j(t_j)-1)$ the retained part of this box is the part of the unit cube with $\sum_{j\ne i}z_j\le36-d$. Its fraction of the box volume is
\[
 p_d:=\frac{1}{36!}\sum_{r=0}^{36-d}(-1)^r\binom{36}{r}(36-d-r)^{36},\qquad 1\le d\le35,
\]
by inclusion--exclusion on the simplex, translating each of the $r$ coordinates that exceed one. The shared coordinates have the smaller of the two shell caps. For this cap the Dickman density decreases, so on each coarse cell the mean density of the next cell is a lower bound and that of the preceding cell is an upper bound. On the first cell use $1$ as the upper bound. Integrating these constant bounds over the clipped box contributes the factor $p_d$ to each product. The two erased coordinates retain their original shell integrals. All profile factors are nonnegative. Summing over $d$ and the shell pairs and dividing by the opposite endpoint for $I$ bounds $\gamma$. Adding the coarse core before division gives the stated interval for $G+\gamma$. Use the directed Dickman means of Lemma~\ref{lem:cell_means} and the product recurrence of Definition~\ref{def:cell_products}.
\end{proof}

\begin{definition}[First unit strip]
\label{def:first_unit_strip}
For Trial~A the equality $g(0)=0$ in Definition~\ref{def:trial_a_factors} leaves one extra grid unit available on a prime shift. Write $S_i:=\{6656<s_i\le6657\}$ and let
\[
 \eta:=\frac{\rho}{I}\sum_{i=1}^{37}\int_{S_i} V_i^2\,\d \nu^{36}.
\]
\end{definition}

\begin{lemma}[Arithmetic credit for the first unit strip]
\label{lem:unit_strip_credit}
For Trial~A, with $\eta$ as in Definition~\ref{def:first_unit_strip} and under the pairing input of Lemma~\ref{lem:classical_inner_transfer}, one has $0.000213012\le\eta\le0.000213013$. For every $\varepsilon>0$ and all sufficiently large integers $x$,
\[
 P_x\ge G+\gamma+\eta-\varepsilon\ge0.851095076-\varepsilon.
\]
\end{lemma}
\begin{proof}
Fix a detected shift $i$ and write $J_\ell:=\lceil N\log_R r_\ell\rceil$ for the grid index of a sampled diagonal root. By the coefficient formula in Lemma~\ref{lem:pre_coefficients}, each nonzero outer coefficient $\lambda_{\boldsymbol d}$ has a contributing root $\boldsymbol r$ with nonzero profile and $d_\ell\mid r_\ell$ for every $\ell$. The support of Trial~A gives $\sum_\ell J_\ell\le8191$. Its factor $g(J_i)$ is nonzero, so $J_i\ge1$. At a prime $n+h_i$ the divisor $d_i$ is $1$, since $d_i\le r_i\le x^{8191\rho/N}<x\le n+h_i$. Hence the full surviving divisor product $u$ satisfies
\[
 u=\prod_{\ell\ne i}d_\ell\le\prod_{\ell\ne i}r_\ell
 \le x^{(\rho/N)\sum_{\ell\ne i}J_\ell}\le x^{8190\rho/N}.
\]
This bound holds for every surviving coefficient because each has such a root.

Set $D_i^+:=\{s_i\le6657\}$. Approximate $D_i^+$ from inside by the boxes of Lemma~\ref{lem:classical_boundary_credit} applied to the rescaled coordinates $(6656/6657)Nt_\ell$. Each inner coefficient in these boxes has divisor product $v\le x^{6657\rho/N}$ by coordinatewise divisibility. For $W\le x^\delta$ the mixed modulus $W\operatorname{lcm}(u,v)$ is at most $x^{\delta+(8190+6657)\rho/N}$. Since $8190+6657=8191+6656$, Lemma~\ref{lem:classical_inner_transfer}(a) places this below $x^\theta$. The inner-square modulus satisfies the same bound since $2\cdot6657<8190+6657$.

For each fixed grid, the classical mixed and inner-square pairings therefore have the same limit, the normalized integral of $V_i^2$ over its retained boxes, summed over $i$. The square comparison in Lemma~\ref{lem:classical_inner_transfer}(b) transfers this integral to $P_x$. The boxes exhaust $D_i^+$ up to the null face $s_i=6657$. First choosing the grid for error below $\varepsilon/2$, then $x$ for error below $\varepsilon/2$, gives the score on $D_i^+$ with error at most $\varepsilon$. Since $D_i^+=D_i\sqcup S_i$, this score is $G+\gamma+\eta$.

For the numerical value, extend the cube fractions of Lemma~\ref{lem:classical_boundary_credit} by $p_0:=1$ and $p_{36}:=0$. In a coarse box with $m_i=6656+d$ the strip occupies volume fraction $p_{d-1}-p_d$ for $1\le d\le36$. These are all contributing boxes since $s_i\le m_i<s_i+36$. Applying the same cellwise density bounds to each positive shell-pair term, using these fractions and the original denominator $I$, gives the stated interval for $\eta$ by the fractional-cell bounds of Definition~\ref{def:cell_products}. Adding its lower endpoint to $0.850882064$ from Lemma~\ref{lem:classical_boundary_credit} gives the second inequality.
\end{proof}

\subsection{Regional bounds for Trial A}
\label{subsec:regional_loss}

\begin{definition}[Regional pairings]
\label{def:regional_scores}
Write $P_*:=\liminf_{x\to\infty}P_x$.
For a family $J:=(J_i)_{i=1}^{37}$ of measurable regions in the retained coordinates, define its geometric score by
\[
 q(J):=\frac{\rho}{I}\sum_{i=1}^{37}\int_{J_i} V_i^2\,\d \nu^{36}.
\]
Thus $F=q(\mathrm{all})$.
\end{definition}

\begin{definition}[Prime pairings of the inner tests]
\label{def:inner_pairings}
We first give the comparison that allows credits for three disjoint regions to be combined with the same outer weight $A^2$ and denominator $D_x$.
For three real inner tests $B_{r,i}(n)$, indexed by $0\le r\le2$, define the symmetric pairing
\[
 \langle U,V\rangle_x:=\frac{1}{D_x}\sum_{i=1}^{37}\sum_n' P_i(n)U_i(n)V_i(n).
\]
With $A_i:=A$, set $H_r(x):=2\langle A,B_r\rangle_x-\langle B_r,B_r\rangle_x$ and $K(x):=2\sum_{r<t}\langle B_r,B_t\rangle_x$.
\end{definition}

\begin{lemma}[Combining regional prime estimates]\label{lem:regional_prime_comparison}
For the pairings of Definition~\ref{def:inner_pairings}, if the partition has three regions and $D_x>0$, then $P_x\ge\sum_{r=0}^2 H_r(x)-K(x)$. Suppose that for every $e>0$ the three tests can be chosen together so that eventually $H_r(x)\ge c_r-e$ for all $r$ and $K(x)\le k+e$. Then $P_*\ge\sum_{r=0}^2 c_r-k=F-\sum_{r=0}^2(q_r-c_r)-k$.
\end{lemma}
\begin{proof}
Summing $P_i(n)(A(n)-\sum_r B_{r,i}(n))^2\ge0$ over $i,n$ and dividing by $D_x$ gives the first inequality after expansion. Each unordered pair occurs twice in the square, which gives the coefficient and sign of $K(x)$. Fix $e>0$ and use the simultaneous estimates to obtain $P_x\ge\sum_r c_r-k-4e$ for all sufficiently large $x$. Since $P_x$ is a weighted average of counts between $0$ and $37$, taking its lower limit and then letting $e$ decrease to zero gives $P_*\ge\sum_r c_r-k$. Disjoint additivity of the integral gives $F=q_0+q_1+q_2$, proving the equality.
\end{proof}

\begin{definition}[Regional differences]
\label{def:regional_differences}
Use the actual retained total $s_i$ to define the three regions in increasing order by $s_i\le6657$, $6657<s_i\le7005$, and $s_i>7005$. For Trial~A only the first region has been transferred so far. The outstanding entry for a region is its geometric score less the credit used in the prime comparison.
\end{definition}

\begin{lemma}[Regional estimates for Trial A]\label{lem:trial_a_regional_loss}
For Trial~A, with the scores and regions of Definitions~\ref{def:regional_scores} and~\ref{def:regional_differences}, $q_0=G+\gamma+\eta$, $F-P_*\le q_1+q_2$, and $.156050897\le q_1+q_2\le.156050932$. Even full middle credit gives $q_0+q_1\le.917265855$, so a score exceeding one requires more than $.082734145$ of net upper-region credit.
\end{lemma}
\begin{proof}
Lemmas~\ref{lem:classical_inner_transfer}, \ref{lem:classical_boundary_credit} and \ref{lem:unit_strip_credit} transfer, respectively, the rounded core, the remainder through $s_i=6656$, and the strip $6656<s_i\le6657$. These three disjoint pieces have scores $G,\gamma,\eta$ and union $s_i\le6657$. Taking the inner test of Lemma~\ref{lem:unit_strip_credit} on a sufficiently fine grid and $B_1=B_2=0$ in Lemma~\ref{lem:regional_prime_comparison} gives $K=0$ and $P_*\ge q_0$. Subtracting from $F$ gives $F-P_*\le F-q_0=q_1+q_2$. Thus the outstanding sum bounds the arithmetic loss even if the prime quotient exceeds this comparison.

For the numerical endpoints, let $p_d$ be the cube fraction in Lemma~\ref{lem:classical_boundary_credit}, extended by $p_d:=1$ for $d\le0$ and $p_d:=0$ for $d\ge36$. In a coarse box with retained index sum $m$, the volume below the actual cutoff $b$ is a fraction $p_{m-b}$ of the whole box. With $a:=p_{m-6657}$ and $b':=p_{m-7005}$ the three fractions are $a,b'-a,1-b'$. They sum to one in every box. For each outer-shell pair, a whole box uses the Dickman cell means and a partially included box uses the adjacent-cell density bounds of Lemma~\ref{lem:classical_boundary_credit}. Each product uses the smaller shared cap and the original two erasure integrals. Summing the nonnegative terms and dividing each numerator by the opposite endpoint for the common denominator gives the stated bounds by the fractional-cell bounds of Definition~\ref{def:cell_products}.

For the two unions, the same calculation uses fractions $1-a$ and $b'$ directly. It gives the stated interval for $q_1+q_2$ and $0.917265738\le q_0+q_1\le0.917265855$. Subtracting the last upper endpoint from $1$ gives the required strict threshold for the net upper-region credit.

The componentwise enclosures on the ordinary denominator of Trial~A are
\begin{center}
\begin{tabular}{@{}lrrcc@{}}
\hline
Actual retained total & \multicolumn{2}{c}{Geometric score} & Credit & Outstanding \\
 & Lower & Upper & & \\
\hline
$s_i\le6657$      & $0.851095076$ & $0.851095178$ & $q_0$ & $0$ \\
$6657<s_i\le7005$ & $0.066170656$ & $0.066170683$ & $0$   & $q_1$ \\
$s_i>7005$        & $0.089880225$ & $0.089880265$ & $0$   & $q_2$ \\
\hline
Full support      & $1.007145979$ & $1.007146104$ & $q_0$ & $q_1+q_2$ \\
\hline
\end{tabular}
\end{center}
\end{proof}

\subsection{Arithmetic credit in the middle band}
\label{subsec:middle_band_credit}

\begin{definition}[Four middle subbands]
\label{def:middle_subbands}
Put $h:=\rho/N$, $v:=1/200000$ and $J_j:=\lceil Nt_j\rceil$.
The following four regions use the rounded retained sum $m_i:=\sum_{j\ne i}J_j$.
Each row gives inclusive integer endpoints $l,u$ and a fragment cap $c/393216$ in $\log_R$ units.
\end{definition}

\begin{definition}[Middle-subband endpoints]
\label{def:middle_endpoints}
\leavevmode\par\nobreak
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\hline
$l$ & $u$ & $c$ & $\delta$ & $\omega$\\ \hline
6693 & 6750 & 38484 & .0270 & .0017\\
6751 & 6800 & 34208 & .0240 & .0025\\
6801 & 6900 & 25656 & .0180 & .0042\\
6901 & 7005 & 16391 & .0115 & .0059\\ \hline
\end{tabular}
\end{center}
\end{definition}

\begin{definition}[Middle-subband credit]
\label{def:middle_credit}
Let $J_{ri}$ consist of the configurations in row $r$ of Definition~\ref{def:middle_subbands} with all retained coordinates satisfying its fragment cap, or with exactly one violating coordinate whose index is at most $1484$.
Since $s_i\le m_i<s_i+36$, every row lies inside $6657<s_i\le7005$.
Define $J_i:=\bigcup_r J_{ri}$ and $C:=q((J_i)_i)$.
\end{definition}

\begin{lemma}[Moduli for the four middle subbands]\label{lem:middle_moduli}
Fix a row of Definition~\ref{def:middle_endpoints} and a sufficiently large $x$. For its mixed pairing with Trial~A, every compatible modulus $q$ is at most $x^{1/2-v}$ or is squarefree, singly $x^\delta$-densely divisible, and at most $x^{1/2+2\omega-1/20000}$. All pairings between two inner tests from the four rows or the covered region of Lemma~\ref{lem:unit_strip_credit} have moduli below $x^{0.471808}$.
\end{lemma}
\begin{proof}
Let $D,E$ be the surviving outer and inner coefficient products. The sampled-root formula in Lemma~\ref{lem:pre_coefficients} gives coordinatewise divisibility. Thus $D\le x^{8190h}$ by Lemma~\ref{lem:unit_strip_credit}, and every prime dividing $D$ is at most $x^{\rho\,246256/393216}<x^{.173}$. Factor $E=Te$, where $e$ is the exceptional coordinate divisor, or $1$ if there is none. The caps give $p\le x^{\rho c/393216}\le x^\delta$ for $p\mid T$ prime, $e\le x^{1484h}<x^{.05}$, and $E\le x^{uh}$. These bounds pass to divisors even when the lower endpoint $l$ of the row does not.

Compatibility gives $q=W[D,E]$, squarefree and divisible by $T$. If $q>x^{1/2-v}$, then $q\le W D T e$ and $W\le x^v$ imply $T>x^{.174}$, since $v+8190h+.05+.174<1/2-v$. Every prime of $q$ is at most $x^{.173}$ by the outer cap, the two bounds on factors of $E$, and $W\le x^v$. Put $Y:=x^\delta$. For a prime $p\mid q$ with $p>Y$, all primes of $T$ are smaller than $p$. Since $q$ is squarefree and $T\mid q$, the product $q_{<p}$ of its primes below $p$ is at least $T>p$. The order-one criterion in Lemma~\ref{lem:pre_dense} gives single dense divisibility, including when $D$ and $E$ share primes. In each row, direct substitution gives
\[
 v+(8190+u)h<1/2+2\omega-1/20000,\qquad 108\omega+30\delta<1.
\]
The first inequality and $q\le WDE$ give the mixed level. For any two inner tests the exponent is at most $v+2\cdot7005h<0.471808$, since each retained coefficient product is at most $x^{7005h}$.
\end{proof}

\begin{lemma}[Arithmetic bounds in the middle band]\label{lem:middle_band_loss}
For the original Trial~A weight and the credit $C$ of Definition~\ref{def:middle_credit}, $P_*\ge q_0+C\ge0.860211379$. The four rows together satisfy $0.009116303\le C\le0.009119031$. The outstanding score on the entire middle band and the resulting total arithmetic loss satisfy
\[
 0.057051625\le q_1-C\le0.057054380,\qquad F-P_*\le0.146934629.
\]
\end{lemma}
\begin{proof}
Use the four canonical inner profiles $\mathbf1_{J_{ri}}V_i$ together with the covered test on the fixed approximating grid of Lemma~\ref{lem:unit_strip_credit}. For each mixed row pairing split its modulus family at $x^{1/2-v}$. Below the cutoff use Lemma~\ref{lem:pre_distribution}. Above it, Lemma~\ref{lem:middle_moduli} and $108\omega+30\delta<1$ give the full-prime estimate of Lemma~\ref{lem:pre_distribution} with retreat $1/20000$. This estimate is uniform in a primitive global class fixed outside the modulus sum, as required in Lemma~\ref{lem:pre_pairing}. Summing the two error bounds gives that equation on the complete mixed support of each row. The covered test uses Lemma~\ref{lem:unit_strip_credit}. Every inner pair, including distinct rows and the covered test, lies in the classical range by Lemma~\ref{lem:middle_moduli}.

The profiles are bounded. Their cutoff faces have measure zero: coordinate totals have a density, and the fragment intensity $\d t/t$ gives zero mass to a fragment at a specified positive cap. Thus Lemma~\ref{lem:pre_pairing} gives all the pairing limits on the same ordinary denominator. Distinct profiles have disjoint supports, so each off-diagonal inner product has limit zero. Each diagonal limit equals its mixed limit because $V_i(\mathbf1_J V_i)=(\mathbf1_J V_i)^2$. With $B_i$ the sum of all five tests, the square comparison $P_x\ge2\langle A,B\rangle_x-\langle B,B\rangle_x$ gives the covered grid score plus $C$ in the lower limit. Exhausting $s_i\le6657$ as in Lemma~\ref{lem:unit_strip_credit} yields $P_*\ge q_0+C$.

For the integral, let $a$ be the polynomial of the $g(j)^2$-weighted cell masses satisfying the row cap. Let $b$ contain, through cell $1484$ only, the unrestricted cell mass minus its capped mass with the same weight. The retained polynomial is $a^{35}(a+36b)$ because a violating slot is unique. The row cap and the maximum exceptional total are below every outer shell cap. Thus at each index $m$ the retained coefficient multiplies the square of the sum of the three outer erasure integrals, with each erasure retaining its own cap. Sum over the row, multiply by $37\rho$ with the cell normalization of Lemma~\ref{lem:trial_a_regional_loss}, and divide by the original ordinary mass. Use opposite endpoints for subtraction and division as in Definition~\ref{def:cell_products}. In units of $10^{-9}$ the endpoints are
\[
\begin{array}{c|rr}
 m_i & \text{lower} & \text{upper}\\ \hline
 6693\text{--}6750&4285799&4286402\\
 6751\text{--}6800&2776497&2777065\\
 6801\text{--}6900&2006455&2007594\\
 6901\text{--}7005&47551&47971\\ \hline
 \text{union}&9116303&9119031
\end{array}
\]
The union is summed before rounding. Adding its lower endpoint to $0.851095076$ gives the prime bound. Subtracting opposite endpoints from the middle score in Lemma~\ref{lem:trial_a_regional_loss} gives the interval for $q_1-C$. Finally $F-P_*\le q_1+q_2-C\le0.156050932-0.009116303=0.146934629$.
\end{proof}

\subsection{Arithmetic credit in the upper region}
\label{subsec:upper_region_credit}

\begin{definition}[Five upper tests]
\label{def:upper_tests}
We split the actual retained total $s_i>7005$ at $7035,7070,7105,7140,7175$ and $7207$.
In each of the first five rows, a retained coordinate violates the cap if its largest fragment exceeds $c/393216$ in $\log_R$ units.
Let $K_{ri}$ consist of the configurations with $l<s_i\le u$ and at most six violating coordinates.
If there are exactly $k\ge1$ of them, each must satisfy $J_j\le b_k$, where
\[
 b_k:=\lfloor\frac{0.224}{(k+1)h}\rfloor,\qquad
 (b_1,\ldots,b_6)=(3325,2217,1662,1330,1108,950).
\]
\end{definition}

\begin{definition}[Upper-test parameters]
\label{def:upper_parameters}
The cap and distribution parameters for each row are as follows.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\hline
$l$ & $u$ & $c$ & $10^4\delta$ & $10^5\omega$\\ \hline
7005 & 7035 & 14681 & 103 & 639\\
7035 & 7070 & 11687 & 82 & 698\\
7070 & 7105 & 8552 & 60 & 757\\
7105 & 7140 & 5558 & 39 & 816\\
7140 & 7175 & 2565 & 18 & 875\\ \hline
\end{tabular}
\end{center}
\end{definition}

\begin{definition}[Covered upper region]
\label{def:upper_coverage}
Set $K_i:=\bigcup_{r=1}^5 K_{ri}$ and $C_{\rm u}:=q((K_i)_i)$.
These tests give zero credit above $7175$.
The split at $7207$ identifies the limit of the mixed product bound at integer endpoints.
The order-one condition $108\omega+30\delta<1$ with $\delta>0$ requires $1/2+2\omega<1/2+1/54$, whereas $v+(8190+7208)h>1/2+1/54$.
We obtain dense divisibility first for the inner divisor product and then for the full mixed modulus.
\end{definition}

\begin{lemma}[Factorization for the upper-region tests]\label{lem:upper_row_moduli}
For each of the five rows of Definition~\ref{def:upper_tests} with parameters from Definition~\ref{def:upper_parameters} and all sufficiently large $x$, every compatible mixed modulus $q$ for the original outer weight and the test on $K_{ri}$ satisfies $q\le x^{1/2-v}$ or is squarefree, singly $x^\delta$-densely divisible, and at most $x^{1/2+2\omega-1/20000}$. In each row $108\omega+30\delta<1$. Every inner pair drawn from these rows and the five tests of Lemma~\ref{lem:middle_band_loss} has modulus below $x^{0.484}$.
\end{lemma}
\begin{proof}
Let $D,E$ be the outer and inner coefficient products. For a nonzero inner coefficient choose a contributing root as in Lemma~\ref{lem:pre_coefficients}. Coordinatewise divisibility gives $E\le x^{uh}$ from the actual total of this root. Factor $E=Te$, where $T$ is the product from its cap-satisfying coordinates. Put $Y:=x^\delta$. Every prime in $T$ is at most $x^{\rho c/393216}\le Y$ by the row parameters. If the root has $k\ge1$ violating coordinates, put $b:=b_k h$. Each of their divisors is at most $x^b$, so $e\le x^{kb}$ and every prime of $e$ is at most $x^b$. For $k=0$ take $e:=1$ and $b:=0$. In either case $(k+1)b\le0.224$.

Compatibility gives the squarefree modulus $q=W[D,E]$. Suppose $q>x^{1/2-v}$. Since $q\le WDE$, $W\le x^v$ and $D\le x^{8190h}$ by Lemma~\ref{lem:unit_strip_credit}, one has $E>x^{0.224}$ by $2v+8190h+0.224<1/2$. Hence $T=E/e>x^{0.224-kb}\ge x^b$. The $Y$-smooth integer $T$ is singly $Y$-densely divisible. If $N$ is singly $Y$-densely divisible and a new prime $p$ satisfies $p\le YN$, then $Np$ is singly $Y$-densely divisible by the order-one insertion step of Lemma~\ref{lem:pre_dense}. Indeed a divisor in $[t/Y,t]$ comes from $N$ for $1\le t\le YN$, and otherwise from multiplying a divisor for target $t/p$ by $p$. Adjoining the primes of $e$ therefore gives dense divisibility of $E$. Every prime of $q/E$ divides $W$ or $D$, and is at most $x^{0.173}<E$ by the outer cap of Lemma~\ref{lem:middle_moduli}. Adjoining these primes gives the claim for $q$, even when $D$ and $E$ overlap.

Direct substitution gives $v+(8190+u)h<1/2+2\omega-1/20000$ and $108\omega+30\delta<1$ in each row. The first inequality bounds $q\le WDE$. All ten inner tests have divisor product at most $x^{7175h}$, so their pairwise moduli have exponent at most $v+2\cdot7175h<0.484$.
\end{proof}

\begin{lemma}[Arithmetic bounds in the upper region]\label{lem:upper_region_loss}
For Trial~A, with $C_{\rm u}$ as in Definition~\ref{def:upper_coverage}, $P_*\ge q_0+C+C_{\rm u}\ge.861556984$. The upper credit lies in $[.001345605,.001353914]$, the outstanding upper score in $[.088526311,.088534660]$, and $F-P_*\le.145589024$. The part above $7207$ carries more outstanding score than the other six intervals combined.
\end{lemma}
\begin{proof}
Use $\mathbf1_{K_{ri}}V_i$ for the five upper tests. The actual-total cuts, cell-index cuts and fragment caps have null boundaries under the fragment measure, as in Lemma~\ref{lem:middle_band_loss}. For each mixed pairing with $A$, Lemma~\ref{lem:upper_row_moduli} splits the complete compatible modulus family between Lemma~\ref{lem:pre_distribution} and Lemma~\ref{lem:pre_distribution}. Both estimates are uniform in the primitive global class required by Lemma~\ref{lem:pre_pairing}. All inner pairs are in the classical range by Lemma~\ref{lem:upper_row_moduli}. For a fixed covered grid, sum the five previous tests and the five upper tests. Their profiles are pairwise disjoint since the middle profiles have $s_i\le7005$ and the upper intervals are disjoint. By Lemma~\ref{lem:pre_pairing}, each normalized off-diagonal pairing tends to zero and each diagonal pairing has the same limit as its mixed pairing with $A$. The square comparison of Lemma~\ref{lem:classical_inner_transfer} now gives the covered grid score plus $C+C_{\rm u}$. Passing to the limit over covered grids gives the first inequality for $P_*$.

For the numerical bounds, in a box of rounded total $m$ the volume fraction in $(l,u]$ is $p_{m-u}-p_{m-l}$ by Lemma~\ref{lem:classical_boundary_credit}; in the tail it is $1-p_{m-7207}$. These seven fractions sum to $1-p_{m-7005}$, accounting for every point in the upper region up to null faces. Integrating the unrestricted scores uses the outer-shell pairs of Lemma~\ref{lem:trial_a_regional_loss}.

For a tested row, let $a$ be the polynomial of capped cell masses with weights $g(j)^2$ and let $d_k$ contain the unrestricted minus capped masses with the same weights through cell $b_k$. Configurations with exactly $k$ violating slots have retained polynomial $\binom{36}{k}a^{36-k}d_k^k$. Summing these terms for $1\le k\le6$ and adding $a^{36}$ counts each configuration once. The row caps and $b_1/N$ lie below every outer-shell cap, so the two erased coordinates integrate independently with their respective outer caps, as in Lemma~\ref{lem:middle_band_loss}.

For each $m$, let $I_-,I_+$ bound the whole retained coefficient and let $L,H$ bound its density summed over boxes of that total, in unit-cube coordinates. The neighboring Dickman cell means in Lemma~\ref{lem:classical_boundary_credit} give $L,H$, with opposite endpoints for each subtraction defining $d_k$. For a common volume fraction $z$, direct integration and subtraction of its complement enclose the clipped coefficient between
\[
 \max\{zL,I_--(1-z)H\}\quad\text{and}\quad
 \min\{zH,I_+-(1-z)L,I_+\}.
\]
Multiply these bounds by the squared erasure sum, normalize by the original ordinary mass as in Definition~\ref{def:cell_products}, and round outward. Sum the five unrounded credits before taking the endpoints for $C_{\rm u}$.

Subtracting opposite endpoints from $q_2$ in Lemma~\ref{lem:trial_a_regional_loss} gives the outstanding upper interval. Applying $P_*\ge q_0+C+C_{\rm u}$ to the bounds of Lemmas~\ref{lem:trial_a_regional_loss} and~\ref{lem:middle_band_loss} gives $P_*\ge0.860211379+0.001345605$ and $F-P_*\le0.146934629-0.001345605$. Finally the six intervals through $7207$ together leave at most $0.088534660-0.059573344=0.028961316$, which is smaller than the tail alone.

The modulus bounds allow the five upper tests to enter the same prime comparison as the covered and middle regions. The uncovered mass is evaluated separately in each radial interval.
The componentwise enclosures on the indicated denominators are
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\hline
$s_i$ & Geometric score & Upper-region credit & Outstanding score\\ \hline
$(7005,7035]$ & $[4914057,4914086]$ & $[993890,998723]$ & $[3915334,3920196]$\\
$(7035,7070]$ & $[5560031,5560067]$ & $[333608,336266]$ & $[5223765,5226459]$\\
$(7070,7105]$ & $[5367264,5367303]$ & $[18086,18737]$ & $[5348527,5349217]$\\
$(7105,7140]$ & $[5165416,5165459]$ & $[20,185]$ & $[5165231,5165439]$\\
$(7140,7175]$ & $[4954067,4954113]$ & $[0,5]$ & $[4954062,4954113]$\\
$(7175,7207]$ & $[4345923,4345969]$ & $0$ & $[4345923,4345969]$\\
$(7207,\infty)$ & $[59573344,59573390]$ & $0$ & $[59573344,59573390]$\\ \hline
\end{tabular}
\end{center}
\end{proof}

\subsection{Combined prime comparison for Trial A}
\label{subsec:combined_prime_comparison}

\begin{definition}[Residual prime square]
\label{def:residual_square}
On the $k$th covered grid of Lemma~\ref{lem:unit_strip_credit}, let $B^{(k)}$ be the sum of the covered test, the four middle tests and the five upper tests. Write $q_{0,k}$ for the covered grid score. With $A$ denoting the original outer divisor sum at every shift, define
\[
 R_{x,k}:=\langle A-B^{(k)},A-B^{(k)}\rangle_x,\qquad
 L:=(q_1-C)+(q_2-C_{\rm u}).
\]
Here $R_{x,k}$ is the prime-weighted square with denominator $D_x$, and $L$ is the geometric score left outside the ten tests in the grid limit.
\end{definition}

\begin{theorem}[Combined prime comparison for Trial A]\label{thm:combined_prime_comparison}
For each fixed $k$, with $R_{x,k}$ as in Definition~\ref{def:residual_square}, the original prime quotient satisfies
\[
 P_x=R_{x,k}+q_{0,k}+C+C_{\rm u}+o_{x\to\infty}(1).
\]
For every $\varepsilon>0$ there is a fixed $k$ such that all sufficiently large integers $x$ satisfy $|P_x-R_{x,k}-(F-L)|<\varepsilon$. Consequently,
\[
 P_*\ge F-L=q_0+C+C_{\rm u}\ge0.861556986,\qquad
 F-P_*\le L,\qquad 0.145577954\le L\le0.145589022.
\]
\end{theorem}
\begin{proof}
For $D_x>0$, expanding the square in $R_{x,k}$ gives the exact identity
\[
 P_x-R_{x,k}=2\langle A,B^{(k)}\rangle_x-\langle B^{(k)},B^{(k)}\rangle_x.
\]
The ordinary mass $I>0$ gives $D_x>0$ eventually by Lemma~\ref{lem:pre_pairing}. For fixed $k$, label the ten component tests $B_a$ and their geometric scores $g_a$. Lemmas~\ref{lem:unit_strip_credit}, \ref{lem:middle_band_loss} and~\ref{lem:upper_region_loss} give $\langle A,B_a\rangle_x\to g_a$ and $\langle B_a,B_a\rangle_x\to g_a$ on this denominator. For $a\ne b$, Lemma~\ref{lem:upper_row_moduli} places the pairing in the classical range. Its limit is zero by disjointness of the two profiles and Lemma~\ref{lem:pre_pairing}. Thus the ten mixed terms sum to $\sum_a g_a+o(1)$. The inner square has ten diagonal terms and twice the sum over the $45$ unordered distinct pairs, giving the same limit $\sum_a g_a=q_{0,k}+C+C_{\rm u}$.

By grid exhaustion, $q_{0,k}\to q_0$. Choose $k$ with $|q_{0,k}-q_0|<\varepsilon/2$, then take $x$ large enough that the fixed-grid error is below $\varepsilon/2$ in absolute value. Lemma~\ref{lem:trial_a_regional_loss} gives $F=q_0+q_1+q_2$, hence $F-L=q_0+C+C_{\rm u}$. The triangle inequality gives the asserted error bound. Since $R_{x,k}\ge0$, taking the lower limit gives $P_*\ge F-L$.

To retain the common denominator in the numerical estimate, let $d$ be the scaled ordinary mass used in Lemmas~\ref{lem:trial_a_regional_loss}, \ref{lem:middle_band_loss} and~\ref{lem:upper_region_loss}. Add their numerator bounds for $q_0,C,C_{\rm u}$ to enclose $d(F-L)$. Subtract the opposite numerator endpoints for $C,C_{\rm u}$ from the joint numerator for $q_1+q_2$ to enclose $dL$. This gives
\[
\begin{array}{c|rr}
 & \mathrm{lower} & \mathrm{upper}\\ \hline
 d & 7184323124985665 & 7184323456004123\\
 d(F-L) & 6189704063489794 & 6189783775184971\\
 dL & 1045879110329957 & 1045958575846903
\end{array}
\]
All entries are positive. Dividing opposite endpoints and rounding outward gives the displayed bounds.
\end{proof}

\subsection{The Trial A shortfall}
\label{subsec:trial_a_shortfall}

\begin{definition}[Signed margin]
\label{def:signed_margin}
Write $B:=B(1)=F-1$ for the full recovery budget of Lemma~\ref{lem:recovery_budget} and $S:=F-L$ for the score of the ten tests in Theorem~\ref{thm:combined_prime_comparison}. Their shortfall from $1$ is $\Delta:=1-S=L-B$. An additional net credit $a$ means an improvement of the comparison to $P_*\ge S+a$ on the same ordinary denominator.
\end{definition}

\begin{lemma}[Signed margin and required credit]\label{lem:trial_a_signed_margin}
For Trial~A, with $B,S$ as in Definition~\ref{def:signed_margin}, $.007145979\le B\le.007146104$ and $-.138443014<B-L<-.138431879$. The score $S+a$ exceeds one exactly when $a>\Delta$. A credit of $.138443014$ suffices, and $.950912<\Delta/L<.950917$.
\end{lemma}
\begin{proof}
Subtracting $1$ from the full-score interval of Lemma~\ref{lem:trial_a_regional_loss} gives the budget. Since $B-L=S-1$, use the numerator for $S$ and the positive ordinary mass in Theorem~\ref{thm:combined_prime_comparison}. Division at opposite endpoints gives
\[
 \frac{6189704063489794}{7184323456004123}\le S\le
 \frac{6189783775184971}{7184323124985665}.
\]
Cross-multiplication places the left fraction strictly above $0.861556986$ and the right fraction strictly below $0.861568121$. Subtracting $1$ gives the signed margin. The identity $S+a-1=a-\Delta$ gives the strict credit criterion. Finally, $L>0$ by Theorem~\ref{thm:combined_prime_comparison}. In $\Delta/L=1-B/L$, inserting the upper budget and lower loss bound gives $1-7146104/145577954>0.950912$ as a lower bound. The opposite endpoints give $1-7145979/145589022<0.950917$ as an upper bound.
\end{proof}

\begin{definition}[Necessary credit in each region]
\label{def:regional_credits}
Let $T$ be the geometric score on $s_i>7207$. The outstanding scores on $(6657,7005]$, $(7005,7207]$ and $(7207,\infty)$ are respectively $M:=q_1-C$, $H:=q_2-C_{\rm u}-T$ and $T$. For additional credits $0\le a_M\le M$, $0\le a_H\le H$ and $0\le a_T\le T$, put $S':=S+a_M+a_H+a_T$.
\end{definition}

\begin{lemma}[Necessary credit in each region]\label{lem:trial_a_regional_thresholds}
If the score $S'$ in Definition~\ref{def:regional_credits} exceeds one, then
\[
 a_M>0.049905521,\qquad a_H>0.021806817,\qquad a_T>0.052427240.
\]
If $a_T=0$, then $S'\le0.947572760$, even at full recovery in the other two regions.
\end{lemma}
\begin{proof}
The regions are disjoint and exhaust the outstanding score, so $L=M+H+T$. Consequently
\[
 S'=F-((M-a_M)+(H-a_H)+(T-a_T)).
\]
If $S'>1$, the sum of the three nonnegative deficits is strictly below $B$. Each deficit is therefore below $B$. Lemma~\ref{lem:middle_band_loss} gives $M\ge0.057051625$. Lemma~\ref{lem:upper_region_loss} gives $T\ge0.059573344$ and $H\ge0.088526311-0.059573390=0.028952921$. Subtract the budget upper bound of Lemma~\ref{lem:trial_a_signed_margin} from these three lower bounds. Finally, if $a_T=0$, the same identity gives $S'\le F-T\le1.007146104-0.059573344=0.947572760$.
\end{proof}
\subsection{Tests using the largest fragment in each coordinate}
\label{subsec:fragment_bands}

\begin{definition}[Sixteen fragment tests]
\label{def:fragment_tests}
We use the original Trial~A weight and retain the covered test on $s_i\le6657$.
Above this cutoff we choose a new family of sixteen disjoint tests.
Write $J_\ell:=\lceil Nt_\ell\rceil$, $m:=\sum_{\ell\ne i}J_\ell$, and let $M_\ell$ be the largest prime fragment in coordinate $\ell$ in $\log_x$ units.
\end{definition}

\begin{definition}[Recorded fragments]
\label{def:recorded_fragments}
Choose the recording threshold of Lemma~\ref{lem:pre_fragments} below every cutoff used below.
A coordinate with no recorded fragment has $M_\ell=0$.
\end{definition}

\begin{definition}[Rounded rows]
\label{def:rounded_rows}
Start at $m=6657$ and form successive right-closed rows with the following upper endpoints $u$:
\[
\begin{array}{c|l}
\text{route}&u\\ \hline
1&6686,6746,6805,6865,6924,6954,7013,7073,7132\\
2&7179,7203,7217,7224,7228,7232,7234 .
\end{array}
\]
Every row also requires the actual total $s_i>6657$.
\end{definition}

\begin{definition}[Distribution stages]
\label{def:distribution_stages}
Let $h:=\rho/N$, $v:=1/200000$.
The mixed modulus ranges start at exponent $1/2-v$.
The common first six right endpoints $10^5\gamma$ are $50100$, $50300$, $50500$, $50700$, $50900$, $51000$, all of order one.
Route~1 continues with $51200,51400,51600$ at order one.
\end{definition}

\begin{definition}[Second distribution route]
\label{def:second_route}
Route~2 continues with
\[
51403,51630,51760,51840,51886,51912,51925,51937,51943
\]
at order two.
In each row stop at the first $\gamma\ge v+(8190+u)h$.
\end{definition}

\begin{definition}[Stage parameters]
\label{def:stage_parameters}
For a stage $(\beta,\gamma]$ of order $r$ set
\[
 \omega:=(\gamma-1/2+0.00006)/2,\qquad
 \delta:=10^{-5}(\lfloor 10^5(K-A\omega)/B\rfloor-1),
\]
where $(K,A,B):=(1,108,30)$ for $r=1$ and $(3,280,80)$ for $r=2$.
\end{definition}

\begin{definition}[Rounded fragment cutoffs]
\label{def:rounded_cutoffs}
In each row round each fragment cutoff $y$ down to $\rho\lfloor393216y/\rho\rfloor/393216$.
Use the minimum stage $\delta$ as the first cutoff, and append the larger entries of
\[
 10^{-3}(6,9,13,18,24,32,42,56,73,91,110,130)
\]
through $0.130$ on route~1 and through $0.110$ on route~2, rounding all entries as above.
\end{definition}

\begin{definition}[Admissible fragments]
\label{def:admissible_fragments}
Use the recording convention of Definition~\ref{def:recorded_fragments} and let $t$ be the largest rounded cutoff in Definition~\ref{def:rounded_cutoffs}.
Require every $M_\ell\le t$ and at most sixteen $M_\ell$ above the first rounded cutoff.
For each consecutive pair $a<b$ of rounded cutoffs require
\[
 J(a):=\sum_{M_\ell>a}J_\ell\ \le K_b:=\lfloor\min_{(r,\beta,\delta):\,\delta<b}
         \frac{\beta-v-8190h+\delta-rb}{h}\rfloor ,
\]
where the minimum runs over the stages of the row.
Denote the resulting row profiles by $\mathbf1_{H_{ji}}V_i$ and their total score by $J:=q((\bigcup_j H_{ji})_i)$.
\end{definition}

\begin{lemma}[Mixed moduli for the fragment tests]\label{lem:fragment_band_moduli}
Use the tests of Definition~\ref{def:fragment_tests} with the stages of Definitions~\ref{def:distribution_stages} and~\ref{def:second_route} and the parameters of Definition~\ref{def:stage_parameters}.
For all sufficiently large $x$, every compatible mixed modulus from a fragment row of Definition~\ref{def:admissible_fragments} and the original outer weight is either at most $x^{1/2-v}$ or is squarefree and $r$-fold $x^\delta$-densely divisible in its stage $(x^\beta,x^\gamma]$. Each stage satisfies $\gamma<1/2+2\omega-1/20000$ and $A\omega+B\delta<K$. Any inner pair from the sixteen rows and the covered grid has modulus below $x^{0.488}$.
\end{lemma}
\begin{proof}
Let $q:=W[D,E]$, where $D$ is the surviving outer divisor product and $E:=\prod_{\ell\ne i} e_\ell$ is the inner divisor product. Compatibility gives squarefreeness. Choose a contributing root for each coefficient by Lemma~\ref{lem:pre_coefficients}. Then $e_\ell\le x^{hJ_\ell}$ and $D\le x^{8190h}$ by Lemma~\ref{lem:unit_strip_credit}. Thus $q\le x^{v+(8190+u)h}$. For an inner pair the exponent is at most $v+2\cdot7234h<0.488$. For each listed stage the definitions give $\omega,\delta>0$ and the two strict margins in the statement.

Suppose $q>x^\beta$ in its stage. For a prime $p\mid q$ with $p>x^\delta$, put $Q_{\ge p}:=\prod_{z\mid q,\ z\text{ prime},\ z\ge p}z$ and $Q_{<p}:=q/Q_{\ge p}$. First let $p\le x^t$. There is a consecutive pair $a,b$ with $x^a<p\le x^b$, since the first cutoff is at most $\delta$. A prime $z\mid q$ with $z\ge p$ divides $W$, $D$, or some $e_\ell$ for which $M_\ell>a$. Squarefreeness therefore gives $Q_{\ge p}\mid WD\prod_{M_\ell>a} e_\ell$, including when $D$ and $E$ share primes. Since $b>\delta$, the row restriction gives
\[
 p^r Q_{\ge p}\le x^{rb+v+8190h+hJ(a)}\le x^{\beta+\delta}<qx^\delta .
\]

Now let $p>x^t$. Every prime at least $p$ dividing $q$ divides $D$, since $W\le x^v<x^t$ and all inner primes are at most $x^t$. At order one, every outer prime is below $x^{0.173}$, so $pQ_{\ge p}\le x^{0.173+8190h}<x^{1/2-v}$. At order two one has $\beta\ge0.510$. In the first two outer shells the detected coordinate has index at least one, so $D\le x^{7841h}$ and $q\le x^{v+(7841+7234)h}<x^{0.510}$. Thus the outer root is in the last shell and every prime of $D$ is at most $x^{c_*}$, where $c_*:=186253\rho/393216$. Three primes at least $p$ would give $D\ge p^3>x^{3t}>x^{8190h}$. Hence $Q_{\ge p}\le x^{2c_*}$, and $p^2Q_{\ge p}\le x^{4c_*}<x^{\beta+\delta}$ in every order-two stage. Here each strict inequality uses the rounded value of $t$ given above.

In all cases $p^r\le x^\delta Q_{<p}$. As $x^\delta\ge2$ eventually for all finitely many stages, Lemma~\ref{lem:pre_dense} gives the required dense divisibility.
\end{proof}

\begin{lemma}[Arithmetic credit from the fragment tests]\label{lem:fragment_band_credit}
For Trial~A, the sixteen rows of Definition~\ref{def:rounded_rows} give $J\ge0.094286709$, including at least $0.000871946$ on the actual tail $s_i>7207$. On the original ordinary denominator,
\[
 P_*\ge q_0+J>0.945381785,\qquad F-P_*\le q_1+q_2-J<0.061764219 .
\]
\end{lemma}
\begin{proof}
Use the covered grid of Lemma~\ref{lem:unit_strip_credit} and the sixteen new rows. The fragment and total cuts have null boundaries by the densities in Lemma~\ref{lem:pre_fragments}. For each mixed pairing apply Lemma~\ref{lem:pre_distribution} below the classical level and Lemma~\ref{lem:pre_distribution} at the stated order in each of the finitely many remaining ranges, using Lemma~\ref{lem:fragment_band_moduli}. These bounds sum with the same primitive global class as required in Lemma~\ref{lem:pre_pairing}. All inner pairs are classical. The row profiles have disjoint supports, also disjoint from the covered grid. Thus Lemma~\ref{lem:pre_pairing} gives the row score for both its mixed and its diagonal pairing and zero for every distinct inner pair. Expanding the nonnegative square as in Theorem~\ref{thm:combined_prime_comparison} and exhausting the covered grid gives $P_*\ge q_0+J$. Lemma~\ref{lem:trial_a_regional_loss} gives $F=q_0+q_1+q_2$.

For the integral, take the difference of the two capped Dickman cell masses for $M_\ell\in(a,b]$, subtracting the upper endpoint from the lower endpoint and taking the positive part for a lower bound. Weight this by $g(J_\ell)^2$. Process the bins in decreasing order. If $A_k$ is the retained-index polynomial for $k$ labelled coordinates already assigned to bins, and $d$ is the next single-coordinate bin polynomial, replace it by
\[
 A'_k:=[z^{\le K_b}]\sum_{j=0}^k\binom{k}{j} A_{k-j}d^j,\qquad 0\le k\le16 .
\]
Here $[z^{\le K_b}]$ discards degrees above $K_b$. Start with $A_0:=1$, $A_k:=0$ for $k>0$. This truncation imposes exactly the new bound on $J(a)$ for the assigned coordinates. With $a_0$ the polynomial below the first cutoff, sum $\binom{36}{k}a_0^{36-k}A_k$ over $k$. Each assignment occurs once. All retained cutoffs lie below the three outer caps. Thus the two independent erased coordinates contribute the squared sum of the shell integrals in Lemma~\ref{lem:upper_region_loss}.

On cells cut by $s_i>c$, use the neighboring-cell pointwise bounds of Lemma~\ref{lem:classical_boundary_credit} with opposite endpoints for the bin difference, and multiply by the volume fraction $1-p_{m-c}$ from that lemma, extended by $0$ or $1$ at the endpoints. Use $c=6657$ for the union and $c=7207$ for its tail subset. Divide each one-coordinate polynomial by $Z:=\sum_j g(j)^2$, round products down in units of $2^{-100}$, and restore $Z^{36}$ in the common normalization. For the scaled ordinary mass $d$ of Lemma~\ref{lem:trial_a_regional_loss} it gives
\[
 dJ\ge677386216127948,\qquad dJ_{s_i>7207}\ge6264342720820 .
\]
With $d\in[7184323124985665,7184323456004123]$, division gives the two credit bounds. Adding the first numerator to $6114542320927544\le dq_0$ and subtracting it from $1121120318409153\ge d(q_1+q_2)$ proves the strict score and loss bounds by cross-multiplication.
\end{proof}

\subsection{Recovering the prime square on the tail}
\label{subsec:trial_a_face_tail}

\begin{definition}[Ordinary upper sieve]
\label{def:ordinary_upper_sieve}
Let $S:=q_0+J$ be the score in Lemma~\ref{lem:fragment_band_credit}.
At a fixed covered grid write $B_0$ for the sum of its seventeen tests.
We estimate the prime square of $A-B_0$ by pairing it with three tests supported above the largest rounded total of those tests.
The ordinary upper sieve controls the part of the outer face for which a direct prime pairing is unavailable.
\end{definition}

\begin{definition}[Ordinary and prime pairings]
\label{def:sieve_pairings}
Set $z:=0.224$ and $Z:=x^z$.
Write $\mathcal P_x(U,V)$ for the prime pairing divided by $D_x$, and $\mathcal M_x(U,V)$ for the pairing with $P_i(n)$ replaced by $L_Z(n+h_i)^2$, where $L_Z$ is the one-dimensional Selberg divisor sum of Lemma~\ref{lem:pre_selberg}.
Both pairings sum over all shifts.
For profiles $u_i,v_i$ on the retained coordinates put
\[
 [u,v]:=\frac{\rho}{I}\sum_{i=1}^{37}\int u_i v_i\,\d \nu^{36}.
\]
\end{definition}

\begin{definition}[Retained profiles for the upper sieve]
\label{def:retained_profiles}
Use finite linear combinations of canonical retained divisor sums and exact faces with bounded arrays, coefficient-root radius at most $8190h$ in $\log_x$ units and limiting profiles as in Lemma~\ref{lem:pre_pairing}.
\end{definition}

\begin{lemma}[Ordinary upper sieve on the detected shift]\label{lem:trial_a_upper_sieve}
For the pairings of Definition~\ref{def:sieve_pairings} and retained sums $U,V$ with profiles $u,v$ as in Definition~\ref{def:retained_profiles}, one has $\mathcal M_x(U,V)\to [u,v]/z$. If $E,C$ are two such combinations with profiles $e,c$, $[e,c]=0$, and $\mathcal P_x(C,C)\to j$ with $j:=[c,c]$, then for every $t>0$,
\[
 2\mathcal P_x(E,C)\ge -\frac{t}{z}[e,e]-\frac{1-z}{t}j+o(1).
\]
\end{lemma}
\begin{proof}
For a retained array $y$ at one shift, expand both ordinary squares $L_Z^2 B_{y,i}^2$ by the Chinese remainder theorem. Lemmas~\ref{lem:pre_coefficients} and~\ref{lem:pre_selberg} bound the sum of the counting errors by $x^{2(8190h+z)+o(1)}$; here $2(8190h+z)<0.999615$. Indeed the four divisor products range up to $x^{8190h},x^{8190h},Z,Z$, with at most a divisor power of multiplicity and coefficient size $x^{o(1)}$.

For the main term, use the local ordinary kernels $K_p,D_p$ in Lemma~\ref{lem:pre_kernels}, with no marked prime pair. The actual kernel includes occurrences shared by the auxiliary index and a retained coordinate. Its difference from the independent kernel has absolute entry sum $O_{37}(p^{-2})$. The independent kernel has absolute entry sum $(1+36/(p-1))(1+1/(p-1))$. Telescoping their products costs $o(B_R^{-36}/B_x)$ in the CRT mean: the two bounded retained arrays contribute $O(B_R^{-72})$, the auxiliary diagonals contribute $O(G_Z^{-2})$, the product of local absolute sums is $O(B_R^{37})$, and $\sum_{p>w_0}p^{-2}=o(1)$. Here $B_R=\rho B_x$ and $G_Z=(z+o(1))B_x$. The independent diagonal contributes $B_R^{-36}\|y\|_{R,36}^2/G_Z$ by Lemma~\ref{lem:pre_selberg}. Multiplying by $x/W$, dividing by the original ordinary mass, and applying Lemma~\ref{lem:pre_pairing} gives $\rho\|u_i\|_2^2/(zI)$. Polarization and summation over shifts prove the first assertion.

For the second, write $P:=P_i(n)$ and $M:=L_Z(n+h_i)^2$. On a prime $M=1$ and on a composite $P=0$. In either case
\[
 2PEC\ge 2zMEC-tME^2-t^{-1}((1-2z)P+z^2M)C^2 .
\]
After multiplication by $t$, the difference is $(tE+(1-z)C)^2$ on primes and $M(tE-zC)^2$ on composites. Sum over $n,i$ and use the limits for $\mathcal M_x$ and $\mathcal P_x(C,C)$.
\end{proof}

\begin{definition}[Three tail tests]
\label{def:tail_groups}
Use the following three groups of rounded totals $l<m\le u$, where $m:=\sum_{\ell\ne i}J_\ell$.
The integer $d$ is the largest rounded total allowed for the approximating face in the group.
Put $h:=\rho/8192$, $v:=1/200000$, and $H:=\lfloor(0.514-v)/h\rfloor-u$.
\end{definition}

\begin{definition}[Tail radii and face cutoffs]
\label{def:tail_radii}
\[
\begin{array}{c|rrrr}
g&l&u&d&H\\ \hline
1&7234&7378&8190&7884\\
2&7378&7438&8130&7824\\
3&7438&7510&8070&7752
\end{array}
\]
\end{definition}

\begin{definition}[Approximating tail faces]
\label{def:tail_faces}
For the groups and cutoffs in Definitions~\ref{def:tail_groups} and~\ref{def:tail_radii}, let $T_g$ consist of the retained configurations with $m\le d$.
When $m>H$, impose three additional conditions in physical $\log_x$ units: every fragment is at most $c:=0.1307$, at most one exceeds $b:=0.097$, and at most two exceed $a:=0.082$.
Write $G_{gi}$ for the canonical sum with profile $\mathbf1_{T_g}V_i$.
On primes the outer sum equals its exact face by Lemma~\ref{lem:pre_coefficients}.
Subtracting $G_{gi}$ from that face defines an error sum $E_{gi}$ with limiting profile $\mathbf1_{T_g^c}V_i$.
\end{definition}

\begin{definition}[Distribution stages for the tail]
\label{def:tail_stages}
For each group use classical distribution through $1/2-v$.
For the subsequent stages $(\beta,\gamma]$ the values $10^5\gamma$ are
\[
\begin{array}{c|l}
r&10^5\gamma\\ \hline
1&50100,50400,50700,51000,51200,51400\\
3&51600,51800,52000,52100,52200,52280,52350,52400,52440,52470,52485 .
\end{array}
\]
\end{definition}

\begin{definition}[Prefix parameters for the tail]
\label{def:tail_prefix}
For an inner rounded total $m$, stop at the first endpoint of Definition~\ref{def:tail_stages} satisfying $\gamma\ge v+(d+m)h$.
Each prefix defines a row with largest rounded total $w$.
As in Lemma~\ref{lem:fragment_band_moduli}, set $\omega:=(\gamma-1/2+0.00006)/2$ and $\delta:=10^{-5}(\lfloor10^5(K-A\omega)/B\rfloor-1)$, with $(K,A,B):=(1,108,30)$ or $(3,240,80)$ according to the order.
\end{definition}

\begin{definition}[Tail fragment cutoffs]
\label{def:tail_cutoffs}
Start the fragment cutoffs at the minimum $\delta$ of the prefix and append, in increasing order, the larger entries of
\[
\begin{gathered}
10^{-5}\{12,20,40,65,100,150,300,450,600,800,1100,1500,\\
2000,2600,3300,4100,4800,5600,6100\}.
\end{gathered}
\]
Round each cutoff $y$ down to $\rho\lfloor393216y/\rho\rfloor/393216$.
Require every inner fragment to lie below or at the last cutoff.
\end{definition}

\begin{definition}[Tail admission inequalities]
\label{def:tail_admission}
For consecutive rounded cutoffs $a'<b'$ in Definition~\ref{def:tail_cutoffs}, impose
\[
 \sum_{M_\ell>a'}J_\ell\le
 \lfloor \min_{(r,\beta,\delta):\,\delta<b'}
 \frac{\beta-v-dh+\delta-rb'}h\rfloor .
\]
All $36$ coordinates may exceed the first cutoff.
Let $C_{gi}$ be the canonical sum with profile $\mathbf1_{K_g}V_i$, where $K_g$ is the union of the retained rows in group $g$.
\end{definition}

\begin{lemma}[Prime pairings for the three tail tests]\label{lem:trial_a_tail_pairings}
Take $B_0$ from Definition~\ref{def:ordinary_upper_sieve}. For the faces, rows and tests of Definitions~\ref{def:tail_faces}, \ref{def:tail_prefix} and~\ref{def:tail_admission}, put $j_g:=[\mathbf1_{K_g}V,\mathbf1_{K_g}V]$. For each fixed covered grid,
\[
 \mathcal P_x(G_g-B_0,C_g)\longrightarrow j_g,\qquad
 \mathcal P_x(C_f,C_g)\longrightarrow \mathbf1_{f=g}j_g .
\]
\end{lemma}
\begin{proof}
For a row with right endpoint $w$, let $D$ and $E$ be the coefficient products from $G_g$ and the row, respectively. A contributing root gives $D\le x^{dh}$ and $E\le x^{wh}$. Thus the compatible squarefree modulus $q:=W[D,E]$ lies in the classical range or in the stated prefix. For $q>x^\beta$ and $x^\delta<p\mid q$ prime, define $Q_{\ge p}$ as in Lemma~\ref{lem:fragment_band_moduli}. When $p$ lies within the inner cutoffs, the same marked-coordinate divisibility gives $p^rQ_{\ge p}\le x^{rb'+v+dh+h\sum_{M_\ell>a'}J_\ell}\le x^{\beta+\delta}$. Otherwise all primes of $q$ at least $p$ divide $D$, since $W\le x^v$ and $p$ exceeds the inner cap.

At order one $pQ_{\ge p}\le x^{0.173+dh}<x^{1/2-v}$. At order three $q>x^{0.514}$ forces the outer root above $H$, since $v+(H+u)h\le0.514$. For $p\le x^a$, use $p^3Q_{\ge p}\le x^{3a+dh}$. For $x^a<p\le x^b$, there are at most two primes in $Q_{\ge p}$, at most one above $x^b$, giving $p^3Q_{\ge p}\le x^{4b+c}$. For $p>x^b$ the sole prime is $p$ and $p^3Q_{\ge p}=p^4\le x^{4c}$. Substitution gives $\max(3a+dh,4b+c,4c)<\beta+\delta$ at every order-three stage. Consequently $p^r\le x^\delta Q_{<p}$. Lemmas~\ref{lem:pre_dense} and~\ref{lem:pre_distribution} apply, since $x^\delta\ge2$ eventually, $A\omega+B\delta<K$, and $\gamma<1/2+2\omega-1/20000$ in every stage. Evaluate these rational inequalities at each of the stated stage endpoints.

Every root of $C_f$ has rounded total at most $7510<\min_g H_g$ and fragment cap at most $0.061$. It can serve as the first root in the same modulus argument for $C_f,C_g$. For $B_0,C_g$ the product exponent is at most $v+(7234+7510)h<1/2-v$, also for the covered grid whose actual cutoff is $6657$. The three $K_g$ are disjoint, each lies in $T_g$, and each is disjoint from all previous profiles: $m>7234$ implies $s_i>7198$. The distribution estimates sum uniformly in the primitive global class. The pairing formulas of Lemma~\ref{lem:pre_pairing} now give the stated limits. The positive fragment thresholds and the total-cell boundaries have zero boundary measure.
\end{proof}

\begin{lemma}[Additional credit from the prime square]\label{lem:trial_a_face_credit}
For the original Trial~A weight the three tail tests give additional net credit greater than 0.011993234. Consequently
\[
 P_*>S+0.011993234,\qquad P_*>0.957375019,\qquad F-P_*<0.049770985 .
\]
\end{lemma}
\begin{proof}
Let $e_g:=[\mathbf1_{T_g^c}V,\mathbf1_{T_g^c}V]$. For fixed $0<\lambda_g<1$, expand the nonnegative prime square of $A-B_0-\sum_g\lambda_g C_g$. The exact face equals $G_g+E_g$ on primes. Lemma~\ref{lem:trial_a_tail_pairings} evaluates the $G_g-B_0$ terms and the entire inner square. The error profile and $K_g$ are disjoint. Apply Lemma~\ref{lem:trial_a_upper_sieve} to $E_g,C_g$ with $t_g:=(1-z)/(1-\lambda_g)$. The resulting coefficient of $j_g$ is $2\lambda_g-\lambda_g^2-\lambda_g(1-z)/t_g=\lambda_g$. Thus
\[
 \mathcal P_x(A-B_0,A-B_0)\ge
 \sum_{g=1}^3(\lambda_g j_g-
 \frac{\lambda_g(1-z)}{z(1-\lambda_g)}e_g)+o(1).
\]
For each fixed covered grid the difference between $P_x$ and the prime square on the left tends to the score of that grid plus $J$, by the square identity in Lemma~\ref{lem:fragment_band_credit}. Taking the lower limit in $x$ first and exhausting the covered grid gives $P_*\ge S$ plus the displayed sum.

Let $D_0\in[7184323124985665,7184323456004123]$ be the scaled ordinary mass of Lemma~\ref{lem:trial_a_regional_loss}. Each summand has the indicated lower bound in billionths.
\[
\begin{array}{c|rrcr}
g&D_0 j_g\ \text{lower}&D_0 e_g\ \text{upper}&\lambda_g&10^9\,\text{credit}\\ \hline
1&77874370474929&33599725808&4807/5000&10017547\\
2&27115333010916&843973497000&6717/10000&1702507\\
3&28413100914876&4457094345649&2629/10000&273180
\end{array}
\]
For $j_g$, apply the labelled-bin recurrence in Lemma~\ref{lem:fragment_band_credit} with $0\le k\le36$ and the cutoffs for the corresponding row. The rounded-total intervals contain whole boxes. The two erased coordinates integrate independently on each pair of outer shells. Sum the nonnegative lower coefficients before dividing by the ordinary mass.

For $e_g$, charge the full squared marginal on $m>d$. On $H<m\le d$, failure of the largest-fragment cap costs at most the unrestricted shell-pair mass less the mass capped at $c$; use opposite directed endpoints for the difference. For the other failures use a union bound. Two fragments above $b$ occur in one slot or two distinct slots. Three above $a$ occupy slots with multiplicities $3$, $2+1$, or $1+1+1$. A slot containing $k$ such fragments above $y$ satisfies $hJ_\ell>ky$ and $M_\ell>y$. Its cell mass is bounded above by the unrestricted mass less the lower capped mass at the downward-rounded $y$. Drop the retained outer caps in these five upper bounds. The numbers of choices of slots are respectively $36$, $\binom{36}{2}$, $36$, $36\cdot35$, and $\binom{36}{3}$. Multiplying by the upper squared erasure sum and adding gives the error numerators.

For the bin masses and the erased factors use Definition~\ref{def:cell_products}. Divide the test numerators by the upper ordinary mass and the error numerators by the lower ordinary mass. Summing before rounding yields a strict lower bound of 0.011993234 for the increment. The score and loss follow from Lemma~\ref{lem:fragment_band_credit} on the same denominator.
\end{proof}

\subsection{Marking large factors on both sides}
\label{subsec:two_sided_marking}

\begin{definition}[Marked coordinates and admissible groups]
Keep the original Trial~A weight and the seventeen tests with score $S$ from Lemma~\ref{lem:fragment_band_credit}.
In a mixed modulus, a prime above a threshold can come only from a coordinate whose largest fragment exceeds that threshold.
We mark these coordinates on each coefficient root.
\end{definition}

\begin{definition}[Marked degree and grid]
\label{def:marked_degree}
For a retained root $X$ put $J_X(a):=\sum_{M_\ell(X)>a}J_\ell(X)$ and $m(X):=\sum_\ell J_\ell(X)$.
Write $[y]_f:=\rho\lfloor393216y/\rho\rfloor/393216$.
\end{definition}

\begin{definition}[Eight common marks]
\label{def:common_marks}
For $a_k:=[10^{-5}b_k]_f$, with the rounding of Definition~\ref{def:marked_degree}, let $\mathcal A$ be the set of roots satisfying $J_X(a_k)\le N_k$ for the eight pairs below.
\[
\begin{array}{c|rrrrrrrr}
 b_k&120&300&600&1200&2400&4500&7000&9500\\
 N_k&7990&7650&7300&6960&6700&6530&6440&6400
\end{array}
\]
\end{definition}

\begin{definition}[Marked outer groups]
\label{def:marked_groups}
Use the following groups.
In group $g$ let $T_g'$ consist of roots in $\mathcal A$ from Definition~\ref{def:common_marks} with $m\le d$.
If $m>H$, also impose the three outer fragment conditions of Lemma~\ref{lem:trial_a_tail_pairings}.
\[
\begin{array}{c|rrrr}
 g&l&u&d&H\\ \hline
 1&7234&7380&8190&7882\\
 2&7380&7430&8150&7832\\
 3&7430&7515&8070&7747
\end{array}
\]
\end{definition}

\begin{definition}[Ordered marked cutoffs]
\label{def:marked_cutoffs}
For $l<m\le u$, use the same distribution stages as in Lemma~\ref{lem:trial_a_tail_pairings}, stopping at the first endpoint $\gamma\ge v+(d+m)h$.
For each resulting row let $\delta_0$ be the least stage parameter $\delta$.
Sort the eight $a_k$, $[\delta_0]_f$, and the rounded cutoffs $[b]_f$ with $b>\delta_0$ from that lemma together with
\[
 10^{-5}(\{6700+500j:0\le j\le12\}\cup\{13000\}).
\]
Take each distinct cutoff once.
\end{definition}

\begin{definition}[Marked stopping rule]
\label{def:marked_stopping}
For two consecutive cutoffs $a<b$ in Definition~\ref{def:marked_cutoffs}, put
\[
 D(a):=\min(\{d\}\cup\{N_k:a_k\le a\}).
\]
Starting from the lowest interval, stop just before the first interval $a<b$ for which some active stage ($\delta<b$) has
\[
 \lfloor (\beta+\delta-rb-v)/h-D(a)\rfloor\le\lfloor a/h\rfloor,
\]
or for which a common or earlier interval bound on $J_X(a)$ is at most $\lfloor a/h\rfloor$.
In that case $a$ is the last retained cutoff.
Otherwise keep all the intervals.
\end{definition}

\begin{definition}[Surviving marked roots]
\label{def:marked_survivors}
Let $K_g'$ consist of roots in $\mathcal A$ in the rows of Definition~\ref{def:marked_groups} whose fragments lie below or at the last cutoff retained by Definition~\ref{def:marked_stopping} and satisfy, for each retained interval and active stage,
\[
       r b+v+h(D(a)+J_X(a))\le\beta+\delta .
\]
The canonical sums $G_g',C_g'$ have profiles $\mathbf1_{T_g'}V$ and $\mathbf1_{K_g'}V$, respectively.
Put $j_g':=[\mathbf1_{K_g'}V,\mathbf1_{K_g'}V]$.
\end{definition}

\begin{lemma}[Prime pairings with both roots marked]\label{lem:trial_a_two_sided_pairings}
For the marked tests of Definition~\ref{def:marked_survivors} and each fixed covered grid, with $B_0$ its sum together with the sixteen fragment tests,
\[
 \mathcal P_x(G_g'-B_0,C_g')\longrightarrow j_g',\qquad
 \mathcal P_x(C_f',C_g')\longrightarrow\mathbf1_{f=g}j_g'.
\]
\end{lemma}
\begin{proof}
Fix a compatible squarefree modulus $q:=W[D,E]$ with outer and inner coordinate divisors $d_\ell,e_\ell$ and contributing roots $Y,X$, respectively. Suppose $x^\beta<q\le x^\gamma$ in a nonclassical stage and $x^\delta<p\mid q$ is prime. If $x^a<p\le x^b$ in a cutoff interval, any prime of $q$ at least $p$ divides $W$, a $d_\ell$ with $M_\ell(Y)>a$, or an $e_\ell$ with $M_\ell(X)>a$. By squarefreeness,
\[
 Q_{\ge p}\ |\ W\prod_{M_\ell(Y)>a}d_\ell
                         \prod_{M_\ell(X)>a}e_\ell .
\]
Coordinatewise divisibility by the roots and $Y\in T_g'$ bound the first product by $x^{hD(a)}$ and the second by $x^{hJ_X(a)}$. The row inequality therefore gives $p^r Q_{\ge p}\le x^{\beta+\delta}<q x^\delta$.

Above the last cutoff only the outer root can supply primes at least $p$. At order one use $0.173+dh<1/2-v$. At order three $q>x^{0.514}$ implies $m(Y)>H$, since $v+(H+u)h\le0.514$. The three cases in Lemma~\ref{lem:trial_a_tail_pairings} then give the same bound $p^rQ_{\ge p}\le x^{\beta+\delta}$. All products have exponent at most $v+(d+u)h\le0.52485$. The prime-factor criterion of Lemma~\ref{lem:pre_dense} and the stage margins of Lemma~\ref{lem:trial_a_tail_pairings} give the hypotheses of Lemma~\ref{lem:pre_distribution}.

Each $K_f'$ lies in every $T_g'$ since it obeys the eight common inequalities and $m\le7515<\min_g H$. Thus the same argument applies to every inner pair. The products with $B_0$ are classical by $v+(7234+7515)h<1/2-v$. The three inner supports are disjoint. They miss the previous sixteen rows by their rounded totals and the covered test since $m>7234$ implies $s_i>7198$. The finite masks have null boundaries. Applying Lemmas~\ref{lem:pre_distribution} and~\ref{lem:pre_pairing} as in Lemma~\ref{lem:trial_a_tail_pairings} gives the two pairing limits.
\end{proof}

\begin{definition}[Nested error coefficients]
\label{def:nested_coefficients}
The approximating regions satisfy $T_3'\subseteq T_2'\subseteq T_1'$.
The intersection of two excluded sets therefore has the smaller excluded mass.
We use these masses to estimate the three mixed errors together.
Put $e_i':=[\mathbf1_{(T_i')^c}V,\mathbf1_{(T_i')^c}V]$ and set
\[
 (\alpha,\beta_0,\chi):=(3/40,1/500,1/20),\qquad
 (t_1,t_2,t_3):=(20,10/3,1/2).
\]
\end{definition}

\begin{definition}[Nested-error matrices]
\label{def:nested_matrices}
With the coefficients of Definition~\ref{def:nested_coefficients}, use the matrices
\[
 L:=\begin{pmatrix}1&-\alpha&-\beta_0\\0&1&-\chi\\0&0&1\end{pmatrix},
 \qquad U:=L^{-\mathsf T}=
 \begin{pmatrix}1&0&0\\\alpha&1&0\\\beta_0+\alpha\chi&\chi&1\end{pmatrix}.
\]
\end{definition}

\begin{definition}[Nested-error weights]
\label{def:nested_weights}
For the matrices in Definition~\ref{def:nested_matrices} define $\theta_i:=\sum_s U_{si}^2/t_s$, $\lambda_i:=(1+(1-z)\theta_i)^{-1}$, and
\[
 \eta_i:=\sum_{s=1}^3 t_s\sum_{\min(f,g)=i}L_{sf}L_{sg}.
\]
\end{definition}

\begin{lemma}[Joint comparison for the nested errors]\label{lem:trial_a_joint_errors}
For the original Trial~A weight and the coefficients $\lambda_i,\eta_i$ of Definition~\ref{def:nested_weights},
\[
 P_*\ge S+\sum_{i=1}^3(\lambda_i j_i'-\frac{\eta_i}{z}e_i').
\]
All six coefficients $\lambda_i,\eta_i$ are positive.
\end{lemma}
\begin{proof}
Write $E_g$ for the exact face minus $G_g'$ and $\Lambda:=\operatorname{diag}(\lambda_1,\lambda_2,\lambda_3)$. Form the column vectors $\mathcal E:=LE$ and $\mathcal D:=U\Lambda C'$ shift by shift. Since $L^{\mathsf T}U=I_3$, we have the finite identity
\[
 \sum_s\mathcal P_x(\mathcal E_s,\mathcal D_s)
 =\sum_i\lambda_i\mathcal P_x(E_i,C_i').
\]
Expand the nonnegative prime square of $A-B_0-\sum_i\lambda_i C_i'$. Lemma~\ref{lem:trial_a_two_sided_pairings} evaluates the mixed terms with $G_i'-B_0$ and the inner square. The residual square of $A-B_0$ is therefore at least
\[
 \sum_i(2\lambda_i-\lambda_i^2)j_i'
       +2\sum_s\mathcal P_x(\mathcal E_s,\mathcal D_s)+o(1).
\]

Each error profile is disjoint from every inner profile. Nesting gives the error Gram entries $e_{\min(f,g)}'$, while the inner Gram matrix is diagonal with entries $j_i'$. Thus the squared profile norms of $\mathcal E_s$ and $\mathcal D_s$ are, respectively,
\[
 h_s:=\sum_{f,g}L_{sf}L_{sg}e_{\min(f,g)}',\qquad
 k_s:=\sum_i U_{si}^2\lambda_i^2j_i'.
\]
Bilinearity and Lemma~\ref{lem:trial_a_two_sided_pairings} also give $\mathcal P_x(\mathcal D_s,\mathcal D_s)\to k_s$. Lemma~\ref{lem:trial_a_upper_sieve} applied to each transformed pair gives $2\mathcal P_x(\mathcal E_s,\mathcal D_s)\ge-t_sh_s/z-(1-z)k_s/t_s+o(1)$. Summation gives coefficient $-\eta_i/z$ for $e_i'$ and coefficient $2\lambda_i-\lambda_i^2(1+(1-z)\theta_i)=\lambda_i$ for $j_i'$. Take the lower limit in $x$ at fixed covered grid, then exhaust the grid as in Lemma~\ref{lem:trial_a_face_credit}. Finally,
\[
 (\eta_1,\eta_2,\eta_3)=
 (t_1(1-2\alpha-2\beta_0),\ 
 t_1(\alpha^2+2\alpha\beta_0)+t_2(1-2\chi),\ 
 t_1\beta_0^2+t_2\chi^2+t_3),
\]
whose entries are positive. The definition and $0<z<1$ give $\lambda_i>0$.
\end{proof}

\begin{lemma}[Bound for Trial A with both roots marked]\label{lem:trial_a_marked_loss}
On the original ordinary denominator the new tests give
\[
 P_*>S+0.016549394,\qquad P_*>0.961931180,\qquad F-P_*<0.045214823 .
\]
In particular $(F-P_*)/(F-1)<6.327310$.
\end{lemma}
\begin{proof}
Let $D_0\in[7184323124985665,7184323456004123]$ be the scaled ordinary mass in Lemma~\ref{lem:trial_a_regional_loss}. Write $n_i$ for a lower bound on $D_0j_i'$ and $b_i$ for an upper bound on $D_0e_i'$. The marked-coordinate column gives the part of $b_i$ charged for failure of the eight marked-coordinate bounds.
\[
\begin{array}{c|rrr}
 i&n_i&\text{marked-coordinate charge}&b_i\\ \hline
 1&101490567574001&10143788220&44049308860\\
 2&28486563557335&9221484562&331816399911\\
 3&41777775488411&5799954121&4465034426787
\end{array}
\]
For $n_i$, apply the labelled-coordinate recurrence of Lemma~\ref{lem:fragment_band_credit} to the new bins, allowing all $36$ marked coordinates. At each cutoff impose both the common bound, when present, and the active stage bounds. The sets of marked coordinates decrease as the cutoff increases, so a previous smaller bound continues to hold. A coordinate above $a$ has $J_\ell> a/h$, which permits the stopping rule. Each right-closed row contains whole boxes and its last cutoff is below every outer shell cap. The squared erasure integral therefore has the same factor as in Lemma~\ref{lem:trial_a_face_credit}.

For $b_i$, first charge the removed radial tail and the three outer fragment conditions by the upper calculation of Lemma~\ref{lem:trial_a_face_credit} with the new $d,H$. To charge failure at $(a_k,N_k)$, split each coordinate into $M_\ell\le a_k$ and $M_\ell>a_k$. Let $A,B$ be upper cell-mass polynomials for these two cases, weighted by $g(J_\ell)^2$. Drop the outer caps on retained coordinates. The first polynomial uses upper capped cell masses, and the second uses unrestricted cell masses minus lower capped cell masses. For exactly $v$ marked coordinates the failure polynomial through degree $d$ is bounded coefficientwise by
\[
 \binom{36}{v}[y^{\le d}](A(y)^{36-v}[y^{>N_k}]B(y)^v).
\]
Here the brackets retain only the indicated degrees. Sum over $v$ and the eight cutoffs, multiply by the upper squared erasure integral in each total degree, and restore the common normalization. This union bound gives the marked-coordinate column. Round lower polynomial products down and upper polynomial products up in units of $2^{-100}$ after division by the one-coordinate normalization.

Set $N:=\sum_i(\lambda_i n_i-\eta_i b_i/z)$. Lemma~\ref{lem:trial_a_joint_errors} gives $D_0(P_*-S)\ge N$. Lemma~\ref{lem:fragment_band_credit} gives
\[
 D_0 S\ge6791928537055492,\qquad D_0(F-S)\le443734102281205.
\]
Add $N$ to the score numerator and subtract it from the loss numerator. Division by the corresponding outward endpoints for $D_0$ gives the displayed bounds. Dividing the loss upper bound by the budget lower bound $0.007145979$ of Lemma~\ref{lem:trial_a_signed_margin} gives the ratio.

We evaluate the three test masses and the cost of the excluded roots on the same scale as the original score.
\end{proof}

\subsection{Cumulative tests for overlapping radial ranges}
\label{subsec:cumulative_faces}

\begin{definition}[Cumulative tests]
A root can satisfy the factorization inequalities for more than one outer radius.
Testing it at the first admissible radius permits all later tests to revisit the same radial range.
We use the ordinary denominator of the weight being tested throughout.
\end{definition}

\begin{definition}[Cumulative radial profile]
\label{def:cumulative_profile}
Keep the shells, grid and coordinate factor of Trial~A.
Let $f$ be a bounded nonnegative function of the rounded full total giving positive ordinary mass.
Write $V$ for its erased profile and $U_0$ for the union of the covered region with the sixteen rows of Lemma~\ref{lem:fragment_band_credit}.
\end{definition}

\begin{definition}[Outer test pairs]
\label{def:outer_test_pairs}
Choose three pairs $(d_g,u_g)$ with decreasing $d_g\le8190$ and increasing $6805<u_g\le7600$.
Put $H_g:=\lfloor(0.514-v)/h\rfloor-u_g$ and assume
\[
 u_3<\min_g H_g,\qquad H_g\le d_g,\qquad
 v+(d_g+u_g)h\le0.52485,\qquad v+(7234+u_3)h<1/2-v.
\]
\end{definition}

\begin{definition}[First-admission sets]
\label{def:first_admission}
For the pairs in Definition~\ref{def:outer_test_pairs} define $T_g$ by the eight common bounds of Lemma~\ref{lem:trial_a_two_sided_pairings}, the condition $m\le d_g$, and its three outer fragment conditions when $m>H_g$.
Let $K_g$ consist of the roots on $6805<m\le u_g$ passing the inner tests of that lemma with outer radius $d_g$, stopping at the first stage endpoint $\gamma\ge v+(d_g+m)h$.
Write $U_g:=U_{g-1}\cup K_g$, $C_g:=K_g\setminus U_{g-1}$, $s_g:=[\mathbf1_{U_g}V,\mathbf1_{U_g}V]$, and $e_g:=[\mathbf1_{T_g^c}V,\mathbf1_{T_g^c}V]$.
All sets are taken shift by shift.
\end{definition}

\begin{lemma}[Prime comparison for cumulative tests]\label{lem:cumulative_face_comparison}
Use the profile of Definition~\ref{def:cumulative_profile} and the sets of Definition~\ref{def:first_admission}. With the coefficients of Lemma~\ref{lem:trial_a_joint_errors},
\[
 P_*\ge (1-\lambda_1)s_0+(\lambda_1-\lambda_2)s_1+
 (\lambda_2-\lambda_3)s_2+\lambda_3s_3-
 \sum_{g=1}^3\eta_g e_g/z .
\]
All four coefficients of the cumulative scores are positive.
\end{lemma}
\begin{proof}
Fix the covered grid. Restricting an inner profile to $C_g\subseteq K_g$ preserves the divisibility and size bounds for every contributing coefficient root. For the mixed product with $T_g$, the marked-coordinate argument of Lemma~\ref{lem:trial_a_two_sided_pairings} gives $p^rQ_{\ge p}\le x^{\beta+\delta}$ on each retained prime interval. Above the last cutoff its order-one bound uses $d_g\le8190$, and its order-three bound uses $q>x^{0.514}$ to force $m>H_g$ on the outer root. The bound on $d_g+u_g$ covers all stages. Each $C_i$ satisfies the common bounds and has $m\le u_3<H_g\le d_g$, so it lies in every $T_g$. Thus the same proof applies to all pairs of new tests. The bound on $7234+u_3$ gives classical distribution for every mixed product of an old and a new test.

The sets $C_g$ are mutually disjoint and disjoint from $U_0$. Their boundaries have measure zero, as finite Boolean combinations of the earlier cuts. By Lemmas~\ref{lem:pre_distribution} and~\ref{lem:pre_pairing}, the mixed limit of the approximating face minus the old test against $C_g$ is $s_g-s_{g-1}$, and the new prime Gram matrix is diagonal with these entries. The old square comparison of Lemma~\ref{lem:fragment_band_credit} applies with the present $f$: its modulus estimates depend only on support, and its pairing formulas integrate the present profile. Since $d_g$ and $H_g$ decrease, $T_{g+1}\subseteq T_g$. The error profiles have ordinary Gram entries $e_{\min(i,j)}$ and are orthogonal to every new inner profile. The square expansion and upper-sieve estimate in Lemma~\ref{lem:trial_a_joint_errors}, first at fixed grid and then on exhaustion, now give $P_*\ge s_0+\sum_g(\lambda_g(s_g-s_{g-1})-\eta_g e_g/z)$. Collecting coefficients proves the inequality. Their positivity follows from $1>1000000000/1040160813>25000/30917>125/319>0$.
\end{proof}

\begin{definition}[Enlarged baseline]
\label{def:enlarged_baseline}
We enlarge the baseline on $6805<m\le7234$ before taking the three unions.
Use the two stage lists of Lemma~\ref{lem:fragment_band_moduli}, appending $51700$, $51760$, $51800$, $51820$, and $51840$ to the order-one list in units of $10^{-5}$.
For each list take the shortest prefix reaching $v+(8190+m)h$ whenever one exists.
Use the same $\beta,\gamma,\delta,r$ as in that lemma.
\end{definition}

\begin{definition}[Baseline fragment cutoffs]
\label{def:baseline_cutoffs}
Write $c_*:=186253\rho/393216$.
Above the smallest rounded $\delta$ in the prefix, take the larger rounded cutoffs from the following list in units of $10^{-5}$:
\[
\begin{gathered}
12,20,30,45,65,90,120,160,210,280,370,480,610,770,950,1150,\\
1400,1700,2050,2450,2900,3400,4000,4700,5500,6400,7400,8500,\\
9200,9800,10500,11200,11900,12500,13000 .
\end{gathered}
\]
\end{definition}

\begin{definition}[Baseline admission rule]
\label{def:baseline_admission}
Let $t$ be the last cutoff.
Require all inner fragments to be at most $t$.
For consecutive cutoffs $a<b$ and every stage with $b>\delta$, require
\[
 rb+v+B_r(a)+hJ_X(a)\le\beta+\delta,\qquad
 B_r(a):=\begin{cases}
 \min(8190h,2c_*)&r=2,\ 3a\ge8190h,\\
 8190h&\text{otherwise}.
 \end{cases}
\]
All 36 inner coordinates may be marked.
Denote the union of the admissible rows from both lists with $U_0$ by $U_0^+$.
\end{definition}

\begin{lemma}[Enlargement of the baseline tests]\label{lem:cumulative_baseline}
For every radial factor in Lemma~\ref{lem:cumulative_face_comparison}, its prime comparison holds with $U_0^+$ in place of $U_0$ and $U_g=U_{g-1}\cup K_g$ formed from the enlarged baseline of Definitions~\ref{def:enlarged_baseline}, \ref{def:baseline_cutoffs} and~\ref{def:baseline_admission}.
\end{lemma}
\begin{proof}
Fix an inner root and a compatible mixed modulus $q=W[D,E]$ with the full outer weight. The bound $q\le x^{v+(8190+m)h}$ selects the prefix. In a nonclassical stage take a prime divisor $p>x^\delta$ of $q$. For $x^a<p\le x^b$ every inner prime at least $p$ divides a marked coordinate. The product of the outer primes at least $p$ is at most $x^{8190h}$. At order two, $\beta\ge0.510$ and $v+(7841+7234)h<0.510$ force the last outer shell by Lemma~\ref{lem:fragment_band_moduli}. Each outer prime is then at most $x^{c_*}$. If $3a\ge8190h$, three distinct primes at least $p$ would have product greater than $x^{3a}\ge x^{8190h}$. Thus two such primes cost at most $x^{2c_*}$. Squarefreeness now gives $p^rQ_{\ge p}\le x^{rb+v+B_r(a)+hJ_X(a)}\le x^{\beta+\delta}$. For $p>x^t$ every prime at least $p$ is outer. At order one use $0.173+8190h<1/2-v$; at order two use $3t>8190h$ and $4c_*<\beta+\delta$ as in the same lemma. This proves the prime-factor criterion for every surviving modulus.

The stage parameters satisfy the strict margins of Lemma~\ref{lem:pre_distribution}. Its distribution estimate and the classical estimate therefore evaluate the mixed terms. All baseline inner pairs are classical since $v+2(7234)h<1/2-v$. Partition the new rows by their first occurrence, subtracting $U_0$ and all preceding rows. These differences preserve the modulus bounds and give disjoint profiles. The mixed limit and the diagonal limit for each difference are its squared profile mass, and the distinct inner pairings vanish by Lemma~\ref{lem:pre_pairing}. This gives the old square comparison with baseline score $[\mathbf1_{U_0^+}V,\mathbf1_{U_0^+}V]$. Its mixed pairs with the three added tests are classical by $v+(7234+u_3)h<1/2-v$. The proof of Lemma~\ref{lem:cumulative_face_comparison} then applies.
\end{proof}

\begin{definition}[Radial profiles]
\label{def:radial_profiles_trial_a}
Keep the three outer shells and the coordinate factor $g$ of Trial~A.
Define three further radial factors by taking the floor of the linear interpolant between consecutive knots in Definitions~\ref{def:lower_radial_knots} and~\ref{def:upper_radial_knots}.
The argument $m$ here is the rounded total of all 37 coordinates before erasure.
\end{definition}

\begin{definition}[Radial knots through 7050]
\label{def:lower_radial_knots}
\begingroup\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{c|rrrrrrrrrr}
 m&0&2048&3400&4500&5300&5800&6200&6550&6800&7050\\ \hline
 \mathrm I&799&3120&5549&7662&8983&9589&9903&10000&9921&9754\\
 \mathrm {II}&790&3036&5424&7525&8864&9501&9854&10000&9977&9860\\
 \mathrm {III}&784&2983&5345&7436&8783&9439&9815&9990&10000&9913
\end{array}
\]
\endgroup
\end{definition}

\begin{definition}[Radial knots above 7050]
\label{def:upper_radial_knots}
\begingroup\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{c|rrrrrrrrr}
m&7234&7380&7500&7650&7800&7930&8040&8130&8192\\ \hline
 \mathrm I&9330&8845&8070&7021&6434&6009&5662&4927&4280\\
 \mathrm {II}&9574&9244&8739&8018&7517&7097&6703&6056&5463\\
 \mathrm {III}&9707&9468&9130&8625&8191&7782&7364&6791&6255
\end{array}
\]
\endgroup
\end{definition}

\begin{definition}[Score differences for radial weights]
\label{def:radial_scores}
For each weight write $B:=F-1$ for its budget and $L:=F-P_*$ for its normalized arithmetic loss.
\end{definition}

\begin{lemma}[Bounds for four radial weights]\label{lem:cumulative_radial_loss}
For Trial~A and weights I, II and III of Definition~\ref{def:radial_profiles_trial_a}, the bounds with $B,L$ as in Definition~\ref{def:radial_scores} are
\[
\begin{array}{c|cc|rrr}
 &B_{\rm lo}&B_{\rm hi}&P_{\rm lo}&L_{\rm hi}&(L/B)_{\rm hi}\\ \hline
 \mathrm A&.007145979&.007146104&.964927837&.042218267&5.907976\\
 \mathrm I&.001406902&.001406991&.974947994&.026458997&18.806568\\
 \mathrm {II}&.005741827&.005741934&.971052123&.034689811&6.041599\\
 \mathrm {III}&.007229811&.007229931&.966884735&.040345196&5.580395
\end{array}
\]
\end{lemma}
\begin{proof}
Start each candidate range at $6805<m$ in the retained coordinates. Index the available $(d,u)$ in the following order, starting at 1:
\[
\begin{array}{c|rrrrrrrr}
 d&8190&8170&8150&8110&8070&8050&8030&7990\\
 u&7390&7415&7435&7475&7515&7535&7555&7595
\end{array}
\]
For these pairs $7667\le H_g\le7872$, $H_g\le d_g$, and $v+(d_g+u_g)h\le0.52485$. Also $v+(7234+7595)h<1/2-v$. We may therefore apply Lemmas~\ref{lem:cumulative_face_comparison} and~\ref{lem:cumulative_baseline} to the specified increasing triples. In units of $10^{-9}$, the four score entries are lower bounds and the three error entries are upper bounds.
\[
\begin{array}{c|c|rrrr}
 &\text{triple}&s_0&s_1&s_2&s_3\\ \hline
 \mathrm A&(1,3,6)&947136191&962699535&966207925&974210172\\
 \mathrm I&(2,3,7)&959929468&973699312&974949586&981881411\\
 \mathrm {II}&(1,3,7)&953844001&968273440&971439441&980045587\\
 \mathrm {III}&(1,3,7)&948376258&964069760&967588569&977289245
\end{array}
\]
\[
\begin{array}{c|rrr}
 & e_1&e_2&e_3\\ \hline
 \mathrm A&6343&46295&889886\\
 \mathrm I&5723&18640&552976\\
 \mathrm {II}&4560&28656&816495\\
 \mathrm {III}&5565&36357&1012976
\end{array}
\]
For each weight, first enclose the ordinary mass, full numerator and covered numerator by the cell integrals of Lemma~\ref{lem:trial_a_regional_loss}. Recompute the erased coordinate sums with that radial factor. On $m>6805$ one has $s_i\ge m-36>6657$, so the covered part is disjoint. For each $m$, the mass of a union is at least the largest of its individual test masses at that $m$. All the added masks have a fragment cap below the three outer caps. Their squared erased factor is therefore common on each cell. The labelled-coordinate recurrence of Lemma~\ref{lem:fragment_band_credit} counts up to all 36 marked coordinates for the new rows. For these lower bounds the Dickman mesh has $8\cdot393216$ intervals and each normalized polynomial product is rounded down to a multiple of $2^{-192}$. The covered part and the original sixteen rows retain their directed bounds. Summing these lower bounds and dividing by the upper ordinary mass gives the four score columns. For the three errors, use the radius, fragment and eight marked-coordinate exclusions of Lemma~\ref{lem:trial_a_marked_loss}, with the upper erased sums of the same weight and its lower ordinary mass.

The four score coefficients in Lemma~\ref{lem:cumulative_face_comparison} are positive, and each error has coefficient $-\eta_g/z<0$. Substitution in that inequality and rounding down gives $P_{\rm lo}$. The directed full-score interval gives $B_{\rm lo}$ and $B_{\rm hi}$. Finally $L\le1+B_{\rm hi}-P_{\rm lo}$ and $B\ge B_{\rm lo}>0$. Dividing the positive loss bound by $B_{\rm lo}$ and rounding up proves the ratio column.
\end{proof}

\subsection{An order-two test for larger retained fragments}
\label{subsec:second_order_union}

\begin{definition}[Test split by largest fragment]
\label{def:fragment_split}
Keep the outer sets $T_g$, the radial weights and the triples of
Lemma~\ref{lem:cumulative_radial_loss}.
For a retained total $6805<m\le u_g$,
take the first $e$ in
\[
 51800,51900,51960,52000,52040,52075,52100,52120,52132
\]
with $v+(d_g+m)h\le e/10^5$.
If none exists, the additional test is empty.
\end{definition}

\begin{definition}[Endpoint and stage parameters]
\label{def:split_stages}
Use the increasing endpoints $\gamma:=j/10^5$ for multiples of five from
$50005$ through $e$, together with $e$ itself.
Start at $\beta:=1/2-v$
and then take the preceding endpoint as $\beta$.
Set
\[
 r:=\begin{cases}1&\gamma\le .514,\\2&\gamma>.514,\end{cases}
 \quad \omega:=(\gamma-1/2+.00006)/2,\qquad
 \delta:=10^{-7}(\lfloor 10^7(K-A\omega)/B\rfloor-1),
\]
where $(K,A,B):=(1,108,30)$ for $r=1$ and $(3,280,80)$ for $r=2$.
\end{definition}

\begin{definition}[Common marks and rounded cutoffs]
\label{def:split_cutoffs}
Use the eight common marks of Lemma~\ref{lem:trial_a_two_sided_pairings}.
Take their cutoffs, the smallest $\delta$ in the list, and the following
cutoffs above that minimum, in units of $10^{-5}$.
Round each cutoff down
to the fragment grid.
\[
\begin{gathered}
12,20,35,55,80,120,180,240,300,450,600,800,1000,1200,1500,1900,2400,\\
3000,3700,4500,5200,6000,6650,7000,7400,7700,8100,8210,8500,9000,\\
9500,9710,10000,10500,11000,11500,12000,12500,13000 .
\end{gathered}
\]
\end{definition}

\begin{definition}[Degree caps for each bin]
\label{def:bin_degree_caps}
For consecutive rounded cutoffs $a<b$, put
$D(a):=h\min(\{8190\}\cup\{N_k:a_k\le a\})$.
Set $D_r(a):=D(a)$ except that $D_2(a):=\min(D(a),.1307)$ when
$a\ge .097$.
Impose the eight common marks and, for each stage with
$b>\delta$, the bound
\[
       rb+v+D_r(a)+hJ_X(a)\le\beta+\delta .
\]
Here $J_X(a)$ sums the cell indices of retained coordinates having a
fragment larger than $a$.
\end{definition}

\begin{definition}[Last retained interval]
\label{def:last_interval}
Carry each degree bound of Definition~\ref{def:bin_degree_caps} to subsequent intervals.
Stop before the first interval whose cumulative bound is at most
$\lfloor a/h\rfloor$, and require all inner fragments to be at most the
last retained endpoint.
Denote this test by $K'_g$.
\end{definition}

\begin{lemma}[Prime comparison split by the largest retained fragment]
\label{lem:two_order_fragment_union}
The comparison of Lemmas~\ref{lem:cumulative_face_comparison} and~\ref{lem:cumulative_baseline} holds for $K_g\cup K'_g$ with $K'_g$ from Definition~\ref{def:last_interval}. For weights A, I, II and III respectively, $P_*$ is at least $.967144963$, $.976734570$, $.973088571$, $.969097383$, and $L/B$ is at most $5.597714$, $17.536702$, $5.686930$, $5.274350$.
\end{lemma}
\begin{proof}
For each endpoint of Definition~\ref{def:split_stages} in the split of Definition~\ref{def:fragment_split}, $\omega,\delta>0$, $A\omega+B\delta<K$, and
$\gamma<1/2+2\omega-1/20000$. With the cutoffs of Definition~\ref{def:split_cutoffs}, the last retained endpoint in each of the
nine tests is $t:=163914\rho/393216>.097$. Fix a compatible mixed modulus
$q=W[D,E]$ with outer root in $T_g$ and inner root in $K'_g$.
Its size selects either the classical range or one of the stated stages.
For a prime divisor $p>x^\delta$ with $x^a<p\le x^b$, the outer primes
at least $p$ divide the product of the marked outer coordinates. The radius
and the common marks bound this product by $x^{D(a)}$.
At order two, $q>x^{\beta}\ge x^{.514}$ forces the outer total above
$H_g$ by the definition of $H_g$ and $m\le u_g$. The outer fragment
conditions then allow at most one prime larger than $x^{.097}$ and give
it size at most $x^{.1307}$. For $a\ge.097$ this proves the second
bound on the product of the outer primes at least $p$. Every inner prime
at least $p$ divides a marked inner coordinate. Squarefreeness and the
presieve bound give
\[
    p^rQ_{\ge p}\le x^{rb+v+D_r(a)+hJ_X(a)}\le x^{\beta+\delta}.
\]
For $p>x^t$ all primes at least $p$ are outer. At order one use
$.173+8190h<1/2-v$. At order two there is only the prime $p$ itself,
and $p^2 Q_{\ge p}=p^3\le x^{3(.1307)}<x^{\beta+\delta}$.
Lemmas~\ref{lem:pre_dense} and~\ref{lem:pre_distribution} now give the required
factorization and distribution ranges. Every new inner root satisfies
the common marks and has $m\le u_3<\min_j H_j$, so it belongs to
every $T_j$. Thus each mixed pairing uses the estimate for the inner
piece in question. The pairs with the baseline are classical by the
bound on $7234+u_3$. Taking successive set differences as in
Lemma~\ref{lem:cumulative_face_comparison} gives its prime comparison.
The outer sets and their error integrals are unchanged.

Let $\tau:=109751\rho/393216$ be the rounded cutoff $.077$. In each cell
and for each prefix, retain the old lower bound $W$ used in
Lemma~\ref{lem:cumulative_radial_loss}. Split the new masks according to
whether the largest retained fragment is at most $\tau$ or exceeds
$\tau$. Let $A_0,A_1$ be the largest individual lower bounds in the
respective parts, using zero for an empty list. In $A_0$ also include
each old marked test in the prefix with $v+(d_g+m)h>.514$. Its last
cutoff is $\tau$, as the endpoint calculation verifies. The two regions
are disjoint, so $\max(W,A_0+A_1)$ is a lower bound for the union,
including when several tests cover the same root.

Compute both parts
with the directed recurrence of Lemma~\ref{lem:cumulative_radial_loss}.
For the lower part omit the bins above $\tau$. For the upper part discard
the zero-marked state after processing those bins and require a nonempty
marked set in the final sum. After multiplication by the squared lower
erasure factor, sum the nonnegative improvements
$\max(0,A_0+A_1-W)$ over the cells. Divide by the upper ordinary
mass for that weight and round down. In units of $10^{-9}$ the amounts
to add to the four published lower endpoints are
\[
\begin{array}{c|rrrr}
 &s_0&s_1&s_2&s_3\\ \hline
 \mathrm A&0&1381265&1942381&3053684\\
 \mathrm I&0&1349096&1584442&2348164\\
 \mathrm {II}&0&1294793&1815895&2760838\\
 \mathrm {III}&0&1392476&1958790&3020433
\end{array}
\]
The sum of the two rounded lower endpoints is a lower endpoint for
the combined calculation. Substitution in
Lemma~\ref{lem:cumulative_face_comparison} gives the score column.
Subtract it from the upper endpoint for $F$ in
Lemma~\ref{lem:cumulative_radial_loss}, and divide the resulting loss
bound by the lower endpoint for $F-1$ to obtain the last column.

The componentwise enclosures on the indicated denominators are
\[
\begin{array}{c|rrr}
 & P_*\ge & L\le & L/B\le \\ \hline
 \mathrm A&.967144963&.040001141&5.597714\\
 \mathrm I&.976734570&.024672421&17.536702\\
 \mathrm {II}&.973088571&.032653363&5.686930\\
 \mathrm {III}&.969097383&.038132548&5.274350
\end{array}
\]
\end{proof}

\subsection{Changing the coordinate and radial weights}
\label{subsec:coordinate_weight_comparison}

\begin{definition}[Reweighted coordinate profiles]
\label{def:reweighted_profiles}
On the grid and three outer shells of Trial~A, set $g(0):=0$ and
\[
 g(j):=\lfloor 1024(1+180\frac{2j-1}{2N})^{-9/10}\rfloor
 \qquad (1\le j\le N).
\]
Multiply $\prod_{i=1}^{37}g(j(t_i))$ by the floored linear interpolant
of Lemma~\ref{lem:cumulative_radial_loss} with the knot heights in Definitions~\ref{def:lower_reweighted_knots} and~\ref{def:upper_reweighted_knots}.
\end{definition}

\begin{definition}[Comparison weights]
\label{def:comparison_weights}
Row C is the original candidate.
In a comparison of 37 weights on the
existing tests, U gave the largest certified prime score, P the largest
with positive budget, M the largest with budget lower bound at least
$0.001406902$, and R the smallest certified ratio among the positive budgets.
\end{definition}

\begin{definition}[Reweighted knots through 7050]
\label{def:lower_reweighted_knots}
\begingroup\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{c|rrrrrrrrrr}
 m & 0 & 2048 & 3400 & 4500 & 5300 & 5800 & 6200 & 6550 & 6800 & 7050 \\ \hline
\mathrm{C} & 1105 & 4324 & 6920 & 8775 & 9676 & 9957 & 10000 & 9867 & 9664 & 9362 \\
\mathrm{U} & 1125 & 4517 & 7157 & 8981 & 9803 & 10000 & 9954 & 9725 & 9424 & 9027 \\
\mathrm{P} & 1122 & 4489 & 7124 & 8955 & 9790 & 10000 & 9967 & 9752 & 9464 & 9080 \\
\mathrm{M} & 1120 & 4470 & 7101 & 8937 & 9781 & 10000 & 9977 & 9772 & 9494 & 9120 \\
\mathrm{R} & 1104 & 4325 & 6921 & 8779 & 9679 & 9959 & 10000 & 9865 & 9656 & 9350 \\
\end{array}
\]
\endgroup
\end{definition}

\begin{definition}[Reweighted knots above 7050]
\label{def:upper_reweighted_knots}
\begingroup\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{c|rrrrrrrrr}
 m & 7234 & 7380 & 7500 & 7650 & 7800 & 7930 & 8040 & 8130 & 8192 \\ \hline
\mathrm{C} & 9060 & 8778 & 8494 & 8138 & 7479 & 6037 & 5536 & 5154 & 4957 \\
\mathrm{U} & 8608 & 8121 & 7504 & 6126 & 5249 & 4839 & 4173 & 2295 & 1122 \\
\mathrm{P} & 8670 & 8212 & 7480 & 6295 & 5494 & 5095 & 4373 & 3402 & 2232 \\
\mathrm{M} & 8723 & 8284 & 7598 & 6484 & 5709 & 5301 & 4592 & 3637 & 2476 \\
\mathrm{R} & 9035 & 8710 & 8268 & 7658 & 7130 & 6688 & 6218 & 5650 & 5173 \\
\end{array}
\]
\endgroup
\end{definition}

\begin{lemma}[Prime scores for reweighted coordinate profiles]\label{lem:coordinate_weight_comparison}
For the profiles of Definition~\ref{def:reweighted_profiles} and weights C, U, P, M and R of Definition~\ref{def:comparison_weights} respectively, $P_*$ is at least $.971203844$, $.978780792$, $.978544687$, $.978203014$, $.970571645$ on each weight's ordinary denominator. For the four positive-budget weights C, P, M and R, respectively, $L/B$ is at most $5.183901$, $108.636381$, $15.547127$, $4.866341$.
\end{lemma}
\begin{proof}
For $1\le j\le N$, $1\le1+180(2j-1)/(2N)\le181$, so $1\le g(j)\le1024$. Each interpolated
radial height is positive. Thus every weight has the same coefficient
support as Trial~A. The new factors are bounded grid functions, and the
positive grid cuts and shell boundaries have measure zero.
For each triple, the factorization estimates of
Lemmas~\ref{lem:cumulative_baseline} and~\ref{lem:two_order_fragment_union}
hold for every contributing pair of roots. Use
Lemmas~\ref{lem:pre_distribution} and~\ref{lem:pre_pairing}
with the present coefficient and erased profiles. On the ordinary mass
of this weight, each mixed limit is the corresponding increment
$s_g-s_{g-1}$, the inner Gram matrix is diagonal with these increments,
and the nested excluded profiles have Gram entries $e_{\min(i,j)}$.
The square expansion and grid exhaustion in
Lemma~\ref{lem:cumulative_face_comparison} now give its prime inequality
for this weight.

For the ordinary mass and $F$, use the directed cell integrals of
Lemma~\ref{lem:cumulative_radial_loss} with this $g$ and the listed
radial heights. For each retained cell, use the larger of the old
whole-cell bound and the sum of the two disjoint sector bounds of
Lemma~\ref{lem:two_order_fragment_union}. Apply the normalized polynomial
recurrences with $Z:=\sum_{j=1}^N g(j)^2$ and multiply by the squared
lower erased factor of this weight. Sum before dividing by its upper
ordinary mass and rounding down. Charge each excluded set using the
upper erased factor, the radius and fragment exclusions, and the eight
marked-coordinate exclusions, dividing by the lower ordinary mass
and rounding up. In units of $10^{-9}$ the resulting cumulative
lower endpoints and error upper endpoints are as follows. The indices
of the triples start at one in the order of the eight pairs in
Lemma~\ref{lem:cumulative_radial_loss}.

\begingroup\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{c|c|rrrr}
 & (i_1,i_2,i_3)&s_0&s_1&s_2&s_3 \\ \hline
\mathrm{C} & (2,3,8) & 948066024 & 968580313 & 970691354 & 985317110 \\
\mathrm{U} & (3,5,8) & 958687366 & 975759262 & 981023481 & 985294543 \\
\mathrm{P} & (2,4,8) & 959013959 & 975179628 & 979617259 & 986830239 \\
\mathrm{M} & (2,4,8) & 958208372 & 974889866 & 979517726 & 987110403 \\
\mathrm{R} & (1,3,7) & 948448807 & 966420978 & 970660889 & 981666558 \\
\end{array}
\]
\endgroup

\begingroup
\[
\begin{array}{c|rrr}
 & e_1&e_2&e_3 \\ \hline
\mathrm{C} & 7106 & 29133 & 1357087 \\
\mathrm{U} & 3507 & 75040 & 414181 \\
\mathrm{P} & 2596 & 52865 & 657996 \\
\mathrm{M} & 2977 & 61499 & 739778 \\
\mathrm{R} & 3377 & 32880 & 962072 \\
\end{array}
\]
\endgroup

The four score coefficients are positive and each error coefficient is
$-\eta_g/z<0$ by Lemma~\ref{lem:cumulative_face_comparison}.
Substitution gives $P_{\rm lo}$. Subtract this from $F_{\rm hi}$ for the
loss bound. When $F_{\rm lo}>1$, divide the loss bound by $F_{\rm lo}-1$
and round up. For the profiles of Definition~\ref{def:radial_profiles}, the same recurrence gives the ordinary masses,
the full-score intervals and the comparison for all $\binom{8}{3}=56$ triples for each of the 37 weights. The comparison includes the original coordinate factor and the three slopes $170,180,190$ at exponent $9/10$.

The componentwise enclosures on the indicated denominators are
\begingroup
\[
\begin{array}{c|rr|rrr}
 & B_{\rm lo}&B_{\rm hi}&P_{\rm lo}&L_{\rm hi}&(L/B)_{\rm hi} \\ \hline
\mathrm{C} & 0.006882630 & 0.006882713 & 0.971203844 & 0.035678869 & 5.183901 \\
\mathrm{U} & -0.003024499 & -0.003024442 & 0.978780792 & 0.018194766 & \text{--} \\
\mathrm{P} & 0.000199332 & 0.000199394 & 0.978544687 & 0.021654707 & 108.636381 \\
\mathrm{M} & 0.001498375 & 0.001498439 & 0.978203014 & 0.023295425 & 15.547127 \\
\mathrm{R} & 0.007611446 & 0.007611532 & 0.970571645 & 0.037039887 & 4.866341 \\
\end{array}
\]
\endgroup
\end{proof}

\subsection{Pairings through rounded total 7801}
\label{subsec:wide_pairings}

\begin{definition}[Five cumulative regions]
\label{def:cumulative_regions}
Write $m:=\sum_{\ell}J_\ell$ for the rounded retained total of a coefficient
root and $y$ for its actual retained total in units of $h$.
Thus $m-36\le y\le m$.
Use five successive tests for each weight of
Lemma~\ref{lem:coordinate_weight_comparison}.
Their outer radii $d$ and
inner cutoffs $b$ are
\[
\begin{array}{c|rrrrr}
 &1&2&3&4&5\\ \hline
 \mathrm P\ (d,b)&(8170,7415)&(8150,7435)&(8110,7475)&(7990,7595)&(7801,7784)\\
 \mathrm R\ (d,b)&(8170,7415)&(8150,7435)&(8110,7475)&(8030,7555)&(7801,7784).
\end{array}
\]
\end{definition}

\begin{definition}[Outer and inner regions]
\label{def:outer_inner_regions}
The outer set $T(d,b)$ requires $y\le d$ and the eight common marked
bounds of Lemma~\ref{lem:trial_a_two_sided_pairings}.
When
$y>H$, where $H:=15262-b$, it also requires a fragment cap of $.1307$, at most one
fragment above $.097$ and at most two above $.082$.
The inner set $K(d,b)$ requires $6805<m\le b+17$, $y\le b$ and the
eight common marks.
\end{definition}

\begin{definition}[Original and order-two tests]
\label{def:order_two_tests}
At the first four radii include the original inner
tests of Lemma~\ref{lem:two_order_fragment_union} on their original ranges.
Also include each order-two test of that lemma whose endpoint
$e/10^5$ satisfies $v+(d+y)h\le e/10^5$.
\end{definition}

\begin{definition}[Marked tests at five radii]
\label{def:marked_radii}
At all five radii include
the marked tests of Lemma~\ref{lem:trial_a_two_sided_pairings}, with
largest fragment at most $[.061]_f$.
Use the prefixes ending at
$e=52000,\allowbreak52200,\allowbreak52350,\allowbreak52440,\allowbreak52485$ for which $v+(d+y)h\le e/10^5$.
All unions are taken on the coefficient roots before forming their
canonical divisor sums.
\end{definition}

\begin{definition}[Cumulative regions and their masses]
\label{def:cumulative_masses}
For both weights let $U_0$ be the enlarged baseline of
Lemma~\ref{lem:cumulative_baseline}, $U_i:=U_{i-1}\cup K_i$,
$C_i:=K_i\setminus U_{i-1}$, and $s_i:=[\mathbf1_{U_i}V,\mathbf1_{U_i}V]$.
Write $C_i$ also for its canonical sum, $G_i$ for the face restricted
to $T_i$, and $B_0$ for the baseline test at fixed covered grid.
Put $j_i:=s_i-s_{i-1}$.
\end{definition}

\begin{lemma}[Prime pairings through rounded total 7801]\label{lem:wide_prime_moments}
For P and R, with the sums and masses of Definition~\ref{def:cumulative_masses}, the mixed prime moment of $G_i-B_0$ with $C_i$ tends to $j_i$. The limiting Gram entries are $\mathbf1_{i=k}j_i$, with baseline exhaustion as in Lemma~\ref{lem:cumulative_baseline}.
\end{lemma}
\begin{proof}
For the radii and regions of Definitions~\ref{def:cumulative_regions} and~\ref{def:outer_inner_regions} and the tests of Definitions~\ref{def:order_two_tests} and~\ref{def:marked_radii}, the two coefficient products in a matched pair are bounded by
$x^{dh}$ and $x^{yh}$, so the compatible modulus is at most
$x^{v+(d+y)h}$ with $d+b\le15585$ and $v+15585h\le.52485$.
In a stage above $.514$ the opposite root must have actual total
greater than $H$, since $v+15262h\le.514$. Its three fragment
conditions are therefore available at precisely the stages using them.
For a prime in an inner fragment bin, the eight rounded marked sums
still bound the corresponding prime products. For a prime above the
inner cap the order-one, order-two and order-three estimates in
Lemmas~\ref{lem:trial_a_two_sided_pairings} and~\ref{lem:two_order_fragment_union}
use only the true product radius and these fragment conditions.
This proves their prime-factor criterion throughout each selected prefix.

Each of the first four inner tests has $m\le7612<7667\le H$ for
all four of their outer sets. A last-test root has $y\le7784$ and
fragment cap at most $.061$, hence lies in all five outer sets.
For an earlier test paired with the last one, take the earlier test as
the inner root. These facts cover every inner pair, including the diagonal.
For a covered-grid root $m\le6693$, one has $v+(6693+7801)h<1/2-v$.
For the remaining baseline roots $m\le7234$,
$v+(7234+7801)h<.510$. Take the baseline root as the inner root.
Only the classical range and order-one stages of its existing prefix
can occur. Their full opposite radius $8190h$ and cap $.173$ both
hold here. Subtracting earlier sets preserves every support bound.
The cuts on $y$ add finitely many hyperplanes of zero boundary measure.
The mixed limits now follow from
Lemmas~\ref{lem:pre_distribution} and~\ref{lem:pre_pairing}.
Disjoint first occurrences give the stated diagonal Gram matrix.

\end{proof}

\begin{lemma}[Prime comparison through rounded total 7801]\label{lem:wide_pairings}
For P and R respectively, the five-test bounds are $P_*\ge.980115399,.972951642$ and $L/B\le100.756502,4.553654$.
\end{lemma}
\begin{proof}
The moment claims follow from Lemma~\ref{lem:wide_prime_moments}.
Put $e_i:=[\mathbf1_{T_i^c}V,\mathbf1_{T_i^c}V]$ and
$z:=.224$. For $t_i>0$ put $w_i:=t_i/(t_i+1-z)$. Expand the prime
square of the residual after subtracting $\sum_i w_i C_i$.
In each mixed term involving the excluded face $E_i$, apply
Lemma~\ref{lem:trial_a_upper_sieve} to $E_i,w_i C_i$ with parameter $t_i$.
The ordinary cross moment vanishes since $C_i\subseteq T_i$.
The diagonal cost is $t_i e_i/z+(1-z)w_i^2j_i/t_i$.
Combining it with $(2w_i-w_i^2)j_i$ gives
\[
 P_*\ge s_0+\sum_{i=1}^5(w_i(s_i-s_{i-1})-t_i e_i/z).
\]
The finite-grid comparison passes to the limit as in
Lemma~\ref{lem:cumulative_face_comparison}.

For the integral bounds, intersect each rounded cell with the slices
$y\le\lfloor(e/10^5-v)/h\rfloor-d$ and $y\le b$. If $c$ is the resulting
integer cutoff, the fraction with $y\le c$ is the unit-cube fraction
for a sum of 36 upper-endpoint deficits at least $m-c$.
Use the inclusion-exclusion formula of the clipped volume in Definition~\ref{def:cell_products}.
On a partial slice the upper-cap Dickman density is bounded below by
the next cell's lower mean. Subtract the previous cell's upper mean for
the lower cap and take the positive part. On whole cells use the
original means. For each $m$, take the larger of the old whole-test
bound and the sum of the two sector bounds split at $[.077]_f$.
In each sector take the largest available test bound, including the sums
over disjoint actual-total slices. The covered part and the squared
erased factor are as in Lemma~\ref{lem:coordinate_weight_comparison}.

For an error upper bound charge $y>d$, the eight marked failures, and
the three fragment failures on $y>H$. On a partial cell use the smaller
of the whole-cell bound and the pointwise upper bound times its volume
for the radius and largest-fragment charges. For a slot of physical
total $t$, unordered marking of $k$ fragments larger than $a$ gives
the following upper density by Lemma~\ref{lem:pre_fragments}:
\[
 \frac{1}{k!}\int_{u_j>a,\,\sum u_j\le t}
       \prod_{j=1}^k\frac{\d u_j}{u_j}
 \le \frac{(t-ka)_+^k}{(k!)^2a^k}.
\]
Indeed the residual Dickman density is at most one, each $u_j^{-1}$
is at most $a^{-1}$, and the remaining simplex has volume
$(t-ka)_+^k/k!$. In a cell use $t\le J_\ell h$ and take the smaller
of this bound and the one-fragment upper mean. For two fragments sum
over slot multiplicities $2$ and $1+1$. For three use $3$, $2+1$ and
$1+1+1$. Their labelled slot counts are $36,\binom{36}{2}$ and
$36,36\cdot35,\binom{36}{3}$, respectively.

The directed recurrences give the following endpoints in billionths,
with the square parameters in thousandths.
\[
\begin{array}{c|r|rrrrr}
 &s_0&s_1&s_2&s_3&s_4&s_5\\ \hline
 \mathrm P&959013959&975368846&976919140&979753799&986903211&992014223\\
 \mathrm R&948448807&968853348&970902102&974727217&981825639&992544464
\end{array}
\]
\[
\begin{array}{c|rrrrr|rrrrr}
 &e_1&e_2&e_3&e_4&e_5&10^3t_1&10^3t_2&10^3t_3&10^3t_4&10^3t_5\\ \hline
 \mathrm P&467&1873&25738&511058&3400895&77247&11219&3599&783&1\\
 \mathrm R&1192&7495&94431&725960&6837538&53772&6117&1878&528&1
\end{array}
\]
Here $1>w_1>\cdots>w_5>0$, so all cumulative lower endpoints enter
with positive coefficients. Substitute the two rows, subtract the
result from $F_{\rm hi}$, and divide by $B_{\rm lo}>0$ for the ratio.
Truncating only the inner totals at their previous maxima $7595$ and
$7555$ decreases the same comparison by at least $21641$ and $42104$
billionths respectively. For the two truncations, restrict the same degree sums to the two smaller cutoffs before rounding.
For the four-test comparison, stop the square expansion at $i=4$.
The fifth term in the directed numerical expression costs more than its
weighted score increment. Omitting it gives the last two bounds on the
prime scores, and the same budget intervals give the stated losses and ratios.

The componentwise enclosures on the indicated denominators are
\[
\begin{array}{c|cc|rrr}
 &B_{\rm lo}&B_{\rm hi}&P_{\rm lo}&L_{\rm hi}&(L/B)_{\rm hi}\\ \hline
 \mathrm P&.000199332&.000199394&.980115399&.020083995&100.756502\\
 \mathrm R&.007611446&.007611532&.972951642&.034659890&4.553654
\end{array}
\]

With only the first four tests, P has $P_*\ge.980124003$,
$L\le.020075391$ and $L/B\le100.713338$.
For R the corresponding bounds are $.972968372$, $.034643160$ and $4.551456$.
\end{proof}

\subsection{The outer radius in the prime comparison}
\label{subsec:outer_radius}

\begin{definition}[Fifth-square gain]
\label{def:fifth_square_gain}
For either weight in Lemma~\ref{lem:wide_pairings}, let
$R(d):=[\mathbf1_{\{y>d\}}V,\mathbf1_{\{y>d\}}V]$.
Keep its original four tests, with union $U_4$ and mass $s_4$.
The fifth term of the separate-square comparison is
\[
 g(t):=\frac{t}{t+1-z}j-\frac{t}{z}e,\qquad t>0,\qquad z:=.224,
\]
where $j$ is the new inner mass outside $U_4$ and $e$ the mass
excluded by its outer set.
\end{definition}

\begin{lemma}[Necessary outer radius for a separate fifth square]\label{lem:outer_radius_barrier}
Let $7801\le d\le d_4$ be an integer, $b:=15585-d$, and suppose the
fifth inner set has $y\le b$ and its outer set has $y\le d$.
For the gain $g$ of Definition~\ref{def:fifth_square_gain} and weight P, $g(t)\le0$ for every $t>0$ and $7801\le d\le7849$.
For R the same conclusion holds through $d=7868$.
If the inner cutoff stays at $7784$, a positive fifth term requires
retaining outer mass above $7801$ strictly greater than $.000646252$
for P and $.001554367$ for R.
\end{lemma}
\begin{proof}
Each of the original four inner sets and the baseline has $y\le b$,
since $b\ge15585-d_4$.
The squared profile is a nonnegative measure of total mass $F$.
Disjointness from $U_4$ gives $j\le F-s_4-R(b)$, and the outer cutoff
gives $e\ge R(d)$. A positive $g(t)$ requires $(1-z)e<zj$.
Thus it requires
\[
  (1-z)R(d)<z(F-s_4-R(15585-d)).
\]
For $a\le d\le D$, the left side is at least $(1-z)R(D)$, and the
right side is at most $z(F-s_4-R(15585-a))$.
The following lower endpoints are in billionths.
\[
\begin{array}{c|rr|rr}
 & a&D&R(D)&R(15585-a)\\ \hline
 \mathrm P&7801&7830&2748183&3797852\\
 &7831&7841&2524791&4585321\\
 &7842&7846&2426732&4895510\\
 &7847&7848&2388117&5040443\\
 &7849&7849&2368939&5099114\\ \hline
 \mathrm R&7801&7840&5296662&7547516\\
 &7841&7856&4731279&9419692\\
 &7857&7863&4494649&10231628\\
 &7864&7866&4395226&10598329\\
 &7867&7867&4362351&10757636\\
 &7868&7868&4329607&10811026
\end{array}
\]
For these lower endpoints sum the whole-cell lower means at
$m\ge d+36$. At $d<m<d+36$, multiply the lower density envelope
from the next cell in each slot by the unit-cube fraction with
$y>d$. Multiply by the two lower erased factors, respecting their
common retained cap, then divide by the upper ordinary mass.
This also gives $10^9 R(7801)\ge3388039$ for P and $\ge6819054$ for R.
Inserting $F_{\rm hi}$ and the original $s_{4,\rm lo}$ from
Lemma~\ref{lem:wide_pairings} excludes a positive term on each
displayed interval.

More generally, if the outer set retains mass $q$ on $y>7801$,
then $e\ge R(7801)-q$. At $b=7784$ substitute the first row for
each weight in the upper bound for $j$. Positivity requires
$q>R(7801)-z(F-s_4-R(7784))/(1-z)$, which gives the stated amounts.
Apply the complementary fractional-cell bounds of Definition~\ref{def:cell_products} to the radial tail.
\end{proof}

\begin{definition}[Intermediate radial tests]
\label{def:intermediate_tests}
We now use the original four outer sets and add $T(7940,7645)$ for P
and $T(7972,7613)$ for R.
At each of the five radii enlarge the
inner set as follows.
Keep each of the first four original tests.
At the
fifth radius the marked test with cap $[.061]_f$ and $m\le b+17$ may
also be used, by the same prefix rule as in Lemma~\ref{lem:wide_pairings}.
\end{definition}

\begin{definition}[Fragment conditions at intermediate radii]
\label{def:intermediate_fragments}
For the additional test require
$6805<m\le\min(7801,b+35)$, $y\le b$, and the eight common marks.
When the largest fragment exceeds $[.077]_f$, also require $m\le H$.
\end{definition}

\begin{definition}[Endpoint selection]
\label{def:endpoint_selection}
For $m\le b$ use the first endpoint $e$ in
\[
51750,51950,52100,52250,52350,52420,52455,52472,52480,52485
\]
with $v+(d+m)h\le e/10^5$.
For $m>b$ use the last endpoint.
\end{definition}

\begin{definition}[Orders for the intermediate stages]
\label{def:intermediate_orders}
Take stages $\gamma:=j/10^5$ at multiples of ten from $50010$ through $e$,
including $e$ itself.
Start at $\beta:=1/2-v$ and then use the preceding
endpoint.
The orders are $1$ through $.515$, $2$ through $.5195$, and
$3$ thereafter.
Define $\omega,\delta$ as in
Lemma~\ref{lem:two_order_fragment_union}, using $(K,A,B):=(3,240,80)$
at order three.
\end{definition}

\begin{definition}[Intermediate fragment bins]
\label{def:intermediate_bins}
Use the common marks and the bin construction of
Lemma~\ref{lem:two_order_fragment_union}, with its cutoff list,
the cap $[.115]_f$, and the following additional cutoffs in units of $10^{-5}$:
\[
\begin{gathered}
25,40,45,65,100,150,160,210,350,510,700,950,1100,1350,1500,1700,2000,2200,\\
2600,2700,3300,3350,4050,4100,4800,4850,5550,5600,6100,6350,6950,7400,7700 .
\end{gathered}
\]
Discard extra cutoffs below the smallest stage $\delta$ and all cutoffs
above the cap.
\end{definition}

\begin{definition}[Degree bounds for the bins]
\label{def:bin_degree_bounds}
For each bin $(a,c]$ take $D(a):=h\min(\{d\}\cup
\{N_k:a_k\le a\})$.
At orders $r=2,3$, also take the minimum with
$.097+.1307$ if $a\ge.082$, and with $.1307$ if $a\ge.097$.
Call the resulting bound $D_r(a)$.
Impose
$rc+v+D_r(a)+hJ_X(a)\le\beta+\delta$ whenever $c>\delta$.
Carry the degree bounds forward and stop by the rule of
Lemma~\ref{lem:two_order_fragment_union}.
\end{definition}

\begin{lemma}[Prime comparison with two nested excluded sets]\label{lem:nested_exclusions}
The enlarged tests at the five radii in Definitions~\ref{def:intermediate_tests} and~\ref{def:intermediate_fragments} have the mixed limits and diagonal Gram limits of Lemma~\ref{lem:wide_pairings}. For P and R respectively, $P_*\ge.980315232,.973240866$ and $L/B\le99.753989,4.515656$. With four enlarged tests the score floors are $.980308650$ and $.973227475$.
\end{lemma}
\begin{proof}
Throughout a prefix selected by Definition~\ref{def:endpoint_selection}, $v+(d+y)h\le e/10^5$.
Each stage of Definition~\ref{def:intermediate_orders} satisfies $A\omega+B\delta<K$ and
$\gamma<1/2+2\omega-1/20000$. At orders two and three the opposite
root has $y>H$ by the modulus bound, so it has at most two fragments
above $.082$, at most one above $.097$, and none above $.1307$.
This proves both extra bounds in $D_r(a)$ from Definition~\ref{def:bin_degree_bounds}. For a prime in a retained
bin of Definition~\ref{def:intermediate_bins}, the imposed inequality gives $p^rQ_{\ge p}\le x^{\beta+\delta}$,
as in Lemma~\ref{lem:two_order_fragment_union}. Above the last bin
all primes at least $p$ come from the outer root, since the endpoint
exceeds $v$. At order one use $.173+dh<1/2-v$. At order two the
exponent is at most $\max(2(.097)+dh,3(.1307))$, splitting at $.097$.
At order three split at $.082$ and $.097$ to get the upper bound
$\max(3(.082)+dh,4(.097)+.1307,4(.1307))$. Each of these last two
maxima is below $\beta+\delta$ at its respective stages.
This gives the factorization and distribution estimates of
Lemmas~\ref{lem:pre_dense} and~\ref{lem:pre_distribution}.

The first four inner sets have $y\le7595$, below all five activation
cutoffs ($H_5=7617$ for P and $7649$ for R). In the fifth set the
high sector has $y\le H_5\le H_i$, and its low sector satisfies the
three fragment conditions. The optional $.061$ test also satisfies them.
Thus every inner set lies in every outer set. For mixed inner pairs
use the test whose partner is treated as the outer root. For baseline
pairs use the bounds at $6693$ and $7234$ from
Lemma~\ref{lem:wide_pairings}. Taking first occurrences gives the mixed
and diagonal limits by Lemma~\ref{lem:pre_pairing}.
In particular every ordinary mixed moment of $E_4,E_5$ with $C_4,C_5$
vanishes. Since $T_5\subseteq T_4$, the ordinary inner product of the
two excluded profiles equals $e_4$.

Choose $t_i>0$ and $0\le a<1/2$. Put $\theta_i:=1/t_i$ except that
$\theta_4:=1/t_4+a^2/t_5$, and $w_i:=1/(1+(1-z)\theta_i)$.
Write $D_i:=w_i C_i$. In the residual prime square use
$\sum_i D_i$. In its last two excluded mixed terms use bilinearity:
\[
 \langle E_4,D_4\rangle+\langle E_5,D_5\rangle
 =\langle E_4-aE_5,D_4\rangle+\langle E_5,D_5+aD_4\rangle.
\]
Apply Lemma~\ref{lem:trial_a_upper_sieve} separately to the two
terms on the right with $t_4,t_5$. The first excluded square has
ordinary numerator $(1-2a)e_4+a^2 e_5$. The last test square has
prime numerator $w_5^2j_5+a^2w_4^2j_4$ by disjointness.
The corresponding upper-sieve moments have the factor $1/z$.
Together with the first three comparisons this gives
\[
 P_*\ge s_0+\sum_{i=1}^5 w_i(s_i-s_{i-1})
              -z^{-1}\sum_{i=1}^5\eta_i e_i,
\quad
 \eta_i:=t_i\ (i\le3),\quad
 \eta_4:=(1-2a)t_4,\quad \eta_5:=t_5+a^2t_4 .
\]
Indeed $2w_i-w_i^2-(1-z)\theta_iw_i^2=w_i$.
All coefficients of $s_0,\ldots,s_5$ after collecting terms are
nonnegative for the choices below, as are the $\eta_i$.

The whole-cell and partial-cell integrals of
Lemma~\ref{lem:wide_pairings}, with the new bins in each of the two
disjoint sectors, give the following directed endpoints in billionths.
At $m>b$ use the lower density envelope times the fraction with $y\le b$.
\[
\begin{array}{c|rrrrrr}
 &s_0&s_1&s_2&s_3&s_4&s_5\\ \hline
\mathrm P&959013959&975573024&977115640&979961015&987072269&989026778\\
\mathrm R&948448807&969120610&971162835&975010503&982072930&985909256\\ \hline
 & & e_1&e_2&e_3&e_4&e_5\\ \hline
\mathrm P&&467&1873&25738&511058&987404\\
\mathrm R&&1192&7495&94431&725960&1641162
\end{array}
\]
The error rows use the outer integrals of Lemma~\ref{lem:wide_pairings}.
For P take $1000t=(77732,\allowbreak11189,\allowbreak3608,813,34)$ and $a:=.0418$.
For R take $(54128,6106,1885,556,32)$ and $a:=.0558$.
For four tests omit the fifth, set $a:=0$, and use $1000t_4=779$ for P
and $524$ for R. Substitution gives the stated prime bounds. Finally
$L\le 1+B_{\rm hi}-P_{\rm lo}$ and division by $B_{\rm lo}>0$
gives the ratio bounds. 

The componentwise enclosures on the indicated denominators are
\[
\begin{array}{c|rr|rrr}
 & B_{\rm lo}& B_{\rm hi}&P_{\rm lo}&L_{\rm hi}&(L/B)_{\rm hi}\\ \hline
\mathrm P&.000199332&.000199394&.980315232&.019884162&99.753989\\
\mathrm R&.007611446&.007611532&.973240866&.034370666&4.515656
\end{array}
\]
\end{proof}

\subsection{Pairings in the outer band of weight R}
\label{subsec:restoration_band}

\begin{definition}[Outer-band regions]
\label{def:outer_band_regions}
Use weight R and its ordinary denominator from Lemma~\ref{lem:nested_exclusions}.
For a set $A$ of retained roots write $\mu(A):=[\mathbf1_A V,\mathbf1_A V]$.
Put $I:=\{7613<y\le7900\}$ and $M:=I\cap T(7972,7613)$.
The following test treats the two roots symmetrically.
Partition $I$ at
$7685,7740,7783,7792.5$, and let $u$ denote the upper endpoint of the
piece containing a root $X$.
\end{definition}

\begin{definition}[Outer-band stages and cutoffs]
\label{def:outer_band_stages}
Use all stages through $.52485$ of
Lemma~\ref{lem:nested_exclusions}.
On the fragment grid use its list of
cutoffs above the smallest stage $\delta$, together with that minimum
and the upper cap $.105$, rounding down as before.
For each successive
bin $(a,c]$, start with the preceding bound (initially $8192$) and
take the minimum with
\[
 \lfloor\frac{\beta+\delta-v-rc}{2h}\rfloor
       \qquad\text{over stages with }c>\delta .
\]
Call this minimum $L(a)$.
\end{definition}

\begin{definition}[Outer-band stopping rule]
\label{def:outer_band_stop}
For the cutoffs of Definition~\ref{def:outer_band_stages}, stop before the first bin with
$L(a)\le\lfloor a/h\rfloor$.
Require every fragment to lie below or
at the last retained endpoint, and require $J_X(a)\le L(a)$ whenever
$u>L(a)$.
Here $J_X(a)$ sums the rounded slot indices over coordinates
with a fragment larger than $a$.
Let $K$ be the set of roots in $I$
passing this test, and put
\[
 S:=M\cap K\cap\{y\le7792.5\},\qquad D:=M\setminus S,\qquad U:=I\setminus M .
\]
\end{definition}

\begin{lemma}[Mixed and self-pairings in the outer band]\label{lem:outer_band_pairs}
Every root in $M$ from Definition~\ref{def:outer_band_regions} pairs with the covered baseline and all five inner
tests of Lemma~\ref{lem:nested_exclusions} in their prime-distribution
ranges. Any two roots in $K$ from Definition~\ref{def:outer_band_stop} with $y+y'\le15585$ have a prime-distribution
estimate on the compatible moduli. In particular $S$ admits its full
self-pairing. The portion of $M\cap K$ through $7685$ also pairs with
the portion above $7792.5$ through $7900$. For the canonical retained
sum on $S$, the limiting prime square is $\mu(S)$ and its mixed limits
with the five old first occurrences vanish.
\end{lemma}
\begin{proof}
The fifth outer set is contained in all five outer sets: it has the
smallest radius and the smallest activation cutoff $15262-b$, with the
same eight marks and the same three fragment conditions. Use each old
test as the inner root. For a covered-grid root use
$v+(6693+7900)h<1/2-v$, and for each further baseline root use
$v+(7234+7900)h<.510$. The latter range uses the established order-one
tests for the baseline with the original opposite radius and cap.

For a pair in $K$ let $A,B$ be its divisor products and $q:=W[A,B]$.
The product bound gives $q\le x^{v+(y+y')h}\le x^{.52485}$.
Below the classical cutoff use Bombieri--Vinogradov. Otherwise choose
the stage with $x^\beta<q\le x^\gamma$. If $p\mid q$ and $p>x^\delta$,
the cap places $p$ in a bin $x^a<p\le x^c$ with $c>\delta$; primes
in $W$ are below the activation for large $x$. Every prime in $A$ at
least $p$ belongs to a marked slot, so the product of these primes is
at most $x^{hJ_X(a)}$. It is also at most $x^{hy}$. If the bin bound
was omitted for this root, $y\le u\le L(a)$; otherwise
$J_X(a)\le L(a)$. The same two alternatives apply to $B$. Hence
\[
 p^r q_{\ge p}\le x^{rc+v+2hL(a)}\le x^{\beta+\delta}<q x^\delta .
\]
Squarefreeness gives $p^r\le x^\delta q_{<p}$.
Lemmas~\ref{lem:pre_dense} and~\ref{lem:pre_distribution} give the required
factorization and distribution estimates. For the two asserted
rectangles use $2(7792.5)=7685+7900=15585$.
The finite cuts have null boundaries. The moment evaluation follows
from Lemma~\ref{lem:pre_pairing}, since
every old inner set has $y\le7613$ and $S$ is disjoint from it.
\end{proof}

\begin{lemma}[Mass available for mixed and self-pairings]\label{lem:outer_band_mass}
For weight R, $10^9\mu(I)\in[13813758,13813791]$, $10^9\mu(S)\in[8944794,9305046]$, and $10^9\mu(D)\in[4503616,4863901]$. Also $\mu(U)\le.000005096$, $\mu(M)\ge.013808662$ and $\mu(\{y\le7613\})+\mu(S)\le.999751371$. The pairable portion of $M\cap K$ in $(7792.5,7900]$ has mass in $[.000017422,.000110693]$.
\end{lemma}
\begin{proof}
Write $G$ for the mass of a row and $B$ for its mass in
$K\cap\{y\le7792.5\}$. The directed calculation for $K$ before
intersecting with $M$ gives the following endpoints in billionths, in
the order of the four row intervals:
\[
 [4309267,4373564],\quad[4534298,4809888],\quad
 [58000,173645],\quad[22518,110693].
\]
Integrating the first three intervals together gives
$8949890\le 10^9 B\le9305046$ there. For the geometric masses use
the two erased factors with their common retained cap, as in
Lemma~\ref{lem:outer_radius_barrier}. For $K$, all permitted
fragments satisfy the smallest retained cap of R. Thus the retained
factor is common to the erased terms and their sum is squared.
Process the fragment bins from largest to smallest. For $k$ labelled
marked slots, choosing $j$ in the current bin gives multiplicity
$\binom{k}{j}$; convolve their one-slot densities with the retained
coefficients for the $k-j$ higher slots. Discard degrees above $L(a)$
at each active bound. Complete the remaining slots with the density
below the first active bin. Use the lower and upper refined cell means
and directed products as in Lemma~\ref{lem:wide_pairings}.

For a partial cell of rounded total $m$, the volume fraction on
$(l,r]$ is $C(m-r)-C(m-l)$, where $C(t)$ is the unit-cube volume
on which the sum of 36 coordinate deficits is at least $t$.
For a slot with fragment cap $c$, the next cell's lower mean and the
preceding cell's upper mean bound its density throughout the cell.
Subtract opposite endpoints for a difference of two cap densities
and truncate the lower endpoint at zero. For a fixed test a slice
is bounded by its volume times these envelopes. An upper bound is
also its whole-cell upper mass, and a lower bound is its whole-cell
lower mass minus the geometric upper mass of its complement. For the
geometric upper mass one may also subtract the lower envelope on the
complement from the whole-cell upper mass. At a change of test within
the cell, use the more restrictive test for a lower bound and the less
restrictive test for an upper bound on a group of pieces. Take the best
bounds over partitions of the pieces at the stated cuts. All divisions
use the opposite ordinary endpoint. The two complementary bounds use Definition~\ref{def:cell_products}.

Since $T(7972,7613)$ requires $y\le7972$, its complement contains
both $U$ and the disjoint tail $\{y>7972\}$. The fifth excluded
mass in Lemma~\ref{lem:nested_exclusions} is at most $.001641162$;
the directed tail lower bound is $.001636066$. Subtraction bounds
$\mu(U)$ over the entire band. Within any row let $x$ and $w$ be the
masses in $U$ inside and outside the set defining $B$. Then
$x+w\le.000005096$, $\mu(S\cap\mathrm{row})=B-x$, and
$\mu(D\cap\mathrm{row})=G-B-w$. These identities give the indicated endpoints
and the last-interval mixed bound. Finally, subtracting the directed
tail lower bound above $7613$ from the full upper mass gives
$\mu(\{y\le7613\})\le.990446325$. Adding the upper bound for
$\mu(S)$ gives the last assertion.

The componentwise enclosures on the indicated denominators are
\[
\begin{array}{c|rr|rr|rr}
 &\multicolumn{2}{c|}{\mu(I\cap\mathrm{row})}
 &\multicolumn{2}{c|}{\mu(S\cap\mathrm{row})}
 &\multicolumn{2}{c}{\mu(D\cap\mathrm{row})}\\
 y&\mathrm{lo}&\mathrm{hi}&\mathrm{lo}&\mathrm{hi}&\mathrm{lo}&\mathrm{hi}\\ \hline
 (7613,7685]   &4569297&4569331&4304171&4373564&190637&260064\\
 (7685,7783]   &5004260&5004294&4529202&4809888&189276&469996\\
 (7783,7792.5] &413280&413292&52904&173645&234539&355292\\
 (7792.5,7900] &3826871&3826899&0&0&3821775&3826899\\ \hline
 I             &13813758&13813791&8944794&9305046&4503616&4863901
\end{array}
\]
\end{proof}

\subsection{A correction on the full outer shell}
\label{subsec:full_shell_correction}

\begin{definition}[Restored shell]
\label{def:restored_shell}
Let $n:=\sum_{i=1}^{37}j(t_i)$ be the full rounded total and let
$W_{\rm R}$ be the coefficient profile of row R in
Lemma~\ref{lem:coordinate_weight_comparison}, including its three shell caps.
Define $W_0:=W_{\rm R}\mathbf1_{n\le7792}$ and $G:=g_n W_{\rm R}$, where
\[
\begin{array}{c|rrrr}
 n&n\le7792&7792<n\le8130&8130<n\le8170&8170<n\le8191\\ \hline
 1000g_n&0&997&981&963 .
\end{array}
\]
The last outer shell ends at $\lfloor393177/48\rfloor=8191$.
For $\lambda\ge0$ define $W_\lambda:=W_0+\lambda G$.
Erasing one coordinate of a nonzero cell of $W_0$ leaves rounded total
at most $7791$. Thus on every face with $7792.5<y\le7900$ the entire
erased profile of $W_\lambda$ comes from $\lambda G$.
\end{definition}

\begin{lemma}[Prime comparison for a full-shell correction]\label{lem:full_shell_correction}
For $W_0,G$ as in Definition~\ref{def:restored_shell}, the ordinary mixed coefficient vanishes. For $\lambda\ge0$, $P_*(W_\lambda)\ge(897225129+75733892\lambda-61899\lambda^2)/(945700280+53717655\lambda^2)$. This rational function exceeds $.973240866$ on $[.440,1.007]$ and stays below $.977581$ on $[0,\infty)$.
\end{lemma}
\begin{proof}
All 37 coordinates obey the original cap in each full shell. Multiplication
by the radial factors preserves boundedness and restricts the supporting
roots. The cuts are cell boundaries of measure zero. Thus the distribution
estimates, ordinary counting estimate and face limits used in
Lemma~\ref{lem:nested_exclusions} apply to the five tests of each
$W_\lambda$, by Lemmas~\ref{lem:pre_distribution} and~\ref{lem:pre_pairing}. Inserting the R parameters of that lemma leaves a
nonnegative coefficient on each cumulative mass and a nonpositive
coefficient on each excluded mass.

Use the ordinary mass $I_{\rm R}$ as a common unit for the following
entries. Let $D$ denote the ordinary mass, $C$ the lower comparison
numerator, $J$ the full geometric numerator, and $J_{\rm top}$ its
part with $7792.5<y\le7900$. For each column with two endpoints
take the left and right endpoints separately. The coefficients of
$1,2\lambda,\lambda^2$, in that order, are enclosed as follows in
billionths of $I_{\rm R}$:
\[
\begin{array}{c|rr|r|rr|rr}
 &D_{\rm lo}&D_{\rm hi}&C_{\rm lo}&J_{\rm lo}&J_{\rm hi}
 &J_{\rm top,lo}&J_{\rm top,hi}\\ \hline
 00&945700239&945700280&897225129&906105231&906105278&0&0\\
 0G&0&0&37866946&42631085&42631103&0&0\\
 GG&53717635&53717655&-61899&15599802&15599808&3790895&3790924
\end{array}
\]
The $C$ column bounds the quadratic lower comparison for the combined
weight. The genuine prime pairing of $W_0$ with $G$ is retained in the
prime square on the left of that comparison.

For the ordinary entries, multiply the radial factors of the two
profiles in each full cell; the disjoint supports give the middle zero.
For the face entries let $E_a^i(m)$ be the integral of the erased slot
at retained rounded total $m$ from the full shell of cap $a$, for
$i=0,G$. Erasure is linear. In each cap pair $(a,b)$ the two retained
factors use the common cap $\min(a,b)$ and the erased product is
$E_a^i(m)E_b^j(m)$. Summing over ordered cap pairs includes both
orders; symmetry in the 37 shifted positions supplies their common
factor $37$. The cut on $y$ uses the partial-cell volume of
Lemma~\ref{lem:outer_band_mass}. For the lower comparison multiply
these nonnegative products by the covered and cumulative lower kernels
of Lemma~\ref{lem:nested_exclusions}. For each excluded set charge the
physical radius, fragment counts and eight marked failures with the
upper erased factors. In each cap pair a partial-cell charge may use
the smaller of its whole-cell and pointwise upper bounds. Use opposite
ordinary endpoints for the positive and subtracted terms. These operations
give the stated endpoints by directed rational arithmetic, using the cell means of Lemma~\ref{lem:cell_means}.

Divide the $C$ polynomial by the ordinary upper polynomial when its
numerator is nonnegative; otherwise use $P_*\ge0$. For the strict
lower comparison with $.973240866$, the difference after multiplication
by the positive denominator is concave and positive at both interval
endpoints. For the upper comparison with $.977581$, subtract the
numerator from $.977581$ times the denominator. The resulting quadratic
has positive leading coefficient and negative discriminant.

Substitute $\lambda=.72$ into these bounds. At $\lambda=1$ one can also
sum the two erased profiles before bounding each partial-cell integral.
In billionths on this weight's own denominator the six cumulative lower
endpoints and five excluded upper endpoints are
\[
\begin{split}
 s&=(948600696,969246915,971285821,975126650,982174072,985999643),\\
 e&=(1159,7013,89553,706050,1608338).
\end{split}
\]
With the parameters of Lemma~\ref{lem:nested_exclusions} these give
$P_*\ge.973464254$. Direct ordinary and full integration gives the
displayed budget interval. For both rows use
$L\le1+B_{\rm hi}-P_{\rm lo}$ and
$L/B=1+(1-P_*)/B\le1+(1-P_{\rm lo})/B_{\rm lo}$.

The componentwise enclosures on the indicated denominators are
\[
\begin{array}{c|rr|rrr}
 \lambda&B_{\rm lo}&B_{\rm hi}&P_{\rm lo}&L_{\rm hi}&(L/B)_{\rm hi}\\ \hline
 .72&.002088668&.002088800&.977580889&.024507911&11.733689\\
 1&.007553698&.007553783&.973464254&.034089529&4.512948 .
\end{array}
\]
\end{proof}

\begin{definition}[Restored faces]
\label{def:restored_faces}
For $W_1$ let $A$ denote its exact prime face and use $S$ from
Lemma~\ref{lem:outer_band_pairs}. Define $H:=M\cap\{7792.5<y\le7900\}$.
Let $C_S,C_H$ be the canonical sums of the two restricted face profiles.
Set $s:=[\mathbf1_S V_1,\mathbf1_S V_1]$ and
$u:=[\mathbf1_H V_1,\mathbf1_H V_1]$, with $V_1$ the erased profile of
$W_1$ and brackets on its ordinary denominator. All prime pairings
below have this same normalization.
For $a,b\ge0$ define the observable
\[
 T_x(a,b):=2a\mathcal P_x(A,C_S)+2b\mathcal P_x(A,C_H)
 -2ab\mathcal P_x(C_S,C_H)-b^2\mathcal P_x(C_H,C_H).
\]
\end{definition}

\begin{lemma}[Break-even estimates for the restored faces]\label{lem:restored_face_threshold}
For $a,b\ge0$ and $T_x(a,b)$ as in Definition~\ref{def:restored_faces}, $P_*(W_1)\ge.973464254+\liminf_x T_x(a,b)-a^2s$, with $s\in[.008299955,.009310466]$ and $u\in[.003788003,.003793133]$. At $(a,b)=(1,1)$, a lower limit strictly above $.013185118$ suffices for $L/B<4$ and one above $.035846212$ suffices for $P_*>1$.
\end{lemma}
\begin{proof}
Pointwise $.963 W_{\rm R}\le W_1\le W_{\rm R}$ on the coefficient
roots. The erased profiles are positive integrals, so the same
inequalities hold on each face. The ordinary ratio $I_1/I_{\rm R}$
lies in $[.999417874,.999417935]$ by
Lemma~\ref{lem:full_shell_correction}. Apply this ratio and the squared
profile bounds to $S$ in Lemma~\ref{lem:outer_band_mass}.
For $H$ the top mass before imposing $M$ is between $.003790895$ and
$.003790924$ in units of $I_{\rm R}$. The excluded part there costs at most
$.000005096$ in those units, since $V_1\le V_{\rm R}$. Division gives
the stated bounds.

At a fixed covered grid let $O$ be the old baseline plus the five weighted
first occurrences used in Lemma~\ref{lem:nested_exclusions}. Its
lower comparison leaves the nonnegative residual prime square of $A-O$.
In that square subtract $aC_S+bC_H$ and expand. Every old test pairs
with both new tests by Lemma~\ref{lem:outer_band_pairs}; disjoint radial
supports give zero limiting mixed terms with $O$. The same lemma gives
$\mathcal P_x(C_S,C_S)\to s$. These support estimates apply with the new
bounded radial factors. The ordinary upper sieve and Cauchy--Schwarz
bound all these prime moments. Taking the lower limit and exhausting the
covered grid gives the claimed inequality. This operation retains all
mixed terms involving the unrestricted face $A$.

Since $L/B=1+(1-P_*)/B$, a gain greater than
$1-3(.007553698)-.973464254=.003874652$ suffices for $L/B<4$.
A gain greater than $.026535746$ suffices for $P_*>1$. Adding
$s_{\rm hi}=.009310466$ gives the two joint thresholds. For the first
individual estimate use $(a,b):=(.645,0)$. For the second use
$(a,b):=(0,.48)$. On primes the ordinary upper-sieve majorant equals
one, so Lemma~\ref{lem:trial_a_upper_sieve} gives
$\limsup_x\mathcal P_x(C_H,C_H)\le u/.224$. Substitution of the upper
endpoints of $s,u$ gives the individual thresholds. For the relative
bound take $(a,b):=(.6833,0)$. The gain is at least
$(.6833)^2s\ge(.6833)^2(.008299955)>.003874652$.

Either of the following individual mixed estimates also suffices for
$L/B<4$:
\[
 \liminf_x\mathcal P_x(A,C_S)>.006006232
 \qquad\text{or}\qquad
 \liminf_x\mathcal P_x(A,C_H)>.008100167 .
\]
The relative bound $\liminf_x\mathcal P_x(A,C_S)\ge.6833s$ also
suffices for $L/B<4$.
\end{proof}

\subsection{The mixed prime moment of the corrected face}
\label{subsec:corrected_mixed_moment}

\begin{definition}[Mixed restored moment]
\label{def:mixed_restored_moment}
Keep $W_1$, its full face $A$, the restored test $C_S$, and the mass $s$
of Lemma~\ref{lem:restored_face_threshold}. Write
$m_S:=\liminf_x\mathcal P_x(A,C_S)$. The five outer sets decrease with
their radii. Using their four successive inclusions allows us to retain
a larger part of the prime square before estimating $m_S$.
\end{definition}

\begin{lemma}[Comparison using all five nested outer sets]\label{lem:five_nested_mixed}
With $m_S$ as in Definition~\ref{def:mixed_restored_moment}, for every $a\ge0$ on the denominator of $W_1$,
\[
 P_*(W_1)\ge .973570889+2a m_S-a^2s.
\]
In particular $L\le .033982894$ and $L/B\le4.498831$.
\end{lemma}
\begin{proof}
Use the old first occurrences $C_i$, their masses $j_i:=s_i-s_{i-1}$,
and the excluded sums $E_i:=A-G_i$ of Lemma~\ref{lem:nested_exclusions}.
As $d_i$ decreases, both the radius and the activation cutoff
$H_i:=d_i-323$ decrease. The eight common marks and the three
activated fragment conditions are the same. Thus
$T_{i+1}\subseteq T_i$. The ordinary profile inner product of $E_i$
with $E_{i+1}$ is $e_i$, and that of each $E_i$ with each $C_j$ is zero
since all five tests lie in $T_5$.

Take the following rational parameters, with $c_5:=0$:
\[
 (t_1,\ldots,t_5):=(58.298,6.844,2.109,.584,.0347),\qquad
 (c_1,\ldots,c_4):=(.073,.063,.0888,.0579).
\]
Put $\theta_5:=1/t_5$, $\theta_i:=1/t_i+c_i^2\theta_{i+1}$ for $i<5$,
and $w_i:=1/(1+(1-z)\theta_i)$, where $z:=.224$.
Set $D_1:=w_1 C_1$ and $D_i:=w_i C_i+c_{i-1}D_{i-1}$ for $i>1$.
Bilinearity and this recurrence give
\[
 \sum_{i=1}^5\mathcal P_x(E_i,w_i C_i)
 =\sum_{i=1}^5\mathcal P_x(E_i-c_iE_{i+1},D_i),\qquad E_6:=0.
\]
Apply Lemma~\ref{lem:trial_a_upper_sieve} to each pair on the right
with parameter $t_i$. The first profile has squared norm
$(1-2c_i)e_i+c_i^2e_{i+1}$, taking $e_6:=0$.
The prime square of $D_i$ tends to its profile norm by the diagonal
Gram limits of Lemma~\ref{lem:nested_exclusions}. In the sum of those
norms with weights $1/t_i$, the coefficient of $w_j^2j_j$ is
$\theta_j$ by its backward recurrence.

In the residual prime square use the old baseline and the tests
$\sum_i w_iC_i+aC_S$. The baseline and all five tests have zero
limiting mixed product with $C_S$, whose prime square tends to $s$
by Lemma~\ref{lem:outer_band_pairs}. Collecting the five square
estimates and exhausting the covered grid as in
Lemma~\ref{lem:restored_face_threshold} gives
\[
 P_*(W_1)\ge
 s_0+\sum_{i=1}^5(w_i j_i-\eta_i e_i/z)+2a m_S-a^2s,
 \qquad
 \eta_i:=(1-2c_i)t_i+c_{i-1}^2t_{i-1},
\]
where the second summand of $\eta_1$ is zero. Here the coefficient
of $j_i$ equals $w_i$ since $2w_i-(1+(1-z)\theta_i)w_i^2=w_i$.
The parameters give $1>w_1>\cdots>w_5>0$ and $\eta_i>0$.
Summation by parts therefore permits the six cumulative lower endpoints
and five excluded upper endpoints of Lemma~\ref{lem:full_shell_correction}.
Substitution gives a lower endpoint of $.973570889$. At $a=0$, apply
$L=1+B-P_*$ and $L/B=1+(1-P_*)/B$ with the two budget endpoints of that lemma.
\end{proof}

\begin{definition}[Truncated faces]
\label{def:truncated_faces}
For $d\ge7792.5$ let $A_d$ be the canonical sum of
$\mathbf1_{y\le d}V_1$, and put $m_d:=\liminf_x\mathcal P_x(A_d,C_S)$.
Truncating just this partner gives a choice between its largest
possible modulus and the error from the discarded tail.
Let $U_5$ be the union of the baseline and the five old tests. Define
$D_{8100}:=\{y\le8100\}\setminus(U_5\cup S)$, and write $C_{D_{8100}}$ for its
canonical sum.
The four radii and their threshold constants are
\[
\begin{array}{c|rrrr}
 d&8070&8080&8100&8130\\ \hline
 \varepsilon_d&.34830&.30616&.22458&.11217\\
 r_d&.99900&.95686&.87528&.76287
\end{array}
\]
\end{definition}

\begin{lemma}[Radial truncation of the mixed prime moment]\label{lem:mixed_truncation}
For the truncations of Definition~\ref{def:truncated_faces}, one has $.008899258\le s\le.009257063$ and $m_S\ge m_d-\varepsilon_d s$. Either $m_S\ge.6507s$ or $m_d\ge r_d s$ at any of the four radii suffices for $L/B<4$. At $d=8100$, $\mu_1(D_{8100})\le.012525323$, and $\liminf_x\mathcal P_x(C_{D_{8100}},C_S)\ge-.12472s$ also suffices.
\end{lemma}
\begin{proof}
Write $R_1(d):=[\mathbf1_{y>d}V_1,\mathbf1_{y>d}V_1]$.
Use the clipped-cell integral of Lemma~\ref{lem:outer_band_mass} with
the two erased factors of $W_1$ and its own ordinary denominator,
as in Lemma~\ref{lem:full_shell_correction}. Before imposing $T_5$,
the mass of $K\cap\{7613<y\le7792.5\}$ is between
$.008904344$ and $.009257063$. The same integral without the fragment
mask gives $R_1(7972)\ge.001603252$. Since $T_5^c$ contains the
disjoint tail $y>7972$ and its total mass is at most $.001608338$,
at most $.000005086$ is lost inside this band. Subtraction gives
the asserted mass enclosure.

The radial integral gives the upper endpoints
\[
 10^9 R_1(d)\le311624,\quad240784,\quad129562,\quad32318
\]
in order of increasing $d$. The corrected erased profile of $A-A_d$
is $\mathbf1_{y>d}V_1$ and is orthogonal to the profile on $S$.
Lemma~\ref{lem:trial_a_upper_sieve}, applied with either sign of
$A-A_d$ and optimized over $t>0$, gives
\[
 \limsup_x |\mathcal P_x(A-A_d,C_S)|
 \le \sqrt{(1-z)R_1(d)s/z}.
\]
If the tail mass vanishes, take $t\to\infty$ in that lemma.
Each listed $\varepsilon_d$ satisfies
$\varepsilon_d^2 z(.008899258)\ge (1-z)R_1(d)$.
Bilinearity and the lower limit now give the mixed bound.
Use Definition~\ref{def:cell_products} with the same radial cutoffs in both normalized integrals.

Finally $r_d=.6507+\varepsilon_d$. At $a=.6507$ Lemma~\ref{lem:five_nested_mixed} gives a gain of at least $(.6507)^2s$ whenever
$m_S\ge.6507s$. This exceeds
$1-3(.007553698)-.973570889=.003768017$ even at the lower mass
endpoint, so $L/B<4$.

For the last assertion, $U_5$ lies below $y=7613$ and $S$ ends at
$7792.5$. Subtract their disjoint masses and the radial tail from the
full face mass. Using $10^9R_1(8100)\ge129559$ gives
\[
 10^9\mu_1(D_{8100})\le1007553783-985999643-8899258-129559=12525323,
\]
where $\mu_1$ denotes squared profile mass on the denominator of $W_1$.
Linearity splits $A_{8100}$ into the canonical sums on $U_5,S,D_{8100}$.
The mixed limit on $U_5$ vanishes by Lemma~\ref{lem:outer_band_pairs},
and the self limit on $S$ equals $s$. For the covered baseline, exhaust
the grid as in Lemma~\ref{lem:restored_face_threshold}; Cauchy--Schwarz
and Lemma~\ref{lem:trial_a_upper_sieve} bound the boundary error by a
constant times the square root of the omitted profile mass. Thus
$m_{8100}=s+\liminf_x\mathcal P_x(C_{D_{8100}},C_S)$, and the third
column gives the result.
\end{proof}

\begin{definition}[Unrestricted partner]
\label{def:unrestricted_partner}
The order-one distribution theorem applies to an unrestricted partner
at smaller radii. Put $S_0:=S\cap\{y\le7676\}$,
$s_0':=\mu_1(S_0)$, and $D':=D_{8100}\cap\{y>7598\}$.
\end{definition}

\begin{lemma}[Distribution with an unrestricted partner]\label{lem:unmarked_mixed_partner}
Every restriction of $V_1$ to a fixed region with null boundary in
$y\le7598$ has zero limiting prime pairing with $C_S$. Two further
bounds for the truncated faces of Definition~\ref{def:unrestricted_partner} are
\[
 \lim_x\mathcal P_x(A_{7676},C_{S_0})=s_0'\ge.003760496,
 \qquad m_{7793}\ge.09494s.
\]
Moreover $\mu_1(D')\le.009046529$ and
$m_{8100}=s+\liminf_x\mathcal P_x(C_{D'},C_S)$.
Thus $\liminf_x\mathcal P_x(C_{D'},C_S)\ge-.12472s$ suffices for $L/B<4$.
\end{lemma}
\begin{proof}
Take outer and inner radii $(d,u)$ from the two rectangles
$(7598,7792.5)$ and $(7676,7676)$. Each compatible modulus
$q=W[A,B]$ satisfies $q\le x^{v+(d+u)h}$. The two exponents are below
$.51830$ and $.51710$, respectively. Use classical distribution through
$x^{1/2-v}$. For the remaining range set $\gamma:=j/10^5$ at multiples
of ten starting at $50010$ through the respective endpoint.
Let $\beta$ be the previous endpoint, initially $1/2-v$. Take
\[
 \omega:=(\gamma-1/2+.00006)/2,\qquad
 \delta:=(\lfloor 10^7(1-108\omega)/30\rfloor-1)/10^7.
\]
These choices give $\delta>0$, $108\omega+30\delta<1$ and
$\gamma<1/2+2\omega-1/20000$.

Use the symmetric fragment bins $(a,c]$ and bounds $L(a)$
of Lemma~\ref{lem:outer_band_pairs}, taking the bin list for upper
radius $7900$. On the restricted partner, the exponent of the product
of fragments larger than $a$ is at most $h\min(u,L(a))$. Indeed,
when its own radial piece omits the bin condition, its upper radius
already bounds this exponent by $hL(a)$. The first bin starts below
every stage $\delta$. Fix $x^\beta<q\le x^\gamma$ and a prime
$p\mid q$ with $p>x^\delta$. If $p$ is in a bin ending at $c$,
the exponent of $p q_{\ge p}$ is at most $c+v+(d+\min(u,L(a)))h$.
Above the final bin all primes at least $p$ come from the unrestricted
partner, whose fragment cap is below $.173$, so the exponent is at
most $.173+v+dh$.

Subtract these bounds from $\beta+\delta$, using only bins with
$c>\delta$. The following integers bound the minimum slack from below
in units of $10^{-7}$. The second row ends at $j=51710$.
\[
\begin{array}{c|rrrrr}
 &\multicolumn{5}{c}{\text{last stage of each successive block}}\\
 d&50500&51000&51500&51700&\text{final}\\ \hline
 7598&238087&153045&63184&27238&3606\\
 7676&211820&126778&36916&970&170
\end{array}
\]
For each indicated stage, take the minimum over its retained bins. Thus $p q_{\ge p}\le
x^{\beta+\delta}<q x^\delta$. Squarefreeness and
Lemmas~\ref{lem:pre_dense} and~\ref{lem:pre_distribution} give distribution on
each stage. By Lemma~\ref{lem:pre_pairing}
the limiting prime pairing equals the profile inner product.
The supports are disjoint in the first rectangle. In the second,
the intersection of the unrestricted face with $S_0$ is exactly $S_0$.

In billionths, the first row of the corrected integral for $K$ through
$7685$ has lower endpoint $4292096$. The exclusion by $T_5$ costs at
most $5086$ in the entire band by Lemma~\ref{lem:mixed_truncation}.
Since $10^9 R_1(7676)\le13003161$ and $10^9R_1(7685)\ge12476647$,
subtracting the whole geometric slice $(7676,7685]$ gives
$10^9 s_0'\ge4292096-5086-(13003161-12476647)=3760496$.

For $A_{7793}$ remove its portion through $7598$, which pairs to zero,
and its portion on $S$, which pairs to $s$. The rest has profile
disjoint from $S$ with squared norm
$e:=R_1(7598)-R_1(7793)-s$. The directed radial endpoints give
$10^9 e\le18075346-7071859-8899258=2104229$. By
Lemma~\ref{lem:trial_a_upper_sieve} its mixed error is at most
$\sqrt{(1-z)es/z}$ in limiting absolute value. Since
$.90506^2 z(8899258)>(1-z)(2104229)$, this leaves $m_{7793}\ge.09494s$.

Finally, the first rectangle removes $D_{8100}\setminus D'$ from the
mixed identity of Lemma~\ref{lem:mixed_truncation}.
Subtracting the lower masses of $S$ and $y>8100$ from $R_1(7598)$
gives $10^9\mu_1(D')\le18075346-8899258-129559=9046529$.
The same lemma now gives the signed threshold on $D'$.
\end{proof}

\subsection{Two comparisons through radius 7900}
\label{subsec:two_region_comparisons}

\begin{definition}[Regions through radius 7900]
\label{def:two_regions}
Keep the ordinary denominator of $W_1$ and write $\mu:=\mu_1$.
Let $G:=U_5$ be the covered baseline together with the five old tests,
$I:=\{y\le7613\}\setminus G$, and let $S,H$ be the two sets of
Lemma~\ref{lem:restored_face_threshold}. All sets are taken on the
retained face. Define the nested regions
\[
 T:=G\cup I\cup S\cup H,\qquad R:=\{y\le7900\},\qquad J:=R\setminus T.
\]
The first four pieces are disjoint. Their union includes the entire inner
region, including the part $I$ missed by the five-test comparison.
\end{definition}

\begin{lemma}[Masses of the two regions through radius 7900]\label{lem:two_region_profile_masses}
On the denominator of $W_1$ the squared profile masses of the regions in Definition~\ref{def:two_regions} satisfy
\[
\begin{array}{c|rr}
 X&10^9\mu(X)\text{ lower}&10^9\mu(X)\text{ upper}\\ \hline
 T&1003213163&1003576206\\
 R&1004253712&1004253810\\
 J&677591&1040562
\end{array}
\]
\end{lemma}
\begin{proof}
Write $F:=1+B$ and $R_1(d):=\mu(\{y>d\})$. The radial integral of
Lemma~\ref{lem:mixed_truncation}, with exactly the same erased factors
and ordinary denominator, gives
\[
 17027773\le10^9 R_1(7613)\le17027796,\qquad
 3299973\le10^9 R_1(7900)\le3299986.
\]
For these two evaluations take $t=7613,7900$ in the complementary cell sums of Definition~\ref{def:cell_products}. Put $s:=\mu(S)$ and $u:=\mu(H)$.
Disjoint additivity gives
\begin{align*}
 \mu(T)&=F-R_1(7613)+s+u, & \mu(R)&=F-R_1(7900),\\
 \mu(J)&=R_1(7613)-R_1(7900)-s-u.
\end{align*}
Insert the budget endpoints of Lemma~\ref{lem:full_shell_correction},
the bounds on $s$ from Lemma~\ref{lem:mixed_truncation}, and those on
$u$ from Lemma~\ref{lem:restored_face_threshold}. Taking opposite
endpoints for subtracted terms gives the stated bounds.
\end{proof}

\begin{definition}[Deductions for two regions]
\label{def:regional_deductions}
For a region $X$ let $C_X$ be its canonical face sum and put
$E:=A-C_R$, where $A$ is the original prime face.
This definition retains
the actual arithmetic remainder outside the radial test.
Write
$p(X,Y):=\mathcal P_x(C_X,C_Y)$ and $p(E,X):=\mathcal P_x(E,C_X)$,
suppressing $x$ on the right-hand sides below.
\end{definition}

\begin{definition}[Signed deductions and the gain]
\label{def:signed_deductions}
With the pairings of Definition~\ref{def:regional_deductions}, set
\begin{align*}
 k_x:={}&\mu(I)-p(I,I)+\mu(H)-p(H,H)\\
       &-2\{p(G,I)+p(I,S)+p(I,H)+p(S,H)\},\\
 d_x:={}&k_x-2p(J,T)-2p(E,T),\qquad
 g_x:=p(J,J)+2p(E,J).
\end{align*}
In $p(I,S)$ the part of $I$ through $7598$ has zero limit by
Lemma~\ref{lem:unmarked_mixed_partner}.
Each term above keeps its sign.
\end{definition}

\begin{lemma}[Full prime comparison for the two regions]\label{lem:two_region_prime_comparison}
With $d_x,g_x$ as in Definition~\ref{def:signed_deductions}, the two lower bounds for $P_*$ on $W_1$ are $\mu(T)-\limsup_x d_x$ and $\mu(R)-\limsup_x(d_x+\mu(J)-g_x)$. The respective deduction thresholds for a score above one are $.003213163$ and $.004253712$, both strict. Taking both comparisons at each $x$ gives $P_*\ge\mu(T)-\limsup_x(d_x-\max(0,g_x))$.
\end{lemma}
\begin{proof}
For a test $V$ set $Q_x(V):=2\mathcal P_x(A,V)-\mathcal P_x(V,V)$.
The difference $\mathcal P_x(A,A)-Q_x(V)$ is the nonnegative prime
square of $A-V$. The exact identities $C_R=C_T+C_J$ and $A=C_R+E$
give, by symmetry and bilinearity,
\begin{align*}
 Q_x(C_T)&=p(T,T)+2p(J,T)+2p(E,T),\\
 Q_x(C_R)-Q_x(C_T)&=p(J,J)+2p(E,J)=g_x.
\end{align*}
To expand $p(T,T)$ use $C_T=C_G+C_I+C_S+C_H$.
The diagonal Gram limits of Lemma~\ref{lem:nested_exclusions}, transferred
to $W_1$ in Lemma~\ref{lem:full_shell_correction}, give $p(G,G)\to\mu(G)$.
Lemma~\ref{lem:outer_band_pairs} gives $p(S,S)\to\mu(S)$ and
$p(G,S),p(G,H)\to0$ with the same radial factors. For the covered
baseline take the grid limit as in Lemma~\ref{lem:mixed_truncation}.
All other terms of the square occur in $k_x$. Hence
$Q_x(C_T)=\mu(T)-d_x+o(1)$. Adding $g_x$ gives $Q_x(C_R)$, since
$\mu(R)=\mu(T)+\mu(J)$. The larger test value is
$Q_x(C_T)+\max(0,g_x)$. Both use the same prime numerator and ordinary
denominator. The upper sieve bounds the squares and hence the mixed
terms by Cauchy--Schwarz. Taking lower limits gives all three comparisons.
The strict thresholds follow from Lemma~\ref{lem:two_region_profile_masses}.
\end{proof}

\subsection{A joint bound for the five signed correlations}
\label{subsec:aggregate_five}

\begin{definition}[Correlation errors]
\label{def:correlation_errors}
Keep the baseline, the five disjoint first occurrences $C_i$, and the
nested outer sets $T_i$ of Lemma~\ref{lem:five_nested_mixed}. Write
$j_i:=s_i-s_{i-1}$ for the mass of $C_i$, $e_i:=\mu(T_i^c)$, and
$K:=(1-z)/z=97/28$. Normalize $D_i:=C_i/\sqrt{j_i}$ when $j_i>0$ and
set $D_i:=0$ otherwise. The upper sieve gives a vanishing prime norm for
a zero-mass test. Write $p$ for any subsequential limiting prime form on
the finitely many tests involved, including the full face $A$. These forms
exist after extraction by Cauchy--Schwarz and Lemma~\ref{lem:trial_a_upper_sieve}.
Put $b_i:=p(A,D_i)-\sqrt{j_i}$. Each initial group of correlations can
be tested against a single excluded face.
\end{definition}

\begin{lemma}[Joint bound for the nested correlations]\label{lem:aggregate_prefix}
For the errors $b_i$ of Definition~\ref{def:correlation_errors} and $1\le k\le5$, one has $\sum_{i\le k} b_i^2\le K e_k$. On the
ordinary denominator of $W_1$, if $s=\mu(S)$ and
$\ell=\liminf_x|\mathcal P_x(A,C_S)|$, then
\[
 P_*(W_1)\ge .973817656+\ell^2/s,\qquad
 L\le .033736127,\qquad L/B\le4.466163.
\]
In particular $\ell\ge .62904s$ suffices for $L/B<4$.
\end{lemma}
\begin{proof}
For $i\le k$, the inclusion $T_k\subseteq T_i$ and the support of $C_i$
in $T_k$ give $p(C_{T_k},D_i)=\sqrt{j_i}$ by the mixed distribution
estimate of Lemma~\ref{lem:nested_exclusions}. Thus $b_i=p(A-C_{T_k},D_i)$.
Take $U:=\sum_{i\le k} b_iD_i$. The diagonal Gram limits give
$p(U,U)=[U,U]=\sum_{i\le k}b_i^2=p(A-C_{T_k},U)$, where brackets
refer to limiting profiles. The excluded profile is disjoint from $U$.
Apply Lemma~\ref{lem:trial_a_upper_sieve} to $-(A-C_{T_k}),U$ with
$t:=1-z$. Rearrangement gives the prefix bound.

The normalized baseline, the nonzero $D_i$, and $C_S/\sqrt{s}$ are
orthonormal for $p$ by Lemmas~\ref{lem:wide_pairings} and
\ref{lem:outer_band_pairs}. The squared baseline projection of $A$ is
$s_0$ by the full-partner estimate. As in Lemma~\ref{lem:mixed_truncation},
exhaust the covered baseline by finite grids, using the upper sieve to
bound the omitted norm. Bessel's inequality now gives
\[
 p(A,A)\ge s_0+\sum_i(\sqrt{j_i}+b_i)^2+p(A,C_S)^2/s.
\]
Take $1000t=(70709,9027,2665,817,106)$, $t_6:=0$, and
$w_i:=t_i/(1+t_i)$. Completing the square gives
$(\sqrt{j_i}+b_i)^2+t_i b_i^2\ge w_i j_i$. Multiply the prefix bounds
by $t_k-t_{k+1}$ and sum. The resulting lower bound for the old projection is
\[
 V(t,w):=s_0+\sum_{i=1}^5 w_i(s_i-s_{i-1})
            -K\sum_{i=1}^5(t_i-t_{i+1})e_i .
\]
Since $1\ge w_1\ge\cdots\ge w_5\ge0$ and $t_i\ge t_{i+1}$, substitute
the cumulative mass lower bounds and exclusion upper bounds of
Lemma~\ref{lem:full_shell_correction}. The value exceeds $.973817656$.
Take a subsequence attaining the lower prime score and then a further
subsequence for the remaining moments. The budget endpoints give the
loss and ratio. Finally $(.62904)^2(.008899258)>.003521250$, the gain
needed to exceed $1-3(.007553698)$.
\end{proof}

\begin{lemma}[Aggregate signed deduction at radius 7900]\label{lem:aggregate_radial_cost}
For the two witnesses of Lemma~\ref{lem:two_region_prime_comparison},
\[
 \liminf_x Q_x(C_R)\ge .960450672,\qquad
 \limsup_x(d_x-\max(0,g_x))\le .043125534.
\]
\end{lemma}
\begin{proof}
Pass to a joint limit of the forms as above and write $N$ for the limit
of $N_x$. Put $v_i:=p(C_R,D_i)-\sqrt{j_i}$. Every old test lies in
$R\cap T_5$, which pairs with $C_i$ by the estimate on $T_i$. Hence
$v_i=p(C_{R\setminus T_5},D_i)$. The mass of $R\setminus T_5$ is at
most $.001608338-.001603252=.000005086$: the disjoint tail $y>7972$
also lies in $T_5^c$. Applying the prefix argument to this one omitted
piece gives $\sum_i v_i^2\le K(.000005086)$.

Let $E:=A-C_R$. Disjoint profiles give $N(E,D_i)=-p(E,D_i)=v_i-b_i$.
The nonzero $D_i$ have Gram matrix $K$ times the identity for $N$, by
Lemma~\ref{lem:trial_a_upper_sieve}. Thus
$N(E,E)\ge K^{-1}\sum_i(b_i-v_i)^2$. The scalar inequality
$(b-v)^2\ge(15/16)b^2-15v^2$ follows from $(b-16v)^2\ge0$.
Since $Q_x(C_R)=\mathcal P_x(A,A)+N_x(E,E)-\mathcal M_x(E,E)$,
Bessel's inequality in the two forms gives
\[
 \lim Q_x(C_R)\ge s_0+\sum_i((\sqrt{j_i}+b_i)^2+\gamma b_i^2)
           -15(.000005086)-R_1(7900)/z,
 \qquad \gamma:=15/(16K).
\]
Use the subsequence realizing the lower limit. Take
$1000t=(70438,8756,2394,546,0)$ and $w_i:=(t_i+\gamma)/(1+t_i+\gamma)$.
The same square completion and prefix sum give the lower bound
$V(t,w)-15(.000005086)-.003299986/z\ge .960450672$.
Finally,
\[
 \mu(T)-d_x+\max(0,g_x)=\max(Q_x(C_T),Q_x(C_R))+o(1),
\]
by
Lemma~\ref{lem:two_region_prime_comparison}. Use $\mu(T)\le1.003576206$.

The part of the excluded region below $7900$ is much smaller than the
whole radial tail. The complementary positive form
$N_x:=\mathcal M_x-\mathcal P_x$ allows us to use both facts when
bounding the signed deduction of Lemma~\ref{lem:two_region_prime_comparison}.
\end{proof}

\begin{definition}[Five-test feasible set]
\label{def:prefix_endpoints}
The five prefix bounds also give a numerical test of how much more the
old projection alone can certify. In the following finite optimization
take the six $s_i$ at their lower endpoints and the five $e_i$ at their
upper endpoints in Lemma~\ref{lem:full_shell_correction}. Put $e_0:=0$.
\end{definition}

\begin{lemma}[Precision of the five-test projection bound]\label{lem:prefix_precision}
Over all $b\in\mathbb R^5$ satisfying the five inequalities of
Lemma~\ref{lem:aggregate_prefix}, the infimum of
$s_0+\sum_{i=1}^5(\sqrt{j_i}+b_i)^2$ belongs to
$[.973817656,.973817680]$ for the endpoint data of Definition~\ref{def:prefix_endpoints}.
\end{lemma}
\begin{proof}
The lower bound is the square completion in Lemma~\ref{lem:aggregate_prefix}.
For the upper bound set $b_i:=-q_i\sqrt{j_i}$ with
\[
 10^6q=(13945,99732,272851,550499,903922).
\]
Direct rational comparison gives $q_i^2j_i\le K(e_i-e_{i-1})$ at all
five indices. Summing up to $k$ proves feasibility. Substitution gives
$s_0+\sum_i(1-q_i)^2j_i<.973817680$.
\end{proof}

\subsection{Prime pairings at intermediate radii}

\begin{definition}[Intermediate-radius classes]
\label{def:intermediate_classes}
Write $T_d:=T(d,15585-d)$ for the outer class of Lemma~\ref{lem:nested_exclusions}.
For $7972\le d\le8170$ put $b:=15585-d$.
Fix a reference radius
$D\in\{8170,8150,8110,8030,7972\}$ with $D\ge d$.
\end{definition}

\begin{definition}[Intermediate-radius stage grid]
\label{def:intermediate_grid}
Use the stages of Lemma~\ref{lem:nested_exclusions} with splitting order
$1$ up to $.51830$, $2$ from there to $.52120$, and $3$ thereafter.
The stage grid has spacing $.00010$ above $1/2$, with its last interval
shortened at the selected endpoint $e$.
We use the following endpoints:
\[
 10^5e\in\{51830,51950,52050,52120,52250,52350,52420,52455,52472,52485\}.
\]
\end{definition}

\begin{definition}[True-radius admission]
\label{def:radius_admission}
Let $U(d,D,e)$ consist of the inner cells with $m>6805$, the eight marked
slots, and the retained bin and tail-count tests through $e$ at reference
radius $D$.
Intersect these cells with the true-radius half-space
\[
 y\le u(d,e)=\min\{b,\lfloor(e-v)/h\rfloor-d\}.
\]
Here $y$ is the true radius in units of $h$, and $m$ is its upper cell
index.
We also allow the original splitting schedule and endpoints of
Lemma~\ref{lem:nested_exclusions} with $D\in\{8190,8170,8030\}$, $D\ge d$.
\end{definition}

\begin{lemma}[Pairings at an intermediate radius]\label{lem:intermediate_radius_pairings}
For every $d,D,e$ allowed by Definitions~\ref{def:intermediate_classes} and~\ref{def:intermediate_grid}, the prime pairing of $U(d,D,e)$ from Definition~\ref{def:radius_admission} with $T_d$,
including restrictions to fixed subprofiles, has its geometric main term.
The same conclusion holds for a finite union of these inner profiles at
$d$, and for their restrictions paired with any smaller outer class
$T_{d'}\subseteq T_d$.
\end{lemma}
\begin{proof}
The true-radius cut gives $v+h(y+d)\le e$. Through modulus exponent $1/2-v$
use Bombieri--Vinogradov. In a higher stage $(\beta,\gamma]$ use the
parameters $\omega,\delta$ for its order $r$ from the outer-band proof.
At each stage the downward rounding gives $A\omega+B\delta<K$. Positivity of $\delta$ follows at the largest endpoint of each order, and the choice of $\omega$ gives $\gamma<1/2+2\omega-1/20000$. For the
original schedule use the same checks as in that proof.
For a prime in a retained bin $(a,c]$, the inner tail has exponent at
most $hL(a)$, and the outer tail is bounded by $\Delta_r(a)$, the
corresponding tail bound at $D$. A bin with degree bound at least $7801$ before the first active cutoff is automatic since $m< b+36\le7649$ up to a null boundary. Thus
\[
 p^r q_{\ge p}\le x^{rc+v+hL(a)+\Delta_r(a)}
              \le x^{\beta+\delta}<q x^\delta.
\]
Both the radius bound $d\le D$ and the eight-slot bound apply to the
outer tail. Whenever the order-two or order-three outer tail estimate is
needed, $\beta\ge .514$ forces the outer radius above $15262-b$ since
$v+15262h\le .514$. The three additional fragment restrictions of $T_d$
therefore apply. Above the last retained endpoint only outer primes can
occur. The exponents for $p^rq_{\ge p}$ are then bounded, in order, by
\[
\begin{aligned}
r=1:\ &.173+8190h,\\
r=2:\ &\max\{2(.097)+8190h,3(.1307)\},\\
r=3:\ &\max\{3(.082)+8190h,4(.097)+.1307,4(.1307)\}.
\end{aligned}
\]
These bounds are below $\beta+\delta$ in their respective stages. This
proves the successive divisibility criterion and gives the asserted
main term by Lemmas~\ref{lem:pre_dense} and~\ref{lem:pre_distribution}, followed by the moment evaluation in Lemma~\ref{lem:pre_pairing}. All restrictions are fixed before
passage to the limit. Partition each union into disjoint pieces according
to the first test it passes and apply the same estimate to each piece.
The boundary hyperplanes have geometric measure zero, so box approximation
also gives the assertion with the true-radius cut.
\end{proof}

\begin{definition}[Intermediate-radius mass]
\label{def:intermediate_mass}
For the weight $W_1$ keep the baseline of Lemma~\ref{lem:full_shell_correction}.
At each of the stated radii adjoin all inner tests from
Lemma~\ref{lem:intermediate_radius_pairings} and the previously certified
inner tests at reference radii at least $d$, on their original ranges.
A test first available at an intervening radius is included at the next
listed radius. Write $s_i$ for the cumulative geometric mass of this
union and $e_i$ for the mass of $T_{d_i}^c$, on the ordinary denominator
of $W_1$. Retain $S$, $s=\mu(S)$, and $\ell$ from Lemma~\ref{lem:aggregate_prefix}.
\end{definition}

\begin{lemma}[Prime score from thirteen intermediate radii]\label{lem:intermediate_radius_score}
For $W_1$ with the tests of Definition~\ref{def:intermediate_mass}, the prime score satisfies $P_*\ge .974960532+\ell^2/s$.
In particular $L\le .032593251$ and $L/B\le4.314863$.
The inequality $\ell\ge .51697s$ suffices for $L/B<4$.
\end{lemma}
\begin{proof}
Each new inner root satisfies the eight marks and has $y\le7613$, below
every outer activation cutoff $15262-(15585-d)\ge7649$.
The old tests retain their original pairings since the outer sets shrink
as $d$ decreases. Baseline pairs use the covered grid through $6693$
and the order-one comparison through $7234$ as in Lemma~\ref{lem:wide_pairings}.
The disjoint first occurrences therefore have diagonal prime Gram entries
$j_i=s_i-s_{i-1}$. The set $S$ lies in every outer set and has $y>7613$,
so its prime mixed entries with the new tests vanish. Lemma~\ref{lem:aggregate_prefix}'s
upper-sieve argument applied at each prefix gives $\sum_{j\le i}b_j^2\le K e_i$,
where $K:=97/28$ and $b_i$ is the correlation with the excluded part in
that lemma. Bessel's inequality on a joint limiting subsequence gives
$s_0+\sum_i(\sqrt{j_i}+b_i)^2$ plus the restored-square contribution.

The entries for $10^9s_i$ are lower bounds, the entries for $10^9e_i$ are upper bounds, and $1000t_i$ is exact. The baseline has $10^9s_0\ge948600696$.
\[
\begin{array}{r|rrr@{\qquad}r|rrr}
 d_i&10^9s_i&10^9e_i&1000t_i& d_i&10^9s_i&10^9e_i&1000t_i\\ \hline
8170&970484131&1159&72826 &8100&976675826&130718&1272\\
8165&970894212&1452&19100 &8090&977395341&181446&1023\\
8160&971301365&2345&10472 &8070&979259138&313130&1021\\
8150&972354023&7013&7068  &8030&983336625&706050&731\\
8140&973142785&16945&3788 &8020&983955153&832815&187\\
8130&973912915&33423&2673 &7990&986115112&1284722&175\\
8110&975939669&89553&2228 &&&&
\end{array}
\]
For the directed mass calculation, on a cell of rounded total $m$ let
$\phi_k$ be the volume fraction where the sum of the 36 upper-endpoint
deficits is at least $k:=m-u$. The mass of all fragment configurations
at degree $m$, before multiplication by the squared erased factor, has
pointwise upper bound $H_m:=[z^m](\sum_j g_j^2 z^j/Z)^{36}$ in normalized
units. Thus a whole-cell lower bound $A$ gives a clipped lower bound
$A-(1-\phi_k)H_m$. A pointwise lower bound $a$ independently gives
$\phi_k a$. On the complementary deficit strips $[j,j+1)$ with $j<k$,
add $(\phi_j-\phi_{j+1})$ times the largest pointwise lower bound among
tests valid on that strip. Take the largest certified bound in each
sector separated by $[.077]_f$, then the larger of their sum and the
whole-test bound. Multiply by the lower squared erased factor and sum
as in Lemma~\ref{lem:full_shell_correction}. The error column uses its
radius, fragment and marked exclusions with $b:=15585-d$.
Use the thirteen radii, integer endpoints and prices displayed above.

Put $w_i:=t_i/(1+t_i)$ and $w_{14}:=0$ and $t_{14}:=0$. Completing the square and
summing the prefix bounds with multipliers $t_i-t_{i+1}$ gives
\[
 P_*\ge (1-w_1)s_0+
 \sum_{i=1}^{13}((w_i-w_{i+1})s_i-K(t_i-t_{i+1})e_i)+\ell^2/s.
\]
All prices decrease, so the displayed endpoints apply in the indicated
directions. The constant term rounds down to $.974960532$. Now use
$L=1+B-P_*$, $.007553698\le B\le .007553783$, and
$L/B=1+(1-P_*)/B$. Finally
$(.51697)^2(.008899258)>1-3(.007553698)-.974960532$ and
$s\ge .008899258$ by Lemma~\ref{lem:aggregate_prefix}.
\end{proof}

\subsection{Two Selberg levels and weights depending on the largest slot}

\begin{definition}[Two Selberg levels]
\label{def:selberg_levels}
The thirteen tests have smaller coefficient radii than the excluded face.
Put $z_E:=.22418$, $z_C:=.243$, and $K':=(1-z_C)/z_E$.
Use the Selberg divisor sum $L_Z$ of Lemma~\ref{lem:pre_selberg} on the detected shift.
\end{definition}

\begin{lemma}[Two Selberg levels for a prefix]\label{lem:two_selberg_prefix}
With $K'$ as in Definition~\ref{def:selberg_levels}, for the thirteen radii of Lemma~\ref{lem:intermediate_radius_score},
$\sum_{i\le k} b_i^2\le K'e_k$ for each $k$. This holds for every fixed bounded finite-grid
weight on the same outer support with positive ordinary mass, with all moments and masses
computed for that weight. In particular, on the denominator of $W_1$,
\[
 P_*\ge .975046404+\ell^2/s,\qquad L\le .032507379,\qquad L/B\le4.303494.
\]
\end{lemma}
\begin{proof}
Fix a joint limiting prime form $p$ and a prefix $k$. Let $E:=A-C_{T_{d_k}}$,
$C:=\sum_{i\le k} b_iD_i$ with the normalized tests of
Lemma~\ref{lem:aggregate_prefix}, and $j:=\sum_{i\le k} b_i^2$.
The support pairings give $p(E,C)=p(C,C)=[C,C]=j$ and $[E,C]=0$.
The coefficient radius of $E$ is at most $8190h$. Every first occurrence
used in $C$ has $m\le15585-7990+35=7630$, so its radius is at most $7630h$.
Both $8190h+z_E$ and $7630h+z_C$ are strictly less than $1/2$.

In the ordinary counting inner product use the vectors $L_{x^{z_E}}E$
and $L_{x^{z_C}}C$. Their squared norms tend to $e_k/z_E$ and $j/z_C$
by the calculation in Lemma~\ref{lem:trial_a_upper_sieve}. Their mixed
inner product tends to zero. Indeed the Chinese remainder counting error
has exponent at most $(8190h+z_E)+(7630h+z_C)<1$. In the independent
kernel the auxiliary diagonal is
$G_{x^{\min(z_E,z_C)}}/(G_{x^{z_E}}G_{x^{z_C}})$, by the two diagonal
variables in Lemma~\ref{lem:pre_selberg}. Its normalized factor stays bounded
and the retained diagonal tends to $[E,C]=0$. For the error from shared
primes the telescoping estimate of Lemma~\ref{lem:trial_a_upper_sieve}
applies with the product $G_{x^{z_E}}^{-1}G_{x^{z_C}}^{-1}$ in place of
the square of one normalization.

On primes both auxiliary sums equal one. Writing $a:=p(E,E)$, the prime
and composite parts of Cauchy--Schwarz therefore give, respectively,
\[
 j^2\le aj,\qquad j^2\le(e_k/z_E-a)(j/z_C-j).
\]
Multiply by $1-z_C$ and $z_C$ and add. For $j>0$, division by $j$ gives
the assertion. For $j=0$ it follows from $e_k\ge0$.
The score follows by the square completion of Lemma~\ref{lem:intermediate_radius_score}.
With $K=97/28$, round $10^9K'e_i/K$ upward using its endpoints, and use the prices
\[
\begin{split}
 1000t=(&73767,19344,10623,7172,3850,2720,2270,\\
         &1301,1049,1047,753,202,190).
\end{split}
\]
The constant term rounds down to $.975046404$ and the projection on $S$
adds $\ell^2/s$. The budget interval from Lemma~\ref{lem:full_shell_correction}
gives the other two bounds.
\end{proof}

\begin{lemma}[Weights depending on the largest coordinate slot]\label{lem:largest_slot_score}
There are three symmetric nonnegative weights on the original support with bounds
\[
\begin{array}{c|cc|ccc}
 & B\text{ lower}&B\text{ upper}&P_*\text{ lower}&L\text{ upper}&L/B\text{ upper}\\ \hline
\mathrm{I}&.008303178&.008303264&.976392156&.031911108&3.843230\\
\mathrm{II}&.007148154&.007148236&.978735912&.028412324&3.974767\\
\mathrm{III}&.000540038&.000540105&.982158397&.018381708&34.037681
\end{array}
\]
\end{lemma}
\begin{proof}
Keep the three original shell caps and the coordinate profile $g_j$ of $W_1$. For a full root let $n$ be the sum of the 37 rounded slot indices and let $k$ be the class of the largest index, using inclusive upper endpoints
\[
820,1020,1200,1400,1620,1870,2150,2500,2950,3650,8192.
\]
Multiply the capped product $\prod_j g_{i_j}$ by $f_k(n)$. The eleven rows of integer heights for each weight and their common 25 knots are specified in Definition~\ref{def:largest_slot_data}. Between consecutive knots, take the floor of linear interpolation. These functions are symmetric and nonnegative.

For a shell $I_c$ with fragment cap $c$, write $d_{c,j}$ for the slot mean of its Dickman density, and $u_k$ for a class endpoint. Put $G_{c,k}(X):=\sum_{j\le u_k}g_j^2d_{c,j}X^j$, with $G_{c,0}:=0$ for the empty class preceding class one. The ordinary mass on class $k$ at degree $n\in I_c$ uses $f_k(n)^2[X^n](G_{c,k}^{37}-G_{c,k-1}^{37})$. On a retained root of degree $m$ and maximum class $k$, the erased factor from this shell is
\[
 E_{c,k}(m):=\sum_{j:\,m+j\in I_c}g_jd_{c,j}f_{\max(k,\kappa(j))}(m+j),
\]
where $\kappa(j)$ is the class of $j$. For a pair of shells $c,d$, multiply $E_{c,k}E_{d,k}$ by the class difference of the 36th powers at cap $\min(c,d)$. Each difference sums nonnegative monomials indexed by the tuples in that class. Replacing the cell means in both powers by the same one-sided bounds therefore encloses the class mass. Summation gives the geometric numerator and the ordinary denominator. The covered portion $y\le6657$ uses the adjacent-cell lower density and the clipped volume of Lemma~\ref{lem:intermediate_radius_score} on boundary cells.

At each degree $m$, the disjoint credit above $y=6657$ has the lower retained mass $M$ supplied by a cumulative mask of Lemma~\ref{lem:intermediate_radius_score}. Its retained fragments satisfy every original shell cap. Let $x_k$ be the mass in class $k$, in the same units. Dominate $x_k$ by $H_k$, the outward-rounded mass of the entire class at degree $m$ with all fragment caps removed. Sort the lower squared erased factors $a_k:=(\sum_c E_{c,k}^{\rm lo})^2$ in increasing order, carrying the associated capacities with them. Since $\sum x_k\ge M$, summation by parts gives
\[
 \sum_k a_k x_k\ \ge\ a_1 M + \sum_{k\ge2}(a_k-a_{k-1})(M-\sum_{i<k}H_i)_+ .
\]
Thus one may allocate the guaranteed mass to the cheapest classes first, without knowing its distribution among those classes.

For the excluded mass, sum the radial and cap-failure bounds of Lemma~\ref{lem:intermediate_radius_score} by class, using upper erased factors, whole-cell bounds and adjacent-cell bounds. Charge the remaining multiplicity and marked-product failures with the largest upper squared erased factor at that degree. Cover the cap and multiplicity failures already from $y>\min(15262-b,\lfloor(.514-V)/h\rfloor-b)$, where $b:=15585-d$. This enlarges the excluded set used in the upper bound. Definition~\ref{def:prefix_weights} gives the fourteen cumulative lower endpoints and thirteen excluded upper endpoints for each weight, all on its own denominator. Apply Lemma~\ref{lem:two_selberg_prefix} and the square completion of Lemma~\ref{lem:intermediate_radius_score} with the listed rational prices. Rounding downward gives the score column. For $L$ use $1+B_{\rm upper}-P_{\rm lower}$, and for $L/B$ use $1+(1-P_{\rm lower})/B_{\rm lower}$.
\end{proof}

\subsection{Counting large slots and separating the fragment sectors}

\begin{definition}[Allocation costs]
The tests of Lemma~\ref{lem:intermediate_radius_score} supply a total retained mass and lower masses on the two sides of the fragment cutoff $[.077]_f$. These three estimates can be used simultaneously when the erased factor varies between cells.
\end{definition}

\begin{lemma}[Allocation with two fragment sectors]\label{lem:two_sector_allocation}
Let $0=a_0\le a_1\le\cdots\le a_n$ be costs. In class $i$ let $x_i^-,x_i^+\ge0$ be the masses of two disjoint sectors. Suppose $M$ bounds the total mass from below, $M_-,M_+$ bound the respective sector masses from below, and $H_i,H_i^-,H_i^+$ bound $x_i^-+x_i^+,x_i^-,x_i^+$ from above. Put
\[
 r_j:=M-\sum_{i<j}H_i,\qquad r_j^\pm:=M_\pm-\sum_{i<j}H_i^\pm .
\]
Then, writing $t_+:=\max(0,t)$,
\[
 \sum_{i=1}^n a_i(x_i^-+x_i^+)\ \ge\
 \sum_{j=1}^n(a_j-a_{j-1})\max\{r_j,(r_j^-)_++(r_j^+)_+\} .
\]
\end{lemma}
\begin{proof}
After removing the classes $i<j$, the remaining mass is at least $r_j$. In each sector it is at least $(r_j^\pm)_+$, so their sum gives the other lower bound. Multiply the larger lower bound by $a_j-a_{j-1}$ and sum over $j$. The contribution of the mass in class $i$ has coefficient $\sum_{j\le i}(a_j-a_{j-1})=a_i$.
\end{proof}

\begin{lemma}[Prime scores from counting large slots]\label{lem:counted_slot_score}
There are three symmetric nonnegative weights on the original support with bounds
\[
\begin{array}{c|c|cc|ccc}
 &\lambda&B_{\rm lo}&B_{\rm hi}&P_{*,\rm lo}&L_{\rm hi}&(L/B)_{\rm hi}\\ \hline
\mathrm{I}&39/40&.008288474&.008288703&.977229051&.031059652&3.747303\\
\mathrm{II}&187/200&.006693369&.006693806&.979925733&.026768073&3.999128\\
\mathrm{III}&93/100&.000215458&.000215882&.982593528&.017622354&81.788238
\end{array}
\]
\end{lemma}
\begin{proof}
Keep the coordinate factors $g_j$ and the three shell caps of Lemma~\ref{lem:largest_slot_score}. Let $n$ be the sum of the rounded indices, $v$ the number of indices exceeding $850$, truncated at five, and $k$ the class of the largest index, with inclusive endpoints
\[
820,850,1020,1250,1530,1870,2250,2700,3400,8192.
\]
Multiply the capped product by $f_{k,v}(n)$ to obtain $U$. The 42 height rows, their common knots and the rational prices are given in Definitions~\ref{def:largest_slot_data}, \ref{def:counted_slot_data} and~\ref{def:prefix_weights}. Between knots use the floor of linear interpolation. Put $a:=[.077]_f$ and let $U^\flat$ be the restriction of $U$ to roots with every prime fragment at most $a$. The weight in each row is $W:=\lambda U+(1-\lambda)U^\flat$.

For cap $c$ and endpoint $u_k$ use the polynomial
\[
 G_{c,k}(X,Y):=\sum_{j\le u_k}g_j^2d_{c,j}X^jY^{\mathbf1_{j>850}},
\]
where $d_{c,j}$ is the capped slot mean of Lemma~\ref{lem:largest_slot_score}. In the difference of consecutive $r$th powers extract the coefficients of $Y^v$ for $v<5$ and sum those of degree at least five for $v=5$. This sums the labelled tuples in one class. For $r=37$, weight each degree $n$ by $f_{k,v}(n)^2$ and sum over shells. The ordinary mass is $\lambda^2 I(U)+(1-\lambda^2)I(U^\flat)$.

For $r=36$, restoring slot $j$ sends $(k,v)$ to $(\max(k,\kappa(j)),\min(5,v+\mathbf1_{j>850}))$. In the erased sum of Lemma~\ref{lem:largest_slot_score} use the height of this new class. Write $E_c$ for that sum and $S_c$ for the same sum with the erased fragment cap reduced to $a$. For shells $c,d$ the $E_cE_d$ term uses the retained density at cap $\min(c,d)$, with multiplier $\lambda^2$. The terms $E_cS_d+S_cE_d$ and $S_cS_d$ use the density at cap $a$, with multipliers $\lambda(1-\lambda)$ and $(1-\lambda)^2$. All three multipliers are nonnegative. Whole-cell and adjacent-cell enclosures therefore give the geometric numerator, the covered contribution through $y=6657$, and the radial error as in Lemma~\ref{lem:intermediate_radius_score}.

For each further credit mask and retained degree, use its total lower mass and the lower masses from the two sides of $a$ in the nested tests of Lemma~\ref{lem:intermediate_radius_score}. On a clipped cell of volume fraction $t$, each side retains at least its whole-cell lower mass minus $(1-t)$ times the unrestricted upper density, and at least $t$ times its lower boundary density when available. Take the largest valid lower bound for each side over the included tests. A credited root satisfies the smallest original shell cap. For each $(k,v)$ bound its smooth capacity by the upper class density at $a$, and its rough capacity by the upper class density at the smallest shell cap minus the lower class density at $a$. Apply Lemma~\ref{lem:two_sector_allocation} to the resulting classes with the lower squared amplitudes $(\sum_c(\lambda E_c+(1-\lambda)S_c))^2$ on smooth roots and $(\lambda\sum_cE_c)^2$ on rough roots.

For a marked-product exclusion, write $b$ for its fragment threshold and $D$ for its marked-index sum limit. At maximum index $u$ form polynomials $A_u,H_u$ of degree at most $u$ with coefficients $g_j^2d^{\rm hi}_{b,j}$ and $g_j^2(d^{\rm hi}_{c_{\max},j}-d^{\rm lo}_{b,j})_+$, respectively, where $c_{\max}$ is the largest shell cap. Set the latter coefficient to zero whenever the whole slot is at or below $b$. With $(\cdot)_{>D}$ denoting restriction to degrees above $D$, the polynomial
\[
 \sum_{i=1}^{36}\binom{36}{i}(H_u^i)_{>D}A_u^{36-i}
\]
majorizes the excluded mass coefficientwise. Indeed, choose the $i$ marked slots, enforce their sum limit, and then insert the unmarked slots. Consecutive endpoint differences with the same upper coefficients restrict this positive sum to one maximum class. In each such class multiply by its largest upper squared amplitude over $v$. If $b\ge a$, the exclusion forces the rough amplitude. Each multiplicity failure likewise forces a fragment above $.082$, so only rough classes whose endpoint permits such a slot enter its upper charge. Sum over the eight marked and three multiplicity exclusions and use the cap and radial bounds of Lemma~\ref{lem:largest_slot_score}.

Round the fourteen cumulative masses down and the thirteen excluded masses up as in Definition~\ref{def:prefix_weights} on each weight's own denominator. Apply Lemma~\ref{lem:two_selberg_prefix} and the priced square completion of Lemma~\ref{lem:intermediate_radius_score} to these endpoints. This gives the three stated score floors. The last two columns follow from $L=1+B-P_*$ and $B\ge B_{\rm lo}>0$.
\end{proof}

\subsection{Prefix bounds with overlapping exclusions}

\begin{definition}[Overlapping exclusion]
\label{def:overlapping_exclusion}
Let $p$ be a joint limiting prime form for a fixed bounded finite-grid weight with positive ordinary mass. Write $[\,,\,]$ for the geometric form in the same normalization. Let $D_1,\ldots,D_k$ be orthonormal for both forms and let $C_T$ satisfy $p(C_T,D_i)=[C_T,D_i]$ for every $i$. Put
\[
 E:=A-C_T,\quad h_i:=[E,D_i],\quad b_i:=p(A,D_i)-[A,D_i].
\]
\end{definition}

\begin{lemma}[Projection of an overlapping exclusion]\label{lem:overlapping_exclusion}
Let $E,D_i$ be as in Definition~\ref{def:overlapping_exclusion}. Suppose the coefficient radii of $E$ and all the $D_i$ are at most $r_E$, and those of the $D_i$ are at most $r_C$. For positive Selberg levels $z_E,z_C$ with $r_E+z_E,r_C+z_C<1/2$, one has
\[
 \sum_{i=1}^k b_i^2\le \frac{1-z_C}{z_E}([E,E]-\sum_{i=1}^k h_i^2).
\]
\end{lemma}
\begin{proof}
Set $U:=E-\sum_i h_iD_i$, $C:=\sum_i b_iD_i$ and $j:=\sum_i b_i^2$. Orthonormality gives $[U,D_i]=0$ and $[U,U]=[E,E]-\sum_i h_i^2$. Since $p(E,D_i)=b_i+h_i$, it also gives $p(U,D_i)=b_i$. Thus $p(U,C)=p(C,C)=[C,C]=j$ and $[U,C]=0$. The two-level ordinary counting calculation in the proof of Lemma~\ref{lem:two_selberg_prefix} applies to $U,C$ with these radius bounds. The mixed counting error has exponent at most $(r_E+z_E)+(r_C+z_C)<1$, and its main term vanishes by $[U,C]=0$. Writing $a:=p(U,U)$, the prime and composite Cauchy--Schwarz inequalities give
\[
 j^2\le aj,\qquad j^2\le ([U,U]/z_E-a)(j/z_C-j).
\]
Weight the inequalities by $1-z_C$ and $z_C$, respectively, and add. Division by $j$ gives the claim when $j>0$. When $j=0$, use $[U,U]\ge0$.
\end{proof}

\begin{definition}[Radial restrictions]
\label{def:radial_restrictions}
For each weight of Lemma~\ref{lem:counted_slot_score}, give the retained face its geometric mass $\mu$ on that weight's ordinary denominator. Represent a restriction of the full profile by its indicator in $L^2(\mu)$, so the full profile is $1$.
\end{definition}

\begin{lemma}[Limitation of comparisons based on the sum of two radii]\label{lem:radial_pair_obstruction}
On $L^2(\mu)$ from Definition~\ref{def:radial_restrictions} there exists a positive symmetric bilinear form $q$ with $q(f,f)\le2\|f\|_2^2$ such that
\[
 q(f,g)=\langle f,g\rangle\quad\text{if }\operatorname{supp} f\subseteq\{y\le u\},\quad
 \operatorname{supp} g\subseteq\{y\le v'\},\quad u+v'\le15585.
\]
The values $q(1,1)$ are at most $.995547$, $.995974$ and $.993849$ for weights I, II and III, respectively.
\end{lemma}
\begin{proof}
Put $c:=15585/2$. Take $r:=7613$ for I and II and $r:=7630$ for III, and put $s:=15585-r$. Let $l$ and $h$ be the unit indicators of $(r,c]$ and $(s,\infty)$ in the radius variable. For $P f:=\mathbf 1_{y\le c}f$, set
\[
 Tf:=P f-\langle f,h\rangle l,\qquad q(f,g):=\langle Tf,Tg\rangle.
\]
This form is positive. Decompose $P f$ along $l$ and its orthogonal complement. The inequality $(\langle f,l\rangle-\langle f,h\rangle)^2\le2(\langle f,l\rangle^2+\langle f,h\rangle^2)$ and the disjoint supports of $P f$ and $h$ give the norm bound. If $u+v'\le 2c$, at least one input lies in $y\le c$, so the high--high contributions vanish. A changed cross term would require one radius strictly above $r$ and the other strictly above $s$, contrary to $r+s=2c$. Thus all the stated pairings agree.

Write $M(t):=\mu(y\le t)$ and $F:=1+B$. Direct substitution gives
\[
 q(1,1)=M(r)+(\sqrt{M(c)-M(r)}-\sqrt{F-M(s)})^2.
\]
The following integer intervals enclose $10^9 M(t)$ on each weight's denominator.
\[
\begin{array}{c|rr|rr|rr}
 &\multicolumn{2}{c|}{r}&\multicolumn{2}{c|}{c}&\multicolumn{2}{c}{s}\\
 \mathrm I&992200171&992200400&1001564943&1001565175&1006773060&1006773293\\
 \mathrm {II}&992966251&992966687&1001054315&1001054755&1005460588&1005461028\\
 \mathrm {III}&992019914&992020339&996894843&996895270&999482081&999482508
\end{array}
\]
For $m\le t$ sum the whole-cell face coefficients of Lemma~\ref{lem:counted_slot_score}. In each boundary cell use its clipped simplex volume and the adjacent density bounds, also intersecting with the bound obtained by subtracting the complementary volume from the whole cell. Divide the lower and upper sums by the opposite ordinary endpoints. Apply Definition~\ref{def:cell_products} to the two radial cuts and substitute the two ordinary endpoints in the last display. Both indicator masses have strictly positive lower endpoints. Taking the larger absolute difference between opposite endpoints of the two square-root intervals gives the three upper bounds.
\end{proof}

\begin{lemma}[Prime scores with successively stronger outer fragment bounds]\label{lem:relaxed_mark_scores}
For the three weights of Lemma~\ref{lem:counted_slot_score} the bounds are
\[
\begin{array}{c|cc|ccc}
 &B_{\rm lo}&B_{\rm hi}&P_{*}\text{ lower}&L\text{ upper}&L/B\text{ upper}\\ \hline
\mathrm I&.008288474&.008288703&.977463353&.030825350&3.719035\\
\mathrm {II}&.006693369&.006693806&.980136586&.026557220&3.967626\\
\mathrm {III}&.000215458&.000215882&.982755642&.017460240&81.035822
\end{array}
\]
In particular, weight III gives $L-B\le .017244358$.
\end{lemma}
\begin{proof}
Use the radii $7920\le d\le8190$ listed in Definition~\ref{def:admission_data}, with $b:=15585-d$. All five outer classes require $y\le d$. Class $R$ has only this restriction. The other four have the original cap and two multiplicity restrictions above $H:=\min(15262-b,\lfloor(.514-v)/h\rfloor-b)$. In increasing order of strength these four classes are $U,V,W,O$. Class $U$ omits the eight marked sums. In classes $V,W$ add respectively
\[
 (150,350,600,900,1100,1300,1500,1600),\qquad
 (45,100,210,320,490,650,760,850)
\]
to their eight original limits, truncating at $8190$. Class $O$ uses the original limits. Along each selected sequence the strength increases weakly and the radius decreases weakly, so the outer classes are nested.

For each reference radius $D\ge d$ and endpoint $e$ use the inner cut $y\le\min(b,\lfloor(e-v)/h\rfloor-d)$ of Lemma~\ref{lem:intermediate_radius_pairings}. Keep its bin construction, using the selected outer marked limits as tail bounds and imposing those same limits on the inner root. In each new test restrict a root with a fragment above $[.077]_f$ to $y\le7597$. For $R$ take only order one through $e\le .51830$ at $D=8190$. For $U,V,W,O$ also allow a switch from order one directly to order three at $.51400$. At every stage of order two or three $\beta\ge .514$. Since $v+15262h\le .514$ and the inner radius is at most $b$, a modulus above $x^\beta$ forces the outer radius above $H$. With the parameters of Lemma~\ref{lem:intermediate_radius_pairings}, the chosen parameters satisfy $A\omega+B\delta<K$ and $\gamma<1/2+2\omega-1/20000$ stage by stage. For each retained bin $(a,c']$ it imposes $hL(a)+v+rc'+\Delta_r(a)\le\beta+\delta$, where $r$ is the splitting order and $\Delta_r(a)$ uses exactly the chosen outer limits. Above the last bin it checks the same outer-only inequalities as in that lemma. Any suppressed initial bin with limit at least $7801$ is automatic since $m\le b+35\le7700$. These are the hypotheses used in Lemmas~\ref{lem:pre_dense} and~\ref{lem:pre_distribution}; the moment evaluation in Lemma~\ref{lem:pre_pairing} therefore gives the geometric pairing on every fixed subprofile.

Enlarge the full-partner baseline by the order-one tests at $d=8190$. Every outer root lies in $R$ at that radius. At subsequent prefixes include the available tests of the current and weaker classes, retaining the old credit of Lemma~\ref{lem:counted_slot_score} in $O$. Two inner pieces pair geometrically by using the piece with weaker outer requirements as the inner input; at equal strength either new piece may be used. Indeed the other piece has radius below $7920$ and satisfies the required marks. Its rough portion has $y\le7597\le H$ and its smooth portion satisfies all three fragment restrictions automatically. For inherited tests use their original pairing and inclusion ranges: each inherited nonbaseline piece admitted through $d\ge7990$ has $y\le7595$. Baseline pieces retain their full-partner estimates. Thus disjoint first occurrences have diagonal prime Gram matrix. Each member of a prefix pairs geometrically with its current outer class by nesting. Lemma~\ref{lem:overlapping_exclusion} consequently applies even when an earlier member meets the current exclusion.

For a prefix at $d$ take $z_E:=.22418$, $m_d:=15585-d+35$, and $z_C:=(\lfloor10^7(1/2-m_dh)\rfloor-1)/10^7$. The two counting margins are strict since $8190h+z_E<1/2$ and $m_dh+z_C<1/2$. Drop the nonnegative squared-overlap deduction in Lemma~\ref{lem:overlapping_exclusion}. This bounds the cumulative squared correlation errors by $(1-z_C)e_d/z_E$, with $e_d$ the upper geometric mass of the current exclusion. In $R$ charge only the radial tail. In the other classes use the three fragment charges and the marked-failure polynomials of Lemma~\ref{lem:counted_slot_score} with the limits of that class.

For the cumulative geometric credit, bound the two disjoint fragment sectors separately as in Lemma~\ref{lem:two_sector_allocation}. On a clipped cell subtract an upper bound for the discarded fraction from the whole-cell mass. Take maxima across included tests within each sector, then compare their sum with the direct lower bound for the union. This gives baseline lower endpoints $.952458535$, $.956452930$ and $.961033706$. Definition~\ref{def:relaxed_prefix_data} supplies the cumulative lower masses, upper errors and rational prices at the selected $20$, $20$ and $24$ prefixes. Substitution in the square completion of Lemma~\ref{lem:intermediate_radius_score} gives the score column. Finally $L=1+B-P_*$ gives the two loss columns, using $L/B=1+(1-P_*)/B$ and each weight's own positive budget floor. For III, $1-.982755642=.017244358$.
\end{proof}

\begin{lemma}[The remaining pairings after one radial rectangle]\label{lem:two_rectangle_obstruction}
Put $c:=15585/2$, take $r:=7613$ for I and II and $r:=7630$ for III, and set $s:=15585-r$. For each of the three weights there is a form satisfying all the conclusions on positivity, norm and size-compatible pairings in Lemma~\ref{lem:radial_pair_obstruction} and, in addition,
\[
 q(f,g)=0\quad\text{if }\operatorname{supp} f\subseteq (r,c],\quad
 \operatorname{supp} g\subseteq(s,\infty).
\]
Its full-profile value $q(1,1)$ is at most $.994684739$, $.995216629$ and $.993334594$ for I, II and III, respectively.
\end{lemma}
\begin{proof}
For the choices of $a,b$ below, take the four disjoint intervals
\[
 L_1:=(a,r],\quad H_1:=(2c-a,\infty),\qquad
 L_2:=(b,c],\quad H_2:=(2c-b,s].
\]
Write $l_j,h_j$ for their unit indicators, $x_j:=\mu(L_j)$ and $y_j:=\mu(H_j)$. With $P f:=\mathbf1_{y\le c}f$ put
\[
 Tf:=Pf-\sum_{j=1}^2\langle f,h_j\rangle l_j,\qquad q(f,g):=\langle Tf,Tg\rangle.
\]
On each of the two orthogonal pairs $T$ sends the two coefficients $(u,v)$ to $u-v$. The inequality $(u-v)^2\le2(u^2+v^2)$ gives the norm bound. Positivity and symmetry follow from the inner product. Each changed low--high term has one radius strictly above $a$ and the other above $2c-a$, or one strictly above $b$ and the other above $2c-b$. All high--high terms vanish on size-compatible supports. On the additional rectangle $f$ vanishes on $L_1$ and $g$ vanishes on $H_2$, so both cross terms vanish.

With $M(t):=\mu(y\le t)$ we have
\[
 q(1,1)=M(c)-\sum_{j=1}^2(2\sqrt{x_j y_j}-y_j).
\]
The integers $g_j$ below satisfy $g_j\le10^9(2\sqrt{x_j y_j}-y_j)$.
\[
\begin{array}{c|rr|rr|r}
 &a&b&g_1&g_2&10^9M(c)\text{ upper}\\ \hline
 \mathrm I&7534&7674&2714301&4166135&1001565175\\
 \mathrm {II}&7540&7674&2288209&3549917&1001054755\\
 \mathrm {III}&7558&7686&1456442&2104234&996895270
\end{array}
\]
Enclose each interval mass by subtracting opposite endpoints of the radial sums of Lemma~\ref{lem:radial_pair_obstruction}. The following bounds are in billionths.
\[
\begin{array}{c|rrr|rrr}
 &x_{1,-}&y_{1,-}&y_{1,+}&x_{2,-}&y_{2,-}&y_{2,+}\\ \hline
 \mathrm I&5586558&447498&447959&5686445&1326661&1327127\\
 \mathrm {II}&4519864&399953&400829&4887616&1112154&1113035\\
 \mathrm {III}&3123613&227066&227916&2896760&659715&660570
\end{array}
\]
All four masses are positive. The integer bound $g_j:=2\lfloor\sqrt{x_{j,-}y_{j,-}}\rfloor-y_{j,+}$ gives the claimed estimates.
\end{proof}

\begin{lemma}[Prime scores with the full classical inner interval]\label{lem:classical_slot_scores}
For the weights of Lemma~\ref{lem:counted_slot_score} the bounds are
\[
\begin{array}{c|cc|ccc}
 &B_{\rm lo}&B_{\rm hi}&P_*\text{ lower}&L\text{ upper}&L/B\text{ upper}\\ \hline
 \mathrm I&.008288474&.008288703&.977632386&.030656317&3.698641\\
 \mathrm {II}&.006693369&.006693806&.980311670&.026382136&3.941468\\
 \mathrm {III}&.000215458&.000215882&.982938785&.017277097&80.185805
\end{array}
\]
In particular, weight III gives $L-B\le .017061215$.
\end{lemma}
\begin{proof}
At outer radius $d$ in Lemma~\ref{lem:relaxed_mark_scores}, adjoin the whole inner interval $y\le t_d$, where $t_d:=14847-d$. For every outer partner of radius at most $d$ the modulus exponent is at most $v+14847h<1/2-v$. The classical estimate therefore gives the geometric pairing on fixed subprofiles, by the classical case of Lemma~\ref{lem:intermediate_radius_pairings}. The new intervals increase along a prefix. Their largest radius is $6927$, and all earlier inner tests have radius at most $7700$. Since $6927+7700<14847$, the new tests also pair geometrically with every inner test and with each other. At $d=8190$ this interval pairs with the full profile.

On degrees $6658\le m\le6805$ also use the order-one full-partner and direct-switch fragment tests of Lemma~\ref{lem:relaxed_mark_scores}, restricted to $6657<y\le u(d,e)$. Their stage inequalities hold because decreasing the inner degree preserves every upper tail bound, and every suppressed bound is at least $7801$. Their mutual and earlier inner pairings follow from the same classical estimate. For the two fragment sectors subtract an upper bound for the part of a cell outside this radial interval from its whole-cell lower mass. Take maxima over the tests in each sector before adding the two bounds.

For $m>6805$ split the smooth sector at maximum slot indices $1250$, $1870$ and $2250$. For each listed test form the positive bin polynomial of Lemma~\ref{lem:relaxed_mark_scores}, first restricting every slot to index at most $J$. For successive cutoffs subtract an upper evaluation at the smaller cutoff from a lower evaluation at the larger, taking the positive part. Both evaluations use the same lower single-slot coefficients. Expanding before rounding identifies their exact difference with the minorant on the intervening class. The final cutoff uses the entire smooth sector. On a clipped cell subtract the discarded volume fraction times the unrestricted class density, obtained by differencing consecutive 36th powers of $\sum_{j\le J}g_j^2 X^j$. Take the largest lower mass in each class over eligible tests.

In increasing order of squared erased amplitude, subtract the capacities of the earlier bins from each mass demand. Write $T,S,H$ for the remaining total, smooth and rough demands and $G_1,\ldots,G_4$ for the remaining smooth-class demands. The mass still to be charged is at least
\[
 \max\{T,H_++\max(S,\textstyle\sum_{j=1}^4 (G_j)_+)\}.
\]
Multiply by successive differences of the ordered squared amplitudes as in Lemma~\ref{lem:two_sector_allocation}. In each degree compare the resulting covered mass, including the original core, with the geometric mass through $t_d$ and take the larger. The latter uses the whole-cell lower mass on complete cells. On a boundary cell use both its lower density on the retained fraction and its whole-cell lower mass less the upper density on the complementary fraction.

Refine the disjoint first occurrences and the baseline by membership in the finitely many outer exclusions. In Lemma~\ref{lem:overlapping_exclusion} the squared geometric projections of $E$ on the refined tests sum to the mass of $E$ inside the tested union. Each normalized indicator lying in $E$ contributes its own mass. The baseline has zero correlation error and may be included. Thus the excluded charge may omit marked failures in whole cells $m\le t_d$. Charge the radial tail using the smaller of the upper density on its volume and the whole-cell upper mass minus the lower density on its complement. For cap failures charge only $H_d<y\le d$, where $H_d$ is the fragment threshold of Lemma~\ref{lem:relaxed_mark_scores}. Keep the preceding multiplicity upper bounds. All new tests have coefficient indices within the same Selberg levels as that lemma.

The three baseline lower masses are $.952496872$, $.956498887$ and $.961078304$. The directed integral endpoints and rational prices for the $20$, $20$ and $25$ prefixes are those in Definition~\ref{def:classical_prefix_data}. Applying the square completion of Lemma~\ref{lem:intermediate_radius_score} to the refined first occurrences and summing within each prefix gives the stated score floors. The last two columns follow from $L=1+B-P_*$ on that row's denominator.
\end{proof}

\begin{lemma}[Selberg norm for radial exclusions]\label{lem:selberg_radial_norm}
Refine the admission groups of Lemma~\ref{lem:classical_slot_scores} by any finite partition into true-radius intervals. For each nonzero piece $D$ let $u_D$ be its upper support radius in units of $h$, and put $a_D:=1/2+hu_D$. At every prefix $k$,
\[
 \sum_{i\le k}\sum_{D\in i} b_D^2/a_D\le C_k,
\]
with $C_k$ as in the proof.
\end{lemma}
\begin{proof}
Use one weight throughout, with $h:=\rho/8192$. Work along a subsequence attaining the lower limiting prime score and pass to joint limits on the finitely many profiles. As in Lemma~\ref{lem:classical_slot_scores}, refine the disjoint first occurrences and baseline by all outer exclusions and the stated radius intervals. Normalize each nonzero refined piece $D$ by its geometric norm; write $j_D$ for its mass and $b_D:=p(A,D)-\sqrt{j_D}$ for its discrepancy. Here $p$ is the limiting prime form, and $[\,,\,]$ denotes the geometric form. Both Gram matrices are the identity. Baseline discrepancies are zero.

At prefix $k$ remove from its excluded profile $E_k$ its geometric projections on all tested pieces through $k$, including the baseline. The residual $U_k$ is the original face restricted to the part of the exclusion outside the tested union, since every refined piece lies entirely inside or outside the exclusion. Lemma~\ref{lem:overlapping_exclusion} gives $p(U_k,D)=b_D$ for every tested $D$. Write $d_i$ for the radius at admission of group $i$, $r_k$ for the raw exclusion upper endpoint in billionths divided by $10^9$, and $K(t):=1/(1/2-th)$. The proof of Lemma~\ref{lem:classical_slot_scores} gives $[U_k,U_k]\le r_k$. All tested roots have radius below $7920$, whereas $d_i\ge7920$. Thus the entire tail $y>d_i$ is disjoint from the tested union and belongs to the $i$th exclusion. Its geometric mass is at most $r_i$.

For prefix $k$ order the distinct elements of $\{d_k,8190\}\cup\{d_i:d_i\ge d_k\}$ increasingly as $t_0,\ldots,t_m$. Split $U_k$ at these radii. Give each layer with upper radius $t$ the Selberg level $1/2-th$, and each tested piece $D$ the level $c_D:=1/2-hu_D$. Indeed, the new marked tests at $d_i$ require $y\le15585-d_i$, the classical interval ends at $14847-d_i$, and inherited tests satisfy the true or rounded bound $15585-d'$ at their original radius $d'\ge d_i$. Thus $u_D\le15585-d_i$. The product of the coefficient divisors divides the product of a contributing root, whose logarithm to base $x$ is $hy$. Decreasing every level by $\epsilon>0$ gives a strict counting margin on each leg. Radial cuts can first be exhausted by finite grids, using absolute continuity and the ordinary upper-sieve estimate of Lemma~\ref{lem:trial_a_upper_sieve} for the discarded boundary cells.

Multiply each residual layer by its own Selberg sum and add the resulting vectors to form $Y$. Multiply each tested $D$ by its own Selberg sum to form $X_D$. The mixed ordinary counting calculation of Lemma~\ref{lem:two_selberg_prefix} gives zero for geometrically disjoint supports, even at different levels. Consequently the ordinary Gram of the $X_D$ is diagonal with entries $1/(c_D-\epsilon)$, and $Y$ is orthogonal to every $X_D$. On primes all multipliers equal one, so the prime Gram of the $X_D$ is the identity and their pairings with $Y$ are $b_D$. On the complementary set the Gram entries are $1/(c_D-\epsilon)-1$ and the pairings are $-b_D$. Apply Bessel's inequality on both sets, add, and let $\epsilon$ decrease to zero. Since $1-c_D=a_D$, this gives
\[
 \sum_{i\le k}\sum_{D\in i}\frac{b_D^2}{a_D}
 \le K(d_k)[U_k,U_k]+
 \sum_{j<m}(K(t_{j+1})-K(t_j))[\mathbf1_{y>t_j}U_k,\mathbf1_{y>t_j}U_k]
 \le C_k,
\]
where the first step uses disjointness of the residual layers to telescope their squared ordinary norms, and the second uses the total and tail bounds above with
\[
 C_k:=K(d_k)r_k+\sum_{j<m}(K(t_{j+1})-K(t_j))
       \min(\{r_k\}\cup\{r_i:d_i\le t_j\}).
\]

\end{proof}

\begin{lemma}[Prime scores with individual Selberg levels]\label{lem:classical_layered_score}
For weights $\mathrm I,\mathrm{II},\mathrm{III}$ of Lemma~\ref{lem:classical_slot_scores}, $P_*$ is at least $.977691254$, $.980366953$, $.982987337$, respectively.
\end{lemma}
\begin{proof}
Put $a_i:=1/2+(15585-d_i)h$. Every piece in admission group $i$ satisfies $a_D\le a_i$, so Lemma~\ref{lem:selberg_radial_norm} gives $\sum_{i\le k}\sum_{D\in i} b_D^2/a_i\le C_k$.
For each weight take $d_i,m_i,e_i,m_0$ from Definition~\ref{def:classical_prefix_data}. Set $s_i:=m_i/10^9$, $r_i:=e_i/10^9$ and $s_0:=m_0/10^9$. Subdivide each radial layer further at every integer $t$ from $7920$ through $8190$, including those below $d_k$. Bound its tail also by $R^+(t)$, the upper geometric mass of $y>t$. Take $7920$ as the lowest cutoff, give the entire first layer level $1/2-7920h$, and include $R^+(t_j)$ in the minimum. Each added term bounds the same residual tail, so the prefix inequality still holds. Definition~\ref{def:radial_prices} specifies the rational upper endpoints $C_k^+$ of these charges and the cumulative prices $v_i$. Put $v_{n+1}:=0$, $\lambda_i:=v_i-v_{i+1}$ and $w_i:=v_i/(a_i+v_i)$. The $v_i$ decrease weakly, and the $a_i$ increase weakly, so $1\ge w_1\ge\cdots\ge w_n\ge0$. Multiply the prefix inequalities by $\lambda_k$ and sum. For each piece use $(\sqrt{j_D}+b_D)^2+(v_i/a_i)b_D^2\ge w_i j_D$. Prime Bessel and summation by parts give
\[
 P_*\ge s_0+\sum_{i=1}^n w_i(s_i-s_{i-1})-\sum_{k=1}^n\lambda_k C_k^+ .
\]
Here the nonnegative coefficients of the cumulative masses after summation by parts permit all the indicated lower endpoints simultaneously. Multiplying the right side by $10^9$ and taking its floor with rational arithmetic gives $977691254$, $980366953$, and $982987337$, respectively.
\end{proof}

\begin{lemma}[Geometric mass at the last inner radius]\label{lem:inner_radial_threshold}
For weight $\mathrm I$ of Lemma~\ref{lem:classical_layered_score}, put $G(t):=\mu(y\le t)$. Then $G(7595)\in[.991011120,.991011391]$, $G(7755)<1<G(7756)$, and $7756$ is the least integer radius with geometric score above one.
\end{lemma}
\begin{proof}
Write $R(t):=\mu(y>t)$, so $G(t)=1+B-R(t)$. For $t\ge7595$ and retained rounded degree $m>t$, the erased slot $j\le8191-m$ is below $820$, below the count cutoff $850$ and below every active fragment cap. It preserves the retained class $g$. Only the second and third full shells can occur. Let $H_2,H_3$ denote the sums of $g_j f_g(m+j)$ over $j\ge1$ in these respective shells, and put $\lambda:=39/40$.

Use the $36$-slot class polynomials of Lemma~\ref{lem:counted_slot_score} at the second shell cap, the third shell cap and the smooth cap, respectively. Multiply their degree-$m$ coefficients by
\[
 \lambda^2H_2^2,\qquad \lambda^2H_3(2H_2+H_3),\qquad
 (1-\lambda^2)(H_2+H_3)^2 .
\]
The first two terms give the nested shell restrictions, and on the smooth sector their sum is $\lambda^2(H_2+H_3)^2$. Sum over classes. For $m\ge t+36$ use the whole-cell mass. On $t<m<t+36$ multiply the adjacent-cell density endpoints of Definition~\ref{def:cell_products} by the complementary cube volume from Lemma~\ref{lem:classical_boundary_credit}. Cap the upper endpoint by the whole-cell upper mass. Normalize by the opposite ordinary endpoint as in Lemma~\ref{lem:counted_slot_score}. Rounding outwards gives the following integer intervals, in order:
\[
\begin{aligned}
 10^9 R(7595)&\in[17277312,17277354],\\
 10^9 R(7755)&\in[8322177,8322209],\\
 10^9 R(7756)&\in[8277170,8277202].
\end{aligned}
\]
Subtract from $10^9(1+B)$ using $10^9 B\in[8288474,8288703]$ from Lemma~\ref{lem:classical_slot_scores}. Monotonicity of $G$ proves the assertion about the least integer radius.
\end{proof}

\begin{lemma}[Limit of the radial prefix inequalities]\label{lem:radial_prefix_limit}
For weight $\mathrm I$, take disjoint first occurrences, a baseline in $y\le7595$, and cumulative inner and outer radii $t,d$ with $v+h\max(2t,t+d)\le.525$ at every prefix. Even with every radial charge $C_k$ in Lemma~\ref{lem:selberg_radial_norm} multiplied by $3/5$, its scalar inequalities admit discrepancies whose prime Bessel lower bound is at most $.991011391$.
\end{lemma}
\begin{proof}
Refine each tested piece at $7595$. Take $b_D:=0$ on the lower pieces and $b_D:=-\sqrt{j_D}$ on the upper pieces, where $j_D:=\mu(D)$ in the normalized face measure. The squared Bessel contribution $(\sqrt{j_D}+b_D)^2$ then vanishes on every upper piece. The baseline and lower pieces are disjoint, so their contributions sum to at most $G(7595)$ from Lemma~\ref{lem:inner_radial_threshold}. Coarser pieces give the same feasible comparison by Cauchy--Schwarz applied to their normalized projections.

Put $s:=\max(t,d)$ and $a_*:=1/2+7595h$. For $t\le7595$ all tested discrepancies vanish. For $t>7595$ the left side of the prefix inequality is at most $(R(7595)-R(t))/a_*$. Every root above $s$ belongs to the radial exclusion and lies outside the tested union. Its ordinary Selberg cost per unit mass is at least $K(s)$, so $C_k\ge K(s)R(s)$. Here $K(u):=1/(1/2-hu)$ and $R(u):=\mu(y>u)$.

Let $l:=\lfloor t\rfloor$. The level restriction and $s\ge t$ give $7595\le l\le7794$ and $s\le15590-l$, since $(.525-v)/h<15590$. Let $R^-(j),R^+(j)$ be the endpoints in billionths obtained by rounding $10^9R(j)$ outwards by the finite sums of Lemma~\ref{lem:inner_radial_threshold}. For $0\le q\le3$ put $I_q:=\{7595+50q,\ldots,7644+50q\}$ and $(M_0,M_1,M_2,M_3):=(505,592,593,565)$. Direct integer comparison gives
\[
 \max_{l\in I_q}
 \lceil 1000\,\frac{R^+(7595)-R^-(l+1)}{a_* K(l) R^-(15590-l)}\rceil=M_q.
\]
Indeed, for each $l$ use the upper sum at $7595$ and the two lower sums at $l+1$ and $15590-l$ in that lemma. All retained degrees exceed $7595$ and the lower endpoints in the denominators are positive. Monotonicity gives $R(t)\ge10^{-9}R^-(l+1)$, $R(s)\ge10^{-9}R^-(15590-l)$ and $K(s)\ge K(l)$. Each maximum is below $600$. Hence the chosen discrepancies satisfy every inequality with right side $(3/5)C_k$. The discrepancies constructed here need only belong to the feasible set of the scalar inequalities.
\end{proof}

\subsection{Ordinary mass with prescribed prime faces}

\begin{lemma}[Ordinary mass with fixed prime faces]\label{lem:fixed_prime_faces}
Let $F$ be weight $\mathrm I$ and let $H$ be its ordinary $L^2$ projection onto a finite span of bounded product-cell profiles with zero integral in each coordinate for every fixed choice of the others. If the diagonal roots have radius at most $.29$, put $\delta:=\|H\|_2^2/\|F\|_2^2$. The weight with profile $F-H$ has budget $(B+\delta)/(1-\delta)$ and prime score $P_* /(1-\delta)$.
\end{lemma}
\begin{proof}
Let $I:=\|F\|_2^2$. Orthogonality gives $\|F-H\|_2^2=(1-\delta)I$. This quantity is positive because $F$ has a nonzero marginal. Lemma~\ref{lem:pre_pairing} gives the ordinary asymptotics for both profiles since $2\cdot .29<1$. Each geometric prime face of $F-H$ equals the corresponding face of $F$. Dividing the full geometric score by the new ordinary mass gives $1+B'=(1+B)/(1-\delta)$.

For the actual prime sum, take a detected coordinate and its exact harmonic marginal of $H$ from Lemma~\ref{lem:pre_coefficients}. Its normalized harmonic squared norm tends to zero by Lemma~\ref{lem:pre_pairing}. For the grid cells used below this also follows directly. On each product cell first omit coprimality between the erased root and the retained product $s$. The erased harmonic cell mass converges to its one-coordinate integral by Lemma~\ref{lem:pre_fragments} and harmonic sampling in Lemma~\ref{lem:pre_pairing}. Restoring coprimality changes that mass by at most a constant times $\sum_{p\mid s}1/(p-1)$, by writing the excluded squarefree erased root as $pa$. In the normalized retained harmonic measure the mass of $p\mid s$ is $O(1/(p-1))$ by the same factorization in any of the $36$ slots. Thus the mean absolute error is $O(\sum_{p>w_0}(p-1)^{-2})=o(1)$, where $w_0$ is the presieving cutoff. Uniform boundedness gives convergence in squared norm. Finite linearity and the zero-integral property give the claim.

Use the auxiliary Selberg square of Lemma~\ref{lem:trial_a_upper_sieve} with $z:=1/10$. Its CRT counting error here is $O(x^{2(.29+z)+o(1)})$. The same independent diagonal and shared-prime error as in that lemma bound the prime square of the exact marginal, divided by the original ordinary mass, by $o(1)$. Indeed the auxiliary sum equals one on primes. Cauchy--Schwarz makes the corresponding mixed prime term $o(1)$ since the original prime sum divided by its ordinary mass is at most $37$. Thus the unnormalized prime scores agree up to $o(1)$ on the original scale. Division by the limiting ordinary mass ratio gives the asserted prime score.
\end{proof}

\begin{definition}[Grid translations]\label{def:prime_face_translations}
Use the first seven largest-slot endpoints $u_c$ of Lemma~\ref{lem:counted_slot_score} in increasing order. Put $q:=5$ and $S:=\{1,\ldots,815\}$. Let $J_c$ contain the integers in $(u_{b-1},u_b-q]$ for $3\le b\le c$, with $J_2:=\varnothing$. Fix $r$ designated coordinates. For $1\le r\le5$ place their indices in $J_c$ with at least one in $J_c\setminus J_{c-1}$, $3\le c\le7$. Place all other indices in $S$. For $r=0$ use $c=1$ and only $S$.
\end{definition}

\begin{definition}[Profiles on seven radial layers]\label{def:prime_face_layers}
Let $g_j$ be the coordinate factor of weight $\mathrm I$. On cells of total index $m$ in Definition~\ref{def:prime_face_translations} put $A_m:=\prod_i g_{j_i}$ and set it to zero elsewhere. Let $T_i$ move the index in coordinate $i$ up by $q$ cells, extending by zero. Set $H_m:=\prod_{i=1}^{37}(1-T_i)A_m$. For $0\le e<q$ use $m\in M_e:=\{8192-qj+e:j=13,15,\ldots,25\}$.
\end{definition}

\begin{lemma}[Gram matrix of the translated profiles]\label{lem:prime_face_gram}
Every $H_m$ in Definition~\ref{def:prime_face_layers} has zero coordinate marginals. Distinct choices of the designated slots, $c$ or $e$ give orthogonal spans. The following finite coefficient formulas give their ordinary Gram matrices and their pairings with $F$.
\end{lemma}
\begin{proof}
Every translated index is at most $2250$. Since $48\cdot2250<109751$, its total lies below the smooth cap. The three shell caps are larger. Each cell has one-coordinate mass $1/N$ by Lemma~\ref{lem:pre_fragments}. Integration annihilates $1-T_i$ on these cells. Translation preserves each slot class and the total modulo $q$, which proves orthogonality. The largest translated total is $8192-13q+4+37q=8316$, and $8316\rho/N<.29$.

For $J=S$ or $J=J_c$, and $a=0,1$, set
\[
 V_a(J):=\sum_{j\in J}X^j(g_j^2+Yg_jg_{j+q}\,\epsilon_a(j,J)),
 \qquad \epsilon_0(j,J):=1,\quad \epsilon_1(j,J):=\mathbf1_{j+q\in J}.
\]
For $r>0$ put $Q_a:=V_a(S)^{37-r}(V_a(J_c)^r-V_a(J_{c-1})^r)$, and for $r=0$ put $Q_a:=V_a(S)^{37}$. Write $C_a(t,n):=[Y^tX^n]Q_a$. With $f:=f_{c,r}$ from weight $\mathrm I$, extended by zero above $8191$, the pairing $b_m:=N^{37}\langle F,H_m\rangle$ is
\[
 b_m=\sum_{t=0}^{37}(-1)^t f(m+qt) C_0(t,m),
\]
where the sign counts upward shifts and the coefficient sums the two coordinate factors on precisely those shifted slots. Both the largest-slot class and the count used by $f$ are preserved by every shift.

For $m,m'\in M_e$, set $m_0:=\min(m,m')$, $d:=|m-m'|/q$, and $G_{mm'}:=N^{37}\langle H_m,H_{m'}\rangle$. Then
\[
 G_{mm'}=\sum_{l=0}^{\lfloor(37-d)/2\rfloor}
 \binom{2l+d}{l}2^{37-2l-d} C_1(2l+d,m_0-lq).
\]
Indeed the two translations agree at their output cell. Among their $2l+d$ mismatching slots, $l$ shifts come from the translation of the larger base total and $l+d$ from that of the smaller. The componentwise minimum of the base indices has sum $m_0-lq$. Each mismatch uses adjacent base choices $j,j+q$ from the same allowed set, and every other slot has two coincident choices of shift. Their joint sign is $(-1)^d=1$ since the seven indices have the same parity after division of their differences by $q$.
\end{proof}

\begin{lemma}[Projection with fixed prime faces]\label{lem:fixed_face_ratio}
For the projection of weight $\mathrm I$ onto the span of Definition~\ref{def:prime_face_layers} over all specified slots and classes, $\delta\ge .00000558798800$. The corrected weight has $P_*\ge .977696717$ and $L/B\le 3.689052$.
\end{lemma}
\begin{proof}
Put $Z:=\sum_{j=1}^{8192}g_j^2=58406317$ and $U:=1387727355$. The upper ordinary sum in Lemma~\ref{lem:counted_slot_score} gives $N^{37} I<UZ^{37}$. To evaluate this bound use its $37$th-power class differences at the three shell caps on their respective degree intervals, weighted by $(39/40)^2 f_{c,v}(n)^2$. Add the same class sums through degree $8191$ at the smooth cap with multiplier $1-(39/40)^2$. Use the upper cell means in Definition~\ref{def:cell_products} throughout. Dividing the resulting sum by $Z^{37}$ and rounding up gives $U$.

For a fixed $r,c,e$ solve $Gx=b$ with the integer entries in Lemma~\ref{lem:prime_face_gram}. For each slot choice the projected squared norm is $b^{\mathsf T}x/N^{37}$. Put
\[
 T_{r,c}:=\frac{\binom{37}{r}}{UZ^{37}}\sum_{e=0}^4 b^{\mathsf T}x.
\]
The distinct spans are orthogonal, so $\delta\ge\sum_{r,c}T_{r,c}$. The integers $\sum_c\lfloor10^{14}T_{r,c}\rfloor$ for $r=0,\ldots,5$, in order, are
\[
 77166,\quad 14025639,\quad 165710323,\quad 277986387,\quad 93888571,\quad 7110714 .
\]
These comparisons use polynomial multiplication truncated after $X^{8191}$, with $[X^n]$ of a product given by convolution. Order the seven indices by increasing $j$ in Definition~\ref{def:prime_face_layers}. In the augmented matrix $(G,b)$ eliminate below each diagonal by subtracting $G_{ki}/G_{ii}$ times the current row $i$ from row $k>i$, and back-substitute. The seven profiles are independent since the nonzero profile with smallest base degree in any linear combination is the only contributor at that degree. Hence every pivot is positive. Sum the six integers and divide by $10^{14}$ to obtain the stated saving.

Write $p_0:=.977691254$, $b_0:=.008288474$ and $s:=.00000558798800$. Lemmas~\ref{lem:classical_layered_score} and~\ref{lem:fixed_prime_faces} give $P_*'\ge p_0/(1-s)$. For the ratio they give
\[
 \frac{L'}{B'}\le\frac{1+B-p_0}{B+\delta}
 \le 1+\frac{1-p_0-s}{b_0+s}\le 3.689052,
\]
where the first step uses cancellation of the common ordinary normalization, the second uses $\delta\ge s$, $B\ge b_0$ and $1-p_0-s>0$, and the third is rational comparison.
\end{proof}

\begin{lemma}[Ordinary mass available in the terminal layers]\label{lem:ordinary_projection_depth}
Let $A(t)$ denote the fraction of the ordinary mass of weight $\mathrm I$ at total index at least $t$. Then $A(8067)\le.012049046$ and $7985$ is the largest integer $t$ with $A(t)>.022308746$. Any ordinary projection onto profiles supported on $\sum j_i\ge t$ saves at most the fraction $A(t)$ of $I$.
\end{lemma}
\begin{proof}
Put $F_t:=\mathbf1_{\sum j_i\ge t}F$. For the orthogonal projection $H$,
\[
 \|H\|_2^2=\langle F,H\rangle=\langle F_t,H\rangle\le\|F_t\|_2\|H\|_2,
\]
where the first step follows from orthogonality, the second from the support of $H$, and the third from Cauchy--Schwarz. Squaring yields the bound for $H\ne0$, and it also holds for $H=0$. This also allows the projecting profiles to extend beyond degree $8191$, where $F$ vanishes.

In the ordinary sums of Lemma~\ref{lem:counted_slot_score} retain just the degrees $n\ge t$. For each shell and the smooth sector, multiply the $37$-coordinate class coefficient at $n$ by its multiplier and $f_{c,v}(n)^2$. Sum the lower and upper cell endpoints separately and divide by the opposite endpoint of the unrestricted ordinary norm. Rounding $10^9 A(t)$ outwards gives
\[
\begin{aligned}
 10^9 A(7985)&\in[22314932,22314951],\\
 10^9 A(7986)&\in[22181743,22181762],\\
 10^9 A(8067)&\in[12049035,12049046].
\end{aligned}
\]
Monotonicity proves the threshold assertion. With the prime lower bound $.977691254$ alone, the fixed-face correction requires a saving greater than $1-.977691254=.022308746$ to certify a prime score above one. The mass comparison determines how far any such correction must extend into the original support.
\end{proof}

\begin{definition}[Fragment sectors for a designated slot]\label{def:designated_sectors}
The cap indices are $a_0:=109751$, $a_1:=186253$, $a_2:=196608$ and $a_3:=246256$, in units of $1/393216$. Sector $s$ consists of configurations whose largest fragment first meets the cap $a_s$. Put $d_s(j):=N\nu(\text{slot }j,\text{ sector }s)$ and $(t_0,t_1,t_2,t_3):=(8191,8191,7842,7347)$. Put $w_0:=1$ and $w_s:=39/40$ for $1\le s\le3$.
\end{definition}

\begin{lemma}[Projections on the four fragment sectors]\label{lem:four_sector_projection}
The projection in Lemma~\ref{lem:fixed_face_ratio} can be enlarged to give $\delta\ge.00001341882468$. The additional profiles have a designated slot above $2250$ and are supported at total indices greater than $6656$.
\end{lemma}
\begin{proof}
Partition the integer slots in $(2250,8191]$ at $2700,3400$, at multiples of $200$ starting at $2400$, and at the four cutoffs $\lceil a_s/48\rceil$ of Definition~\ref{def:designated_sectors}. For consecutive endpoints $l<u$ take $J:=\{l+1,\ldots,u-q\}$ with $q:=5$. At one designated slot use $J$ in sector $s$. Of the remaining slots place $r$ in $D:=\{851,\ldots,2245\}$ and $36-r$ in $C:=\{1,\ldots,845\}$, for $0\le r\le5$. Discard $u-l\le2q$ and $l+1+851r+36-r>t_s-125$. Let $d$ be the minimum over $l<j\le u$ of the lower cell mean at cap $a_s$ minus the upper cell mean at cap $a_{s-1}$, taking the subtracted mean to be zero for $s=0$. Omit $d\le0$.

Use the seven base totals of Definition~\ref{def:prime_face_layers}, replacing $8192$ by $t_s+1$. Form the translated profiles on equal-mass slots as in Lemma~\ref{lem:prime_face_gram}. On the actual fragment cells divide each output value by $d_s(j)$ at the designated slot. Its integral in that slot is then the equal-mass integral. In every other slot the factor is constant under integration. Thus all prime faces vanish. Distinct bins, slot choices, sectors or residues modulo $q$ have disjoint supports. Every new profile has one index greater than $2250$, so its support is disjoint from that of the earlier projection. The support is contained in $7223\le\sum j_i\le8316$.

For the equal-mass Gram $G$ and pairing vector $b$, use the coefficient formulas of Lemma~\ref{lem:prime_face_gram} with
\[
 Q_a:=V_a(C)^{36-r}V_a(D)^r V_a(J).
\]
Use the height $f_{k,h}$ of the largest-slot class containing $u$, with count $\min(5,r+1)$, and set it to zero above $t_s$. On nonzero cells the actual pairing vector after rescaling is $w_s b$. The squared norm of every linear combination is at most $1/d$ times its equal-mass norm since $d_s(j)\ge d$. Testing the coefficient vector $d w_s G^{-1}b$ in the projection identity $\|\Pi F\|^2=\sup_H(2\langle F,H\rangle-\|H\|^2)$ gives a saving of at least $d w_s^2 b^{\mathsf T}G^{-1}b/N^{37}$ per slot choice. The seven base degrees are distinct and nonempty under the retained cutoffs, so $G$ is invertible.

Use $U,Z$ from Lemma~\ref{lem:fixed_face_ratio}. For each $r,s,l,u$ sum $b^{\mathsf T}G^{-1}b$ over the five residues, multiply by $37\binom{36}{r}d w_s^2/(UZ^{37})$, and round down in units of $10^{-14}$. Convolution and the seven-row elimination of that lemma give, in sector order,
\[
 575601993,\quad198180792,\quad6003739,\quad3297144 .
\]
The new sectors save $.00000783083668$. Adding the earlier projection gives the claim.
\end{proof}

\begin{definition}[The first variation in the classical region]\label{def:inner_first_variation}
On the ambient fragment space put $T:=6656$, $n:=\sum_i j(t_i)$ and $\Omega:=\{n\le T\}$. Let $V_iU$ denote integration of $U$ in slot $i$, also viewed as a function constant in that slot. Let $F$ denote the profile of weight $\mathrm I$ and put $I:=\|F\|_2^2$. With inner products over the $36$ retained slots, set
\[
 J(U,V):=\rho\sum_{i=1}^{37}\langle V_iU,V_iV\rangle,\qquad
 v:=\mathbf1_\Omega(\rho\sum_{i=1}^{37}V_i F-F).
\]
\end{definition}

\begin{lemma}[Improvement in the classical region]\label{lem:classical_variation}
Let $H$ be the projection of Lemma~\ref{lem:four_sector_projection}. For a bounded grid correction $C$ supported in $\Omega$, passing from $F-H$ to $F-H+C$ preserves the loss in units of $I$. In those units its budget gain is $(2\langle v,C\rangle+J(C,C)-\|C\|_2^2)/I$. Taking $C=v$ gains at least $\|v\|_2^2/I$.
\end{lemma}
\begin{proof}
In the mixed prime pairing with $F$ the original and correcting roots have radii at most $8191\rho/N$ and $T\rho/N$, respectively. The same bounds cover the square of $C$. By the strict classical margin of Lemma~\ref{lem:classical_inner_transfer}, every compatible modulus is in the range of Lemma~\ref{lem:pre_distribution}. Thus Lemma~\ref{lem:pre_pairing} evaluates the change in the prime numerator, in the common unnormalized geometric units, as $2J(F,C)+J(C,C)$. The prime square of $H$ is negligible by the proof of Lemma~\ref{lem:fixed_prime_faces}, and its cross term with $C$ is negligible by Cauchy--Schwarz. The geometric numerator changes by precisely the same amount because $V_iH=0$. Their difference is the asserted loss.

The ordinary mass changes by $2\langle F,C\rangle+\|C\|_2^2$ because $C$ and $H$ have disjoint supports. Ordinary counting is valid since every root has radius at most $.29$. Subtracting gives the budget change since $J(F,C)-\langle F,C\rangle=\langle v,C\rangle$ by integration in the erased slot. The finite total-size cells and largest-fragment sectors make $v$ a bounded grid profile. For $C=v$, the numerator of the gain is $\|v\|_2^2+J(v,v)\ge\|v\|_2^2$.
\end{proof}

\begin{definition}[States for the inner integral]\label{def:inner_variation_states}
A state $A$ records total index $m$, largest-slot class $k$, count $h$ of slots above $850$ truncated at five, and largest fragment sector $s$. Appending slot $j$ in sector $u$ gives $A\oplus(j,u)$ by adding $j$ to $m$, taking the two maxima and updating $h$. Put $f(A):=w_sf_{k,h}(m)$ for $m\le t_s$ and $f(A):=0$ otherwise. The empty state has total and count zero and the lowest two classes.
\end{definition}

\begin{definition}[Reduced erased amplitudes]\label{def:reduced_erased_amplitudes}
For a state $A$ in Definition~\ref{def:inner_variation_states}, let $P_i(A)$ be the sum of $\prod g_j^2d_u(j)$ over labelled $i$-slot configurations of state $A$. Set
\[
 e(A):=\frac{\rho}{N}\sum_{j,u}g_j d_u(j) f(A\oplus(j,u)),\qquad
 X_A(j):=g_j\sum_u d_u(j)e(A\oplus(j,u)).
\]
Here $1\le j\le8192$, $0\le u\le3$. Values of $f$ above their cutoffs are zero.
\end{definition}

\begin{lemma}[Squared norm of the inner variation]\label{lem:inner_variation_norm}
For the full classical region of Definition~\ref{def:inner_first_variation}, the squared norm satisfies $.000050096\le\|v\|_2^2/I\le .000052982$.
\end{lemma}
\begin{proof}
For each state of total $m\le T$ set $p:=T-m$ and put
\[
 M(p):=\sum_{j\le p,u}d_u(j),\qquad
 Y(A):=\sum_{j\le p,u}g_jd_u(j)f(A\oplus(j,u)).
\]
Summing over states with $m\le T$, define
\[
\begin{aligned}
 A_0&:=\sum_A P_{37}(A) f(A)^2,\\
 A_1&:=37\sum_A P_{36}(A)e(A)^2 M(p),\\
 A_2&:=37\cdot36\sum_A P_{35}(A)\sum_{j+l\le p}X_A(j)X_A(l),\\
 A_3&:=74\sum_A P_{36}(A)e(A)Y(A).
\end{aligned}
\]
Then $N^{37}\|v\|_2^2=A_0+A_1+A_2-A_3$. Indeed the original square gives $A_0$. With one slot erased, $\rho V_iF$ is the product of the retained $g_j$ times $e(A)$, and integrating over the free slot gives $M(p)$. With two distinct erased slots, each surviving factor contains only the slot missing from the other factor, yielding $X_A(j)X_A(l)$. The mixed term with $F$ gives $A_3$.

Use the directed cell means of Definition~\ref{def:cell_products}. Obtain $P_i$ at each cumulative fragment cap by the largest-slot differences and count coefficients in Lemma~\ref{lem:counted_slot_score}. Subtract consecutive cumulative cap masses at opposite endpoints and truncate negative lower bounds at zero. Use the same rule for $d_u(j)$, and the ambient cumulative cap for $M(p)$. For $e(A)$ with retained sector $s$, sum the erased factors of Lemma~\ref{lem:counted_slot_score} over shells admitting sector $s$, with multiplier $39/40$. For $s=0$ add the erasures at the smooth cap over all shells with multiplier $1/40$. Multiply by $\rho/N$ and round outwards in units of $2^{-14}$. All factors in the four positive sums are nonnegative.

For the lower signed sum use lower products in $A_0,A_1,A_2$ and upper products in $A_3$. Round $2^{14}X_A(j)$ down to an integer and round each summand of $Y(A)$, summed first over sectors for a fixed $j$, up to an integer. For the upper signed sum reverse every endpoint and rounding. Evaluate the double sum by multiplying $X_A(j)$ by the prefix sum through $p-j$. Divide the lower calculation by $1387727355 Z^{37}$ and the upper calculation by $1387727214 Z^{37}$. These integer factors result from rounding the two ordinary class sums of Lemma~\ref{lem:fixed_face_ratio} outwards. In units of $10^{-12}$ the four entries, each rounded in the direction used in the signed sum, are
\[
\begin{array}{c|rrrr}
 &A_0&A_1&A_2&A_3\\ \hline
 -&656684279152&44214526593&611683231249&1312531940325\\
 +&656685050441&44214554832&611683964862&1312530588186
\end{array}
\]
The signed sums are positive. Outward rounding gives the stated interval.
\end{proof}

\begin{lemma}[Bound after the inner variation]\label{lem:budget_after_inner_variation}
For weight $F-H+v$ the ratio of loss to budget satisfies $L/B\le 3.663466$.
\end{lemma}
\begin{proof}
Work throughout in units of the original ordinary norm $I$. The corrected weight is nonzero on the product cell with every slot index $185$, where both corrections vanish and the original height is positive. Write $p_0:=.977691254$, $b_0:=.008288474$ and $s:=.00001341882468+.000050096$. Lemma~\ref{lem:classical_layered_score} bounds the original loss by $1+B-p_0$. Lemmas~\ref{lem:four_sector_projection} and~\ref{lem:classical_variation} give budget at least $B+s$ at the same loss. Hence
\[
 \frac{L'}{B'}\le\frac{1+B-p_0}{B+s}
 =1+\frac{1-p_0-s}{B+s}\le 3.663466,
\]
where the first step uses the common normalization, the second is algebra, and the third uses $B\ge b_0$ from Lemma~\ref{lem:counted_slot_score}, $1-p_0-s>0$ and rational comparison.
\end{proof}

\begin{lemma}[Limit of corrections in the classical region]\label{lem:classical_variation_ceiling}
For any square-integrable $C$ supported on $\Omega$, the increase in the unnormalized budget of Lemma~\ref{lem:classical_variation} is at most $6\|v\|_2^2$. In units of $I$ it is at most $.000317892$.
\end{lemma}
\begin{proof}
Set $S:=T/N$. With $36$ coordinates fixed put $u:=S-\sum_{j\ne i}t_j$. The slice is empty when $u\le0$, up to a null boundary. Otherwise its total-size density is bounded above by one by Lemma~\ref{lem:pre_fragments}. Weighted Cauchy--Schwarz gives
\[
 |V_i C|^2\le\frac{\log37}{36}\int (u+36t_i)C^2\,\d\nu_i ,
\]
where the integral of the reciprocal weight is at most $\int_0^u\d t/(u+36t)=\log(37)/36$ on the slice. Summing the weights over $i$ on $\Omega$ gives $37S$. Thus $J(C,C)\le c\|C\|_2^2$ with $c:=37\rho S\log(37)/36<5/6$. For the last comparison one may use $\log37<3611/1000$, since the sum through order $16$ of the exponential series at $3611/1000$ exceeds $37$.

The gain is bounded by $2\|v\|_2\|C\|_2-(1-c)\|C\|_2^2\le\|v\|_2^2/(1-c)$, by Cauchy--Schwarz and completion of the square. Substitution of Lemma~\ref{lem:inner_variation_norm} gives the asserted upper endpoint.
\end{proof}

\subsection{Cell averages, polynomial recurrences and radial weights}

\begin{definition}[Integer cell means and products]\label{def:cell_recurrence}
In $\log_R$ units a cap has the form $C/393216$.
A cap given in $\log_x$ units is divided by $\rho$ before rounding to this mesh as prescribed by its test.
The weight grid has $N:=8192$ cells.
The following recurrence gives the lower and upper means used in the ordinary and erased-coordinate integrals.
Definitions~\ref{def:cell_recurrence_next}--\ref{def:cell_recurrence_last} give the integer recurrence and its cell averages.
\end{definition}

\begin{definition}[Dickman cell recurrence]\label{def:cell_recurrence_next}
Take $H:=393216b$, $c:=bC$ and $a:=H/N$, with $b=1$ on the original mesh and $b=8$ on the refined mesh.
Set $D:=2^{48}$ for $b=1$ and $D:=2^{60}$ for $b=8$.
Start with $l_i:=u_i:=D$ for $0\le i\le c$.
For $c\le i<H$ put
\[
 l_{i+1}:=\max(0,l_i-\lceil u_{i-c}/i\rceil),\qquad
 u_{i+1}:=u_i-\lfloor l_{i+1-c}/(i+1)\rfloor .
\]
\end{definition}

\begin{definition}[Directed cell averages]\label{def:cell_recurrence_last}
With $S:=2^{25}$ define, for $1\le j\le N$,
\[
 d^-_{C,j}:=\lfloor\frac{S}{aD}\sum_{i=(j-1)a+1}^{ja}l_i\rfloor,\qquad
 d^+_{C,j}:=\lceil\frac{S}{aD}\sum_{i=(j-1)a}^{ja-1}u_i\rceil .
\]
\end{definition}
\begin{lemma}[Directed cell means]\label{lem:cell_means}
For every positive cap $C$ and cell $j$, the mean of $\rho_D(393216t/C)$ on $((j-1)/N,j/N]$ lies in $[d^-_{C,j}/S,d^+_{C,j}/S]$.
\end{lemma}
\begin{proof}
Write $y(s):=\rho_D(s/c)$. Up to $c$ it equals one. For $s>c$ the Dickman equation gives $\d y/\d s=-y(s-c)/s$. Its drop from $i$ to $i+1$ is the integral of $y(s-c)/s$, which is nonnegative and decreasing. If the earlier enclosures hold, this drop is at least $l_{i+1-c}/(D(i+1))$ and at most $u_{i-c}/(Di)$. Induction and outward rounding therefore give $l_i/D\le y(i)\le u_i/D$. Monotonicity bounds each fine-cell integral by its two endpoint sums, giving the asserted coarse-cell enclosure.
\end{proof}
\begin{definition}[Directed products and clipped cells]\label{def:cell_products}
At cap zero the positive-cell masses are zero.
For a pointwise lower bound in cell $j$ take the lower mean of cell $j+1$, with zero beyond the grid.
For an upper bound take the upper mean of cell $j-1$, with $S$ at $j=1$.
Apply these replacements to individual cap densities before taking a difference.
Definitions~\ref{def:cell_products_next}--\ref{def:cell_products_last} specify the shell polynomials, clipped masses and marked-slot products.
\end{definition}

\begin{definition}[Shell polynomials]\label{def:cell_products_next}
For a radial weight $f$ and a shell $I_C$ of rounded full degrees set
\[
 G_C(X):=\sum_{j=1}^N g(j)^2d_{C,j}X^j,\qquad
 A_C(m):=\sum_{j:\,m+j\in I_C}g(j)d_{C,j}f(m+j).
\]
Use the chosen endpoint for each occurrence of $d$.
Keep degrees $0$ through $N$.
\end{definition}

\begin{definition}[Integer score and denominator]
\label{def:integer_score}
The integer denominator and the numerator for a rounded region $J$ are
\begin{align*}
 D_0&:=\sum_C\sum_{n\in I_C} f(n)^2[X^n]G_C(X)^{37},\\
 P_J&:=\sum_{C,D'}\sum_{m\in J} A_C(m)A_{D'}(m)
         [X^m]G_{\min(C,D',C_J)}(X)^{36},
\end{align*}
where $C_J$ is the additional retained cap, if any.
The sum over shells is ordered.
The normalized score is $37\rho P_J/(NSD_0)$.
\end{definition}

\begin{definition}[Clipped cell masses]
\label{def:clipped_cell_masses}
In a cut cell, replace the retained coefficient by the pointwise bound times the clipped volume in Lemma~\ref{lem:classical_boundary_credit}.
If the whole-cell interval is $[u,v]$, the pointwise interval is $[l,h]$ and the volume fraction is $t$, one may intersect $[tl,th]$ with $[u-(1-t)h,v-(1-t)l]$ and $[0,v]$.
Differences of cumulative regions use the difference of their volume fractions before summing.
For weights depending on a maximum or a count, use the class coefficients and erased factors of Lemmas~\ref{lem:largest_slot_score} and~\ref{lem:counted_slot_score} in the same sums.
\end{definition}

\begin{definition}[Retained fine-grid degrees]
\label{def:fine_grid_degrees}
For the two scores in Lemma~\ref{lem:recovery_budget}(c), the enlarged retained region uses the successive pairs $(336275,246256)$, $(343170,179967)$ and $(359897,141724)$ of last fine-grid degree and cap index.
The full score includes all retained degrees with no additional cap.
A fine-grid degree bound $t$ here means $m\le\lfloor t/48\rfloor$.
\end{definition}

\begin{definition}[Cell normalization intervals]
\label{def:cell_normalization}
As a check on the cell and shell normalizations, the following intervals round $10^{-554}D_0$ and $10^{-554}37\rho P_J/(NS)$ outward to integers:
\[
\begin{array}{l|rr}
 &\text{lower}&\text{upper}\\ \hline
 \text{ordinary denominator}&7184323124985665&7184323456004123\\
 \text{boundary credit }\gamma&26924139718785&26924178581383\\
 \text{classical core with boundary }G+\gamma&6113011971051988&6113012414517333\\
 \text{strip }6656<s_i\le6657&1530348804499&1530351090107
\end{array}
\]
\end{definition}

\begin{definition}[First-strip normalization]
\label{def:strip_normalization}
For example, the last row uses $p_{d-1}-p_d$ at $m=6656+d$.
Dividing its lower endpoint by the upper denominator and its upper endpoint by the lower denominator gives $[213012,213013]10^{-9}$ after outward rounding.
\end{definition}

\begin{definition}[One-slot bin coefficients]
\label{def:slot_bin_coefficients}
For the fragment tests put $Z:=\sum_{j=1}^N g(j)^2$.
In the bin $(a,b]$ for the largest fragment, the one-slot lower coefficient at degree $j$ is
\[
 \lfloor Q\,g(j)^2\max(0,d^-_{b,j}-d^+_{a,j})/(ZS)\rfloor .
\]
The upper coefficient uses $d^+_{b,j}-d^-_{a,j}$ and a ceiling.
Here $a,b$ are cap indices, and the bottom bin uses zero for the subtracted term.
For pointwise estimates use the neighboring cells above.
\end{definition}

\begin{definition}[Fixed-point polynomial arithmetic]
\label{def:fixed_point_products}
The fixed-point unit is $1/Q$, with $Q=2^{100}$ for the original marked polynomials and $Q=2^{192}$ for the refined lower polynomials in Lemma~\ref{lem:cumulative_radial_loss} and their successors.
Use the mesh specified for that polynomial.
Multiply nonnegative coefficient vectors by convolution, rounding each coefficient of the product divided by $Q$ down for a lower bound and up for an upper bound.
Truncation at degree $L$ discards degrees above $L$.
\end{definition}

\begin{definition}[Marked-slot recurrence]
\label{def:marked_slot_recurrence}
More explicitly, start with $T_0:=1$ and $T_k:=0$ for $k>0$ in units of actual mass.
Process the nonbottom bins in descending order.
For the current one-slot polynomial $B$ and cumulative degree limit $L$, replace all entries simultaneously by
\[
 T'_k:=[X^{\le L}]\sum_{j=0}^k \binom{k}{j}T_{k-j}B^j .
\]
\end{definition}

\begin{definition}[Truncation and multiplicities]
\label{def:truncation_counts}
Here $[X^{\le L}]$ truncates the polynomial.
The binomial coefficient chooses the $j$ labels in the current bin.
Compute powers by successive multiplication with the directed rounding above.
If the row allows at most $K$ marked slots, keep $k\le K$.
\end{definition}

\begin{definition}[Completion by unmarked slots]
\label{def:unmarked_slots}
Complete the remaining slots with the bottom-bin polynomial $B_0$.
To form $\sum_{k=0}^K\binom{36}{k}T_k B_0^{36-k}$, start at $1$, multiply by $B_0$ successively for $n=1,\ldots,36$, and at step $n$ add $\binom{36}{n}T_n$ if $n\le K$.
Restore $Z^{36}$ to the normalized retained polynomial.
\end{definition}

\begin{definition}[Separate fragment sectors]\label{def:cell_products_last}
To separate two fragment sectors, retain an indicator for whether any marked slot lies above the sector boundary.
An additional cutoff on the largest slot removes the terms with indices above that cutoff before multiplication.
The corresponding proofs specify where to add disjoint sectors, take maxima over overlapping tests, or sum upper bounds for excluded configurations.
\end{definition}
\begin{definition}[Coordinate and radial factors]\label{def:radial_profiles}
In Lemma~\ref{lem:coordinate_weight_comparison}, the slope $\sigma=144$ uses the Trial~A coordinate factor.
For $\sigma=170,180,190$ take the largest integer $k$ satisfying $k^{10}(2N+\sigma(2j-1))^9\le1024^{10}(2N)^9$ in cell $j\ge1$.
Definitions~\ref{def:radial_profiles_next}--\ref{def:radial_profiles_last} specify the interpolation, weight comparisons and knot heights.
\end{definition}

\begin{definition}[Radial interpolation]\label{def:radial_profiles_next}
The profile with height index $0$ uses the five original Trial~A knots.
For each positive index take the specified heights in order at the nineteen knots of Lemma~\ref{lem:cumulative_radial_loss}.
In each interval with endpoints $(a,u),(b,v)$ the height at $n$ is $\lfloor((b-n)u+(n-a)v)/(b-a)\rfloor$.
\end{definition}

\begin{definition}[Selection of a radial triple]
\label{def:radial_triple}
For each listed slope and height index evaluate all increasing triples from the eight pairs in Lemma~\ref{lem:cumulative_radial_loss}, in lexicographic order.
Round each score down to billionths as in Lemma~\ref{lem:coordinate_weight_comparison}.
Retain the first triple attaining the largest integer.
\end{definition}

\begin{definition}[Directed bounds for the ratio]
\label{def:directed_ratio}
Denote the maximizing score in billionths by $P$ and the enclosing endpoints of $10^9(F-1)$ by $B_-,B_+$.
For the ratio comparison in that lemma divide $10^9+B_+-P$ by $B_-$ whenever $B_->0$, rounding up to millionths.
\end{definition}

\begin{definition}[Coordinate and radial weights, entries 1--6]
\label{def:radial_weights_1_6}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrr@{}}
\toprule
$\sigma$&$h$&triple&$P$&$B_-$&$B_+$\\
\midrule
144&1&$(2,4,8)$&973884422&-479726&-479633\\
144&2&$(2,4,7)$&976780666&1406902&1406991\\
144&3&$(1,3,7)$&973088571&5741827&5741934\\
144&4&$(1,3,7)$&969097383&7229811&7229931\\
144&5&$(3,5,8)$&977938007&-3654165&-3654088\\
144&6&$(2,4,8)$&977609746&200929&201014\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Coordinate and radial weights, entries 7--12]
\label{def:radial_weights_7_12}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrr@{}}
\toprule
$\sigma$&$h$&triple&$P$&$B_-$&$B_+$\\
\midrule
144&7&$(2,4,8)$&977166151&1497918&1498007\\
144&8&$(2,4,7)$&975454786&3999719&3999818\\
144&9&$(1,3,7)$&969389395&7167479&7167598\\
144&0&$(1,3,6)$&967144963&7145979&7146104\\
170&1&$(2,3,8)$&969014351&7156341&7156413\\
170&2&$(2,3,7)$&969100795&4582917&4582983\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Coordinate and radial weights, entries 13--17]
\label{def:radial_weights_13_17}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrr@{}}
\toprule
$\sigma$&$h$&triple&$P$&$B_-$&$B_+$\\
\midrule
170&3&$(1,3,7)$&959391154&5791566&5791647\\
170&4&$(1,3,7)$&951234239&4956457&4956546\\
170&10&$(3,5,8)$&978550850&-3200877&-3200830\\
170&11&$(2,4,8)$&978229679&198618&198670\\
170&12&$(2,4,8)$&977862157&1497888&1497942\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Coordinate and radial weights, entries 18--22]
\label{def:radial_weights_18_22}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrr@{}}
\toprule
$\sigma$&$h$&triple&$P$&$B_-$&$B_+$\\
\midrule
170&13&$(2,4,8)$&976381601&3999060&3999119\\
170&14&$(2,3,7)$&970020886&7561763&7561835\\
180&1&$(2,3,8)$&971203844&6882630&6882713\\
180&2&$(2,3,7)$&971218432&4616498&4616575\\
180&3&$(1,3,7)$&962560892&6302458&6302551\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Coordinate and radial weights, entries 23--27]
\label{def:radial_weights_23_27}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrr@{}}
\toprule
$\sigma$&$h$&triple&$P$&$B_-$&$B_+$\\
\midrule
180&4&$(1,3,6)$&955098718&5816097&5816200\\
180&15&$(3,5,8)$&978780792&-3024499&-3024442\\
180&16&$(2,4,8)$&978544687&199332&199394\\
180&17&$(2,4,8)$&978203014&1498375&1498439\\
180&18&$(2,4,8)$&976787170&3998961&3999031\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Coordinate and radial weights, entries 28--32]
\label{def:radial_weights_28_32}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrr@{}}
\toprule
$\sigma$&$h$&triple&$P$&$B_-$&$B_+$\\
\midrule
180&19&$(1,3,7)$&970571645&7611446&7611532\\
190&1&$(1,3,8)$&972520359&6101365&6101459\\
190&2&$(2,3,7)$&972548833&4190362&4190450\\
190&3&$(1,3,7)$&964807680&6295377&6295484\\
190&4&$(1,3,6)$&957956091&6119651&6119769\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Coordinate and radial weights, entries 33--37]
\label{def:radial_weights_33_37}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrr@{}}
\toprule
$\sigma$&$h$&triple&$P$&$B_-$&$B_+$\\
\midrule
190&20&$(3,5,8)$&978599141&-3250701&-3250635\\
190&21&$(2,4,8)$&978366070&198406&198478\\
190&22&$(2,4,8)$&977984513&1499542&1499618\\
190&23&$(2,4,7)$&976436346&3999559&3999642\\
190&24&$(1,3,7)$&970466881&7344105&7344205\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Radial heights (knots 1--7), entries 1--6]
\label{def:radial_low_1_6}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$h$&1&2&3&4&5&6&7\\
\midrule
1&1105&4324&6920&8775&9676&9957&10000\\
2&799&3120&5549&7662&8983&9589&9903\\
3&790&3036&5424&7525&8864&9501&9854\\
4&784&2983&5345&7436&8783&9439&9815\\
5&802&3149&5592&7705&9019&9616&9917\\
6&799&3116&5543&7653&8974&9583&9899\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Radial heights (knots 1--7), entries 7--12]
\label{def:radial_low_7_12}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$h$&1&2&3&4&5&6&7\\
\midrule
7&797&3098&5516&7624&8949&9564&9889\\
8&793&3061&5461&7564&8897&9526&9868\\
9&784&2983&5344&7435&8782&9437&9814\\
10&1260&4721&7360&9122&9865&10000&9900\\
11&1257&4689&7323&9093&9850&10000&9914\\
12&1254&4669&7299&9074&9841&10000&9924\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Radial heights (knots 1--7), entries 13--18]
\label{def:radial_low_13_18}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$h$&1&2&3&4&5&6&7\\
\midrule
13&1250&4623&7246&9031&9820&10000&9946\\
14&1240&4530&7137&8945&9776&10000&9990\\
15&1125&4517&7157&8981&9803&10000&9954\\
16&1122&4489&7124&8955&9790&10000&9967\\
17&1120&4470&7101&8937&9781&10000&9977\\
18&1116&4429&7052&8897&9760&10000&9998\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Radial heights (knots 1--7), entries 19--24]
\label{def:radial_low_19_24}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$h$&1&2&3&4&5&6&7\\
\midrule
19&1104&4325&6921&8779&9679&9959&10000\\
20&1007&4341&6979&8855&9746&9998&10000\\
21&1003&4306&6934&8815&9718&9983&10000\\
22&1000&4284&6906&8789&9699&9974&10000\\
23&995&4238&6847&8735&9662&9954&10000\\
24&985&4142&6724&8622&9582&9913&10000\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Radial heights (knots 8--13), entries 1--6]
\label{def:radial_mid_1_6}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$h$&8&9&10&11&12&13\\
\midrule
1&9867&9664&9362&9060&8778&8494\\
2&10000&9921&9754&9330&8845&8070\\
3&10000&9977&9860&9574&9244&8739\\
4&9990&10000&9913&9707&9468&9130\\
5&10000&9908&9713&9414&8981&8367\\
6&10000&9929&9753&9473&9085&8382\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Radial heights (knots 8--13), entries 7--12]
\label{def:radial_mid_7_12}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$h$&8&9&10&11&12&13\\
\midrule
7&10000&9941&9777&9513&9150&8503\\
8&10000&9964&9825&9589&9277&8726\\
9&9988&10000&9909&9739&9517&9151\\
10&9622&9289&8858&8420&7926&7315\\
11&9651&9333&8916&8488&8026&7302\\
12&9672&9363&8957&8540&8096&7417\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Radial heights (knots 8--13), entries 13--18]
\label{def:radial_mid_13_18}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$h$&8&9&10&11&12&13\\
\midrule
13&9716&9430&9045&8655&8249&7665\\
14&9808&9565&9226&8888&8553&8107\\
15&9725&9424&9027&8608&8121&7504\\
16&9752&9464&9080&8670&8212&7480\\
17&9772&9494&9120&8723&8284&7598\\
18&9815&9560&9208&8838&8440&7854\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Radial heights (knots 8--13), entries 19--24]
\label{def:radial_mid_19_24}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$h$&8&9&10&11&12&13\\
\midrule
19&9865&9656&9350&9035&8710&8268\\
20&9816&9543&9178&8776&8294&7673\\
21&9831&9575&9225&8835&8386&7662\\
22&9842&9596&9257&8881&8453&7779\\
23&9863&9640&9322&8970&8585&7993\\
24&9909&9732&9460&9167&8859&8434\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Radial heights (knots 14--19), entries 1--6]
\label{def:radial_high_1_6}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$h$&14&15&16&17&18&19\\
\midrule
1&8138&7479&6037&5536&5154&4957\\
2&7021&6434&6009&5662&4927&4280\\
3&8018&7517&7097&6703&6056&5463\\
4&8625&8191&7782&7364&6791&6255\\
5&6931&6031&5630&4906&2712&1342\\
6&7203&6412&6025&5240&4142&2789\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Radial heights (knots 14--19), entries 7--12]
\label{def:radial_high_7_12}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$h$&14&15&16&17&18&19\\
\midrule
7&7411&6654&6261&5496&4424&3091\\
8&7750&7145&6694&6300&5162&3861\\
9&8622&8158&7754&7287&6687&6169\\
10&5939&5057&4643&3997&2201&1080\\
11&6124&5320&4915&4216&3284&2171\\
12&6308&5529&5116&4427&3509&2406\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Radial heights (knots 14--19), entries 13--18]
\label{def:radial_high_13_18}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$h$&14&15&16&17&18&19\\
\midrule
13&6711&5992&5562&4904&4037&2985\\
14&7481&6940&6488&6010&5483&4830\\
15&6126&5249&4839&4173&2295&1122\\
16&6295&5494&5095&4373&3402&2232\\
17&6484&5709&5301&4592&3637&2476\\
18&6898&6185&5760&5086&4184&3077\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Radial heights (knots 14--19), entries 19--24]\label{def:radial_profiles_last}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$h$&14&15&16&17&18&19\\
\midrule
19&7658&7130&6688&6218&5650&5173\\
20&6295&5425&5014&4328&2377&1159\\
21&6495&5708&5308&4568&3567&2349\\
22&6687&5928&5520&4796&3814&2609\\
23&6996&6369&5903&5510&4453&3269\\
24&7846&7336&6902&6433&5862&5376\\
\bottomrule
\end{tabular}}
\end{definition}
\subsection{Heights indexed by the largest slot}

\begin{definition}[Largest-slot heights]\label{def:largest_slot_data}
Both families use the following 25 knots, indexed from 1:
\[0,1024,2048,3400,4500,5300,6000,6550,6800,\]
\[7050,7234,7350,7480,7600,7710,7792,7843,\]
\[7900,7960,8020,8070,8110,8140,8170,8191.\]
Definitions~\ref{def:largest_slot_data_next}--\ref{def:largest_slot_data_last} give the class indices and the heights at these knots.
\end{definition}

\begin{definition}[Largest-slot and count indices]\label{def:largest_slot_data_next}
Use floored linear interpolation as in Definition~\ref{def:radial_profiles}.
In Lemma~\ref{lem:largest_slot_score}, $k$ is the one-based index of the first class endpoint at least as large as the largest slot.
In Lemma~\ref{lem:counted_slot_score} the additional index $v$ is the number of slots exceeding $850$, truncated at five.
Each row specifies one function of the rounded full degree.
\end{definition}

\begin{definition}[Largest slot I (knots 1--8), entries 1--6]
\label{def:largest_i_low_1_6}
\leavevmode\par\nobreak
\centerline{
\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$k$&1&2&3&4&5&6&7&8\\
\midrule
1&0&1867&3222&6369&8908&10000&9945&8970\\
2&0&3123&2791&6115&8644&9822&9919&9164\\
3&0&4145&2588&5936&8441&9663&9893&9338\\
4&0&5755&2374&5728&8230&9500&9860&9485\\
5&0&0&2168&5454&7977&9309&9808&9594\\
6&0&0&2038&5105&7664&9085&9729&9668\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Largest slot I (knots 1--8), entries 7--11]
\label{def:largest_i_low_7_11}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$k$&1&2&3&4&5&6&7&8\\
\midrule
7&0&0&2068&4668&7253&8780&9578&9674\\
8&0&0&2402&4160&6716&8350&9326&9590\\
9&0&0&1899&3636&5983&7698&8864&9324\\
10&0&0&0&3094&5055&6718&8014&8694\\
11&0&0&0&1064&3819&5250&6566&7358\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Largest slot I (knots 9--16), entries 1--6]
\label{def:largest_i_mid_1_6}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$k$&9&10&11&12&13&14&15&16\\
\midrule
1&8218&7372&6642&6154&5546&4892&4299&3882\\
2&8552&7840&7215&6795&6243&5604&5028&4630\\
3&8839&8253&7712&7338&6824&6198&5632&5246\\
4&9085&8601&8137&7799&7313&6697&6145&5774\\
5&9293&8886&8479&8179&7724&7115&6574&6219\\
6&9444&9113&8750&8479&8051&7460&6934&6593\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Largest slot I (knots 9--16), entries 7--11]
\label{def:largest_i_mid_7_11}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$k$&9&10&11&12&13&14&15&16\\
\midrule
7&9506&9244&8934&8690&8285&7706&7200&6879\\
8&9498&9296&9036&8827&8456&7896&7407&7102\\
9&9338&9239&9042&8868&8533&8004&7548&7270\\
10&8841&8883&8802&8702&8442&7973&7570&7334\\
11&7602&7766&7774&7812&7710&7330&7036&6873\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Largest slot I (knots 17--25), entries 1--6]
\label{def:largest_i_high_1_6}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&17&18&19&20&21&22&23&24&25\\
\midrule
1&3624&3337&3037&2737&2450&2210&2028&1845&1680\\
2&4383&4108&3818&3524&3222&2964&2765&2562&2361\\
3&5005&4739&4456&4167&3851&3577&3364&3145&2913\\
4&5542&5283&5007&4724&4397&4111&3886&3654&3397\\
5&5996&5749&5484&5210&4875&4578&4344&4102&3820\\
6&6379&6141&5887&5622&5284&4981&4741&4491&4189\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Largest slot I (knots 17--25), entries 7--11]
\label{def:largest_i_high_7_11}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&17&18&19&20&21&22&23&24&25\\
\midrule
7&6678&6454&6212&5958&5617&5309&5064&4809&4490\\
8&6912&6701&6474&6235&5897&5589&5342&5085&4752\\
9&7096&6902&6691&6467&6130&5823&5575&5316&4972\\
10&7184&7018&6836&6639&6316&6016&5773&5519&5166\\
11&6801&6720&6594&6460&6181&5918&5700&5472&5127\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Largest slot II (knots 1--8), entries 1--6]
\label{def:largest_ii_low_1_6}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$k$&1&2&3&4&5&6&7&8\\
\midrule
1&0&1889&3273&6439&8957&10000&9881&8846\\
2&0&3151&2834&6186&8694&9829&9868&9060\\
3&0&4188&2626&6006&8492&9677&9856&9253\\
4&0&5836&2408&5796&8283&9520&9835&9417\\
5&0&0&2195&5519&8032&9337&9796&9542\\
6&0&0&2056&5168&7722&9120&9730&9631\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Largest slot II (knots 1--8), entries 7--11]
\label{def:largest_ii_low_7_11}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$k$&1&2&3&4&5&6&7&8\\
\midrule
7&0&0&2072&4728&7312&8824&9592&9652\\
8&0&0&2387&4215&6776&8402&9354&9584\\
9&0&0&1889&3683&6042&7756&8905&9336\\
10&0&0&0&3127&5110&6780&8068&8727\\
11&0&0&0&1125&3864&5314&6634&7417\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Largest slot II (knots 9--16), entries 1--6]
\label{def:largest_ii_mid_1_6}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$k$&9&10&11&12&13&14&15&16\\
\midrule
1&8068&7199&6453&5954&5321&4613&3974&3539\\
2&8423&7689&7046&6614&6028&5318&4683&4267\\
3&8730&8121&7561&7172&6619&5908&5274&4866\\
4&8993&8486&8001&7647&7117&6405&5776&5383\\
5&9218&8787&8359&8043&7538&6824&6198&5819\\
6&9385&9030&8645&8357&7877&7170&6554&6188\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Largest slot II (knots 9--16), entries 7--11]
\label{def:largest_ii_mid_7_11}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$k$&9&10&11&12&13&14&15&16\\
\midrule
7&9461&9177&8845&8583&8122&7422&6820&6474\\
8&9470&9245&8962&8736&8307&7618&7029&6699\\
9&9328&9207&8987&8795&8400&7737&7177&6874\\
10&8854&8876&8773&8655&8334&7726&7216&6954\\
11&7651&7807&7800&7831&7673&7152&6753&6568\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Largest slot II (knots 17--25), entries 1--6]
\label{def:largest_ii_high_1_6}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&17&18&19&20&21&22&23&24&25\\
\midrule
1&3271&2978&2672&2367&2062&1808&1619&1430&1254\\
2&4010&3729&3436&3141&2813&2535&2323&2109&1883\\
3&4616&4343&4060&3772&3422&3122&2891&2658&2390\\
4&5140&4876&4601&4319&3951&3633&3386&3138&2832\\
5&5586&5334&5072&4800&4418&4083&3821&3559&3218\\
6&5964&5722&5471&5210&4817&4471&4200&3927&3557\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Largest slot II (knots 17--25), entries 7--11]
\label{def:largest_ii_high_7_11}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&17&18&19&20&21&22&23&24&25\\
\midrule
7&6262&6034&5797&5548&5146&4791&4511&4230&3835\\
8&6498&6284&6062&5829&5425&5066&4781&4495&4079\\
9&6689&6492&6287&6069&5663&5299&5010&4721&4285\\
10&6794&6625&6450&6259&5861&5501&5214&4926&4474\\
11&6486&6401&6283&6155&5795&5467&5201&4937&4484\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Largest slot III (knots 1--8), entries 1--6]
\label{def:largest_iii_low_1_6}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$k$&1&2&3&4&5&6&7&8\\
\midrule
1&0&1953&3429&6652&9099&10000&9697&8494\\
2&0&3221&2967&6398&8841&9851&9725&8767\\
3&0&4299&2747&6214&8646&9718&9750&9014\\
4&0&6049&2514&6000&8442&9582&9766&9227\\
5&0&0&2282&5717&8198&9421&9765&9398\\
6&0&0&2117&5357&7895&9228&9736&9529\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Largest slot III (knots 1--8), entries 7--11]
\label{def:largest_iii_low_7_11}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$k$&1&2&3&4&5&6&7&8\\
\midrule
7&0&0&2091&4907&7490&8956&9635&9591\\
8&0&0&2348&4381&6956&8559&9435&9565\\
9&0&0&1877&3823&6220&7932&9028&9365\\
10&0&0&0&3224&5278&6966&8227&8817\\
11&0&0&0&1319&4000&5506&6835&7586\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Largest slot III (knots 9--16), entries 1--6]
\label{def:largest_iii_mid_1_6}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$k$&9&10&11&12&13&14&15&16\\
\midrule
1&7646&6720&5942&5420&4742&3921&3147&2680\\
2&8065&7272&6588&6124&5472&4599&3778&3320\\
3&8425&7756&7146&6719&6083&5171&4308&3850\\
4&8737&8167&7626&7228&6603&5656&4762&4312\\
5&9007&8509&8022&7659&7048&6069&5148&4707\\
6&9214&8793&8345&8007&7413&6417&5477&5045\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Largest slot III (knots 9--16), entries 7--11]
\label{def:largest_iii_mid_7_11}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$k$&9&10&11&12&13&14&15&16\\
\midrule
7&9331&8980&8584&8270&7687&6676&5729&5313\\
8&9383&9090&8743&8463&7906&6888&5934&5531\\
9&9291&9104&8817&8571&8042&7032&6089&5712\\
10&8885&8845&8676&8503&8043&7073&6163&5825\\
11&7793&7921&7873&7886&7604&6699&5884&5630\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Largest slot III (knots 17--25), entries 1--6]
\label{def:largest_iii_high_1_6}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&17&18&19&20&21&22&23&24&25\\
\midrule
1&2397&2094&1788&1478&1117&841&643&460&291\\
2&3044&2752&2464&2164&1728&1389&1138&907&633\\
3&3575&3293&3019&2726&2221&1827&1532&1264&902\\
4&4044&3769&3506&3218&2649&2209&1874&1575&1133\\
5&4446&4184&3938&3660&3035&2549&2177&1849&1334\\
6&4792&4540&4310&4042&3368&2846&2444&2093&1512\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Largest slot III (knots 17--25), entries 7--11]\label{def:largest_slot_data_last}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&17&18&19&20&21&22&23&24&25\\
\midrule
7&5072&4834&4622&4365&3648&3095&2667&2296&1658\\
8&5300&5077&4883&4642&3890&3312&2863&2477&1788\\
9&5496&5290&5117&4890&4105&3504&3035&2636&1901\\
10&5634&5456&5315&5114&4304&3686&3201&2792&2010\\
11&5517&5418&5337&5195&4381&3770&3286&2888&2068\\
\bottomrule
\end{tabular}}
\end{definition}
\subsection{Counted-slot heights for weight I}

\begin{definition}[Counted-slot heights]\label{def:counted_slot_data}
Definitions~\ref{def:counted_slot_data_next}--\ref{def:counted_slot_data_last} specify the ordered entries for the three weights.
\end{definition}

\begin{definition}[Counted slots I (knots 1--8), entries 1--6]\label{def:counted_slot_data_next}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&1&2&3&4&5&6&7&8\\
\midrule
1&0&0&14238&23780&47305&65776&71566&67701&58622\\
2&0&0&23358&20845&45888&64464&71030&68028&59706\\
3&1&0&24349&19289&44042&63649&72622&71980&64394\\
3&2&0&0&13815&39887&60886&71945&74237&68694\\
3&3&0&0&23800&33611&57088&70010&74809&71550\\
3&4&0&0&0&28872&50598&66549&73902&72887\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots I (knots 1--8), entries 7--12]
\label{def:counted_i_low_7_12}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&1&2&3&4&5&6&7&8\\
\midrule
3&5&0&0&0&0&49179&59998&71270&72395\\
4&1&0&31781&18063&42740&62370&71858&72124&65490\\
4&2&0&0&13548&38270&59181&70663&73909&69654\\
4&3&0&0&0&32328&55121&68284&73930&72040\\
4&4&0&0&0&29395&48911&64605&72582&72729\\
4&5&0&0&0&0&0&57415&69836&71656\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots I (knots 1--8), entries 13--18]
\label{def:counted_i_low_13_18}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&1&2&3&4&5&6&7&8\\
\midrule
5&1&0&45275&16574&40594&60226&70493&72428&67458\\
5&2&0&0&14030&35986&56543&68502&73205&70935\\
5&3&0&0&0&30652&52453&65743&72378&72274\\
5&4&0&0&0&0&46918&61963&70680&71958\\
5&5&0&0&0&0&0&54248&67688&70522\\
6&1&0&0&15567&37505&57065&68286&72526&69881\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots I (knots 1--8), entries 19--24]
\label{def:counted_i_low_19_24}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&1&2&3&4&5&6&7&8\\
\midrule
6&2&0&0&20178&33026&53211&65495&71797&71732\\
6&3&0&0&0&27816&49235&62651&70193&71624\\
6&4&0&0&0&0&42039&59111&68108&70740\\
6&5&0&0&0&0&0&46730&65428&68612\\
7&1&0&0&16094&33397&52699&64832&71351&71522\\
7&2&0&0&0&28925&48845&61593&69217&71101\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots I (knots 1--8), entries 25--30]
\label{def:counted_i_low_25_30}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&1&2&3&4&5&6&7&8\\
\midrule
7&3&0&0&0&22922&44694&58562&67190&70016\\
7&4&0&0&0&0&0&53225&65074&68392\\
7&5&0&0&0&0&0&0&61272&65817\\
8&1&0&0&18666&28890&47231&60015&68364&70947\\
8&2&0&0&0&24540&43486&56631&65534&69015\\
8&3&0&0&0&0&39758&53130&63240&67350\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots I (knots 1--8), entries 31--36]
\label{def:counted_i_low_31_36}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&1&2&3&4&5&6&7&8\\
\midrule
8&4&0&0&0&0&0&45782&59932&64861\\
8&5&0&0&0&0&0&0&0&61006\\
9&1&0&0&0&24888&40250&52801&62291&66903\\
9&2&0&0&0&29140&36594&49792&59588&64543\\
9&3&0&0&0&0&36823&45358&57180&62601\\
9&4&0&0&0&0&0&0&51518&59164\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots I (knots 1--8), entries 37--42]
\label{def:counted_i_low_37_42}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&1&2&3&4&5&6&7&8\\
\midrule
9&5&0&0&0&0&0&0&0&0\\
10&1&0&0&0&17254&31171&42425&52135&57587\\
10&2&0&0&0&0&33526&38663&49924&56242\\
10&3&0&0&0&0&0&32476&46449&53804\\
10&4&0&0&0&0&0&0&0&0\\
10&5&0&0&0&0&0&0&0&0\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots I (knots 9--16), entries 1--6]
\label{def:counted_i_mid_1_6}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&9&10&11&12&13&14&15&16\\
\midrule
1&0&53192&47157&42373&39228&35478&31249&27444&24797\\
2&0&54585&48825&44221&41169&37558&33285&29420&26773\\
3&1&59140&53148&48212&44954&41017&36474&32268&29397\\
3&2&63906&58210&53248&49948&45853&41041&36500&33439\\
3&3&67628&62523&57808&54614&50506&45454&40724&37564\\
3&4&70132&65845&61612&58664&54690&49515&44745&41591\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots I (knots 9--16), entries 7--12]
\label{def:counted_i_mid_7_12}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&9&10&11&12&13&14&15&16\\
\midrule
3&5&70843&67671&64210&61730&58106&53041&48425&45427\\
4&1&60577&55025&50301&47118&43239&38628&34407&31523\\
4&2&65452&60438&55866&52725&48782&43922&39414&36373\\
4&3&68878&64676&60535&57613&53780&48802&44166&41091\\
4&4&70727&67517&63987&61415&57839&52881&48310&45346\\
4&5&70844&68638&65904&63845&60657&55811&51567&48899\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots I (knots 9--16), entries 13--18]
\label{def:counted_i_mid_13_18}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&9&10&11&12&13&14&15&16\\
\midrule
5&1&63298&58297&53908&50844&47000&42254&37862&34871\\
5&2&67755&63695&59763&56932&53204&48337&43791&40761\\
5&3&70181&67123&63818&61353&57905&53061&48588&45688\\
5&4&70512&68728&66063&64041&60937&56247&52026&49399\\
5&5&69912&68834&66806&65198&62359&57430&53834&51623\\
6&1&66746&62545&58463&55571&51830&46981&42416&39318\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots I (knots 9--16), entries 19--24]
\label{def:counted_i_mid_19_24}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&9&10&11&12&13&14&15&16\\
\midrule
6&2&69850&66925&63700&61318&58000&53260&48793&45864\\
6&3&70280&68629&66133&64256&61351&56840&52671&50053\\
6&4&69539&68563&66692&64724&62080&57958&54288&52116\\
6&5&68966&68086&66653&64500&61498&57190&54300&52747\\
7&1&69352&66220&62792&60186&56638&51769&47174&44104\\
7&2&70168&68478&66152&64296&61423&56939&52782&50149\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots I (knots 9--16), entries 25--30]
\label{def:counted_i_mid_25_30}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&9&10&11&12&13&14&15&16\\
\midrule
7&3&69457&68483&66599&64637&61780&57946&54478&52353\\
7&4&68666&67961&66560&64410&60900&57169&54835&53174\\
7&5&67073&66695&65713&64378&60575&57192&55017&53844\\
8&1&70157&68303&65724&63688&60693&56113&51700&48796\\
8&2&69086&68246&66530&64645&61810&58046&54526&52324\\
8&3&67952&67483&66317&64399&60676&57170&54967&53267\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots I (knots 9--16), entries 31--36]
\label{def:counted_i_mid_31_36}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&9&10&11&12&13&14&15&16\\
\midrule
8&4&66182&66312&65486&64347&60227&57178&55166&53717\\
8&5&62538&63105&62529&61870&59854&56549&54388&53293\\
9&1&67593&67376&66201&64718&61959&58356&54597&52258\\
9&2&65660&65842&65043&64372&60862&57005&54805&53110\\
9&3&64074&64635&64096&63967&60382&56929&55181&53714\\
9&4&61423&62757&62557&62833&60336&56885&55193&53713\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots I (knots 9--16), entries 37--42]
\label{def:counted_i_mid_37_42}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&9&10&11&12&13&14&15&16\\
\midrule
9&5&72967&53825&54755&55738&55308&53340&51901&51468\\
10&1&58953&59547&59190&59124&58351&55280&52656&51158\\
10&2&58285&59475&59645&59598&58666&55784&53382&52176\\
10&3&56370&58050&58618&58946&58210&55541&53508&52623\\
10&4&52942&55471&56308&56898&56377&54079&52604&51944\\
10&5&0&0&0&0&0&54566&49295&53821\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots I (knots 17--25), entries 1--6]
\label{def:counted_i_high_1_6}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrrr@{}}
\toprule
$k$&$v$&17&18&19&20&21&22&23&24&25\\
\midrule
1&0&23161&21354&19461&17560&15735&14211&13064&11856&10958\\
2&0&25133&23320&21417&19503&17610&16014&14820&13548&12596\\
3&1&27634&25683&23639&21582&19539&17814&16514&15131&14092\\
3&2&31563&29487&27312&25115&22876&20974&19535&17995&16827\\
3&3&35615&33463&31201&28904&26484&24412&22839&21144&19847\\
3&4&39631&37468&35182&32839&30264&28041&26346&24505&23080\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots I (knots 17--25), entries 7--12]
\label{def:counted_i_high_7_12}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrrr@{}}
\toprule
$k$&$v$&17&18&19&20&21&22&23&24&25\\
\midrule
3&5&43550&41472&39252&36944&34249&31903&30105&28133&26584\\
4&1&29718&27730&25596&23483&21342&19530&18162&16699&15594\\
4&2&34472&32379&30130&27892&25541&23532&22008&20364&19107\\
4&3&39168&37049&34779&32487&29965&27786&26125&24313&22909\\
4&4&43489&41438&39242&36980&34336&32025&30254&28301&26763\\
4&5&47215&45342&43344&41201&38480&36083&34235&32173&30521\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots I (knots 17--25), entries 13--18]
\label{def:counted_i_high_13_18}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrrr@{}}
\toprule
$k$&$v$&17&18&19&20&21&22&23&24&25\\
\midrule
5&1&33003&30932&28773&26548&24254&22295&20813&19217&18001\\
5&2&38860&36753&34533&32238&29734&27566&25915&24113&22718\\
5&3&43865&41841&39687&37443&34815&32509&30741&28785&27242\\
5&4&47736&45888&43897&41794&39106&36724&34886&32825&31171\\
5&5&50221&48634&46874&44981&42280&39883&38021&35911&34187\\
6&1&37373&35216&32933&30603&28124&25988&24363&22599&21243\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots I (knots 17--25), entries 19--24]
\label{def:counted_i_high_19_24}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrrr@{}}
\toprule
$k$&$v$&17&18&19&20&21&22&23&24&25\\
\midrule
6&2&44015&41965&39781&37521&34894&32584&30812&28847&27300\\
6&3&48399&46565&44596&42527&39868&37495&35661&33594&31930\\
6&4&50715&49156&47453&45619&42982&40613&38771&36670&34949\\
6&5&51621&50363&48893&47209&44595&42251&40415&38291&36508\\
7&1&42167&40010&37707&35330&32684&30375&28610&26671&25161\\
7&2&48480&46624&44623&42518&39853&37469&35626&33548&31881\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots I (knots 17--25), entries 25--30]
\label{def:counted_i_high_25_30}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrrr@{}}
\toprule
$k$&$v$&17&18&19&20&21&22&23&24&25\\
\midrule
7&3&50987&49459&47787&45988&43401&41056&39234&37143&35430\\
7&4&52105&50849&49427&47803&45211&42870&41026&38910&37135\\
7&5&52873&51714&47922&47917&45613&43511&41603&39329&37502\\
8&1&46944&44878&42656&40340&37605&35183&33320&31243&29600\\
8&2&50911&49336&47624&45796&43234&40907&39100&37027&35331\\
8&3&52211&50971&49590&48051&45555&43262&41462&39375&37637\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots I (knots 17--25), entries 31--36]
\label{def:counted_i_high_31_36}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrrr@{}}
\toprule
$k$&$v$&17&18&19&20&21&22&23&24&25\\
\midrule
8&4&52762&51559&50131&48551&46028&43612&41638&39377&37658\\
8&5&52639&51909&51136&49140&49026&38406&37159&35788&34590\\
9&1&50733&49032&47177&45196&42553&40150&38280&36153&34437\\
9&2&52082&50878&49547&48067&45650&43417&41625&39387&37679\\
9&3&52760&51563&50127&48556&46030&43614&41620&39380&37686\\
9&4&52770&51595&50104&48656&45898&43848&42247&38335&36758\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots I (knots 17--25), entries 37--42]
\label{def:counted_i_high_37_42}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrrr@{}}
\toprule
$k$&$v$&17&18&19&20&21&22&23&24&25\\
\midrule
9&5&50369&51631&45367&60581&30924&29923&29231&28494&27882\\
10&1&50409&49579&48429&47211&45008&42941&41309&39378&37691\\
10&2&51496&50732&49795&48570&46026&43615&41623&39383&37689\\
10&3&52041&51398&50134&48551&46027&43613&41609&39366&37676\\
10&4&51813&50220&52533&44535&42758&41329&40201&38873&37690\\
10&5&45393&58755&27032&100000&12531&12255&12124&12016&11933\\
\bottomrule
\end{tabular}}
\end{definition}

\subsection{Counted-slot heights for weight II}

\begin{definition}[Counted slots II (knots 1--8), entries 1--6]
\label{def:counted_ii_low_1_6}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&1&2&3&4&5&6&7&8\\
\midrule
1&0&0&19265&32403&63993&88113&94866&88782&76080\\
2&0&0&31532&28378&62119&86391&94249&89333&77642\\
3&1&0&32929&26296&59812&85677&96918&95119&84240\\
3&2&0&0&18289&54399&82278&96503&98732&90521\\
3&3&0&0&27985&45934&77354&94256&100000&94901\\
3&4&0&0&0&40119&68600&89812&98880&97114\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots II (knots 1--8), entries 7--12]
\label{def:counted_ii_low_7_12}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&1&2&3&4&5&6&7&8\\
\midrule
3&5&0&0&0&0&68089&81096&95594&96589\\
4&1&0&43226&24588&58056&83982&95964&95417&85813\\
4&2&0&0&17684&52208&80001&94851&98416&91968\\
4&3&0&0&0&44133&74718&91997&98945&95742\\
4&4&0&0&0&41166&66270&87241&97222&97100\\
4&5&0&0&0&0&0&77293&93837&95655\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots II (knots 1--8), entries 13--18]
\label{def:counted_ii_low_13_18}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&1&2&3&4&5&6&7&8\\
\midrule
5&1&0&62314&22484&55158&81146&94264&96030&88653\\
5&2&0&0&18020&49090&76476&92061&97684&93949\\
5&3&0&0&0&41710&71135&88652&97018&96314\\
5&4&0&0&0&0&63325&83785&94738&96103\\
5&5&0&0&0&0&0&72232&91208&94078\\
6&1&0&0&20970&50980&76963&91499&96473&92210\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots II (knots 1--8), entries 19--24]
\label{def:counted_ii_low_19_24}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&1&2&3&4&5&6&7&8\\
\midrule
6&2&0&0&26085&45022&72025&88147&96060&95353\\
6&3&0&0&0&37843&66760&84602&94225&95605\\
6&4&0&0&0&0&56518&79992&91442&94680\\
6&5&0&0&0&0&0&63578&88003&91842\\
7&1&0&0&21344&45431&71157&87092&95261&94820\\
7&2&0&0&0&39396&66178&83047&92818&94801\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots II (knots 1--8), entries 25--30]
\label{def:counted_ii_low_25_30}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&1&2&3&4&5&6&7&8\\
\midrule
7&3&0&0&0&32843&60426&79243&90374&93728\\
7&4&0&0&0&0&0&72021&87485&91413\\
7&5&0&0&0&0&0&0&81882&88016\\
8&1&0&0&24257&39323&63869&80834&91578&94424\\
8&2&0&0&0&33369&58962&76535&88139&92317\\
8&3&0&0&0&0&53732&71894&85318&90403\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots II (knots 1--8), entries 31--36]
\label{def:counted_ii_low_31_36}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&1&2&3&4&5&6&7&8\\
\midrule
8&4&0&0&0&0&0&61750&80667&86913\\
8&5&0&0&0&0&0&0&0&81826\\
9&1&0&0&0&33800&54527&71298&83751&89454\\
9&2&0&0&0&39244&49682&67431&80394&86648\\
9&3&0&0&0&0&50197&61450&77376&84280\\
9&4&0&0&0&0&0&0&69757&79699\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots II (knots 1--8), entries 37--42]
\label{def:counted_ii_low_37_42}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&1&2&3&4&5&6&7&8\\
\midrule
9&5&0&0&0&0&0&0&0&0\\
10&1&0&0&0&23447&42274&57523&70445&77527\\
10&2&0&0&0&0&45335&52465&67609&75924\\
10&3&0&0&0&0&0&44098&62759&72689\\
10&4&0&0&0&0&0&0&0&0\\
10&5&0&0&0&0&0&0&0&0\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots II (knots 9--16), entries 1--6]
\label{def:counted_ii_mid_1_6}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&9&10&11&12&13&14&15&16\\
\midrule
1&0&68755&60522&54093&49866&44733&38517&33058&29391\\
2&0&70696&62817&56603&52469&47548&41188&35582&31912\\
3&1&77037&68766&62053&57618&52170&45410&39250&35239\\
3&2&83811&75864&69027&64487&58742&51507&44754&40449\\
3&3&89293&82085&75500&71055&65202&57451&50329&45870\\
3&4&93093&87028&81044&76903&71141&63011&55743&51288\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots II (knots 9--16), entries 7--12]
\label{def:counted_ii_mid_7_12}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&9&10&11&12&13&14&15&16\\
\midrule
3&5&94081&89606&84882&81423&76063&67833&60765&56576\\
4&1&79033&71333&64872&60518&55115&48158&41955&37926\\
4&2&86037&78982&72636&68285&62700&55234&48489&44209\\
4&3&91161&85164&79327&75229&69690&61865&54800&50445\\
4&4&94069&89481&84441&80802&75520&67519&60434&56232\\
4&5&94075&91052&87254&84429&79655&71593&64949&61213\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots II (knots 9--16), entries 13--18]
\label{def:counted_ii_mid_13_18}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&9&10&11&12&13&14&15&16\\
\midrule
5&1&82852&75838&69777&65553&60141&52880&46330&42110\\
5&2&89356&83566&78036&74075&68705&61061&54122&49805\\
5&3&93160&88728&83993&80497&75398&67537&60559&56416\\
5&4&93345&91242&87375&84535&79850&72051&65360&61622\\
5&5&93199&90887&88092&85292&80972&72755&67305&64399\\
6&1&87709&81727&76018&71986&66636&59080&52160&47748\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots II (knots 9--16), entries 19--24]
\label{def:counted_ii_mid_19_24}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&9&10&11&12&13&14&15&16\\
\midrule
6&2&92485&88233&83614&80231&75333&67649&60661&56434\\
6&3&93251&90989&87343&84671&80212&72612&65969&62197\\
6&4&92371&91004&88095&85096&80047&73570&67836&64890\\
6&5&91863&90304&88134&84826&79268&72042&67851&65871\\
7&1&91548&86975&82085&78399&73221&65446&58330&53900\\
7&2&93194&90675&87262&84581&80240&72711&65994&62143\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots II (knots 9--16), entries 25--30]
\label{def:counted_ii_mid_25_30}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&9&10&11&12&13&14&15&16\\
\midrule
7&3&92281&90909&88001&85063&79885&73497&68038&65033\\
7&4&91417&90024&88139&84819&78635&71979&68491&66294\\
7&5&88911&88265&86350&84839&80388&73534&68549&65574\\
8&1&92977&90153&86360&83418&78901&71319&64287&60033\\
8&2&92072&90693&87939&85119&80010&73897&68072&64869\\
8&3&90915&89989&87971&84730&78615&71891&68680&66278\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots II (knots 9--16), entries 31--36]
\label{def:counted_ii_mid_31_36}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&9&10&11&12&13&14&15&16\\
\midrule
8&4&88522&88338&87190&84724&77627&72040&69187&67186\\
8&5&83244&83659&82373&81310&77685&71838&68275&66780\\
9&1&90066&89459&87553&85275&80490&74363&68093&64608\\
9&2&87932&87821&86538&84790&78951&71873&68391&65931\\
9&3&85998&86418&85501&84639&77732&71823&69215&67185\\
9&4&82733&84355&83627&84010&77719&72306&69220&67053\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots II (knots 9--16), entries 37--42]
\label{def:counted_ii_mid_37_42}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&9&10&11&12&13&14&15&16\\
\midrule
9&5&68142&77986&70020&70388&69790&66785&65084&64539\\
10&1&79109&79582&78845&78651&77040&71254&66577&64301\\
10&2&78513&79835&79814&79578&77845&71236&67449&65727\\
10&3&76001&78048&78699&78981&77388&70763&67963&66769\\
10&4&71365&74493&75188&76313&74475&70455&66100&70233\\
10&5&0&0&0&0&0&67435&67631&62947\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots II (knots 17--25), entries 1--6]
\label{def:counted_ii_high_1_6}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrrr@{}}
\toprule
$k$&$v$&17&18&19&20&21&22&23&24&25\\
\midrule
1&0&27150&24696&22151&19613&17100&15014&13464&11840&10644\\
2&0&29661&27206&24657&22118&19501&17301&15685&13967&12691\\
3&1&32812&30157&27413&24679&21841&19452&17683&15803&14400\\
3&2&37859&35031&32114&29204&26072&23412&21436&19322&17728\\
3&3&43172&40243&37218&34189&30772&27843&25661&23308&21511\\
3&4&48573&45640&42601&39531&35852&32668&30287&27695&25691\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots II (knots 17--25), entries 7--12]
\label{def:counted_ii_high_7_12}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrrr@{}}
\toprule
$k$&$v$&17&18&19&20&21&22&23&24&25\\
\midrule
3&5&53993&51208&48294&45304&41390&37974&35407&32585&30366\\
4&1&35429&32721&29822&27017&24028&21507&19637&17640&16140\\
4&2&41566&38711&35662&32702&29386&26557&24452&22181&20450\\
4&3&47766&44880&41827&38816&35214&32103&29779&27240&25275\\
4&4&53652&50878&47967&45028&41191&37836&35320&32536&30345\\
4&5&58913&56429&53868&51129&47098&43548&40873&37878&35474\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots II (knots 17--25), entries 13--18]
\label{def:counted_ii_high_13_18}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrrr@{}}
\toprule
$k$&$v$&17&18&19&20&21&22&23&24&25\\
\midrule
5&1&39510&36675&33787&30823&27600&24852&22812&20616&18953\\
5&2&47144&44256&41286&38248&34676&31585&29279&26759&24813\\
5&3&53861&51102&48244&45310&41496&38149&35641&32857&30663\\
5&4&59316&56833&54237&51538&47558&44034&41380&38393&35991\\
5&5&62586&60594&58418&56106&52054&48468&45752&42662&40127\\
6&1&45020&42051&38963&35858&32336&29307&27050&24599&22723\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots II (knots 17--25), entries 19--24]
\label{def:counted_ii_high_19_24}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrrr@{}}
\toprule
$k$&$v$&17&18&19&20&21&22&23&24&25\\
\midrule
6&2&53822&51000&48063&45082&41269&37918&35405&32615&30421\\
6&3&59877&57387&54794&52124&48184&44671&42023&39028&36617\\
6&4&63017&61013&58884&56624&52662&49111&46424&43344&40812\\
6&5&64486&62949&61211&59164&55139&51553&48767&45592&42947\\
7&1&51154&48166&45040&41868&38059&34740&32258&29530&27414\\
7&2&59762&57203&54525&51770&47824&44296&41638&38634&36225\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots II (knots 17--25), entries 25--30]
\label{def:counted_ii_high_25_30}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrrr@{}}
\toprule
$k$&$v$&17&18&19&20&21&22&23&24&25\\
\midrule
7&3&63165&61151&59022&56780&52888&49368&46707&43647&41131\\
7&4&64936&63387&61678&59721&55749&52173&49434&46245&43596\\
7&5&63501&60800&57736&53112&51877&51242&43161&41277&39438\\
8&1&57377&54495&51472&48385&44380&40839&38179&35211&32871\\
8&2&62868&60728&58485&56154&52302&48811&46175&43141&40655\\
8&3&64905&63324&61634&59776&55945&52446&49731&46409&43871\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots II (knots 17--25), entries 31--36]
\label{def:counted_ii_high_31_36}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrrr@{}}
\toprule
$k$&$v$&17&18&19&20&21&22&23&24&25\\
\midrule
8&4&65914&64394&62593&60810&56705&52835&49648&46506&43537\\
8&5&66026&64259&65112&55826&47392&50113&51006&40511&35016\\
9&1&62387&60006&57493&54881&50915&47319&44597&41496&38999\\
9&2&64535&62956&61289&59480&55772&52348&49736&46417&43883\\
9&3&65939&64420&62641&60887&56790&52851&49715&46405&43882\\
9&4&65498&63614&62934&61770&56213&51350&48609&46375&43895\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots II (knots 17--25), entries 37--42]
\label{def:counted_ii_high_37_42}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrrr@{}}
\toprule
$k$&$v$&17&18&19&20&21&22&23&24&25\\
\midrule
9&5&63986&63594&62135&63018&53350&73067&30597&29940&29311\\
10&1&63168&61985&60501&58986&55502&52271&49744&46405&43889\\
10&2&64805&63845&62638&60887&56788&52869&49727&46423&43893\\
10&3&65951&64387&62625&60916&56782&52814&49686&46377&43873\\
10&4&63128&62342&61918&60386&59855&48629&28590&39474&27177\\
10&5&69245&53131&87835&34387&33248&32599&32063&31435&30825\\
\bottomrule
\end{tabular}}
\end{definition}

\subsection{Counted-slot heights for weight III}

\begin{definition}[Counted slots III (knots 1--8), entries 1--6]
\label{def:counted_iii_low_1_6}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&1&2&3&4&5&6&7&8\\
\midrule
1&0&0&11426&19533&38007&51286&54087&49562&41623\\
2&0&0&18536&17084&36942&50330&53844&50014&42656\\
3&1&0&19341&15853&35717&50275&55881&53728&46626\\
3&2&0&0&10521&32688&48596&56141&56368&50671\\
3&3&0&0&17818&27360&45945&55240&57652&53717\\
3&4&0&0&0&26229&40530&52772&57585&55574\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots III (knots 1--8), entries 7--12]
\label{def:counted_iii_low_7_12}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&1&2&3&4&5&6&7&8\\
\midrule
3&5&0&0&0&0&44548&47499&55957&55694\\
4&1&0&25587&14791&34681&49321&55416&54038&47679\\
4&2&0&0&9956&31377&47290&55267&56350&51722\\
4&3&0&0&0&26239&44412&53998&57204&54453\\
4&4&0&0&0&27472&39093&51296&56749&55787\\
4&5&0&0&0&0&0&44516&55171&55069\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots III (knots 1--8), entries 13--18]
\label{def:counted_iii_low_13_18}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&1&2&3&4&5&6&7&8\\
\midrule
5&1&0&37471&13462&32965&47728&54595&54653&49579\\
5&2&0&0&9985&29486&45266&53781&56203&53213\\
5&3&0&0&0&24640&42318&52145&56310&55134\\
5&4&0&0&0&0&37640&49215&55509&55386\\
5&5&0&0&0&0&0&42636&53389&54502\\
6&1&0&0&12430&30484&45371&53231&55284&51999\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots III (knots 1--8), entries 19--24]
\label{def:counted_iii_low_19_24}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&1&2&3&4&5&6&7&8\\
\midrule
6&2&0&0&14909&26984&42706&51669&55599&54444\\
6&3&0&0&0&21884&39776&49848&54926&55018\\
6&4&0&0&0&0&33921&47002&53510&54746\\
6&5&0&0&0&0&0&39436&51141&53155\\
7&1&0&0&12373&27189&42063&50944&55001&53944\\
7&2&0&0&0&23568&39300&48865&54011&54491\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots III (knots 1--8), entries 25--30]
\label{def:counted_iii_low_25_30}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&1&2&3&4&5&6&7&8\\
\midrule
7&3&0&0&0&19592&35948&46827&52837&54225\\
7&4&0&0&0&0&0&42704&51217&53303\\
7&5&0&0&0&0&0&0&47806&51422\\
8&1&0&0&13634&23544&37861&47541&53251&54153\\
8&2&0&0&0&20159&35020&45217&51539&53409\\
8&3&0&0&0&0&31751&42580&49983&52542\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots III (knots 1--8), entries 31--36]
\label{def:counted_iii_low_31_36}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&1&2&3&4&5&6&7&8\\
\midrule
8&4&0&0&0&0&0&36613&47215&50146\\
8&5&0&0&0&0&0&0&0&47553\\
9&1&0&0&0&20119&32437&42148&49069&51790\\
9&2&0&0&0&23134&29595&39987&47317&50453\\
9&3&0&0&0&0&30581&36452&45761&49347\\
9&4&0&0&0&0&0&0&41764&46590\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots III (knots 1--8), entries 37--42]
\label{def:counted_iii_low_37_42}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&1&2&3&4&5&6&7&8\\
\midrule
9&5&0&0&0&0&0&0&0&0\\
10&1&0&0&0&14031&25156&34216&41585&45403\\
10&2&0&0&0&0&26913&31197&40044&44613\\
10&3&0&0&0&0&0&25290&36841&42385\\
10&4&0&0&0&0&0&0&0&0\\
10&5&0&0&0&0&0&0&0&0\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots III (knots 9--16), entries 1--6]
\label{def:counted_iii_mid_1_6}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&9&10&11&12&13&14&15&16\\
\midrule
1&0&37359&32408&28678&26200&23208&19253&15488&13250\\
2&0&38568&33809&30169&27694&24885&20762&16777&14522\\
3&1&42313&37247&33273&30612&27410&23082&18632&16133\\
3&2&46471&41519&37378&34598&31165&26508&21461&18741\\
3&3&50058&45450&41361&38571&35006&29868&24378&21535\\
3&4&52791&48763&44946&42267&38692&33115&27287&24425\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots III (knots 9--16), entries 7--12]
\label{def:counted_iii_mid_7_12}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&9&10&11&12&13&14&15&16\\
\midrule
3&5&53976&50855&47656&45320&41929&36063&30063&27367\\
4&1&43565&38812&34941&32298&29095&24544&20016&17509\\
4&2&47965&43497&39595&36887&33511&28537&23407&20696\\
4&3&51378&47474&43779&41154&37737&32370&26745&23942\\
4&4&53529&50458&47161&44749&41429&35684&29761&27048\\
4&5&53139&51943&49247&47297&44239&38150&32281&29875\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots III (knots 9--16), entries 13--18]
\label{def:counted_iii_mid_13_18}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&9&10&11&12&13&14&15&16\\
\midrule
5&1&45992&41561&37860&35249&31993&27161&22230&19545\\
5&2&50174&46410&42919&40391&37084&31854&26337&23528\\
5&3&52868&49881&46793&44479&41277&35663&29789&27056\\
5&4&52895&51777&49142&47210&44226&38424&32458&29985\\
5&5&52717&51966&49949&47647&43833&37987&33050&31318\\
6&1&49051&45159&41585&39031&35754&30625&25237&22377\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots III (knots 9--16), entries 19--24]
\label{def:counted_iii_mid_19_24}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&9&10&11&12&13&14&15&16\\
\midrule
6&2&52366&49483&46468&44226&41140&35676&29807&26980\\
6&3&53010&51556&49066&47227&44368&38684&32719&30173\\
6&4&52524&51776&49679&47681&43541&38258&33349&31438\\
6&5&51918&50469&49394&47461&43222&37016&33242&32181\\
7&1&51609&48501&45332&42928&39691&34271&28475&25531\\
7&2&53100&51299&48965&47105&44313&38719&32702&30051\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots III (knots 9--16), entries 25--30]
\label{def:counted_iii_mid_25_30}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&9&10&11&12&13&14&15&16\\
\midrule
7&3&52537&51740&49647&47691&43557&38290&33492&31422\\
7&4&52018&51558&49929&47432&43179&36867&33499&32189\\
7&5&50531&49900&48816&47435&42966&36413&34117&32608\\
8&1&52813&50767&48176&46160&43257&37748&31672&28766\\
8&2&52607&51615&49639&47752&43688&38675&33516&31253\\
8&3&52267&51608&49731&47469&43203&36983&33624&32083\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots III (knots 9--16), entries 31--36]
\label{def:counted_iii_mid_31_36}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&9&10&11&12&13&14&15&16\\
\midrule
8&4&50304&49367&48582&47398&42940&36309&34034&32706\\
8&5&47124&46890&44523&43199&38752&35850&33397&35218\\
9&1&51725&50991&49474&47862&43913&39280&33549&31063\\
9&2&50843&50459&49374&47514&43282&37277&33540&31883\\
9&3&50115&49901&49113&47382&42946&36295&34033&32694\\
9&4&47855&48595&47823&47393&42946&36304&34035&32693\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots III (knots 9--16), entries 37--42]
\label{def:counted_iii_mid_37_42}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$k$&$v$&9&10&11&12&13&14&15&16\\
\midrule
9&5&100000&33804&36201&34734&37219&29594&38183&23040\\
10&1&45982&45810&45054&44776&43332&37528&33169&31528\\
10&2&45867&46318&45899&45751&43226&36515&33391&32249\\
10&3&44284&45526&45519&45716&43085&36197&33960&32705\\
10&4&39750&42982&41309&44159&36502&32519&30301&30147\\
10&5&0&0&0&0&0&32775&31177&29783\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots III (knots 17--25), entries 1--6]
\label{def:counted_iii_high_1_6}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrrr@{}}
\toprule
$k$&$v$&17&18&19&20&21&22&23&24&25\\
\midrule
1&0&11903&10469&9026&7552&5811&4467&3507&2546&1894\\
2&0&13154&11716&10277&8801&6902&5419&4375&3312&2584\\
3&1&14657&13094&11543&9945&7850&6214&5047&3860&3044\\
3&2&17155&15483&13842&12136&9710&7808&6445&5048&4080\\
3&3&19867&18132&16446&14663&11868&9672&8092&6460&5321\\
3&4&22735&21002&19337&17522&14316&11803&9986&8098&6769\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots III (knots 17--25), entries 7--12]
\label{def:counted_iii_high_7_12}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrrr@{}}
\toprule
$k$&$v$&17&18&19&20&21&22&23&24&25\\
\midrule
3&5&25762&24137&22595&20817&17133&14273&12196&10027&8489\\
4&1&15966&14365&12676&11034&8766&6999&5736&4444&3552\\
4&2&19045&17346&15580&13836&11160&9066&7561&6006&4921\\
4&3&22250&20530&18799&17013&13894&11449&9685&7844&6547\\
4&4&25414&23775&22194&20440&16846&14042&12011&9874&8357\\
4&5&28443&27012&25760&24106&19969&16799&14496&12064&10324\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots III (knots 17--25), entries 13--18]
\label{def:counted_iii_high_13_18}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrrr@{}}
\toprule
$k$&$v$&17&18&19&20&21&22&23&24&25\\
\midrule
5&1&17920&16221&14609&12845&10310&8316&6888&5416&4392\\
5&2&21833&20088&18433&16607&13548&11136&9399&7583&6305\\
5&3&25409&23746&22187&20412&16841&14038&12008&9864&8341\\
5&4&28505&27038&25696&24056&19977&16818&14524&12086&10340\\
5&5&30263&29210&28239&26858&22348&18961&16493&13868&11977\\
6&1&20642&18842&17075&15207&12307&10021&8378&6671&5477\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots III (knots 17--25), entries 19--24]
\label{def:counted_iii_high_19_24}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrrr@{}}
\toprule
$k$&$v$&17&18&19&20&21&22&23&24&25\\
\midrule
6&2&25276&23546&21894&20072&16547&13762&11745&9613&8099\\
6&3&28648&27143&25761&24118&20075&16910&14608&12151&10388\\
6&4&30312&29200&28225&26857&22436&19053&16586&13943&12034\\
6&5&31396&30616&30002&28796&23980&20406&17989&13787&11800\\
7&1&23744&21903&20106&18167&14844&12214&10314&8322&6918\\
7&2&28454&26867&25387&23670&19693&16550&14264&11821&10071\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots III (knots 17--25), entries 25--30]
\label{def:counted_iii_high_25_30}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrrr@{}}
\toprule
$k$&$v$&17&18&19&20&21&22&23&24&25\\
\midrule
7&3&30248&29074&28047&26671&22340&18974&16519&13881&11976\\
7&4&31416&30623&29961&28768&24071&20467&17678&14841&12739\\
7&5&31862&31328&31261&30344&22540&18267&16744&14820&12688\\
8&1&26987&25179&23440&21513&17755&14771&12607&10312&8680\\
8&2&29941&28637&27477&26019&21803&18490&16077&13476&11599\\
8&3&31239&30374&29668&28525&23971&20456&17725&14828&12869\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots III (knots 17--25), entries 31--36]
\label{def:counted_iii_high_31_36}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrrr@{}}
\toprule
$k$&$v$&17&18&19&20&21&22&23&24&25\\
\midrule
8&4&31967&31214&30700&29171&24170&20490&17673&14887&12752\\
8&5&18817&17337&17123&16803&15501&15790&13656&12781&11977\\
9&1&29534&28018&26607&24934&20803&17516&15118&12551&10713\\
9&2&30960&30041&29287&28147&23711&20245&17721&14837&12846\\
9&3&31964&31164&30588&29356&24308&20437&17730&14818&12878\\
9&4&32014&31128&30578&29383&24343&20422&18540&13484&13094\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Counted slots III (knots 17--25), entries 37--42]\label{def:counted_slot_data_last}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrrrrrrr@{}}
\toprule
$k$&$v$&17&18&19&20&21&22&23&24&25\\
\midrule
9&5&22877&22721&22608&22256&19975&18856&15909&13550&3864\\
10&1&30731&29965&29294&28291&23903&20455&17727&14824&12874\\
10&2&31747&31173&30587&29358&24311&20440&17734&14819&12882\\
10&3&31957&31167&30591&29361&24303&20434&17716&14787&12849\\
10&4&30216&29673&31133&26351&24588&12361&12122&12195&11771\\
10&5&33247&24815&43348&14825&13801&13189&12627&11995&11469\\
\bottomrule
\end{tabular}}
\end{definition}
\subsection{Outer-class cutoffs and prefix prices}

\begin{definition}[Stage endpoints by outer class]\label{def:admission_data}
For Lemmas~\ref{lem:relaxed_mark_scores} and~\ref{lem:classical_slot_scores} use the following decreasing outer radii:
\[8190,8188,8185,8180,8175,8170,8168,8165,8163,8160,\]
\[8155,8150,8145,8140,8135,8130,8125,8110,8100,8095,\]
\[8090,8080,8070,8060,8050,8040,8030,8020,8010,8000,\]
\[7990,7980,7972,7960,7950,7940,7930,7920.\]
Definitions~\ref{def:admission_data_next}--\ref{def:admission_data_last} specify the admissible stage endpoints and smooth-slot subclasses.
\end{definition}

\begin{definition}[Reference radii for the outer classes]\label{def:admission_data_next}
In the following lists $e$ is the integer endpoint in units of $10^{-5}$.
At class $R$, use reference radius $8190$ with each of
\[
51000,51250,51400,51500,51600,51700,51770,51830.
\]
At $U$, use both $8190,8030$ with each of $52120,52350,52485$.
At $V$ and $W$, use $8190$ with each of $51830,52120,52350,52485$.
These tests use the stage orders of Lemma~\ref{lem:intermediate_radius_pairings}.
\end{definition}

\begin{definition}[Direct stage transitions]
\label{def:stage_transitions}
At each of $U,V,W,O$ also use the direct transition from order one to order three at $51400$ for the pairs
\[
(8190,52485),(8190,52120),(8110,52485),(8030,52485),(8190,51830).
\]
Retain earlier tests through the weaker classes in the order $R,U,V,W,O$.
At $O$ take their union with the original tests.
\end{definition}

\begin{definition}[Grid cutoffs by outer class]
\label{def:outer_grid_cutoffs}
Round cutoffs down on the fragment mesh and use the tail limits for the indicated class in Lemma~\ref{lem:relaxed_mark_scores}.
For degrees $6658$ through $6805$ use the eight class $R$ tests and these five direct-transition pairs for each of the four remaining classes.
For the smooth slot subclasses above degree $6805$ use the following additional list.
\end{definition}

\begin{definition}[Smooth-slot class conditions]
\label{def:smooth_slot_classes}
Here A denotes the original outer-radius partition switching at $51500$ and $51950$, B the stage partition switching at $51830$ and $52120$, C the unrestricted order-one partition, and D the direct transition at $51400$.
The class determines the eight marked limits in Lemma~\ref{lem:relaxed_mark_scores}.
Apply the three slot cutoffs to each indicated bin polynomial as in Lemma~\ref{lem:classical_slot_scores}.
\end{definition}

\begin{definition}[Smooth slot subclasses, entries 1--6]
\label{def:smooth_slots_1_6}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrr@{}}
\toprule
class&$D$&$e$&partition\\
\midrule
V&8190&52485&D\\
W&8190&52485&D\\
O&8190&52485&A\\
O&8170&52485&B\\
O&8170&52485&A\\
O&8110&52485&B\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Smooth slot subclasses, entries 7--12]
\label{def:smooth_slots_7_12}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrr@{}}
\toprule
class&$D$&$e$&partition\\
\midrule
O&8030&52485&B\\
R&8190&51770&C\\
R&8190&51830&C\\
V&8190&52120&D\\
O&8190&52100&A\\
O&8170&52120&B\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Smooth slot subclasses, entries 13--17]\label{def:admission_data_last}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrr@{}}
\toprule
class&$D$&$e$&partition\\
\midrule
O&8110&52120&B\\
O&8030&52120&B\\
O&8030&52485&A\\
O&8110&52485&D\\
O&8030&52485&D\\
\bottomrule
\end{tabular}}
\end{definition}
\begin{definition}[Cumulative prefix masses and prices]\label{def:prefix_weights}
The integer $m$ is a lower cumulative mass, $e$ is an upper excluded mass and $p$ is the numerator of a price $t:=p/1000$.
Both masses are in billionths on the indicated weight's ordinary denominator.
The row at radius $d$ includes tests admitted through that radius.
At repeated radii the class specifies the next admission.
Definitions~\ref{def:prefix_weights_next}--\ref{def:prefix_weights_last} give the exclusion charges, price recurrence and prefix data.
\end{definition}

\begin{definition}[Integer exclusion charges]\label{def:prefix_weights_next}
At each of the thirteen radii form the integer
\[
 k:=\lceil(75700/22418)(28/97)e\rceil .
\]
For the outer classes use the indicated $k$.
With $h:=\rho/8192$, $z_E:=.22418$ and $z_C:=(\lfloor10^7(1/2-(15585-d+35)h)\rfloor-1)/10^7$, each printed $k$ satisfies $(1-z_C)e/z_E\le(97/28)k$.
\end{definition}

\begin{definition}[Prefix price recurrence]
\label{def:prefix_recurrence}
Let $m_0$ be the indicated baseline and $k_0:=0$.
Starting from $V_0:=m_0$, evaluate
\[
 V_i:=V_{i-1}+(m_i-m_{i-1})\frac{p_i}{1000+p_i}
       -\frac{97}{28}(k_i-k_{i-1})\frac{p_i}{1000}.
\]
Summation by parts gives the priced square completion in Lemma~\ref{lem:intermediate_radius_score}.
The score floor is $\lfloor V_n\rfloor/10^9$.
\end{definition}

\begin{definition}[Classical baseline endpoints]
\label{def:classical_endpoints}
For Lemma~\ref{lem:classical_layered_score} use the full classical interval prefixes, taking the raw excluded mass $e$ in its layer sum.
\end{definition}

\begin{definition}[Largest slot, I, baseline $950996525$, entries 1--5]
\label{def:largest_prefix_i_1_5}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrr@{}}
\toprule
$d$&$m$&$e$&$p$\\
\midrule
8170&971998528&1375&66237\\
8165&972386884&1651&19414\\
8160&972772185&2499&10604\\
8150&973813387&6987&7288\\
8140&974561972&16571&3809\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Largest slot, I, baseline $950996525$, entries 6--9]
\label{def:largest_prefix_i_6_9}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrr@{}}
\toprule
$d$&$m$&$e$&$p$\\
\midrule
8130&975292799&32472&2689\\
8110&977299415&86708&2310\\
8100&977994012&126362&1278\\
8090&978672858&175074&1064\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Largest slot, I, baseline $950996525$, entries 10--13]
\label{def:largest_prefix_i_10_13}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrr@{}}
\toprule
$d$&$m$&$e$&$p$\\
\midrule
8070&980511286&301349&1064\\
8030&984476424&678824&764\\
8020&985055931&800862&192\\
7990&987153411&1237083&192\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Largest slot, II, baseline $954276654$, entries 1--5]
\label{def:largest_prefix_ii_1_5}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrr@{}}
\toprule
$d$&$m$&$e$&$p$\\
\midrule
8170&974255106&1162&70344\\
8165&974618975&1370&21747\\
8160&974979685&2016&11856\\
8150&975961026&5477&8164\\
8140&976659714&12962&4258\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Largest slot, II, baseline $954276654$, entries 6--9]
\label{def:largest_prefix_ii_6_9}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrr@{}}
\toprule
$d$&$m$&$e$&$p$\\
\midrule
8130&977340936&25493&3012\\
8110&979223182&68709&2591\\
8100&979867297&100588&1446\\
8090&980495472&139983&1206\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Largest slot, II, baseline $954276654$, entries 10--13]
\label{def:largest_prefix_ii_10_13}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrr@{}}
\toprule
$d$&$m$&$e$&$p$\\
\midrule
8070&982207908&243011&1206\\
8030&985863725&556236&859\\
8020&986391978&658738&239\\
7990&988313342&1028800&239\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Largest slot, III, baseline $959949577$, entries 1--5]
\label{def:largest_prefix_iii_1_5}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrr@{}}
\toprule
$d$&$m$&$e$&$p$\\
\midrule
8170&977001043&567&93343\\
8165&977297077&613&42577\\
8160&977589625&762&23133\\
8150&978402907&1643&15532\\
8140&978965115&3739&7913\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Largest slot, III, baseline $959949577$, entries 6--9]
\label{def:largest_prefix_iii_6_9}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrr@{}}
\toprule
$d$&$m$&$e$&$p$\\
\midrule
8130&979510236&7492&5559\\
8110&981047081&21507&4699\\
8100&981553485&32522&2690\\
8090&982042987&46728&2197\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Largest slot, III, baseline $959949577$, entries 10--13]
\label{def:largest_prefix_iii_10_13}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrr@{}}
\toprule
$d$&$m$&$e$&$p$\\
\midrule
8070&983408616&86280&2197\\
8030&986224589&221290&1485\\
8020&986614971&269226&553\\
7990&988056376&454538&518\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Largest slot and count, I, baseline $952218936$, entries 1--5]
\label{def:counted_prefix_i_1_5}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrr@{}}
\toprule
$d$&$m$&$e$&$p$\\
\midrule
8170&972923444&1219&69898\\
8165&973307382&1496&19260\\
8160&973688450&2343&10547\\
8150&974693991&6788&7185\\
8140&975433486&16205&3822\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Largest slot and count, I, baseline $952218936$, entries 6--9]
\label{def:counted_prefix_i_6_9}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrr@{}}
\toprule
$d$&$m$&$e$&$p$\\
\midrule
8130&976158121&31781&2712\\
8110&978096784&84879&2288\\
8100&978784019&123710&1289\\
8090&979455196&171416&1056\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Largest slot and count, I, baseline $952218936$, entries 10--13]
\label{def:counted_prefix_i_10_13}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrr@{}}
\toprule
$d$&$m$&$e$&$p$\\
\midrule
8070&981230224&295107&1056\\
8030&985111787&665108&763\\
8020&985684607&784796&191\\
7990&987724819&1212810&188\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Largest slot and count, II, baseline $956188493$, entries 1--5]
\label{def:counted_prefix_ii_1_5}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrr@{}}
\toprule
$d$&$m$&$e$&$p$\\
\midrule
8170&975647872&1019&74173\\
8165&976003314&1229&21427\\
8160&976355698&1871&11747\\
8150&977275081&5257&7966\\
8140&977956558&12475&4288\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Largest slot and count, II, baseline $956188493$, entries 6--9]
\label{def:counted_prefix_ii_6_9}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrr@{}}
\toprule
$d$&$m$&$e$&$p$\\
\midrule
8130&978623713&24486&3056\\
8110&980385874&65817&2553\\
8100&981014435&96287&1472\\
8090&981626721&133919&1195\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Largest slot and count, II, baseline $956188493$, entries 10--13]
\label{def:counted_prefix_ii_10_13}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrr@{}}
\toprule
$d$&$m$&$e$&$p$\\
\midrule
8070&983226364&232270&1195\\
8030&986709464&531057&858\\
8020&987222396&628785&247\\
7990&989033172&981389&233\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Largest slot and count, III, baseline $960789960$, entries 1--5]
\label{def:counted_prefix_iii_1_5}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrr@{}}
\toprule
$d$&$m$&$e$&$p$\\
\midrule
8170&977608962&494&99362\\
8165&977903929&550&38346\\
8160&978195617&724&21321\\
8150&978965272&1675&14481\\
8140&979524832&3796&7838\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Largest slot and count, III, baseline $960789960$, entries 6--9]
\label{def:counted_prefix_iii_6_9}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrr@{}}
\toprule
$d$&$m$&$e$&$p$\\
\midrule
8130&980070143&7497&5606\\
8110&981524793&21202&4606\\
8100&982030521&31956&2732\\
8090&982519929&45805&2235\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Largest slot and count, III, baseline $960789960$, entries 10--13]\label{def:prefix_weights_last}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrr@{}}
\toprule
$d$&$m$&$e$&$p$\\
\midrule
8070&983810328&84297&2151\\
8030&986538113&215713&1479\\
8020&986927481&262411&571\\
7990&988307343&443026&504\\
\bottomrule
\end{tabular}}
\end{definition}
\subsection{Prefix bounds for outer fragment classes and the full classical interval}

\begin{definition}[Relaxed marked prefixes]\label{def:relaxed_prefix_data}
Definitions~\ref{def:relaxed_prefix_data_next}--\ref{def:relaxed_prefix_data_last} specify the ordered entries for the three weights.
\end{definition}

\begin{definition}[Outer fragment classes, I, baseline $952458535$, entries 1--5]\label{def:relaxed_prefix_data_next}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrr@{}}
\toprule
class&$d$&$m$&$e$&$k$&$p$\\
\midrule
V&8190&965693044&9&9&650517\\
V&8175&965889742&10&10&237283\\
W&8175&967315121&37&36&124797\\
O&8170&972924226&1219&1179&36637\\
O&8168&973076388&1281&1239&26056\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Outer fragment classes, I, baseline $952458535$, entries 6--10]
\label{def:outer_prefix_i_6_10}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrr@{}}
\toprule
class&$d$&$m$&$e$&$k$&$p$\\
\midrule
O&8165&973308961&1496&1447&16966\\
O&8163&973462017&1749&1692&12429\\
O&8160&973690799&2343&2267&9717\\
O&8150&974694823&6788&6569&7208\\
O&8145&975065806&10793&10448&4254\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Outer fragment classes, I, baseline $952458535$, entries 11--15]
\label{def:outer_prefix_i_11_15}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrr@{}}
\toprule
class&$d$&$m$&$e$&$k$&$p$\\
\midrule
O&8140&975435882&16205&15690&3514\\
O&8135&975798937&23161&22429&2943\\
O&8130&976161081&31781&30783&2537\\
O&8110&978109802&84879&82288&2305\\
O&8100&978787525&123710&119986&1278\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Outer fragment classes, I, baseline $952458535$, entries 16--20]
\label{def:outer_prefix_i_16_20}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrr@{}}
\toprule
class&$d$&$m$&$e$&$k$&$p$\\
\midrule
O&8095&979125067&146426&142050&1101\\
O&8070&981235664&295107&286608&1053\\
O&8030&985113017&665108&647105&762\\
O&8020&985687443&784796&763894&192\\
O&7990&987730014&1212810&1182086&187\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Outer fragment classes, II, baseline $956452930$, entries 1--5]
\label{def:outer_prefix_ii_1_5}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrr@{}}
\toprule
class&$d$&$m$&$e$&$k$&$p$\\
\midrule
V&8175&969093492&8&8&674354\\
W&8175&970438010&30&29&134946\\
O&8170&975649156&1019&986&38646\\
O&8168&975790112&1066&1031&29070\\
O&8165&976005352&1229&1189&18830\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Outer fragment classes, II, baseline $956452930$, entries 6--10]
\label{def:outer_prefix_ii_6_10}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrr@{}}
\toprule
class&$d$&$m$&$e$&$k$&$p$\\
\midrule
O&8163&976146954&1421&1375&13824\\
O&8160&976358465&1871&1810&10847\\
O&8150&977276445&5257&5088&7991\\
O&8145&977618538&8322&8056&4768\\
O&8140&977959398&12475&12078&3946\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Outer fragment classes, II, baseline $956452930$, entries 11--15]
\label{def:outer_prefix_ii_11_15}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrr@{}}
\toprule
class&$d$&$m$&$e$&$k$&$p$\\
\midrule
O&8135&978293844&17830&17267&3313\\
O&8130&978627139&24486&23718&2862\\
O&8110&980398053&65817&63808&2571\\
O&8100&981018316&96287&93389&1460\\
O&8095&981326506&114181&110769&1262\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Outer fragment classes, II, baseline $956452930$, entries 16--20]
\label{def:outer_prefix_ii_16_20}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrr@{}}
\toprule
class&$d$&$m$&$e$&$k$&$p$\\
\midrule
O&8070&983231906&232270&225581&1189\\
O&8030&986711423&531057&516683&858\\
O&8020&987225837&628785&612038&248\\
O&7990&989038622&981389&956527&232\\
O&7972&989959547&1237008&1206636&31\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Outer fragment classes, III, baseline $961033706$, entries 1--6]
\label{def:outer_prefix_iii_1_6}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrr@{}}
\toprule
class&$d$&$m$&$e$&$k$&$p$\\
\midrule
V&8188&971828350&4&4&881607\\
W&8180&973079599&12&12&211481\\
W&8175&973137131&13&13&127869\\
W&8170&973203702&18&18&60994\\
O&8168&977727194&506&490&51597\\
O&8165&977905811&550&532&34037\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Outer fragment classes, III, baseline $961033706$, entries 7--12]
\label{def:outer_prefix_iii_7_12}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrr@{}}
\toprule
class&$d$&$m$&$e$&$k$&$p$\\
\midrule
O&8163&978023087&601&582&25020\\
O&8160&978198147&724&701&19607\\
O&8150&978966553&1675&1621&14527\\
O&8145&979247699&2563&2481&8714\\
O&8140&979527421&3796&3676&7220\\
O&8135&979801162&5424&5253&6079\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Outer fragment classes, III, baseline $961033706$, entries 13--18]
\label{def:outer_prefix_iii_13_18}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrr@{}}
\toprule
class&$d$&$m$&$e$&$k$&$p$\\
\midrule
O&8130&980073253&7497&7262&5253\\
O&8110&981534341&21202&20555&4633\\
O&8100&982033896&31956&30995&2717\\
O&8095&982280703&38471&37322&2356\\
O&8070&983815238&84297&81870&2153\\
O&8030&986539947&215713&209875&1479\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Outer fragment classes, III, baseline $961033706$, entries 19--24]\label{def:relaxed_prefix_data_last}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrr@{}}
\toprule
class&$d$&$m$&$e$&$k$&$p$\\
\midrule
O&8020&986930568&262411&255422&573\\
O&7990&988312099&443026&431803&504\\
O&7972&988996489&582906&568594&202\\
O&7960&989446896&689527&672956&116\\
O&7950&989808919&786615&768052&48\\
O&7940&990168030&891250&870604&5\\
\bottomrule
\end{tabular}}
\end{definition}
\begin{definition}[Full classical prefixes]\label{def:classical_prefix_data}
Definitions~\ref{def:classical_prefix_data_next}--\ref{def:classical_prefix_data_last} specify the ordered entries for the three weights.
\end{definition}

\begin{definition}[Full classical interval, I, baseline $952496872$, entries 1--5]\label{def:classical_prefix_data_next}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrr@{}}
\toprule
class&$d$&$m$&$e$&$k$&$p$\\
\midrule
V&8190&965839902&9&9&653183\\
V&8175&966182037&10&10&313262\\
W&8175&967604176&37&36&124654\\
O&8170&973021432&1219&1179&35988\\
O&8168&973174809&1281&1239&26164\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Full classical interval, I, baseline $952496872$, entries 6--10]
\label{def:classical_prefix_i_6_10}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrr@{}}
\toprule
class&$d$&$m$&$e$&$k$&$p$\\
\midrule
O&8165&973409498&1496&1447&17047\\
O&8163&973564014&1749&1692&12493\\
O&8160&973795049&2343&2267&9770\\
O&8150&974807018&6787&6568&7241\\
O&8145&975182063&10792&10447&4283\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Full classical interval, I, baseline $952496872$, entries 11--15]
\label{def:classical_prefix_i_11_15}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrr@{}}
\toprule
class&$d$&$m$&$e$&$k$&$p$\\
\midrule
O&8140&975556231&16203&15688&3540\\
O&8135&975923412&23158&22426&2966\\
O&8130&976289713&31777&30780&2558\\
O&8110&978266501&84873&82282&2329\\
O&8100&978944304&123704&119981&1278\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Full classical interval, I, baseline $952496872$, entries 16--20]
\label{def:classical_prefix_i_16_20}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrr@{}}
\toprule
class&$d$&$m$&$e$&$k$&$p$\\
\midrule
O&8095&979284784&146419&142044&1111\\
O&8070&981416750&295100&286601&1063\\
O&8030&985312684&665101&647098&766\\
O&8020&985888258&784790&763888&193\\
O&7990&987935732&1212804&1182080&189\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Full classical interval, II, baseline $956498887$, entries 1--5]
\label{def:classical_prefix_ii_1_5}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrr@{}}
\toprule
class&$d$&$m$&$e$&$k$&$p$\\
\midrule
V&8175&969387914&8&8&680959\\
W&8175&970728042&30&29&134724\\
O&8170&975755634&1019&986&37942\\
O&8168&975897686&1066&1031&29186\\
O&8165&976114860&1229&1189&18919\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Full classical interval, II, baseline $956498887$, entries 6--10]
\label{def:classical_prefix_ii_6_10}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrr@{}}
\toprule
class&$d$&$m$&$e$&$k$&$p$\\
\midrule
O&8163&976257796&1421&1375&13894\\
O&8160&976471367&1871&1810&10905\\
O&8150&977396619&5257&5088&8026\\
O&8145&977742432&8321&8055&4800\\
O&8140&978087041&12473&12076&3974\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Full classical interval, II, baseline $956498887$, entries 11--15]
\label{def:classical_prefix_ii_11_15}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrr@{}}
\toprule
class&$d$&$m$&$e$&$k$&$p$\\
\midrule
O&8135&978425267&17827&17264&3338\\
O&8130&978762371&24483&23715&2884\\
O&8110&980559301&65812&63803&2597\\
O&8100&981179380&96281&93383&1460\\
O&8095&981490258&114176&110764&1272\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Full classical interval, II, baseline $956498887$, entries 16--20]
\label{def:classical_prefix_ii_16_20}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrr@{}}
\toprule
class&$d$&$m$&$e$&$k$&$p$\\
\midrule
O&8070&983415243&232264&225575&1200\\
O&8030&986911886&531051&516677&862\\
O&8020&987427408&628779&612032&249\\
O&7990&989244817&981383&956522&234\\
O&7972&990168621&1237002&1206630&33\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Full classical interval, III, baseline $961078304$, entries 1--5]
\label{def:classical_prefix_iii_1_5}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrr@{}}
\toprule
class&$d$&$m$&$e$&$k$&$p$\\
\midrule
V&8188&971987704&4&4&886286\\
V&8180&972165087&5&5&225282\\
W&8180&973331487&12&12&218315\\
W&8175&973407617&13&13&147242\\
W&8170&973477179&18&18&62372\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Full classical interval, III, baseline $961078304$, entries 6--10]
\label{def:classical_prefix_iii_6_10}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrr@{}}
\toprule
class&$d$&$m$&$e$&$k$&$p$\\
\midrule
O&8168&977836240&506&490&50632\\
O&8165&978016745&550&532&34222\\
O&8163&978135321&601&582&25164\\
O&8160&978312381&724&701&19724\\
O&8150&979087805&1675&1621&14598\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Full classical interval, III, baseline $961078304$, entries 11--15]
\label{def:classical_prefix_iii_11_15}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrr@{}}
\toprule
class&$d$&$m$&$e$&$k$&$p$\\
\midrule
O&8145&979372534&2563&2481&8776\\
O&8140&979655865&3795&3675&7276\\
O&8135&979933243&5423&5252&6125\\
O&8130&980208998&7496&7261&5295\\
O&8110&981693858&21200&20553&4679\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Full classical interval, III, baseline $961078304$, entries 16--20]
\label{def:classical_prefix_iii_16_20}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrr@{}}
\toprule
class&$d$&$m$&$e$&$k$&$p$\\
\midrule
O&8100&982194136&31955&30994&2719\\
O&8095&982443699&38469&37320&2375\\
O&8070&983997130&84294&81867&2173\\
O&8030&986738251&215710&209872&1486\\
O&8020&987130054&262408&255419&576\\
\bottomrule
\end{tabular}}
\end{definition}

\begin{definition}[Full classical interval, III, baseline $961078304$, entries 21--25]\label{def:classical_prefix_data_last}
\leavevmode\par\nobreak
\centerline{\begin{tabular}{@{}rrrrrr@{}}
\toprule
class&$d$&$m$&$e$&$k$&$p$\\
\midrule
O&7990&988516155&443022&431799&506\\
O&7972&989203373&582902&568590&204\\
O&7960&989655689&689523&672952&119\\
O&7950&990019318&786612&768049&51\\
O&7940&990380049&891246&870600&8\\
\bottomrule
\end{tabular}}
\end{definition}
\subsection{Radial charges and cumulative prices}

\begin{definition}[Radial charges and cumulative prices]\label{def:radial_prices}
Put $h:=\rho/8192$, $K(t):=1/(1/2-th)$ and $R(t):=\mu(y>t)$.
For each integer $7920\le t<8190$ use the upper endpoint $R^+(t)$ obtained as follows.
Only the terminal shell contributes.
Definitions~\ref{def:radial_prices_next}--\ref{def:radial_prices_last} specify the tail masses, charges and prices.
\end{definition}

\begin{definition}[Terminal erased slots]\label{def:radial_prices_next}
If the rounded retained degree is $m>t$, its erased slot satisfies $1\le j\le8191-m\le270$.
This slot is below the first maximum-slot boundary $820$, the count cutoff $850$ and the two fragment caps, since $270\cdot48<109751<186253$.
Thus it preserves the retained class $g$.
\end{definition}

\begin{definition}[Two smoothness components]
\label{def:smooth_components}
Put $A_g(m):=\sum_{j=1}^{8191-m} g_j f_g(m+j)$.
In the two smoothness components use the $36$-slot class polynomial at caps $186253$ and $109751$, with respective factors $\lambda^2$ and $1-\lambda^2$.
Multiply each degree coefficient by $A_g(m)^2$.
\end{definition}

\begin{definition}[Directed radial tail mass]
\label{def:radial_tail_mass}
For $m\ge t+36$ take the whole upper mass.
For $t<m<t+36$, use the smaller of the whole upper mass and the upper density times the complementary volume from Lemma~\ref{lem:classical_boundary_credit}.
Sum, divide by the opposite ordinary endpoint on the same weight, apply the normalization of Definition~\ref{def:cell_products}, and round up to billionths.
The expansion with the two factors follows because $U^\flat=U$ on the smooth sector and vanishes elsewhere.
\end{definition}

\begin{definition}[Cumulative radial charge]
\label{def:cumulative_radial_charge}
For a prefix with radius $d_k$ put $r_i:=e_i/10^9$.
Define
\[
\begin{aligned}
 H_k(t)&:=\min(\{r_k,R^+(t)\}\cup\{r_i:d_i\le t\}),\\
 C_k^+&:=10^{-12}\lceil 10^{12}(K(7920)r_k+
    \textstyle\sum_{t=7920}^{8189}(K(t+1)-K(t))H_k(t))\rceil .
\end{aligned}
\]
\end{definition}

\begin{definition}[Units for the radial charges and prices]
\label{def:radial_price_units}
For each weight the two integer vectors below specify the charges $10^{12}C_k^+$ and the cumulative prices $10^6 v_k$ in admission order.
\end{definition}

\begin{definition}[Radial charges for weight I]
\label{def:radial_charges_i}
\[\begin{aligned}
10^{12}(C_k^+)_k:=(&40054,44502,164590,5416002,5691310,6645951,\\
&7769192,10405830,30116564,47864572,71826720,102604421,\\
&140718383,375054500,546074977,646008439,1298599631,2914686928,\\
&3435656889,5293079119).
\end{aligned}\]
\end{definition}

\begin{definition}[Cumulative prices for weight I]
\label{def:radial_prices_i}
\[\begin{aligned}
10^6(v_k)_k:=(&499165423,239549941,93538018,27080762,19703009,12837157,\\
&9413838,7362090,5460193,3233906,2674595,2243300,\\
&1936535,1767271,974564,848751,815488,594044,\\
&157938,156506).
\end{aligned}\]
\end{definition}

\begin{definition}[Radial charges for weight II]
\label{def:radial_charges_ii}
\[\begin{aligned}
10^{12}(C_k^+)_k:=(&35603,133451,4527162,4735862,5459550,6311907,\\
&8309279,23326934,36904647,55291187,78983782,108416926,\\
&290818601,425010405,503738293,1022047448,2327072810,2752452533,\\
&4282615251,5388091829).
\end{aligned}\]
\end{definition}

\begin{definition}[Cumulative prices for weight II]
\label{def:radial_prices_ii}
\[\begin{aligned}
10^6(v_k)_k:=(&520570461,100648770,28561526,21857414,14261832,10472046,\\
&8211218,6053170,3623875,3002088,2524547,2182982,\\
&1970559,1112398,971421,919448,667260,201208,\\
&191231,38095).
\end{aligned}\]
\end{definition}

\begin{definition}[Radial charges for weight III]
\label{def:radial_charges_iii}
\[\begin{aligned}
10^{12}(C_k^+)_k:=(&17806,22254,53384,57830,80062,2247201,\\
&2442463,2668784,3214528,7431442,11365924,16821046,\\
&24024723,33191075,93668725,141034450,169691641,370815467,\\
&944756669,1148014316,1931768351,2536694144,2996792339,3415090305,\\
&3865241646).
\end{aligned}\]
\end{definition}

\begin{definition}[Cumulative prices for weight III]\label{def:radial_prices_last}
\[\begin{aligned}
10^6(v_k)_k:=(&677248916,172256379,166945983,112628063,47720345,38114152,\\
&25598406,19086582,14860484,11004295,6623962,5497298,\\
&4629229,4004840,3546574,2067356,1808060,1659389,\\
&1144063,451190,400071,170136,105255,53610,\\
&21069).
\end{aligned}\]
\end{definition}
\subsection{Small fragments in one slot}

\begin{definition}[Small-fragment mass]\label{def:true_small_mass}
Use physical exponents $\log_x p$. In a slot of total $t$ let $S_a$ be the sum of the exponents at most $a$, including the unrecorded part. Write $S_a^{(36)}$ for its sum over the retained slots.
\end{definition}

\begin{lemma}[Small mass in an unrestricted slot]\label{lem:true_small_slot}
Under the unrestricted fragment law at total $t>a>0$, one has $\Pr(S_a\le s\mid t)\le s/a$ for $0\le s<a$.
\end{lemma}
\begin{proof}
Take a cap at least $t$ and record at $a$. Lemma~\ref{lem:pre_fragments} gives total-size density one. Put $f(u)=\mathbf1_{u>a}/u$ and let $w(z)=\sum_{k\ge1} f^{*k}(z)/k!$ on the positive half-line. Only $k<z/a$ can contribute. For $z>a$ one has
\[
 z w(z)=1+\int_a^{\max(a,z-a)} w(v)\,\d v .
\]
Indeed, multiplying the $k$-fold convolution by the sum of its $k$ arguments cancels one denominator. The $k$ identical choices leave $(k-1)!$ in the denominator. The term $k=1$ gives one. Since $w=0$ on $[0,a]$, induction on intervals of length $a$ gives $w(z)\le1/a$: at $z>a$ the right side is at most $1+(z-2a)_+/a\le z/a$.

The component with no recorded fragment gives $S_a=t$. On $0\le u<a$ the other components have density $\rho_D(u/a)w(t-u)=w(t-u)$ for $S_a=u$, by the product measure in Lemma~\ref{lem:pre_fragments}. Integrating through $s$ gives the bound.
\end{proof}

\subsection{Ordinary completion}

\begin{definition}[Moduli in a completion block]
\label{def:completion_moduli}
Let $m\asymp M$, $N:=x/M$ and $q\asymp Q$. For each squarefree modulus under consideration choose one factorization $q=rv$ with $r\asymp R$, $v\asymp V$ and $RV\asymp Q$. Choose unit classes $a_q$ agreeing modulo every common divisor. Let $\psi$ be smooth of compact support in $(0,\infty)$, let $|\alpha_m|\le\tau(m)^{O(1)}$ and set $H:=x^\epsilon\max(1,Q/N)$ for fixed $\epsilon>0$. All scales here are between $1$ and $O(x)$.
\end{definition}
\begin{lemma}[Completion on moduli with a common divisor]\label{lem:ordinary_divisor_completion}
For the moduli of Definition~\ref{def:completion_moduli}, let $E_q$ denote the discrepancy in $\sum_{mb\equiv a_q\bmod q}\alpha_m\psi(mb/x)$ from $\sum_{(m,q)=1}\alpha_m x\int\psi/(mq)$ on the indicated $m$ block. Then
\[
 (x^{-1}\sum_q|E_q|)^2\ll x^{o(1)}(H^2Q/(M\sqrt R)+H^2/R+H/V)+O(x^{-10}).
\]
If $N>Qx^{2\epsilon}$, the left side is $O(x^{-10})$.
\end{lemma}
\begin{proof}
Poisson summation in $b$ gives the stated zero frequency. Write $e_q(t):=\exp(2\pi\mathrm{i}t/q)$. The other terms have phases $e_q(ha_q\overline m)$ and amplitudes $x\widehat\psi(hx/(mq))/(mq)$, where $\overline m$ is the inverse modulo $q$. Rapid decay permits truncation at $0<|h|\le H$ with error $O(x^{-20})$ after summation, and gives the last assertion. After extracting $N/Q$, the amplitudes and their $j$th derivatives in $m$ are $O_{j,\psi}(M^{-j})$ for each fixed $j$, by rapid decay of all derivatives of the transform.

Insert a unit phase at each $q$ to take its absolute value. Fix $r$ and apply Cauchy--Schwarz in $m$ to remove $\alpha_m$, at squared cost $Mx^{o(1)}$. Majorize the remaining $m$ interval by a smooth cutoff on its dyadic scale. In the resulting square, two pairs $(v,h),(w,j)$ give a sum on units modulo $K:=r[v,w]$ with phase $e_K(c\overline m)$ and smooth weight on scale $M$. Its absolute value is
\[
 \ll x^{o(1)}(\sqrt K+M(c,K)/K).
\]
Indeed the zero frequency after Poisson summation in $m$ is a Ramanujan sum of size at most $(c,K)$. At nonzero frequency $b$ Lemma~\ref{lem:pre_complete_inverse} gives $\tau(K)^{O(1)}\sqrt{K(b,K)}$. For $Y\ge1$, summing $\sqrt{(b,K)}$ over $1\le|b|\le Y$ costs at most $2Y\sum_{d\mid K}d^{-1/2}$. Summing the rapidly decreasing transform on dyadic intervals gives the displayed bound, also for $M>K$.

The common unit residue modulo $r$ gives $(c,r)=(hw-jv,r)$ since $v,w,(v,w)$ are units there. Thus $(c,K)/K\le(hw-jv,r)/r$. Each signed product $hw$ or $jv$ is nonzero of size $O(HV)$ with $x^{o(1)}$ representations. For fixed $hw$, equality costs $r$ and the sum of the gcd's over distinct remaining product values costs $O(HV\tau(r))$ by summing over divisors of $r$. Since $K\ll Q^2/R$, the sum of the preceding complete estimates at fixed $r$ is at most
\[
 x^{o(1)}((HV)^2 Q/\sqrt R+MHV(1+HV/R)).
\]
Using at most $O(R)$ choices for $r$ and restoring $N/Q$, the squared normalized bound is the last expression times $x^{o(1)}R^2/(Q^2M)$, where the factors follow from Cauchy--Schwarz, $MN=x$ and the sum over $r$. This gives the three asserted terms.
\end{proof}

\begin{definition}[One detected shift]\label{def:lift_profiles}
Use Definition~\ref{def:pre_compatible_profiles} with $k=37$, $\rho=.296$, $\zeta=1$ and $S\le1$.
At shift $i$ take retained profiles $U,V$ of total support at most one each.
Put $J_i(U,V):=(\rho/I)\int UV\,\d\nu_1^{36}$.
\end{definition}

\begin{definition}[Ordinary normalization]\label{def:lift_normalization}
In Definition~\ref{def:lift_profiles} take the presieved class modulo $W$.
Let $D_x$ be the sum of the outer squares on $[x,2x)$ in this class.
Write $U_x,V_x$ for the retained divisor sums of Definition~\ref{def:pre_sampled_divisor_coefficients}.
\end{definition}

\begin{definition}[Mixed lift]\label{def:lift_mixed}
For $0<z_1,z_2\le .4149$ put $Z_j=x^{z_j}$.
Write $\mathcal M_\psi$ for the sum of $U_x(n)V_x(n)L_{Z_1}(n+h_i)L_{Z_2}(n+h_i)\psi((n+h_i)/x)$
over the class in Definition~\ref{def:lift_normalization}, divided by $D_x$.
\end{definition}

\begin{definition}[Auxiliary coefficients]\label{def:lift_coefficients}
With Definition~\ref{def:pre_selberg_coefficients} put
$\alpha_m:=\sum_{[d,e]=m}\lambda_d^{Z_1}\lambda_e^{Z_2}$.
On a block $m\asymp M$ put $N=x/M$.
Take $\psi$ smooth of compact support in $(0,\infty)$.
\end{definition}

\begin{definition}[Counting error]\label{def:lift_error}
Expand $\mathcal M_\psi$ in its four divisors.
Let $\mathcal E_\psi$ be the normalized sum of the nonzero Poisson frequencies in the remaining integer variable, keeping all coefficients and congruence conditions.
\end{definition}

\begin{lemma}[Ordinary lift reduction]\label{lem:longer_nominal_short_lifts}
For each shift in Definitions~\ref{def:lift_profiles}--\ref{def:lift_error},\newline
$\mathcal M_\psi-\mathcal E_\psi=\allowbreak J_i(U,V)\int\psi/\max(z_1,z_2)+o(1)$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:pre_pairing}, since $2\rho S<1$,
\[
 D_x\sim\frac{xI}{WB_R^{37}},\qquad B_R=\rho B_x .
\]
Let $D,E$ be the two retained divisor products. Each divides a contributing root product by Lemma~\ref{lem:pre_coefficients}. Thus
\[
 q:=W[D,E]\le x^{.592+o(1)},\qquad m\le Z_1 Z_2\le x^{.8298}.
\]
The presieve excludes the primes dividing the nonzero shift differences for all sufficiently large $x$. A compatible assignment therefore specifies one unit class $a_q$ for $n+h_i$ modulo $q$. For $(m,q)>1$ the class contains no multiple of $m$. Otherwise put $n+h_i=mb$. Poisson summation in $b$ gives zero frequency $x\int\psi/(mq)$. After subtracting the other frequencies this is precisely the density from the Chinese remainder theorem.

Apply Lemma~\ref{lem:pre_kernels} to this density after extracting $x\int\psi/W$. The retained arrays are bounded and the two auxiliary diagonal arrays are bounded by $1/G_{Z_1}$ and $1/G_{Z_2}$ by Lemma~\ref{lem:pre_selberg}. For $p>w_0$ the sum of the absolute entries of the independent kernel is
\[
 (1+36/(p-1))(1+1/(p-1)).
\]
The actual kernel differs by $O(p^{-2})$ in this sum norm. The product of the larger norms through the largest possible root prime is $O(B_R^{37})$ by the prime harmonic estimate, since all four supports are bounded by fixed powers of $x$. Telescoping the product, including the two factors $B_R^{-36}$ from sampling, bounds the error by
\[
 O\left(B_R^{-72}B_x^{-2}B_R^{37}\sum_{p>w_0}p^{-2}\right)
 =o(B_R^{-36}/B_x).
\]
Here the implied constant may depend on the two fixed positive levels.

For the independent auxiliary factor expand $(d,e)=\sum_{r\mid d,e}\varphi(r)$. Using the diagonal variables of Lemma~\ref{lem:pre_selberg} gives
\[
 \begin{aligned}
 \sum_{d,e}\frac{\lambda_d^{Z_1}\lambda_e^{Z_2}}{[d,e]}
 &=\sum_r\varphi(r)
 \left(\sum_{r\mid d}\frac{\lambda_d^{Z_1}}d\right)
 \left(\sum_{r\mid e}\frac{\lambda_e^{Z_2}}e\right)\\
 &=\frac{G_{\min(Z_1,Z_2)}}{G_{Z_1}G_{Z_2}}
 =\frac{1+o(1)}{B_x\max(z_1,z_2)} .
 \end{aligned}
\]
The independent retained factor is $B_R^{-36}$ times the harmonic pairing. By Lemma~\ref{lem:pre_pairing} the latter converges to $\int UV\,\d\nu_1^{36}$, also for exact marginals. Multiplying by $x\int\psi/W$ and dividing by $D_x$ leaves the factor $B_R/(IB_x)=\rho/I$ in addition to $\int\psi/\max(z_1,z_2)$. Indeed, the normalized error is bounded by
\[
 \frac{x}{WD_x}\,o(B_R^{-36}/B_x)
 =o\left(\frac{B_R}{IB_x}\right)=o(1).
\]
This estimates only the zero frequency. The term $\mathcal E_\psi$ contains all the remaining frequencies.
\end{proof}

\begin{definition}[Coherent discrepancy sum]\label{def:lift_coherence}
On a block of Definition~\ref{def:lift_coefficients} with $q\asymp Q$, let
$\mathcal R_C:=\sup_a\sum_q\tau(q)^C|E_q(a_q)|$.
Use the compatible moduli of Definition~\ref{def:pre_compatible_profiles}, the coherent classes of Definition~\ref{def:completion_moduli} and the discrepancies of Lemma~\ref{lem:ordinary_divisor_completion}.
\end{definition}

\begin{lemma}[Counting the compatible assignments]\label{lem:lift_assignments}
For some fixed $C$, $D_x|\mathcal E_\psi|\ll\sum_{M,Q}\mathcal R_C$ over the dyadic blocks.
\end{lemma}
\begin{proof}
Fix a block. The combined coefficient $\alpha_m$ is independent of $q$ and of the retained assignment. There are at most $\tau(m)^2$ pairs of divisors with least common multiple $m$. By Lemma~\ref{lem:pre_selberg}, $|\alpha_m|\le\tau(m)^4$. In particular the condition $(m,q)=1$ stays in the discrepancy. It is automatic in the original progression, and it restricts the zero frequency to the same set of $m$.

For a fixed $q$ let $j$ count the primes dividing $q/W$. For each such prime compatibility forces all its occurrences into one retained slot. Choose the slot in at most $36$ ways. The prime occurs in the first divisor product, in the second, or in both. Hence at most $108^j$ assignments are possible. By Lemma~\ref{lem:pre_coefficients} the product of the two retained coefficients is $O(\tau(q)^2)$.

At every prime occurring outside $W$ in any of these moduli choose one of the $36$ slots independently and uniformly. Use the residue $h_i-h_k$ for a choice of slot $k$, and the fixed presieved residue for $n+h_i$ on $W$. Each outcome is a single coherent unit system. For a specified assignment at $q$ the probability of matching all its slots is $36^{-j}$. Thus its absolute discrepancy is at most $36^j$ times the expectation of $|E_q(a_q)|$. The expected sum over $q$ is bounded by the supremum in Definition~\ref{def:lift_coherence}, since
\[
 \tau(q)^2 (108\cdot36)^j\le\tau(q)^{14}.
\]
More explicitly, for a compatible assignment $\gamma$ let $a(q,\gamma)$ be its residue and $c(q,\gamma)$ the product of its retained coefficients. On this block we have
\[
 \begin{aligned}
 \left|\sum_q\sum_{\gamma}c(q,\gamma)E_q(a(q,\gamma))\right|
 &\ll\sum_q \tau(q)^2 108^j36^j\,\mathbb E_a|E_q(a_q)|\\
 &\le\mathbb E_a\sum_q\tau(q)^{14}|E_q(a_q)|
 \le\mathcal R_{14},
 \end{aligned}
\]
where $j$ depends on $q$. The expectation is taken over one choice of slots for the whole block. No choice of a different maximizing residue at each modulus is required. Summing over blocks proves the assertion. Any further partition by the sizes of modulus factors can be made before the averaging, with one factorization per modulus in each part.
\end{proof}

\begin{definition}[Mean on the units]\label{def:lift_unit_mean}
On a block of Definition~\ref{def:lift_coefficients} let $C_q$ be the sum of
$\alpha_m\psi(mb/x)$ over $(mb,q)=1$, divided by $\varphi(q)$.
Put $C_q^0:=\sum_{(m,q)=1}\alpha_m x\int\psi/(mq)$.
\end{definition}

\begin{lemma}[Replacing the unit mean]\label{lem:lift_unit_mean}
For every fixed $C\ge0$, $\sum_{q\le x^{.593}}\tau(q)^C|C_q-C_q^0|\ll Mx^{o(1)}$.
\end{lemma}
\begin{proof}
For each $m$ coprime to $q$, invert the condition $(b,q)=1$.
Summation of a smooth function on the progression $d\mid b$ gives
\[
 \begin{aligned}
 \sum_{(b,q)=1}\psi(mb/x)
 &=\sum_{d\mid q}\mu(d)\left(\frac{x}{md}\int\psi+O_\psi(1)\right)\\
 &=\frac{\varphi(q)}q\frac{x}{m}\int\psi+O_\psi(\tau(q)).
 \end{aligned}
\]
The first error is uniform in the step, by the bounded total variation of $\psi$. Divide by $\varphi(q)$, multiply by $\alpha_m$ and sum. Since $q/\varphi(q)\le\tau(q)$, the absolute error after weighting is bounded by a constant times
\[
 \left(\sum_{m\asymp M}|\alpha_m|\right)
 \left(\sum_{q\le x^{.593}}\frac{\tau(q)^{C+2}}q\right)\ll Mx^{o(1)}.
\]
Indeed, given $\delta>0$, the divisor bound gives
\[
 \sum_{m\asymp M}|\alpha_m|\ll_\delta Mx^\delta,\qquad
 \sum_{q\le x^{.593}}\frac{\tau(q)^{C+2}}q
 \ll_{\delta,C} x^\delta(1+\log x).
\]
Taking $\delta$ arbitrarily small proves the estimate uniformly in the block.
\end{proof}

\begin{definition}[Separated coefficients]\label{def:lift_separated}
Take a smooth compactly supported cutoff $\xi$ on $(0,\infty)$ equal to one wherever $b/N$ occurs on the support in Definition~\ref{def:lift_coefficients}.
Put $\alpha_t(m)=\alpha_m(m/M)^{\mathrm{i}t}$ and $\beta_t(b)=\xi(b/N)(b/N)^{\mathrm{i}t}$.
\end{definition}

\begin{definition}[Moduli for the separated coefficients]\label{def:lift_ranges}
Take $N\le\sqrt{x}$. Use either the classical range $q\le x^{1/2-\eta}$ for fixed $\eta>0$ or the singly dense family with the length, density and level restrictions of Lemma~\ref{lem:pre_single_smooth}.
\end{definition}

\begin{lemma}[Smooth convolution on a block]\label{lem:lift_smooth_block}
Under Definition~\ref{def:lift_ranges}, $\mathcal R_C\ll_{A,C}x(\log x)^{-A}$ for each fixed $A,C>0$.
\end{lemma}
\begin{proof}
Use the classical range of Lemma~\ref{lem:pre_bilinear} or the singly dense range of Lemma~\ref{lem:pre_single_smooth}, with the fixed length and level margins required there. The lower bound $N\gg x^{.1702}$ follows from $M\le x^{.8298}$. For $|t|\le\log x$ the long coefficient has the original divisor bound. The rescaled derivatives of the short coefficient of order $j$ are $O_j((1+|t|)^j)$. In the classical range this coefficient also satisfies the auxiliary Siegel--Walfisz condition. Indeed, for an auxiliary coprimality condition invert its divisors and sum the smooth function in each primitive class of the small modulus. The error on each progression is $O(1+|t|)$ by total variation. The same error holds for the average on units. The number of divisors of an auxiliary integer of polynomial size is $x^{o(1)}$, which permits every logarithmic saving relative to $N$.

Set $f(s)=\psi(e^s)$ and $\widehat f(t)=\int_{\mathbb R} f(s)e^{-\mathrm{i}ts}\,\d s$. Since $MN=x$, Fourier inversion gives
\[
 \alpha_m\psi(mb/x)=
 \frac{1}{2\pi}\int_{\mathbb R}\widehat f(t)\alpha_t(m)\beta_t(b)\,\d t .
\]
This identity holds also outside the support by the choice of $\xi$. Apply it both in the primitive progression and in the unit mean of Definition~\ref{def:lift_unit_mean}. For $|t|\le\log x$ the indicated estimates are uniform with the stated derivative bounds. The integral of $|\widehat f|$ is bounded independently of $x$.

For the remaining frequencies the absolute convolution is bounded by a fixed power of $\tau$ on a fixed multiple of $[1,x]$. Lemma~\ref{lem:pre_progression_moment} with error exponent $.1$, summed with the fixed weights over $q\le x^{.593}$, gives $O(x(\log x)^B)$ for some fixed $B$, both in the progression and for its unit mean. Here the additive errors sum to $O(x^{.693+o(1)})$ and $\sum_{q\le x}\tau(q)^K/q$ is bounded by a fixed power of $\log x$ for each fixed $K$. Repeated integration by parts gives
$\int_{|t|>\log x}|\widehat f(t)|\,\d t\ll_{A,B}(\log x)^{-A-B-1}$.
Write $S_q(a_q)$ for the sum in the progression. The preceding bounds apply to every coherent choice, so
\[
 \begin{aligned}
 \mathcal R_C &\le \sup_a\sum_q\tau(q)^C |S_q(a_q)-C_q|
       +\sum_q\tau(q)^C|C_q-C_q^0|\\
 &\ll_{A,C}x(\log x)^{-A}+Mx^{o(1)}
 \ll_{A,C}x(\log x)^{-A}.
 \end{aligned}
\]
In the second line we used Lemma~\ref{lem:lift_unit_mean} and $M\le x^{.8298}$.
\end{proof}

\begin{lemma}[An inverse sum after a shift by a modulus factor]\label{lem:ordinary_inverse_shift}
Let $K=rL$ be squarefree. Let $W$ be smooth on a fixed multiple of a dyadic interval of length $M$, supported there with derivatives $W^{(j)}\ll_j M^{-j}$. Put $D:=(c,L)$. Then
\[
 M^{-1}|\sum_{(m,K)=1}W(m)e_K(c\overline m)|
 \ll x^{o(1)}((r/M)^{1/2}+(D/L)^{1/4}+(LD)^{1/4}/\sqrt M)
\]
for $1\le M,K\le x^{O(1)}$.
\end{lemma}
\begin{proof}
Write the inverse phase with its unit indicator as $f_r(m)f_L(m)$ by the Chinese remainder theorem, including the unit indicators in the factors. If $M<4r$ the first term suffices. Otherwise set $J:=\lfloor M/(2r)\rfloor$. Average the sum over the translates $m\mapsto m+ir$, $1\le i\le J$. The factor $f_r$ is common to all the translates. Cauchy--Schwarz in $m$ removes it at squared cost $O(M)$ since the translated supports lie in an interval of length $O(M)$. In the expanded square the diagonal terms cost $O(M^2/J)$. For shift difference $d$, $1\le d<J$, each inner sum has a smooth weight on scale $M$ and the factor $f_L(m+dr)\overline{f_L(m)}$.

After completion modulo $L$, at a prime $p\mid L$ with $p\nmid cd$ the local phase at any frequency has the form $bu+A/(u+dr)-A/u$ with $A\ne0\bmod p$. Its two distinct simple poles preclude an Artin--Schreier difference, since every pole of $g^p-g$ has order divisible by $p$. Lemma~\ref{lem:pre_two_inverse_poles} bounds the local sum by $O(\sqrt p)$. At the remaining primes use $p$. Consequently every complete coefficient is $\ll x^{o(1)}\sqrt{L(c,L)(d,L)}$. The sum of the absolute Fourier weights in Poisson summation is $O(1+M/L)$ by rapid decay. Thus the incomplete correlation is bounded by $x^{o(1)}(M/\sqrt L+\sqrt L)\sqrt{D(d,L)}$.

Each difference occurs at most $2J$ times and $\sum_{d\le J}\sqrt{(d,L)}\le J\sum_{k\mid L}k^{-1/2}$. Dividing the Cauchy bound by $M^2$ gives
\[
 \ll x^{o(1)}(J^{-1}+\sqrt{D/L}+\sqrt{LD}/M),
\]
where the three terms come from the diagonal and the two terms of the completed correlation, respectively. Take square roots and use $J\gg M/r$.
\end{proof}

\begin{lemma}[Completion after shifting by a varying divisor]\label{lem:varying_divisor_completion}
With the notation of Lemma~\ref{lem:ordinary_divisor_completion}, one has
\[
 (x^{-1}\sum_q|E_q|)^2\ll x^{o(1)}[H^2(\sqrt{V/M}+Q^{-1/4}+Q^{1/4}/\sqrt M)+H/V]+O(x^{-10}).
\]
\end{lemma}
\begin{proof}
Fix $r$ after Poisson summation and Cauchy--Schwarz as in Lemma~\ref{lem:ordinary_divisor_completion}. For the two pairs $(v,h),(w,j)$ put $g:=(v,w)$, $L:=rw/g$, $K:=vL$ and $c:=ha_{rv}w/g-ja_{rw}v/g$. The modulus $K$ is squarefree. The phases combine to $e_K(c\overline m)$ on its units. Coherence modulo $r$ gives $(c,r)=(hw-jv,r)$. Every prime dividing $w/g$ is coprime to $v/g$ and to $a_{rw}$, so $(c,w/g)=(j,w/g)$. Consequently $D:=(c,L)\le (hw-jv,r)(j,w)$.

For $hw=jv$ use the trivial interval bound $O(M)$. There are $O(HVx^{o(1)})$ such quadruples since each nonzero signed product of size $O(HV)$ has $x^{o(1)}$ representations. For $hw\ne jv$ shift by $v$ in Lemma~\ref{lem:ordinary_inverse_shift}; here $L\asymp Q/g$. Its normalized bound is at most
\[
 x^{o(1)}[\sqrt{V/M}+(Q^{-1/4}+Q^{1/4}/\sqrt M) (g(j,w)(hw-jv,r))^{1/4}].
\]
Each of the three gcd factors has first moment $O((HV)^2x^{o(1)})$ over the off-diagonal quadruples. For $g$ sum $d$ over common divisors $d\ll V$, counting $O((V/d)^2)$ pairs divisible by $d$. For $(j,w)$ the corresponding pair count is $O((H/d)(V/d))$ for $d\ll\min(H,V)$, since $j\ne0$. For the remaining gcd, each nonzero difference $k:=hw-jv$ has $O(HVx^{o(1)})$ representations by choosing the first product and factoring both products. Moreover $\sum_{0<|k|\ll HV}(k,r)\ll HV\tau(r)$ by summing over divisors of $r$. Enlarging the allowed index sets to all dyadic entries preserves each upper bound. H\"older's inequality with four exponents equal to four, using the constant one as the fourth factor, bounds the sum of the fourth roots by $(HV)^2x^{o(1)}$. Multiply the summed interval estimates by $x^{o(1)}R^2/(Q^2M)$ from Lemma~\ref{lem:ordinary_divisor_completion} and use $RV\asymp Q$. The equal-product term gives $H/V$.
\end{proof}

%% file: 30_proof.tex
\subsection{A trial of radius \texorpdfstring{$.296$}{.296}}

\begin{definition}[Five-prime correction]\label{def:angular_five_prime_correction}
Set $a:=.40406$, $I_0:=.342$ and $c:=.4040605$. Let $E_a$ consist of squarefree products in $[x,2x)$ of five primes with every pair product below $x^a$. Set $b:=24\mathbf1_{E_a}$ and $\varrho:=\mathbf1_{\mathbb P}-b$.
\end{definition}

\begin{definition}[Modulus ranges]\label{def:angular_modulus_ranges}
For $.49999\le v\le .52595$ put $g:=.00006+.52595-v$. Let $\mathcal Q_v$ consist of the triply $x^{g+.000002}$-densely divisible divisors $q\le x^{v+.0000001}$ of a fixed squarefree product $D$.
\end{definition}

\begin{definition}[Discrepancy on a range]\label{def:angular_range_discrepancy}
For every fixed $A,K>0$ let $\mathcal D_v(f)$ denote the uniform bound $\sum_{q\in\mathcal Q_v}\tau(q)^K|\Delta_J(f;q,u)|\ll_{A,K}x(\log x)^{-A}$ for all $D$, units $u$ modulo $D$ and intervals $J\subseteq[x,2x)$. Use the coprime mean of Lemma~\ref{lem:pre_distribution}.
\end{definition}

\begin{lemma}[Angular minorant]\label{lem:angular_prime_minorant}
For every $v$ in Definition~\ref{def:angular_modulus_ranges}, $\mathcal D_v(\varrho)$ holds.
\end{lemma}
\begin{proof}
Put $\omega:=(v-.5)_+/2+.00000025$, $d:=g+.000005$ and $\theta:=.5+2\omega$. The level retreat is at least $.0000004$ and the gap retreat is $.000003$. Each modulus also has orders one and two by the extreme splits in the recursive definition. We verify the three inputs of Definition~\ref{def:pre_angular_switch_inputs} on this one family.

First consider a shorter factor of exponent $\gamma\in[a-10^{-10},.46]$. The bounds
\[
 \max\{12\omega+6d,16\omega+7d,.3+8\omega+3.2d\}<a-10^{-10},
 \qquad 2(.46)+4\omega+2d<1
\]
hold at $v=.49999,.5,.52595$ by substitution, hence throughout by affinity on either side of $.5$. Also $.46<.5-2\omega$. Thus Lemma~\ref{lem:pre_three_incidence_angular} gives the bilinear estimate with the required auxiliary coprimality uniformity. For $.46\le\gamma\le .5$ use order two in Lemma~\ref{lem:pre_bilinear} with $\sigma=.04001$. The same three endpoint checks give $68\omega+14d<1$ and $56\omega+16d+4\sigma<1$. The uniform estimates apply to the localized coefficients of Lemma~\ref{lem:pre_ordered}.

Second, $a+\theta<1$ and $.25+7\omega+2d<I_0$, so Lemma~\ref{lem:pre_long_smooth} supplies the long smooth factor estimate. Third, put $s_3:=.095939$. At the three endpoints $1/18+28\omega/9+2d/9<s_3<.5-c$. Therefore the three lengths with exponents in $[1-2c,c]$ and pair sums at least $1-c$ meet Lemma~\ref{lem:pre_three_smooth}, with fixed slack in every length.

Finally $1/10<1-2a<1-I_0-a<I_0<a<c<1/2$, $2/5<a<5/12$, $2I_0+3a<2$, $3I_0+7a<4$ and $2I_0+a>1$. An eligible pair in Definition~\ref{def:pre_first_pair} has exponent between $a$ and $1-3(1-2a)+o(1)<.46$. Its positive boundary boxes obey the first estimate with the same slack. Each group has an interval prime factor, so Lemma~\ref{lem:pre_prime_interval_factor} gives the required Siegel--Walfisz bound. Lemma~\ref{lem:pre_angular_switch} now gives $\mathcal D_v(\varrho)$ with precisely the correction of Definition~\ref{def:angular_five_prime_correction}.
\end{proof}

\begin{definition}[Physical cells]\label{def:angular_physical_cells}
Set $s:=.296$, $N:=8192$, $h:=s/N$, $\lambda:=.49999$ and $[z]_h:=\lfloor z/h\rfloor$. Take $R=x^s$, $\zeta=1$, $su_0<.00006$. Physical sizes are $s|X|,su$. For $j:=\lceil s|X|/h\rceil>0$ rescale the fragments of $X$ by $jh/(s|X|)$.
\end{definition}

\begin{definition}[Grades]\label{def:angular_grades}
Set $(d_0,d_1,d_2):=(.0985,.1303,.1705)$. The grade of a root is the least $l$ such that every rescaled fragment is at most $d_l$. Take bounded symmetric profiles on $37$ coordinates, zero off the graded roots with $\sum j\le N$, with null discontinuity set and positive ordinary mass $I$.
\end{definition}

\begin{definition}[Face masses]\label{def:angular_face_masses}
At a detected shift take the exact marginal on $36$ coordinates. Its degree $i$ is the ceiling of the sum of their physical sizes divided by $h$. Its mass on a restriction is $s/I$ times the squared harmonic norm there, summed over the detected shifts. Denote the total by $G$ and the lower limiting prime score by $P$.
\end{definition}

\begin{definition}[Fragment tests]\label{def:angular_fragment_prefix_tests}
Put $A:=.0355$ and $D:=.0588$. For a retained root let $U(p)$ be the sum of physical fragments above $p$, $F(p)$ the sum below $p$ including the residual mass and $n(p)$ the count of rescaled fragments above $p$. The test $T(r,g)$ requires $2F(p)\ge rp-g$ for $g<p\le A$.
\end{definition}

\begin{definition}[First two groups]\label{def:angular_strong_groups}
Both groups require $T(3,.00006)$. Group $0$ requires grade zero, $U(A)\le .1573$ and $n(D)\le1$. Group $1$ requires $U(A)\le .210$, $U(.0505)\le .1909$ and either grade zero with $n(.0809)\le1$ or grade one with $n(.0696)\le1$.
\end{definition}

\begin{definition}[Last two groups]\label{def:angular_weak_groups}
Group $2$ requires $T(1,.00030)$ and $U(A)\le .2297$, $U(D)\le .2259$, $U(.0665)\le .2073$. Group $3$ accepts every graded root. Assign the first passing group in increasing order.
\end{definition}

\begin{definition}[Short and exterior restrictions]\label{def:angular_short_exterior_restrictions}
Set $e:=[\lambda]_h-N$, $k_0:=[\lambda/2]_h$ and $k:=[.255]_h$. Degrees through $e$ are early. Remaining degrees through $k_0$ are short, as are groups $0,1$ through $k$. All other restrictions are exterior. Use one restriction per degree and group.
\end{definition}

\begin{definition}[Pairing cutoffs]\label{def:angular_pairing_cutoffs}
Set $d:=.52130$, $l:=.51830$. Let $C(w)$ have successive rows $(w,w,d,l)$, $(w,d,l,\lambda)$, $(d,l,l,\lambda)$ and $(l,l,\lambda,\lambda)$. Index rows by short groups and columns by exterior groups, from zero. Set $C_p:=C(.52484)$ and $C_\varrho:=C(.52595)$.
\end{definition}

\begin{lemma}[Prime pairings at the angular cutoffs]\label{lem:angular_prime_pairings}
The short prime Gram is geometric. A mixed prime or minorant entry vanishes through its cutoff in $(i+j)h$.
\end{lemma}
\begin{proof}
Let $q$ be a compatible modulus, $u:=\log_x q$ and $t$ the applicable cutoff. If $t=\lambda$, use Lemmas~\ref{lem:pre_distribution} and~\ref{lem:pre_bilinear}, grouping the two largest primes of $E_a$ against the other three. Otherwise use the following orders and initial gaps $(r,g)$ for the three cutoffs in decreasing order.
\[
 (3,.00006),\qquad (2,.00019),\qquad (1,.00030).
\]
For a surviving prime of exponent $p>g$, it suffices that the mass of smaller fragments on both roots be at least $rp-g$, or that the mass at least $p$ plus $rp$ be at most $t+g$. Indeed the deleted mass, including multiplicities, is at most $t-u+o(1)$. The second test bounds the surviving upper mass directly. Either gives Lemma~\ref{lem:pre_dense} with gap $g+t-u+o(1)$.

Through $A$ use the prefix tests. For groups $0,2$ the two lower bounds add to $2p-.00018$ above $.00030$. Below that point group $0$ alone supplies $2p-.00019$ whenever $p>.00019$. At order one either strong group suffices alone, and two weak tests suffice together.

For $p>A$, bound the upper mass including $p$ by the following right endpoints, using each row up to the indicated pivot and zero beyond its last pivot.
\[
\begin{array}{c|l}
0 &(D,.1573),(.0985,.0985)\\
1 &(.0505,.210),(.0696,.1909),(.0809,.1794),(.1303,.1303)\\
2 &(D,.2297),(.0665,.2259),(.10365,.2073),(.1705,.1705)\\
3 &(.1705,.296)
\end{array}
\]
For group $1$, three fragments above $.0696$ exceed $.1909$, and $.0985+.0809=.1794$. For group $2$, two above $.10365$ exceed $.2073$. On row $3$ replace $.296$ by $.249995$. Adding the two bounds and $rp$ at their common subdivision endpoints gives maxima at most $.5246,.5212,.5183$ in the respective orders. These are below $t+g$.

For $u\ge .49999$ take $\omega=(u-.5)_+/2+ .00000025$ and $\delta=g+t-u+.000001$. The three prime tests of Lemma~\ref{lem:pre_distribution} hold at $u=.49999,.5,t$ by substitution, hence on each intervening interval. The strict margins permit a fixed finite subdivision. For smaller $u$ use classical distribution. For a minorant entry at the largest cutoff use Lemma~\ref{lem:angular_prime_minorant} on intervals of width below $10^{-8}$, with $v$ the lower endpoint. At either smaller cutoff the prime test also gives Lemma~\ref{lem:pre_bilinear} with $\sigma$ slightly above $.1$ by dividing the order-one inequality by two or the order-two inequality by five. Thus the largest-pair grouping gives the defect comparison there too, by Lemma~\ref{lem:pre_ordered}.

Two short roots through $k_0$ pair classically. Above $k_0$ the extended root alone has order-one gap at most $.01066$. Beyond $A$ its upper mass plus pivot is at most $.2606$ and its size exceeds $.249995-h$. Its size absorbs every prime of the partner. The order-one prime test at $.51$ holds since $54(.01)+30(.01066)<1$. Lemma~\ref{lem:pre_pairing} therefore gives the geometric short Gram. In the mixed forms the geometric entry is zero by disjointness, proving the assertion.
\end{proof}

\begin{definition}[Short levels]\label{def:angular_short_levels}
Put $J:=2.49996$, $C:=1.244$, $L_0:=.33329$ and $g_0:=.00007$. At cap $t=ih$ use $z=\min\{.4149,C-3.5t\}$. For group $1$ above $k_0$ take also the minimum with $J-C-2g(t)-3.5t$, where $g(t):=\max\{g_0,.260601-t+h\}$.
\end{definition}

\begin{definition}[Exterior levels]\label{def:angular_exterior_levels}
Groups $0,1$ are marked and have $z=\min\{\lambda+L_0-2t,J-C-2g_0-3.5t\}$. Groups $2,3$ are unmarked and have $z=\lambda-t+b_U(t)$, where $b_U(t):=\min\{.37435-1.5t,t/2-.15188\}$.
\end{definition}

\begin{lemma}[Ordinary comparison for the four groups]\label{lem:angular_ordinary_comparison}
The detected Selberg lifts at these levels have diagonal ordinary Gram with entries $m_i/z_i$ for disjoint restrictions of mass $m_i$.
\end{lemma}
\begin{proof}
Use the ordinary normalization of Lemma~\ref{lem:longer_nominal_short_lifts}. Expand the retained divisors first. For two caps $t,y$ put $T:=t+y$, $u:=\log_x q$ for the retained modulus and $\nu:=1-\log_x M$ on a dyadic block of auxiliary least common multiples of scale $M$. Then $u\le T+o(1)$ and $\nu\ge1-z_t-z_y-o(1)$. The auxiliary coefficient is common to the retained assignments and divisor bounded by Lemma~\ref{lem:pre_selberg}. Lemma~\ref{lem:lift_assignments} gives coherent unit classes with a fixed divisor weight. The number of dyadic blocks is $O((\log x)^2)$. Since $D_x\gg x/(\log x)^{38}$ for large $x$, an arbitrary logarithmic saving on each block gives $o(1)$ after normalization. In the completion bounds a fixed divisor weight costs only $x^{o(1)}$.
For the sharp interval, first bound the square of each lifted vector and the squares of their sum and difference between smooth lower and upper weights. The weights may be chosen to cover the translation by the fixed shift, with integrals tending to one. Once the errors below tend to zero for every term of these squares, Lemma~\ref{lem:longer_nominal_short_lifts} gives the limits by squeezing. Polarization gives the mixed limit. If $T+z_t+z_y<1$ use direct counting. Through $u=.499995$ use the classical case of Lemma~\ref{lem:lift_smooth_block} on the smooth convolution or direct decay for $\nu>u+2\epsilon$, where $\epsilon=10^{-8}$. In the former case $\nu\le u+2\epsilon<.5$, so both factors have polynomial length and the shorter one is smooth.

For the remaining blocks set $b_0:=(u-\nu)_+$. With $v$ the exponent of the factor $V$ in Lemma~\ref{lem:ordinary_divisor_completion}, its three error exponents, apart from $2\epsilon+o(1)$, are
\[
 2b_0+(u+v)/2-1+\nu,\qquad 2b_0-u+v,\qquad b_0-v.
\]
Put $B:=(t+y+z_t+z_y-2\lambda)_+$. Unless direct decay applies, $b_0\le B-(T-u)+2\epsilon+o(1)$. If either leg of cap above $\lambda/2$ is marked or extended short, its order-one gap is at most $g_0$ in group $0$ and $g(t)$ in group $1$, using that leg's cap. This follows from the pivot bounds in Lemma~\ref{lem:angular_prime_pairings}. Its mass absorbs any other prime. For gap $g$ we may therefore take
\[
 b_0+.00002\le v\le b_0+.00002+g+T-u+o(1)
\]
by the order-one divisor property, with an arbitrarily small fixed retreat. The target is within the available interval since $\nu>.16$.

For short pairs above the classical range, short against marked exterior, and two marked exterior legs both with gaps above $g_0$, choose the extended short or marked exterior gap respectively. Then $z_t+z_y+3.5T+2g\le J$. Indeed the short bound is $C$, and a marked exterior with gap above $g_0$ has cap below $.26064$ and $z_t+3.5t\le .83328+1.5t$. All these gaps are below $.01066$. For $\nu\le .5$ use the singly dense case of Lemma~\ref{lem:lift_smooth_block}. Apply Lemma~\ref{lem:pre_single_smooth} with $\omega=(u-.5)_+/2+10^{-7}$ and $\delta=g+T-u+2\cdot10^{-7}$. The excess of $\nu$ over $.25+7\omega+2\delta$ is at least $2.5-J-3.5(.000005)-11\cdot10^{-7}-o(1)>0$. For $\nu>.5$ the divisor choice bounds the first two exponents by $3T-.75+(g+.00002)/2-1$ and $2T-1.5+g+.00002$, up to $6\epsilon+o(1)$. Both are negative since $T\le .551$. The third is at most $-.00002$.

For two marked exterior legs with one gap $g_0$ use that gap and $B\le 2L_0-T$. The first two exponents are at most $3L_0+(g_0+.00002)/2-1$ and $6L_0-8(.249995)+g_0+.00002$, up to $8\epsilon+o(1)$. Both are below $-.00008$ before the error.

Finally take an unmarked exterior at $y$. If $B=0$ direct counting applies. Against a short at $t$ choose the surviving short divisor for $V$, so $t-(T-u)\le v\le t$ up to $o(1)$. The three bounds become $2t+1.5y+B-1$, $2B-y$, $B-t$ up to $6\epsilon+o(1)$. The maxima of $z_t+t-\lambda$ and $z_t+3t-\lambda$ occur for the upper short envelope at $t=(C-.4149)/3.5$. They are below $.15180$ and $.62558$, respectively. The two bounds defining $b_U$ thus give strict negativity. Against a marked exterior at $t$ take the surviving $y$ leg for $V$. Now $0<B\le L_0-t+b_U(y)$, so the first exponent is at most $1.5L_0+2y+1.5b_U(y)-1<-.0043$ before errors, by evaluating at $y=.263115$. The other bounds $2B-t$ and $B-y$ are negative since $t,y>.24999$ and $B<.084$. Two unmarked legs have $B=0$. The fixed margins allow finite scale subdivisions. Lemmas~\ref{lem:pre_kernels} and~\ref{lem:pre_selberg} factor the remaining density, giving zero off the diagonal and $m_i/z_i$ on it.
\end{proof}

\begin{definition}[Prices]\label{def:angular_prices}
Give each short restriction $i$ a price $H_i\ge0$. For each exterior restriction $j$ let $A_j$ and $B_j$ be the largest $H_i$ for which the degree sum times $h$ exceeds the entry of $C_\varrho$ and $C_p$, respectively, with empty maximum zero.
\end{definition}

\begin{definition}[Total payment]\label{def:angular_total_payment}
Let $m_*$ be the early mass. Put $q_i:=H_i/(1-z_i+H_i)$, $c_j:=1.004A_j/z_j+.0251(B_j-A_j)/.5851$ and $Q:=m_*+\sum_i q_i m_i-\sum_j c_j m_j$, using the short and exterior indices respectively.
\end{definition}

\begin{lemma}[Four-group comparison]\label{lem:angular_four_group_comparison}
For every choice of prices in Definition~\ref{def:angular_prices}, $P\ge Q$.
\end{lemma}
\begin{proof}
Work in the direct sum over shifts. Use a subsequential limiting Gram matrix along a subsequence attaining the lower limit. The auxiliary lift at level $.19$ bounds all prime squares and all $b$ squares, since $2(s+.19)<1$ and the primes of $E_a$ exceed $x^{1-2a}$. Indeed the four factors complementary to any one factor split into two pairs. The same lift disposes of zero geometric masses. The early restrictions have their full mass and are orthogonal on primes to the rest by $h(e+N)\le\lambda$.

Normalize each nonzero short restriction to a unit vector $S_i$ and denote the original exterior pieces by $Y_j$. Put $w_i:=(S_i,\sum_jY_j)_p$. Lemma~\ref{lem:angular_prime_pairings} and Bessel's inequality on primes give a contribution of at least $\sum_i(\sqrt{m_i}+w_i)^2$ beyond the early mass. Completing the square gives
\[
 (\sqrt{m_i}+w_i)^2\ge m_i q_i-H_i w_i^2/(1-z_i).
\]
At price $v>0$ select $H_i\ge v$. On $A_j\ge v$ let $Y$ be the sum of the exterior pieces. By Lemma~\ref{lem:angular_ordinary_comparison} the complementary positive form obtained by removing the prime contribution from the ordinary lifted square has short diagonal $1/z_i-1$ and mixed entries $-(S_i,Y)_p$. Adding Bessel's inequalities on primes and on this complement yields
\[
 \sum_{H_i\ge v}(S_i,Y)_p^2/(1-z_i)\le\sum_{A_j\ge v}m_j/z_j.
\]

On $A_j<v\le B_j$ denote the exterior sum by $Z$. Each selected entry against $Z$ equals its $b$ entry by Lemma~\ref{lem:angular_prime_pairings}. For $B_j<v$ it is zero on primes. On the short span the $b$ form is scalar by grouping the two largest primes, as their joint exponent lies in $[.4,a]$ up to $o(1)$. On extended short pairs $54(.005)+15(.01066)<.5$, so Lemma~\ref{lem:pre_bilinear} allows $\sigma$ slightly above $.1$. Apply Lemma~\ref{lem:pre_ordered} also to the boundary boxes as in Lemma~\ref{lem:angular_prime_minorant}.

For the scalar $\mu$ put $t:=5a-2$. With increasing exponents $\alpha_i$ summing to one and successive differences $u_i$, the simplex has $2u_1+4u_2+6u_3+3u_4<t$ and Jacobian $1/5$. The concave sum of logarithms is minimized at a vertex. At the origin and at the four intercepts the coordinate products are
\[
 5^{-5},\quad (1-2a)(a/2)^4,\quad ((1-3a/2)/2)^2(a/2)^3,\quad ((1-a)/3)^3(a/2)^2,\quad ((1-a)/3)^4(4a-1)/3.
\]
The second is least. The simplex volume and multiplicity $24$ give $\mu\le t^4/(720(1-2a)(a/2)^4)$. The lift at $.19$ gives $(Z,Z)_b\le(24/.19)\sum_{A_j<v\le B_j}m_j$. Cauchy--Schwarz in the $b$ form bounds the squared norm of the selected vector of mixed entries by $\mu(Z,Z)_b$. Here $24\mu/.19<.0001$.

Combine the two selected vectors with $(r+s)^2\le1.004r^2+251s^2$, using $1-z_i\ge .5851$ for the second. Integrating over $v>0$ charges every exterior piece for lengths $A_j$ and $B_j-A_j$, respectively. Thus $\sum_i H_i w_i^2/(1-z_i)\le\sum_j c_jm_j$. Substitution in the completed squares proves $P\ge Q$.
\end{proof}

\subsection{A three-grade profile at radius \texorpdfstring{$.296$}{.296}}

\begin{definition}[Slot values]\label{def:angular_slot_values}
Put $[v]_b:=2^{-b}\lfloor 2^bv\rfloor$ for integer $b$ and let $[v]^*$ denote rounding to the nearest multiple of $2^{-32}$. For $1\le j\le N$ put $w:=2j-1$, $Y_j:=\lfloor65536a((2N)^2+bw^2)/(2N(2N+(a^2-1)w))\rfloor$.
\end{definition}

\begin{definition}[Slot functions]\label{def:angular_slot_functions}
For $(a,b)=(12,0),(15,0),(18,0),(9,0),(16,4),(11,24)$ in order let $g_0,\ldots,g_5$ have entries $[Y_j\sqrt{N/\sum_{i=1}^N Y_i^2}]^*$. Put $f_\tau(j):=[\exp(-\tau j/N)]^*$. All functions vanish at zero.
\end{definition}

\begin{definition}[Symmetric products]\label{def:angular_symmetric_products}
Write $(g,f,b)$ for the average over the $\binom{37}b$ products with $f$ in $b$ slots and $g$ elsewhere. Let $V_r$ for $0\le r\le5$ be $(g_r,g_r,0)$.
\end{definition}

\begin{definition}[One and two replacements]\label{def:angular_slot_replacements}
Take $V_6,\ldots,V_{15}$ in lexicographic order of $(i,\tau)$ as $(g_i,f_\tau,1)$ for $i=0,3$ and $\tau=0,4,16,48,128$. Take $V_{16},\ldots,V_{23}$ in the same order with two replacements, omitting $\tau=4$.
\end{definition}

\begin{definition}[Radial nodes]\label{def:angular_radial_nodes}
From index zero the nodes are $0$, $1522$, $2214$, $3044$, $3736$, $4428$, $4871$, $5258$, $5563$, $5840$, $6033$, $6199$, $6365$, $6531$, $6670$, $6781$, $6891$, $7002$, $7113$, $7223$, $7306$, $7389$, $7500$, $7583$, $7666$, $7749$, $7832$, $7915$, $7998$, $8081$, $8192$.
\end{definition}

\begin{definition}[Radial heights]\label{def:angular_radial_heights}
For grade $l$ and product $r$, row $(r,u)$ of Tables~\ref{tab:angular_heights_grade_zero_profiles_zero_to_seven}--\ref{tab:angular_heights_grade_two_profiles_sixteen_to_twenty_three} starts at node index $u$. An entry $v$ at node $m$ sets $F_{lr}(m):=[v/10^4]_{168}$. Between consecutive nodes $m,n$ use slope $[(F_{lr}(n)-F_{lr}(m))/(n-m)]_{168}$ from the left.
\end{definition}

\begin{definition}[Trial profile]\label{def:angular_trial_profile}
For grade $l$ with $m:=\sum_i j_i\le N$ take $\sum_{r=0}^{23}F_{lr}(m)V_r(\mathbf j)$, and zero elsewhere. Let $I$ be the integral of the square.
\end{definition}

\begin{definition}[Price choice]\label{def:angular_price_choice}
For short group $r$ at degree $i$ take the largest $10^{-10}\lfloor10^{10}(6/5)^u\rfloor$ for $-29\le u\le78$ with $i-e$ at most the entry for $(r,u)$ in Table~\ref{tab:angular_price_offsets}, or zero if none qualifies.
\end{definition}

\begin{table}[p]
\centering
\caption{Grade $0$ heights for profiles $0$ through $7$ in units of $10^{-4}$.}\label{tab:angular_heights_grade_zero_profiles_zero_to_seven}
\begin{tabular}{@{}r@{\quad}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{}}
\hline
$r$ & Start & $u$ & $u+1$ & $u+2$ & $u+3$ & $u+4$ & $u+5$ & $u+6$ \\
\hline
$0$ & $0$ & $29050$ & $-12569$ & $-31635$ & $-47776$ & $-59561$ & $-68803$ & $-65596$ \\
$0$ & $7$ & $-53744$ & $-37233$ & $-41930$ & $-42331$ & $-36967$ & $-18130$ & $-15848$ \\
$0$ & $14$ & $-31489$ & $-22762$ & $8150$ & $14575$ & $8889$ & $20877$ & $30635$ \\
$0$ & $21$ & $11206$ & $-4227$ & $-16635$ & $-20340$ & $-25125$ & $-15121$ & $-2229$ \\
$0$ & $28$ & $113$ & $-3794$ & $22675$ &  &  &  &  \\
$1$ & $0$ & $-608$ & $-592$ & $-595$ & $-380$ & $11$ & $252$ & $248$ \\
$1$ & $7$ & $132$ & $-143$ & $-270$ & $-307$ & $-375$ & $-677$ & $-876$ \\
\hline
\end{tabular}
\end{table}

\begin{table}[p]
\centering
\caption{Grade $0$ heights for profiles $8$ through $15$ in units of $10^{-4}$.}\label{tab:angular_heights_grade_zero_profiles_eight_to_fifteen}
\begin{tabular}{@{}r@{\quad}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{}}
\hline
$r$ & Start & $u$ & $u+1$ & $u+2$ & $u+3$ & $u+4$ & $u+5$ & $u+6$ \\
\hline
$8$ & $0$ & $0$ & $-50286$ & $-81288$ & $-141041$ & $-226233$ & $-315429$ & $-406022$ \\
$8$ & $7$ & $-490217$ & $-582703$ & $-688680$ & $-663331$ & $-730318$ & $-850891$ & $-868621$ \\
$8$ & $14$ & $-770814$ & $-778353$ & $-873832$ & $-828725$ & $-717035$ & $-650186$ & $-604818$ \\
$8$ & $21$ & $-407669$ & $-224666$ & $-139785$ & $-88218$ & $-53875$ & $-70477$ & $-108488$ \\
$8$ & $28$ & $-105182$ & $-108791$ & $14233$ &  &  &  &  \\
$9$ & $0$ & $0$ & $14265$ & $-58516$ & $-68886$ & $-33385$ & $15597$ & $86891$ \\
$9$ & $7$ & $284233$ & $403815$ & $8008$ & $168947$ & $370198$ & $437150$ & $184828$ \\
\hline
\end{tabular}
\end{table}

\begin{table}[p]
\centering
\caption{Grade $0$ heights for profiles $16$ through $23$ in units of $10^{-4}$.}\label{tab:angular_heights_grade_zero_profiles_sixteen_to_twenty_three}
\begin{tabular}{@{}r@{\quad}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{}}
\hline
$r$ & Start & $u$ & $u+1$ & $u+2$ & $u+3$ & $u+4$ & $u+5$ & $u+6$ \\
\hline
$16$ & $0$ & $0$ & $299787$ & $383860$ & $345732$ & $363884$ & $472611$ & $593349$ \\
$16$ & $7$ & $870994$ & $1032692$ & $531424$ & $461184$ & $196446$ & $84592$ & $38854$ \\
$16$ & $14$ & $7514$ & $-56776$ & $-100042$ & $-129107$ & $-89633$ & $-102849$ & $-94400$ \\
$16$ & $21$ & $-55619$ & $-49168$ & $-57689$ & $-83083$ & $-121601$ & $-151338$ & $-148994$ \\
$16$ & $28$ & $-110496$ & $-28318$ & $-6624$ &  &  &  &  \\
$17$ & $0$ & $0$ & $258564$ & $773375$ & $1390916$ & $2160959$ & $2916248$ & $3529413$ \\
$17$ & $7$ & $4173627$ & $4743675$ & $4900496$ & $4810720$ & $4774559$ & $5023044$ & $5071156$ \\
\hline
\end{tabular}
\end{table}

\begin{table}[p]
\centering
\caption{Grade $1$ heights for profiles $0$ through $7$ in units of $10^{-4}$.}\label{tab:angular_heights_grade_one_profiles_zero_to_seven}
\begin{tabular}{@{}r@{\quad}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{}}
\hline
$r$ & Start & $u$ & $u+1$ & $u+2$ & $u+3$ & $u+4$ & $u+5$ & $u+6$ \\
\hline
$0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $38450$ & $-71784$ & $-47993$ \\
$0$ & $7$ & $-74312$ & $-80641$ & $-81690$ & $-62659$ & $-35061$ & $-62865$ & $-53258$ \\
$0$ & $14$ & $-64110$ & $-58244$ & $-53371$ & $-43352$ & $-29946$ & $-23044$ & $-24106$ \\
$0$ & $21$ & $-23622$ & $-22988$ & $-21566$ & $-21693$ & $-20656$ & $-14772$ & $-6381$ \\
$0$ & $28$ & $1513$ & $-8100$ & $21721$ &  &  &  &  \\
$1$ & $0$ & $0$ & $0$ & $0$ & $0$ & $-1358$ & $-367$ & $-180$ \\
$1$ & $7$ & $166$ & $318$ & $418$ & $295$ & $-118$ & $461$ & $135$ \\
\hline
\end{tabular}
\end{table}

\begin{table}[p]
\centering
\caption{Grade $1$ heights for profiles $8$ through $15$ in units of $10^{-4}$.}\label{tab:angular_heights_grade_one_profiles_eight_to_fifteen}
\begin{tabular}{@{}r@{\quad}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{}}
\hline
$r$ & Start & $u$ & $u+1$ & $u+2$ & $u+3$ & $u+4$ & $u+5$ & $u+6$ \\
\hline
$8$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $-614584$ & $-254494$ \\
$8$ & $7$ & $-181202$ & $-159467$ & $-183896$ & $-183325$ & $-113797$ & $-127488$ & $-117939$ \\
$8$ & $14$ & $-136594$ & $-184850$ & $-272613$ & $-376042$ & $-466280$ & $-518378$ & $-530859$ \\
$8$ & $21$ & $-494304$ & $-471823$ & $-450614$ & $-383050$ & $-292072$ & $-233962$ & $-259364$ \\
$8$ & $28$ & $-254933$ & $-155592$ & $28773$ &  &  &  &  \\
$9$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $8192$ & $-61194$ \\
$9$ & $7$ & $-102355$ & $-49572$ & $-31354$ & $45094$ & $228497$ & $74814$ & $106218$ \\
\hline
\end{tabular}
\end{table}

\begin{table}[p]
\centering
\caption{Grade $1$ heights for profiles $16$ through $23$ in units of $10^{-4}$.}\label{tab:angular_heights_grade_one_profiles_sixteen_to_twenty_three}
\begin{tabular}{@{}r@{\quad}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{}}
\hline
$r$ & Start & $u$ & $u+1$ & $u+2$ & $u+3$ & $u+4$ & $u+5$ & $u+6$ \\
\hline
$16$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $1141230$ & $805666$ \\
$16$ & $7$ & $792772$ & $909970$ & $888343$ & $787401$ & $801413$ & $545318$ & $488805$ \\
$16$ & $14$ & $358511$ & $287823$ & $228204$ & $193582$ & $143200$ & $119011$ & $100738$ \\
$16$ & $21$ & $54029$ & $-55900$ & $-109462$ & $-159657$ & $-196657$ & $-200144$ & $-177979$ \\
$16$ & $28$ & $-137291$ & $-8581$ & $-9093$ &  &  &  &  \\
$17$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $3864156$ & $413435$ \\
$17$ & $7$ & $2282638$ & $2544059$ & $2933341$ & $2857708$ & $2505856$ & $2784874$ & $2588543$ \\
\hline
\end{tabular}
\end{table}

\begin{table}[p]
\centering
\caption{Grade $2$ heights for profiles $0$ through $7$ in units of $10^{-4}$.}\label{tab:angular_heights_grade_two_profiles_zero_to_seven}
\begin{tabular}{@{}r@{\quad}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{}}
\hline
$r$ & Start & $u$ & $u+1$ & $u+2$ & $u+3$ & $u+4$ & $u+5$ & $u+6$ \\
\hline
$0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $-1495$ & $308598$ \\
$0$ & $7$ & $-219020$ & $-113669$ & $-133652$ & $-99819$ & $-79403$ & $-68999$ & $-68780$ \\
$0$ & $14$ & $-67278$ & $-71079$ & $-64632$ & $-50429$ & $-42139$ & $-44597$ & $-44611$ \\
$0$ & $21$ & $-49100$ & $-53728$ & $-49662$ & $-38129$ & $-23317$ & $-422$ & $160$ \\
$0$ & $28$ & $-14056$ & $2683$ & $1510$ &  &  &  &  \\
$1$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $-1411$ & $-2915$ \\
$1$ & $7$ & $425$ & $315$ & $427$ & $303$ & $336$ & $389$ & $524$ \\
\hline
\end{tabular}
\end{table}

\begin{table}[p]
\centering
\caption{Grade $2$ heights for profiles $8$ through $15$ in units of $10^{-4}$.}\label{tab:angular_heights_grade_two_profiles_eight_to_fifteen}
\begin{tabular}{@{}r@{\quad}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{}}
\hline
$r$ & Start & $u$ & $u+1$ & $u+2$ & $u+3$ & $u+4$ & $u+5$ & $u+6$ \\
\hline
$8$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $-7717477$ \\
$8$ & $7$ & $-1069315$ & $-129786$ & $-122795$ & $-129762$ & $-142890$ & $-161324$ & $-49994$ \\
$8$ & $14$ & $114184$ & $-41444$ & $-77696$ & $-185740$ & $-199630$ & $-179354$ & $-117537$ \\
$8$ & $21$ & $-97408$ & $-123062$ & $-167646$ & $-190519$ & $-142550$ & $-26392$ & $-2404$ \\
$8$ & $28$ & $-56979$ & $-2317$ & $880$ &  &  &  &  \\
$9$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $4125439$ \\
$9$ & $7$ & $-377435$ & $-364099$ & $-298937$ & $-124260$ & $-69226$ & $-76394$ & $27517$ \\
\hline
\end{tabular}
\end{table}

\begin{table}[p]
\centering
\caption{Grade $2$ heights for profiles $16$ through $23$ in units of $10^{-4}$.}\label{tab:angular_heights_grade_two_profiles_sixteen_to_twenty_three}
\begin{tabular}{@{}r@{\quad}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{}}
\hline
$r$ & Start & $u$ & $u+1$ & $u+2$ & $u+3$ & $u+4$ & $u+5$ & $u+6$ \\
\hline
$16$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $1126173$ \\
$16$ & $7$ & $2281931$ & $1527719$ & $1416756$ & $1229877$ & $790822$ & $343421$ & $437871$ \\
$16$ & $14$ & $787990$ & $332104$ & $514798$ & $409706$ & $392103$ & $302834$ & $203726$ \\
$16$ & $21$ & $67349$ & $-18687$ & $-68179$ & $-65112$ & $-49916$ & $-89795$ & $-54676$ \\
$16$ & $28$ & $23810$ & $-83$ & $-39$ &  &  &  &  \\
$17$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ \\
$17$ & $7$ & $10867082$ & $2636570$ & $4360709$ & $2904092$ & $2537014$ & $2080959$ & $2061534$ \\
\hline
\end{tabular}
\end{table}

\begin{table}[p]
\centering
\caption{Last degree offsets for group $r$ and price exponents $u$ through $u+11$.}\label{tab:angular_price_offsets}
\begin{tabular}{@{}r@{\quad}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{}}
\hline
$r$ & Start & $u$ & $u+1$ & $u+2$ & $u+3$ & $u+4$ & $u+5$ & $u+6$ & $u+7$ & $u+8$ & $u+9$ & $u+10$ & $u+11$ \\
\hline
$0$ & $-29$ & $1412$ & $1412$ & $1412$ & $1412$ & $1412$ & $1412$ & $1412$ & $1412$ & $1412$ & $1412$ & $1412$ & $1412$ \\
$0$ & $-17$ & $1412$ & $1412$ & $1412$ & $1412$ & $1412$ & $1405$ & $1396$ & $1385$ & $1373$ & $1366$ & $1352$ & $1335$ \\
$0$ & $-5$ & $1317$ & $1297$ & $1275$ & $1252$ & $1228$ & $1203$ & $1177$ & $1152$ & $1126$ & $1100$ & $1075$ & $1051$ \\
$0$ & $7$ & $1039$ & $1016$ & $995$ & $975$ & $957$ & $940$ & $924$ & $910$ & $897$ & $885$ & $873$ & $862$ \\
$0$ & $19$ & $850$ & $839$ & $827$ & $820$ & $808$ & $794$ & $780$ & $765$ & $750$ & $737$ & $724$ & $712$ \\
$0$ & $31$ & $700$ & $689$ & $678$ & $669$ & $659$ & $649$ & $645$ & $636$ & $627$ & $619$ & $611$ & $603$ \\
$0$ & $43$ & $596$ & $590$ & $585$ & $579$ & $574$ & $569$ & $564$ & $559$ & $552$ & $549$ & $545$ & $542$ \\
\hline
\end{tabular}
\end{table}

\clearpage

\begin{definition}[Grade weights]\label{def:angular_grade_weights}
Take $su_0<10^{-6}$. Put $p_l(j):=\rho_D(jh/d_l)$, $p_{-1}:=0$ and $D_l:=p_l-p_{l-1}$. For arrays $M_l(j)$ indexed by the three single-slot grades, let $W_l:=\sum_{z=0}^l M_z$, $W_{-1}:=0$.
\end{definition}

\begin{definition}[Erasing one slot]\label{def:angular_slot_erasure}
For product $r=(g,f,b)$ put $g^{(0)}=g$, $g^{(1)}=f$ and set
$E_{lr}^x(m):=N^{-1}\sum_{j=1}^{N-m}g^{(x)}(j)\big(p_l(j)F_{lr}(m+j)+\sum_{z>l}D_z(j)F_{zr}(m+j)\big)$.
\end{definition}

\begin{definition}[Slot polynomials]\label{def:angular_slot_polynomials}
For two products $r,r'$ use primed letters for the second. Let $q,u,v,w$ be the polynomials $N^{-1}\sum_{j=1}^N W(j)A(j)X^j$ for $A=gg',fg',gf',ff'$ respectively. Truncate all powers above degree $N$.
\end{definition}

\begin{definition}[Intersection counts]\label{def:angular_intersection_counts}
For fixed $n,a,c$ put $\Delta_l K:=K(W_l)-K(W_{l-1})$ where $K(W)=K_{n,a,c}(W):=\sum_{t=0}^{\min(a,c)}\binom na\binom at\binom{n-a}{c-t}q^{n-a-c+t}u^{a-t}v^{c-t}w^t$.
\end{definition}

\begin{definition}[Marked face sum]\label{def:angular_marked_face_sum}
Let $C_{il}(M)$ be $37s/I$ times the integral of the squared marginal over tuples of degree $i$ and maximum grade $l$, using single-slot weights $M_z(j)$ in place of $D_z(j)$ with cell mass $1/N$ and uniform offsets. Write $m_{il}:=C_{il}(D)$.
\end{definition}

\begin{lemma}[Mass of the three grades]\label{lem:angular_grade_masses}
We have $I>.99958$, $m_*>.74660345908560899$ and $1.03449547916999111<G<1.03449547916999112$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:pre_fragments} gives uniform length in each cell, with mass $1/N$. At fixed length the angular distribution is invariant under scaling to the top $jh$, by scaling the residual and the recording threshold together. Changing the threshold below every tested fragment size preserves the measure by integration of the unrecorded factors. For $j\ge2$ the magnification is at most two and for $j=1$ all fragments are at most $h$. Thus $D_z(j)$ gives the disjoint grade probabilities for every offset. The slot origin and all cell, grade and pivot boundaries are null by the same measure formula. In particular a prefix test need only be checked at the ends of its affine pieces, including one-sided limits. The erased slot raises grade $l$ only if its own grade is higher, giving Definition~\ref{def:angular_slot_erasure}.

For each ordered product pair divide the following terms by $\binom{37}b\binom{37}{b'}$, then sum over pairs. In $I$ take $M=D$ and sum over $l$ and $0\le m\le N$ the terms
\[
 F_{lr}(m)F_{lr'}(m)[X^m]\Delta_l K_{37,b,b'}.
\]
Put $J(t):=\sum_{j=0}^t(-1)^j\binom{36}j(t-j)^{36}/36!$. For $C_{il}(M)$ take $0\le x\le\min(b,1)$, $0\le y\le\min(b',1)$ and sum over $x,y$ and $m=i+t\le N$ with $0\le t<36$ the terms
\[
 \frac{37s}{I}\big(J(t+1)-J(t)\big) E_{lr}^x(m)E_{lr'}^y(m)[X^m]\Delta_l K_{36,b-x,b'-y}.
\]
Indeed $x,y$ indicate replacement in the erased slot. Counting the intersection of the two remaining replacement sets gives $K$. Inclusion and exclusion on the unit cube gives $J$ for the sum of the $36$ offsets measured downwards in cell units. Both cumulative products use the same erased factors. Before expansion each grade assignment has a nonnegative squared amplitude. Hence upper bounds on the disjoint slot weights remain upper bounds in $C$.

For the finite evaluation expand $\rho_D((k+x)/4)=\sum_{n\ge0}a_{kn}x^n$ for $0\le x\le1$. Start with $1$ for $k<4$. For $k\ge4$ use continuity at the left endpoint and the delay equation
\[
 (n+1)k a_{k,n+1}=-a_{k-4,n}-na_{kn}.
\]
Induction gives $|a_{kn}|\le4^{-n}$. Retain through degree $108$ and add $[-1,1]4^{-108}/3$ at each endpoint and evaluation. Use outward rounding at $216$ binary places here. For nearest slot values bracket the square root by squaring and the exponential by the alternating series at $\tau/N$ followed by powering, increasing precision until both endpoints round alike.

Use units $1/S=2^{-168}$ for products. Use the lower cumulative Dickman probabilities within one unit. Floor the slot coefficients and allow total absolute error $2(N+1)$ units per polynomial since $|g|,|f|<32$. For two nonnegative arrays with sums $a,b$ and absolute error sums bounded by $d,e$ in units, floor each convolution coefficient and propagate
\[
 N+1+\lceil(ae+bd+de)/S\rceil.
\]
This follows by expansion and the triangle inequality. Form repeated powers by squaring and multiplication. Floor the erasures after summation and allow $2^{30}$ units since $|F_{lr}|<16384$ and the sum of probability errors at a slot costs at most five units. For kernel sum $a$, error $d$, integer absolute height maxima $U,V$ and height error $r$ use the numerator error $d(U+r)(V+r)+ar(U+V+r)$ over $S^3$, with $r=0$ for ordinary heights. Add errors in every difference.

Summing with outward division gives $|I-.999580157690550603|<10^{-18}$. For $m_*$ sum through $e=5645$ and for $G$ sum over all degrees. The early value and the three grade totals, each within $10^{-18}$, are
\[
 .746603459085609000,\quad 1.029390368546476505,\quad .004722078473365538,\quad .000383032150149071.
\]
The last three give the asserted interval for $G$.
\end{proof}

\begin{definition}[Single-slot marks]\label{def:angular_single_slot_marks}
In a slot of index $j$ and top $t=jh$ let $S_c$ be the total true mass through $c$, including the residual. For $\beta=y/c$ let the exponential mark be $e^{-\beta S_c}$. The count marks are $\binom{n(d)}{k}$, $k=1,2$, in this slot alone.
\end{definition}

\begin{definition}[Tilt parameters]\label{def:angular_tilt_parameters}
Use $(10^6c,y)$ in $\{60,400,2000\}\times\{4\}$, $\{24000,32000\}\times\{2.5\}$, $\{3500,7500,14000,29000\}\times\{3\}$, $\{35500\}\times\{4.5,7,10,14\}$, $\{50500\}\times\{9,11\}$, $\{58800\}\times\{12\}$ or $\{66500\}\times\{14,18\}$.
\end{definition}

\begin{definition}[Fine grid]\label{def:angular_fine_grid}
Use $\epsilon:=h/16$, $a:=\lfloor c/\epsilon\rfloor$, $b:=\lceil d_l/\epsilon\rceil$, $p:=\lfloor d_{l-1}/\epsilon\rfloor$ with $d_{-1}=0$ and $q:=\exp(-\beta\epsilon)$. Set $U_n=0$ for $n<0$ and $U_n=q^n$ for $0\le n<a$.
\end{definition}

\begin{definition}[Upper recurrence]\label{def:angular_upper_recurrence}
Put $H_n:=\sum_{i=n-a}^{n-1}q^{n-1-i}U_i$. For $n\ge a$ use $U_n:=\min\{1,(H_n+\sum_{i=n-b}^{n-a}U_i)/(n-1)\}$. At $n=16j$ take $R:=U_n$, also taking the minimum with $p^{-1}\sum_{i=n-b}^{n-p-1}U_i$ if $p>0$.
\end{definition}

\begin{definition}[Unrestricted upper bound]\label{def:angular_unrestricted_upper_bound}
Set $K:=.568$, $L(x):=1-e^{-\beta(x)_+}$ and $B:=e^{-\beta t}+(L(t-c)-(1-K)L(t-c/K))/y$. Put $M_l(j):=D_l(j)^{1/j}\min\{D_l(j),R,B\}^{1-1/j}$ for $j>1$ and $M_l(1):=D_l(1)$.
\end{definition}

\begin{lemma}[Exponential slot bound]\label{lem:angular_exponential_slot_bound}
At each offset in cell $j$, the mean of $e^{-\beta S_c}$ times the grade-$l$ indicator is at most $M_l(j)$.
\end{lemma}
\begin{proof}
First use the rounded slot total $t$. Decreasing the threshold to $a\epsilon$ and increasing the cap to $b\epsilon$ gives an upper bound. Write $V(t)$ for this capped expectation, zero for negative arguments. In the notation of Lemma~\ref{lem:pre_fragments} the residual factor is $f(r)=e^{-\beta r}\rho_D(r/(a\epsilon))$ for $r\ge0$ and zero otherwise. By the Dickman equation $rf(r)=\int_0^{a\epsilon}e^{-\beta u}f(r-u)\,du$. Multiply the fragment integral by the total, splitting it between the residual and the recorded fragments. Marking one recorded fragment cancels its logarithmic denominator, so
\[
 tV(t)=\int_0^{a\epsilon} e^{-\beta u}V(t-u)\,du+\int_{a\epsilon}^{b\epsilon} V(t-u)\,du.
\]
For $t/\epsilon\in[n,n+1]$ let $v_n$ be the supremum there. For $n<a$ it is $q^n$. For $n\ge a$ divide by $\epsilon$ and bound each integral by residual cells. Cell $n$ costs at most $v_n$. The earlier cells cost at most $q^{n-1-i}v_i$ for $n-a\le i<n$ and $v_i$ for $n-b\le i\le n-a$. The shared endpoint cell is allowed twice. Moving $v_n$ to the left gives $(n-1)v_n$ and proves $v_n\le U_n$ by induction. If $p>0$ the grade requires a fragment above $p\epsilon$. Mark it, discard its exponential and use $du/u\le du/(p\epsilon)$. At the integer $t/\epsilon=16j$ this gives the second bound in $R$.

For the unrestricted slot at threshold $c$ the atom at $t$ contributes at most $e^{-\beta t}$. On $0<v<t-c$ the small sum has density $\rho_D(v/c)\omega((t-v)/c)/c$. Indeed, summing the integrals over recorded fragments as in Lemma~\ref{lem:true_small_slot} gives $x\omega(x)=1+\int_1^{\max(1,x-1)}\omega(u)\,du$ for $x>1$. Hence $\omega(x)\le1$, and $\omega(x)\le K$ for $x\ge1/K$. Up to $2$ this follows from $1/x$. On $[2,1+1/K]$ the minimum of $Kx-1-\log(x-1)$ is $K+\log K>0$. Thereafter the delay equation propagates the bound on successive unit intervals. Integrating the two constant majorants against $e^{-\beta v}$ gives $B$.

At any true length in cell $j$, the true mass through $c$ dominates $1-1/j$ times the rounded mass through $c$ by scaling each fragment. The grade does not change at fixed relative sizes. Apply H\"older on this grade with powers $j$ and $j/(j-1)$, using its probability and the least of the three bounds at the top. For $j=1$ use the grade probability alone.
\end{proof}

\begin{definition}[Count bounds]\label{def:angular_count_bounds}
For $k=1,2$ put $V_k:=(t-kd)_+^k/(d^k(k!)^2)$, $L_k(u):=\log_+^k(\min(u,t-(k-1)d)/d)/k!$ where $\log_+ x:=\log\max(1,x)$. Put $A^*_k:=\min(V_k,L_k(d_l))$.
\end{definition}

\begin{definition}[Count weights]\label{def:angular_count_weights}
Write $A_k=(A_{lk})_l$. Set $A_{0k}:=A^*_k$ at $l=0$. For $l>0$ set $v:=d_{l-1}$ and let $A_{lk}$ be the minimum of $A^*_k$ and $L_k(d_l)-L_k(v)+\min(V_k,L_k(v))\min(1,\log_+((t-kd)/v))$.
\end{definition}

\begin{lemma}[Two counted fragments]\label{lem:angular_two_counted_fragments}
For $d,u>0$ the mass in $(i,l)$ with $n(d)\ge2$ is at most $(C_{il}(D+2uA_1+4u^2A_2)-2C_{il}(D+uA_1+u^2A_2)+m_{il} )/(2u^2)$.
\end{lemma}
\begin{proof}
For $k$ marks above $d$, Lemma~\ref{lem:pre_fragments} bounds the density of the remainder by one. Bounding all denominators below by $d$ leaves the simplex volume giving $V_k$. Bounding each marked size above by the smaller of the cap and $t-(k-1)d$ gives $L_k$. At positive grade separate the box in which at least one mark exceeds the former cap $v$. In the remaining box an additional fragment above $v$ is necessary. Its logarithmic integral is at most $\log_+((t-kd)/v)$, also allowing the trivial probability bound. This proves the single-slot bounds.

The coefficient of $z^2$ in the product of the exact single-slot generating functions for $(1+z)^{n(d)}$ counts all unordered pairs. It majorizes the failure indicator. Replacing the coefficients through order two by the indicated upper bounds preserves this comparison by nonnegativity before expanding the squared marginal. For the resulting polynomial $C_{il}(D+zA_1+z^2A_2)$ all coefficients are nonnegative. Taking the second forward difference at zero kills the constant and linear terms, multiplies the quadratic term by $2u^2$ and leaves nonnegative higher terms.
\end{proof}

\begin{definition}[Exponential sums]\label{def:angular_exponential_sums}
At fixed degree $i$ and grade $l$ abbreviate $m:=m_{il}$ and put $W(c,y):=C_{il}(M)$ for Definition~\ref{def:angular_tilt_parameters}. With $\delta:=10^{-7}$ put $T(c,y,v):=e^{(v+\delta)y/c}W(c,y)$.
\end{definition}

\begin{definition}[Prefix deductions]\label{def:angular_prefix_deductions}
On the ordered cutoffs $x\le A$ of Definition~\ref{def:angular_tilt_parameters} take $D(x)=0$ for $x\le g$. Otherwise use $D(x):=\min\{m,\min_{c<x}(D(c)+T(c,y,(rx-g)/2))\}$ over listed pairs with exponent below $65$. Write $D_{r,g}:=D(A)$.
\end{definition}

\begin{definition}[Tail deductions]\label{def:angular_tail_deductions}
For $ih>z$ put $U_{c,z}:=\min\{m,\min_{a\le c}T(a,y,ih-z)\}$ over listed pairs $(a,y)$ with exponent at most $70$. Use $U_{c,z}=0$ for $ih\le z$ and $+\infty$ for an empty inner minimum.
\end{definition}

\begin{definition}[Counts at degree $i$]\label{def:angular_counts_by_degree}
Let $N_d$ denote the bound of Lemma~\ref{lem:angular_two_counted_fragments} with $u=1/40$ for $d=.0588,.0809$ and $u=1/50$ for $d=.0696$. Write $[Z]_l$ for evaluation at grade $l$.
\end{definition}

\begin{definition}[First passing masses]\label{def:angular_first_passing_masses}
Set $X=m-D_{3,.00006}$, $Y=X-U_{A,.210}-U_{.0505,.1909}$. Put $a_i=([X-U_{A,.1573}-N_{.0588}]_0)_+$ and $b_i=\max\{a_i,[Y-N_{.0809}]_0\}+([Y-N_{.0696}]_1)_+$.
\end{definition}

\begin{definition}[Third cumulative mass]\label{def:angular_third_cumulative_mass}
Put $Z=m-D_{1,.00030}-U_{A,.2297}-U_{.0588,.2259}-U_{.0665,.2073}$, $f_i=\max\{b_i,\sum_{l=0}^2([Z]_l)_+\}$ and $v_i=\sum_l m_{il}$. Use the vector $(a_i,b_i-a_i,f_i-b_i,v_i-f_i)$.
\end{definition}

\begin{lemma}[Net payment of the three-grade profile]\label{lem:angular_net_payment}
The prices of Definition~\ref{def:angular_price_choice} give $Q>.98631930691896560$.
\end{lemma}
\begin{proof}
Fix all retained indices and offsets. Multiply the bounds of Lemma~\ref{lem:angular_exponential_slot_bound} using conditional independence. The squared marginal is constant on each choice of indices and grades. Integration over each offset slab as in Lemma~\ref{lem:angular_grade_masses} shows that $W(c,y)$ bounds the integral of the exponential of $-y/c$ times the total small mass through $c$. Hence $T(c,y,v)$ bounds the mass where that total is at most $v$.

For $c<p\le x$ a violation of the prefix condition forces the total through $c$ below $(rx-g)/2$. Induction over $x$ therefore bounds all prefix failures by $D_{r,g}$. If $U(c)>z$ then the total through every $a\le c$ is below $ih-z$. This proves the tail deduction. Subtract the union bounds and apply Lemma~\ref{lem:angular_two_counted_fragments}. The grade-zero contributions to the first two groups together dominate each of the two separate lower bounds, so take their maximum and add the grade-one contribution. Similarly the first three groups contain every passing root of the third test, including roots already assigned. Thus $a_i,b_i,f_i$ are lower bounds on the three successive cumulative masses.

At each degree $i>e$ use payments $q$ on the short groups and $-c$ on the exterior groups as in Definition~\ref{def:angular_total_payment}. Replace each by its minimum through that group starting at group zero. If the resulting list is $p_0,\ldots,p_3$, the contribution is bounded below by
\[
 a_i(p_0-p_1)+b_i(p_1-p_2)+f_i(p_2-p_3)+v_i p_3.
\]
Indeed the first three differences are nonnegative. This is the dot product with Definition~\ref{def:angular_third_cumulative_mass}. Use a lower endpoint for $v_i$ through $k_0=6918$ and an upper endpoint thereafter, including the mixed degrees through $k=7057$.

For the finite sums use Lemma~\ref{lem:angular_grade_masses} with the following outward roundings. In the exponential marks work at $216$ binary places. For $e^{-x}$ halve $x$ to at most one, use consecutive alternating sums until the next term is below $2^{-216}$ and square back. For positive exponents use reciprocals at $276$ places. In the recurrence one may update the weighted sum $H_n=\sum_{i=n-a}^{n-1}q^{n-1-i}U_i$ by $H_{n+1}=U_n+qH_n-q^a U_{n-a}$ using the same stored upper entries and a lower multiplier in the subtraction. For the fractional power with inputs $D,V=\min(D,R,B)$ bound $(DV^{j-1})^{1/j}$ above by powering or by $((j-1)z+D(V/z)^{j-1})/j$ for $z>0$ by weighted arithmetic and geometric means. For the latter start at a positive approximation to the root, then reuse the upper bound three times, taking zero separately. Round the final weights up at $168$ binary places.

For the count terms use $\log x=2\sum_{r\ge0}w^{2r+1}/(2r+1)$ with $w=(x-1)/(x+1)$ for $1\le x<6$. After $235$ terms bound the tail by $2w^{471}/(471(1-w^2))$. Round the three coefficients $D_l,uA_{l1},u^2A_{l2}$ upwards at $168$ places once and evaluate this same polynomial at $0,1,2$. Its coefficients still majorize the required ones. Take opposite endpoints when subtracting the middle evaluation. Use $10^{-42}$ as unit for normalized masses, exponential multipliers and payments times masses. In the two minima use upper mass endpoints. Round every failure upwards and every cumulative lower bound downwards.

For each exterior degree $j$ and group take the maximum price over short groups and degrees $i>[C]_h-j$ for the corresponding cutoff $C$. The five distinct cutoff indices in descending order are $14556,14525,14427,14344,13837$. Summing the four components of the dot product separately over $5646\le i\le8192$ gives the following lower rewards and upper costs in units of $10^{-17}$, using the indicated rounded masses.
\[
\begin{array}{c|rr}
 \text{Group}&\text{Short reward}&\text{Exterior cost}\\ \hline
 0&24633041452157527&659357136508748\\
 1&269285192481455&198154063178224\\
 2&15931517567715&81607950664583\\
 3&57159089&7554285678570
\end{array}
\]
Subtract the last column from the middle one and add the early lower endpoint in Lemma~\ref{lem:angular_grade_masses}. This gives the stated strict inequality.
\end{proof}

\begin{lemma}[Full ratio at radius $.296$]\label{lem:angular_full_ratio}
For the trial in Definition~\ref{def:angular_trial_profile} the full loss divided by the budget satisfies $L/B<1.39659379751234$.
\end{lemma}
\begin{proof}
Normalize by the ordinary square. Lemmas~\ref{lem:pre_coefficients} and~\ref{lem:pre_pairing} apply since $2s<1$ and the support satisfies $\sum j_i\le N$. At a detected prime the exact marginal is the sum over the early, short and exterior restrictions. The geometric score is $G$ and the lower limiting prime score is $P$. Thus $B=G-1$ and $L=G-P$ in these units. By Lemmas~\ref{lem:angular_four_group_comparison} and~\ref{lem:angular_net_payment} we have $P\ge Q>.98631930691896560$. Lemma~\ref{lem:angular_grade_masses} gives
\[
 B>.03449547916999111,\qquad L<.04817617225102552.
\]
Hence $1.39659379751234B-L>1865690979152974/10^{31}>0$.
\end{proof}

\begin{definition}[Three enlarged pairing ranges]\label{def:angular_enlarged_pairing_ranges}
Use $a_0:=.40406$, $a_1:=.4131$, $b_d:=24\mathbf1_{E_{a_d}}$ for $d=0,1$ as in Definition~\ref{def:angular_five_prime_correction}. For orders $r=1,2,3$ take
\[
 (T_r,g_r):=(.5206,.00030),\quad(.52318,.00019),\quad(.5279,.00006),
\]
respectively. In the first three rows and columns of $C_\varrho$ replace $l,d,.52595$ by $T_1,T_2,T_3$ respectively to obtain $C'$.
\end{definition}

\begin{lemma}[A second five-prime comparison]\label{lem:angular_second_five_prime_comparison}
For $.49999\le v\le T_r$, the estimate of Definition~\ref{def:angular_range_discrepancy} holds for $\mathbf1_{\mathbb P}-b_1$ on the order-$r$ divisors with level $v+.0000001$ and width $g_r+T_r-v+.000002$.
\end{lemma}
\begin{proof}
Put $\omega:=(v-.5)_+/2+.00000025$, $\delta:=g_r+T_r-v+.000005$, $\theta:=.5+2\omega$, $a:=a_1$, $I:=.352$ and $c:=.4132$. The retreats in level and width are at least $.0000004$ and $.000003$. Lower orders follow by taking extreme splits in the recursive definition. These parameters satisfy Definition~\ref{def:pre_angular_switch} with $L=.1738$.

For orders one and two, use $\sigma:=.086901$ in Lemma~\ref{lem:pre_bilinear}. In each case $68\omega+14\delta<1$. In the respective orders,
\[
 54\omega+15\delta+5\sigma<.99530,\qquad
 56\omega+16\delta+4\sigma<.99979 .
\]
For order three apply Lemma~\ref{lem:pre_three_incidence_angular} on $[a-.000001,.460001]$. Above $.46$ apply the order-two estimate with $\sigma:=.04001$. The shorter lengths in the first eligible pair boxes are covered since $1-3L=.4786$. The separated prime factors have the required coprimality bounds by Lemmas~\ref{lem:pre_prime_interval_factor} and~\ref{lem:pre_ordered}. The same estimates apply to the positive boundary boxes, by localizing each ordered factor as in Lemma~\ref{lem:angular_prime_minorant}.

For the single smooth input, $1/4+7\omega+2\delta<I$. Use Lemma~\ref{lem:pre_single_smooth} up to the square root. For lengths from $x^{1/2}$ through $x^{\theta+.001}$ use the preceding bilinear comparison on the complementary coefficient with its required Siegel--Walfisz bound. Beyond that point summation of the smooth variable in a progression costs at most a polylogarithmic factor per modulus and complementary integer by partial summation, giving $O(x^{1-.001+o(1)})$ in total.

For three smooth factors put $\sigma:=.0867$. Through $v=.51855$ we have $1/18+28\omega/9+2\delta/9<.08651$. Above that point $108\omega+2\delta>1$ and $1/30+56\omega/15+4\delta/15<.08544$. All parameter checks follow by evaluating the affine inequalities at $.49999,.5,.51855,T_r$ on their respective intervals, and at both shorter-length endpoints in the incidence estimate. Since $2\sigma<1-2c$ and $1/2-\sigma>c$, Lemmas~\ref{lem:pre_three_smooth} and~\ref{lem:pre_three_smooth_angular} cover the required lengths. Lemma~\ref{lem:pre_angular_switch} proves the claim.
\end{proof}

\begin{lemma}[Enlarged mixed entries]\label{lem:angular_enlarged_mixed_entries}
For short and exterior groups in $\{0,1,2\}$ the mixed prime entry equals its $b_1$ entry through $C'$. On the entire short span the $b_d$ form is $\mu_d$ times the geometric form for $d=0,1$, where
\[
 \mu_d\le (5a_d-2)^4/(720(1-2a_d)(a_d/2)^4).
\]
\end{lemma}
\begin{proof}
The lower prefix tests in Lemma~\ref{lem:angular_prime_pairings} are the same for each order. The upper mass plus $rp$ there is at most $.5183,.5212,.5246$ in orders one, two and three respectively, hence is below $T_r+g_r$. Passing to a compatible modulus of exponent $u$ deletes at most $T_r-u+o(1)$, including duplicate factors. Thus every surviving prime above gap $g_r+T_r-u+o(1)$ satisfies Lemma~\ref{lem:pre_dense} with this gap. Use Lemma~\ref{lem:angular_second_five_prime_comparison} on intervals of width at most $10^{-8}$ starting at $v\ge.49999$. For smaller moduli use Lemmas~\ref{lem:pre_distribution} and~\ref{lem:pre_bilinear} on primes and on the two largest factors against the other three, respectively.

Every prime of a five-prime product exceeds $x^{1-2a_d}$ by deleting two disjoint pairs. This exceeds the retained cap $x^{.1705}$. The two largest primes have joint exponent between $.4$ and $a_d$, so the short-square argument in Lemma~\ref{lem:angular_four_group_comparison} applies for both $d$, including the extended short pairs at order one. Lemma~\ref{lem:pre_ordered} gives their scalar, with the simplex bound of that same argument. In the mixed comparison the coprime mean therefore multiplies the geometric entry, which is zero by disjointness. For both comparisons the compatible shifts prescribe at most $36$ choices per modulus prime outside the wheel. Averaging the absolute discrepancies over independent uniform choices of the shift at each prime costs at most $36^{\omega(q)}$ for the possible residues, where $\omega(q)$ counts the distinct prime factors. This and the assignment multiplicities are fixed divisor powers. Thus the coherent estimates suffice for the exact marginal coefficients of Lemma~\ref{lem:pre_coefficients}.
\end{proof}

\begin{definition}[One marked prime]\label{def:angular_marked_prime}
For $d=0,1$ put $l_d:=1-2a_d$, $u_d:=(4a_d-1)/3$, $z_d':=(1-u_d)/2-.296-.00001$ and $K_d:=24(u_d-l_d)/(5l_d z_d')$. Set $\gamma_0:=.00000422$ and $\gamma_1:=.00175$.
\end{definition}

\begin{lemma}[Exterior square with one marked prime]\label{lem:angular_marked_prime_exterior_square}
For a sum $Y$ of any exterior restrictions of total mass $m$, the limiting square satisfies $(Y,Y)_{b_d}\le K_d m$ and $\mu_d K_d/.5851<\gamma_d$.
\end{lemma}
\begin{proof}
On the support of $b_d$ every prime $p$ has exponent in $(l_d,u_d)$, since the product of the four pairs containing $p$ is $np^3<x^{4a_d}$ for the detected integer $n\ge x$. Mark one of the five primes and give each choice weight $24/5$. At a fixed shift retain the full signed sum $Y$ inside the square. Insert the Selberg sum of Lemma~\ref{lem:pre_selberg} at level $z_d'$ on $n/p$. This is one on the five-prime support because $0<z_d'<l_d$. Extend the resulting nonnegative square to all complementary integers with $x\le n<2x$.

Expand the retained divisors and the two auxiliary divisors on the cofactor. The total counting error over the prime tag, both retained arrays and both auxiliary divisors is
\[
 O(x^{u_d+2(.296+z_d')+o(1)})=O(x^{1-.00002+o(1)}).
\]
The tag exceeds every retained prime and auxiliary divisor. The extra congruence contributes $1/p$ in the principal term, independently of all the other congruences, since their moduli are prime to $p$. Lemmas~\ref{lem:pre_kernels} and~\ref{lem:pre_selberg} give the ordinary diagonal $m/z_d'$ after summing over the shifts. The distinct restrictions are geometrically orthogonal. The limiting tag sum is $\int_{l_d}^{u_d}\d v/v\le(u_d-l_d)/l_d$. This gives $K_d$. Substitution of the two rational endpoints into the bound of Lemma~\ref{lem:angular_enlarged_mixed_entries} gives the two strict inequalities.
\end{proof}

\begin{definition}[Nested exterior prices]\label{def:angular_nested_exterior_prices}
Keep $H_i,A_j,B_j$ of Definitions~\ref{def:angular_price_choice} and~\ref{def:angular_prices}. Put $H_i':=H_i$ on short groups $0,1,2$, and $H_i':=0$ on short group $3$. For exterior groups $0,1,2$ set $R_j$ equal to the largest $H_i'$ beyond the corresponding cutoff $C'$ in $(i+j)h$, taking zero for the empty set. For exterior group $3$ set $R_j:=A_j$.
\end{definition}

\begin{definition}[Payments for the enlarged comparison]\label{def:angular_enlarged_payments}
Put $q_i':=H_i'/(1-z_i+H_i')$ and
\[
 c_j':=\frac{R_j}{.9854z_j}+
 \frac{\gamma_1(A_j-R_j)}{.0142}+
 \frac{\gamma_0(B_j-A_j)}{.0004}.
\]
\end{definition}

\begin{lemma}[Two five-prime corrections at one price]\label{lem:angular_joint_correction_price}
The full prime score satisfies $P\ge m_*+\sum_i q_i'm_i-\sum_j c_j'm_j$.
\end{lemma}
\begin{proof}
Use the unit short vectors $S_i$ and exterior pieces $Y_j$ of Lemma~\ref{lem:angular_four_group_comparison}. For each $v>0$ retain $H_i'\ge v$. The numbers $0\le R_j\le A_j\le B_j$ give three disjoint sums $Y,Z_1,Z_0$ of exterior pieces according as
\[
 R_j\ge v,\qquad R_j<v\le A_j,\qquad A_j<v\le B_j.
\]
On the selected short rows the mixed prime vector is the sum of the prime vector against $Y$ and the two $b_d$ vectors against $Z_d$. Indeed Lemma~\ref{lem:angular_enlarged_mixed_entries} applies on $Z_1$ since neither group is $3$, and Lemma~\ref{lem:angular_prime_pairings} applies on $Z_0$ and makes all entries with $B_j<v$ vanish.

Use the squared norm $\sum_i w_i^2/(1-z_i)$. The two Bessel inequalities on primes and on the positive ordinary complement in Lemma~\ref{lem:angular_four_group_comparison} bound the first squared norm by $\sum_{R_j\ge v}m_j/z_j$. The short Gram for $b_d$ is $\mu_d$ times the identity. Bessel's inequality and Lemma~\ref{lem:angular_marked_prime_exterior_square} bound the corresponding squared norm by $\gamma_d$ times the mass of $Z_d$, since $1-z_i\ge .5851$. A zero scalar gives zero mixed entries by positivity.

Apply weighted Cauchy--Schwarz to the three vectors with weights $.9854,.0142,.0004$ summing to one. Integrating in $v$ gives
\[
 \sum_i\frac{H_i'}{1-z_i}(S_i,\sum_jY_j)_p^2\le\sum_j c_j'm_j.
\]
Completing the short squares as in Lemma~\ref{lem:angular_four_group_comparison} proves the claim.
\end{proof}

\begin{lemma}[Full ratio with two five-prime corrections]\label{lem:angular_two_correction_ratio}
The trial of Definition~\ref{def:angular_trial_profile} satisfies $L/B<1.31798336195525$.
\end{lemma}
\begin{proof}
For the four exterior groups in order put
\[
 (d_0',d_1',d_2',d_3'):=10^{-8}(71133393,71133635,70936659,101077323).
\]
At each exterior degree in group $r$ one has $c_j'\le d_r' c_j$. Here are integer checks of this comparison. Store $10^{10}H_i$ as the largest qualifying $\lfloor10^{10}(6/5)^u\rfloor$ from Definition~\ref{def:angular_price_choice}. Extend by zero after the last short degree of each group. For a cutoff index $n$ read the price at $\max(e+1,n-j+1)$, since prices within a group are nonincreasing. For $B_j,A_j$ the largest cutoff indices are $14525,14556$, respectively, with common remaining indices $14427,14344,13837$. For $R_j$ use $14609,14479,14407$ on the first three groups. Take the respective column maxima as in Definition~\ref{def:angular_nested_exterior_prices}.

For $j=7058,\ldots,8192$ on groups $0,1$ and $j=6919,\ldots,8192$ on groups $2,3$, compute $z_j$ from Definition~\ref{def:angular_exterior_levels}. The positive counts for $c_j$ are $724,724,822,1274$. Zero costs stay zero. Comparing fractions by cross multiplication, the maxima of $c_j'/c_j$ occur at $7648,7647,7483,8192$ respectively, with ceilings at scale $10^8$ equal to the four integers above. At each degree both lists of exterior costs are nondecreasing in the group index.

The cumulative lower masses of Lemma~\ref{lem:angular_net_payment} therefore apply with the same nonnegative mass differences. In degrees through $6918$ retain the first three short rewards and set the fourth to zero. In the mixed degrees the first two short rewards are retained and the two exterior charges still occur in increasing order. Above $7057$ all four entries are exterior. Thus Lemma~\ref{lem:angular_joint_correction_price} gives
\[
\begin{aligned}
 P &> .74660345908560899+
 10^{-17}(24633041452157527+269285192481455+15931517567715)\\
 &\quad -10^{-17}(659357136508748d_0'+198154063178224d_1'
       +81607950664583d_2'+7554285678570d_3')\\
 &=.9890310115612692012897489 ,
\end{aligned}
\]
where the first step follows from the four separate cost bounds and the retained rewards of Lemma~\ref{lem:angular_net_payment}, and the second step is rational addition. Lemma~\ref{lem:angular_grade_masses} gives $B>.03449547916999111$ and $L<.0454644676087219187102511$. The budget floor times $1.31798336195525$ exceeds this loss ceiling by $2612648036178275/10^{31}$.
\end{proof}

\subsection{A nine-group trial at radius 0.296}

\begin{definition}[Nine tests]\label{def:twelve_groups}
Keep Definitions~\ref{def:angular_physical_cells}--\ref{def:angular_weak_groups}. Write $\mathsf D,M,H,W$ for the four tests there, in order. Index the new groups $\mathsf D,M_1,\ldots,M_5,Y,H,W$ from $0$ to $8$, assigning each root to its first passing test.
\end{definition}

\begin{definition}[Intermediate tests]\label{def:twelve_sub}
Put $(\beta_1,\ldots,\beta_5):=(.147,.160,.1785,.197,.210)$. Test $M_j$ requires $M$ and $U(A)\le\beta_j$. Test $Y$ requires $T(3,.00006)$ and $U(A)\le .2073$ in any grade.
\end{definition}

\begin{definition}[Short restrictions]\label{def:twelve_short}
Use Definition~\ref{def:angular_short_exterior_restrictions} with $k=7168$ and groups $0$ through $5$ marked. These are short through $kh=.259$ and the other groups through $k_0h$. Keep $e=5645$ and $k_0=6918$.
\end{definition}

\begin{definition}[Two symmetric matrices]\label{def:twelve_cuts}
Take $C_p$ from $C(.52484)$ of Definition~\ref{def:angular_pairing_cutoffs}, duplicating $M$ for each $M_j$ and $H$ for $Y$, with $WM_j=M_jW=\lambda$. For $C_b$ raise $\mathsf D\mathsf D,\mathsf DM_j,\mathsf DY$ and those $M_iM_j$ with $\beta_i+\beta_j\le .357$ to $T_*=.52837012$ in both orders.
\end{definition}

\begin{definition}[Signal and discrepancy]\label{def:twelve_signal}
Use Definition~\ref{def:angular_five_prime_correction} with $a=.413685$, $I_0=.35$, $c=.4136855$. Use the discrepancy of Definition~\ref{def:angular_range_discrepancy} on the compatible moduli of the entries replaced in Definition~\ref{def:twelve_cuts}, with cap sum at most $T_*$.
\end{definition}

\begin{definition}[Scale intervals]\label{def:twelve_scale}
For $\ell=\log_x Q\ge\lambda$ let $v\in[\lambda,T_*]$ satisfy $v\le\ell\le v+10^{-9}$. Write $g=.00006+T_*-v$, $d=g+10^{-6}$, $d'=g+4\cdot10^{-7}$ and $\omega=(v-.5)_+/2+5\cdot10^{-8}$.
\end{definition}

\begin{lemma}[Bilinear estimates at the replaced entries]\label{lem:twelve_inc}
The bilinear hypothesis of Definition~\ref{def:pre_angular_switch_inputs} holds in Definition~\ref{def:twelve_signal} for short exponents $\gamma\in[a-10^{-10},.5]$.
\end{lemma}
\begin{proof}
Below $\lambda$ use Lemma~\ref{lem:pre_bilinear}. Otherwise take a fixed finite subdivision as in Definition~\ref{def:twelve_scale}, split at $.5,.5182,.52075$. The last interval can start at $T_*$ since $\ell\le T_*+o(1)$. The level $.5+2\omega$ exceeds $\ell$ by at least $9.9\cdot10^{-8}$.

For $\mathsf D\mathsf D,\mathsf DM_j$ retain all of $Q$. For $M_iM_j$ set aside primes of exponent above $.057$, and for $\mathsf DY$ those above $.054$. Write $Q_0$ for the remaining product. At any remaining pivot $p>.00006$ the mass below $p$ after deletion is at least $3p-g-o(1)$. Indeed the two prefix conditions suffice through $A$ since the loss of mass including repetitions is at most $T_*-\ell+o(1)$. Above $A$ use the upper mass including the pivot plus $3p$. The bounds in the three cases are $.5246$ by Lemma~\ref{lem:angular_prime_pairings}, $.357+3(.057)$ and $.1573+.2073+3(.054)$, all below $T_*$. Hence $Q_0$ is triply $x^{d'}$-densely divisible by Lemma~\ref{lem:pre_dense}.

The full $Q$ has order two with gap $d_2=\max\{.00006,g/2,.52130-v\}+10^{-6}$. Through the retained pivots use $3p-g\ge2p-d_2+10^{-6}$ for $p>d_2$. At the set-aside pivots the inclusive upper mass plus $2p$ is at most $.5212$ for $M_iM_j$ and $.5115$ for $\mathsf DY$ by the pivot bounds of Lemma~\ref{lem:angular_prime_pairings}, since $Y$ passes $H$. In particular $d_2\le d$. For $v\le.52075$ use Lemma~\ref{lem:pre_bilinear} with $\sigma=.086316$. At $\lambda,.5,.52075$ one has $56\omega+16d_2+4\sigma<.988$ and $68\omega+14d_2<.760$, hence throughout by convexity. For $v\ge.52075$, $\gamma\ge.46$ use the same lemma with $d,\sigma=.04001$. The bounds are respectively $.956$ and $.966$.

Suppose $v\ge.52075$ and $\gamma\le.46$. Split the set-aside product as $D_0E_0$ of exponents $D',E'$, with sum $L$. For $M_iM_j$, take $E_0=1$ if $L\le.300$. Otherwise put one prime of exponent in $(.057,.0809]$ into $E_0$. Such a prime exists since each root has at most one above $.0809$ and maximum at most $.1303$. Thus $D'\le.300$ and $E'\le4\ell-2$.

For $\mathsf DY$ at most two set-aside primes come from $\mathsf D$. Assign shared primes once. If $\ell\le.524625$ put the smaller of two from $\mathsf D$ into $E_0$, or take $E_0=1$ if fewer occur. Then $E'\le.0588$ and $D'\le.0985+.2073$. Otherwise put the largest from $\mathsf D$ into $E_0$ when present. Then $E'\le.0985\le4\ell-2$ and $D'\le.0588+.2073$. For $\mathsf D\mathsf D,\mathsf DM_j$ both products are one.

Use Lemma~\ref{lem:pre_incidence_windows}. For sufficiently small $0<\epsilon<10^{-8}$ choose $r'\mid Q_0$ at target exponent $\gamma-3\epsilon-L$ with both factors singly dense. Put $r=D_0E_0r'$, $\beta=\log_x r$. Target just below each upper endpoint by $\epsilon/10$, using $d'<d-\epsilon/10$. The first target lies strictly inside the range since $L\le.3646$ and $\ell-\gamma\ge.06075$. For $u\mid Q/r$ and $D_0w$ with $w\mid r'$ use upper endpoints
\[
 U=1-\gamma-6\epsilon-\ell,\qquad V=2\beta+2-\gamma-4\ell-52\epsilon.
\]
Here $U>.0116$ and $\ell-\beta-U>2\ell-1$. Also
\[
 V>\gamma+2-4\ell-2d-58\epsilon>.30008,\qquad
 \log_x r'-(V-D')=\beta-V-E'>4\ell-2+55\epsilon-E'.
\]
For $\ell\le.524625$ the first lower bound exceeds $.3075$. Thus $V-D'$ is admissible, giving all three strict windows of width $d$. At $.52075,T_*$ the maximum of $12\omega+6d,16\omega+7d,.3+8\omega+3.2d$ is below $.413677$, while $.46<.5-2\omega$ and $.92+4\omega+2d<.977$. Affinity gives the claims between endpoints. The choices may depend on $Q,\gamma$ and the residue system stays fixed. The cited estimate now gives the remaining bilinear range.
\end{proof}

\begin{lemma}[Nine-group minorant]\label{lem:twelve_minor}
The discrepancy estimate of Definition~\ref{def:twelve_signal} holds for $\varrho$.
\end{lemma}
\begin{proof}
Below $\lambda$ use Lemmas~\ref{lem:pre_distribution} and~\ref{lem:pre_bilinear}, grouping the largest pair of the signal. In every other interval use Lemma~\ref{lem:twelve_inc} and the full order-two property there. This gives order one at gap $d$. For $\theta=.5+2\omega$ we have $a+\theta<1$ and $.25+7\omega+2d<.34942<I_0$. Apply Lemma~\ref{lem:pre_long_smooth}.

Take $\sigma_3=.08631<.5-c$. Through $v=.5182$ use Lemma~\ref{lem:pre_three_smooth}, since $1/18+28\omega/9+2d/9<.08615$. Above $.5182$ use Lemma~\ref{lem:pre_three_smooth_angular}, since
\[
 108\omega+2d>1.003,\qquad 1/30+56\omega/15+4d/15<.086308.
\]
These inequalities follow by substitution at $\lambda,.5,.5182,T_*$ on the respective affine intervals. Hence the three lengths with exponents in $[1-2c,c]$ and pair sums at least $1-c$ suffice.

Now $1/10<1-2a=.17263<1-I_0-a=.236315<I_0<a<c<1/2$ and $2/5<a<5/12$. The values of $2I_0+3a,3I_0+7a,2I_0+a$ are $1.941055,3.945795,1.113685$. An eligible pair of Definition~\ref{def:pre_first_pair} has exponent in $[a,.48211+o(1)]$. Lemma~\ref{lem:twelve_inc} covers this entire interval, including the positive boundary boxes. Use Lemmas~\ref{lem:pre_prime_interval_factor} and~\ref{lem:pre_ordered} for the uniform coefficient conditions. Lemma~\ref{lem:pre_angular_switch} gives the asserted estimate with the same $b$ in every interval.
\end{proof}

\begin{lemma}[Nine-group pairings]\label{lem:twelve_pair}
The short prime Gram is geometric and the short $b$ Gram is scalar in geometric units. Mixed prime and $\varrho$ entries vanish through $C_p,C_b$, respectively.
\end{lemma}
\begin{proof}
The test $Y$ implies $H$ by the prefix inequality and monotonicity of $U$. Thus the prime comparisons of Lemma~\ref{lem:angular_prime_pairings} apply to the indicated rectangles regardless of the new short endpoint. For marked short pairs the cap sum is at most $.518<.52130$. The other short pairs are classical or have an extended marked leg. The latter supplies gap $.01066$ at cap sum at most $.508995$ as in that lemma.

Every factor of the signal has exponent above $1-2a$, and its largest pair has exponent in $[.4,a]$. Use Lemmas~\ref{lem:pre_bilinear} and~\ref{lem:pre_ordered} with $\sigma=.10001$. For the three triples of order, cap and initial gap
\[
 (1,.508995,.01066),\quad
 (1,.51830,.00030),\quad(2,.52130,.00019)
\]
use the parameters of Lemma~\ref{lem:angular_prime_pairings}. At $\lambda,.5$ and each right endpoint, $68\omega+14\delta<.727$ and the other bilinear expressions are at most $.903,.999,.9996$, respectively. For the extended short comparison use the first and third triples, retaining $.52130$ even at cap sum $.518$. The prime tests give at most $.806<1$ and $2.998<3$. This proves scalar compression on the short span and handles the unchanged mixed entries, using classical distribution at $\lambda$. Lemma~\ref{lem:twelve_minor} handles every replaced entry. Apply Lemma~\ref{lem:pre_pairing} with the coherent residue reduction as in Lemma~\ref{lem:angular_prime_pairings}. The geometric mixed entries vanish by disjointness.
\end{proof}

\begin{definition}[Marked levels]\label{def:twelve_marked}
At cap $t=ih$ put $g(t)=\max\{.00007,a_r-t+h\}$ with $a_r=.216101$ on $\mathsf D$ and $.260601$ on $M_j$. Set $Z=1.25182$. Use $z=\min\{.4149,1.24814-2g(t)-3.5t\}$ on marked shorts and $z=\min\{.83328-2t,Z-3.5t\}$ on marked exteriors.
\end{definition}

\begin{definition}[Unmarked levels]\label{def:twelve_unmarked}
On $Y,H,W$ use $z=\min\{\lambda-t+\min(.16665-t/2,t/8-.00005),Z-3.5t\}$ on both sides.
\end{definition}

\begin{lemma}[Ordinary Gram on nine groups]\label{lem:twelve_ordinary}
The detected Selberg lifts at these levels have diagonal ordinary Gram with entries $m_i/z_i$.
\end{lemma}
\begin{proof}
Use the expansion and notation $T=t+y,u,\nu,b_0,\epsilon$ of Lemma~\ref{lem:angular_ordinary_comparison}, including direct decay for $\nu>u+2\epsilon$ and the classical range through $.499995$. Each cap is between $.20399$ and $.296$. A marked leg supplies gap $g(t)+T-u+o(1)$ even below $\lambda/2$. Indeed above $A$ the upper mass plus pivot is at most $a_r$ by Lemma~\ref{lem:angular_prime_pairings}, and the actual mass exceeds $t-h>.1705$. Through $A$ its prefix condition suffices. Thus $g(t)<.05666$. Choose the divisor exponent between $b_0+.00002$ and $b_0+.00002+g(t)+T-u+o(1)$ as in that proof, using $\nu\ge .1702-o(1)$.

With a marked short choose that leg. Every partner has $z_y+3.5y\le Z$, so
\[
 z_t+z_y+3.5T+2g(t)\le2.49996.
\]
The same holds with a marked exterior of gap above $.00007$ since then $t<.26064$ and $z_t+3.5t+2g(t)<1.23$. As in Lemma~\ref{lem:angular_ordinary_comparison} this suffices by Lemma~\ref{lem:pre_single_smooth} for $\nu\le.5$. For $\nu>.5$ the first two completion bounds are at most $3T-1.75+(g(t)+.00002)/2$ and $2T-1.5+g(t)+.00002$ up to $8\epsilon+o(1)$. Both are negative since $T\le.55664$. The third has saving $.00002$ before allowances.

With no marked short, a marked exterior of gap $.00007$ may instead use $z_i\le.83328-2t_i$ on both legs. The first two bounds of Lemma~\ref{lem:ordinary_divisor_completion} are at most $3(.33329)+.00009/2-1$ and $6(.33329)-4T+.00009$ up to $8\epsilon+o(1)$. Both are below $-.00008$ since $T\ge.499995-o(1)$.

For two unmarked legs put $B=T+z_t+z_y-2\lambda$ and $l=\min(t,y)$. For $B\le0$ use direct counting. Otherwise split off the smaller leg, assigning shared primes to the other leg. Put $h_+=T-l$ and denote the exponent of $V$ by $v$. We have $u\le T$, $u-h_+\le v\le l$ and $\nu\ge T-B$ up to $o(1)$. Set $b=(u-\nu)_+$. The four exponents in Lemma~\ref{lem:varying_divisor_completion}, before the $H$ allowance, are
\[
 2b+(v-1+\nu)/2,\quad 2b-u/4,\quad 2b+u/4-(1-\nu)/2,\quad b-v.
\]
For $\nu\le u$ these are bounded in order by $(T+l-1+3B)/2$, $2B-T/4$, $(3T/2-1+3B)/2$, and $B-l$: substitute $b=u-\nu$, $u\le T$, $\nu\ge T-B$, using $u-v\le h_+$ for the fourth bound. For $u<\nu\le u+2\epsilon$, substitute $b=0$, $T-B-2\epsilon\le u\le T$ and $v\ge u-h_+$; the same bounds hold with an allowance of $2\epsilon$. The first bound is at most the third since $l\le T/2$.

Adding the two level bounds in Definition~\ref{def:twelve_unmarked} gives
\[
 B\le\min(.33330-T/2,T/8-.0001).
\]
Use the first bound for the first and third exponents and the second for the other two. Since $T\le.592$ and $l>.20399$, the four upper bounds are
\[
 -.00005,\qquad -.0002,\qquad -.00005,\qquad -.13009.
\]
The allowance in $H^2$ costs at most $2\epsilon$ more. Thus the largest exponent is at most $-.00004996+o(1)$. All margins allow finite subdivisions. The density factors by Lemmas~\ref{lem:pre_kernels} and~\ref{lem:pre_selberg} as in Lemma~\ref{lem:angular_ordinary_comparison}.
\end{proof}

\begin{definition}[Selected columns]\label{def:twelve_soft}
Use the prices $H_i$ of Definition~\ref{def:angular_prices}, taking $C_b$ for $C_\varrho$. For $v>0$ select the shorts with $H_i\ge v$ and put $Z_v=\sum_{A_j<v\le B_j}Y_j$, with $Y_j$ the original exterior pieces.
\end{definition}

\begin{lemma}[Two signal primes]\label{lem:twelve_tags}
For the selected unit shorts $S_i$, the squared projection satisfies $\sum_i|(S_i,Z_v)_p|^2\le .000077\sum_{A_j<v\le B_j}m_j$.
\end{lemma}
\begin{proof}
On the whole selected rectangle the prime entry equals the $b$ entry by Lemma~\ref{lem:twelve_pair}. Only groups $0$ through $6$ can occur in $Z_v$, since the last two columns have identical cutoffs. They pass $T(3,.00006)$ and have $U(A)\le.210$. By the ordered simplex calculation of Lemma~\ref{lem:angular_four_group_comparison} the short $b$ scalar satisfies
\[
 \mu\le (5a-2)^4/(720(1-2a)(a/2)^4)<.00009635.
\]
Indeed the same five vertex products have their minimum at the second by substitution. It remains to bound $(Z_v,Z_v)_b$.

For the exponents $y\le z$ of any two of the five primes use the polygon
\[
 1-3a/2\le y+z\le a,\qquad 2z-y\le3a-1.
\]
The three remaining exponents have sum at most $3a/2$ by their pair bounds and each is at most $a-z$. In each fixed polygon cell of upper sum $\xi$ attach a Selberg lift of level $w=.24128-\xi/2$ to the two divisibility conditions. Then $.03443<w<.05155<1-2a$. The lift equals one on the signal. Summing the lifted squares over unordered pairs with factor $24/10$ therefore majorizes the signal square. All tags exceed the retained cap $.1705$ and the auxiliary divisor levels.

Group the two primes and the auxiliary least common multiple as a single variable before taking discrepancies. Its coefficient is common to the retained assignments and divisor bounded by Lemma~\ref{lem:pre_selberg}. In the notation of Lemma~\ref{lem:angular_ordinary_comparison} we have $\nu\ge1-2(.24128)-o(1)=.51744-o(1)$. Unless direct decay applies, the surviving primes through $A$ have total exponent at least $u-.420-o(1)>b_0+.00002$. Their product has order one with gap $.00007+T-u+o(1)$ by the prefix tests. Choose a divisor from this product as in that lemma. Since $T\le.592$, the three exponents in Lemma~\ref{lem:ordinary_divisor_completion}, up to $8\epsilon+o(1)$, are bounded by
\[
 3(.592)-1.5(.51744)-1+.000045,\quad
 2(.592)-3(.51744)+.00009,\quad -.00002.
\]
All are strictly negative. For each fixed polygon cell, let $p<p'$ denote its two prime tags. In Lemma~\ref{lem:lift_assignments} replace the auxiliary variable by $m=pp'[d,e]$. Its coefficient is a sum over divisors of $m$, with at most $\tau(m)^4$ choices of $p,p',d,e$ and a fixed divisor bound on each summand. It remains independent of the retained modulus. Both tags are coprime to $q[d,e]$ by the strict exponent inequalities above. Thus the zero frequency is
\[
 \frac{x\int\psi}{qpp'[d,e]} .
\]
The remaining density is exactly that of Lemma~\ref{lem:longer_nominal_short_lifts} at level $w$. Hence the tags contribute $1/(pp')$ with each unordered pair counted once. Squeeze the nonnegative squares by smooth interval bounds, sum the two reciprocal primes by partial summation and then refine the cells. The multiplier of $\sum_{A_j<v\le B_j}m_j$ is bounded by
\[
 \frac{24}{10}\iint\frac{dy\,dz}{yz(.24128-(y+z)/2)}.
\]
Subtract $.2$ from each coordinate and divide by $a-.4$. The vertices become $(-3/4,-3/4)$, $(1/2,1/2)$, $(-1/3,4/3)$ and $(-2,1/2)$, giving area $125/48$ in those coordinates. The integrand is log convex and below $681$ at each vertex. By Cauchy--Schwarz in the $b$ form against a unit combination of the selected shorts, the squared projection coefficient is at most
\[
 .00009635\,(24/10)\,681\,(125/48)\,(.013685)^2<.000077.
\]
\end{proof}

\begin{definition}[Nine-group payment]\label{def:twelve_payment}
Put $q_i=H_i/(1-z_i+H_i)$, $c_j=1.009A_j/z_j+(1+1/.009)\,.000077(B_j-A_j)/.5851$ and $Q=m_*+\sum_iq_i m_i-\sum_j c_jm_j$.
\end{definition}

\begin{lemma}[Nine-group comparison]\label{lem:twelve_compare}
For every choice of nonnegative prices one has $P\ge Q$.
\end{lemma}
\begin{proof}
As in Lemma~\ref{lem:angular_four_group_comparison} pass to a limiting Gram matrix, now using level $.17$ for the preliminary bound since $2(.296+.17)<1$ and $.17<1-2a$. The early mass pairs classically. Write $w_i=(S_i,\sum_jY_j)_p$ on unit shorts. Lemma~\ref{lem:twelve_pair} and completion of squares give
\[
 P\ge m_*+\sum_i\left(q_i m_i-H_i w_i^2/(1-z_i)\right).
\]
At price $v>0$ the columns with $B_j<v$ vanish against every selected short. For $A_j\ge v$ apply Bessel on primes and on the complementary form of Lemma~\ref{lem:twelve_ordinary}, exactly as in Lemma~\ref{lem:angular_four_group_comparison}. For the remaining columns apply Lemma~\ref{lem:twelve_tags} and $1-z_i\ge.5851$. Using $(x+y)^2\le1.009x^2+(1+1/.009)y^2$ gives
\[
 \sum_{H_i\ge v}\frac{w_i^2}{1-z_i}\le 1.009\sum_{A_j\ge v}\frac{m_j}{z_j}
 +\frac{(1+1/.009)\,.000077}{.5851}\sum_{A_j<v\le B_j}m_j.
\]
Integration over $v$ gives the asserted costs.
\end{proof}

\begin{definition}[Refitted profile]\label{def:twelve_profile}
Use Definitions~\ref{def:angular_slot_values}--\ref{def:angular_trial_profile} with Tables~\ref{tab:twelve_heights_grade_zero_products_zero_to_seven}--\ref{tab:twelve_heights_grade_two_products_sixteen_to_twenty_three} replacing the heights. In row $(r,u)$ the first height is at node index $u$.
\end{definition}

\begin{definition}[Refitted prices]\label{def:twelve_prices}
In Tables~\ref{tab:twelve_price_groups_zero_to_two}--\ref{tab:twelve_price_groups_six_to_eight} each row $(r,u)$ starts at exponent $u$. At degree $i$ in short group $r$ take the largest $10^{-10}\lfloor10^{10}(23/20)^j\rfloor$ with $-48\le j\le100$ and entry at $j$ at least $i-e$, or zero for an empty set.
\end{definition}

\begin{table}[p]
\centering
\caption{Grade $0$ heights for products $0$ through $7$ in units of $10^{-4}$.}\label{tab:twelve_heights_grade_zero_products_zero_to_seven}
\scriptsize\setlength{\arraycolsep}{2.5pt}
$
\begin{array}{rr|*{7}{r}}
r&\text{start}&u&u+1&u+2&u+3&u+4&u+5&u+6\\\hline
0&0&27510&-24831&27666&10348&25030&13550&-27415\\
0&7&-32026&-27425&-45090&-33825&-31573&-31955&-7199\\
0&14&-10110&6889&-21453&-14440&2693&43254&89914\\
0&21&164567&174722&126089&16948&-39379&-58731&-49287\\
0&28&-4534&69122&97195\\[2pt]
1&0&-1016&154&-160&17&243&573&740\\
1&7&699&543&550&382&313&211&-139\\
1&14&-164&-508&-435&-760&-1143&-1687&-2162\\
1&21&-2895&-2863&-2238&-985&-424&-347&-407\\
1&28&-158&-98&-84\\[2pt]
2&0&-33&-60&-114&-174&-226&-281&-345\\
2&7&-402&-457&-515&-542&-568&-613&-659\\
2&14&-723&-754&-778&-780&-759&-706&-712\\
2&21&-679&-770&-845&-968&-926&-740&-429\\
2&28&-140&-18&-1\\[2pt]
3&0&0&-3326&292859&105667&259619&134203&27047\\
3&7&-2096&-20406&-69370&-75003&-92125&-123722&-157490\\
3&14&-230122&-234815&-220233&-226700&-237900&-208502&-189358\\
3&21&-164072&-134954&-156509&-187808&-198355&-176947&-83714\\
3&28&-11279&12379&1679\\[2pt]
4&0&1348&336&940&1054&966&793&850\\
4&7&997&1213&1316&1445&1509&1645&1924\\
4&14&2054&2287&2251&2388&2509&2647&2895\\
4&21&3206&3339&3109&2623&2177&1714&1088\\
4&28&365&87&43\\[2pt]
5&0&0&0&0&0&0&0&0\\
5&7&0&0&0&0&0&0&0\\
5&14&0&0&0&0&0&0&0\\
5&21&0&0&0&0&0&0&0\\
5&28&0&0&0\\[2pt]
6&0&151854&-29229&-215894&-170343&-339859&-393709&-250962\\
6&7&-146406&-70790&9332&59327&107350&143143&161381\\
6&14&193606&216074&267964&289275&293787&245600&190067\\
6&21&122604&78395&92955&120511&140743&165087&153397\\
6&28&19645&-162800&-228038\\[2pt]
7&0&-401495&-359633&-2568&-56445&-196828&-253460&-177181\\
7&7&-118145&-75167&-19618&10117&42031&69283&80005\\
7&14&107649&104078&125595&123047&113262&86805&65171\\
7&21&21407&5965&19212&76208&106646&103319&68179\\
7&28&25290&2767&-1189\\
\end{array}$
\end{table}

\begin{table}[p]
\centering
\caption{Grade $0$ heights for products $8$ through $15$ in units of $10^{-4}$.}\label{tab:twelve_heights_grade_zero_products_eight_to_fifteen}
\scriptsize\setlength{\arraycolsep}{2.5pt}
$\begin{array}{rr|*{7}{r}}
r&\text{start}&u&u+1&u+2&u+3&u+4&u+5&u+6\\\hline
8&0&0&-67341&-251762&-236328&-453691&-750978&-786016\\
8&7&-1010861&-1134800&-1270013&-1368965&-1452060&-1510929&-1528819\\
8&14&-1542313&-1490107&-1479755&-1427951&-1375558&-1265094&-1165343\\
8&21&-938906&-516310&-125477&80961&83075&19438&-30327\\
8&28&-698&-10469&14333\\[2pt]
9&0&0&326971&106388&-64227&758673&1190074&1378938\\
9&7&1209999&1023667&980914&715453&478791&325742&-8309\\
\end{array}$
\end{table}

\begin{table}[p]
\centering
\caption{Grade $0$ heights for products $16$ through $23$ in units of $10^{-4}$.}\label{tab:twelve_heights_grade_zero_products_sixteen_to_twenty_three}
\scriptsize\setlength{\arraycolsep}{2.5pt}
$%
$
\end{table}

\begin{table}[p]
\centering
\caption{Grade $1$ heights for products $0$ through $7$ in units of $10^{-4}$.}\label{tab:twelve_heights_grade_one_products_zero_to_seven}
\scriptsize\setlength{\arraycolsep}{2.5pt}
$%
$
\end{table}

\begin{table}[p]
\centering
\caption{Grade $1$ heights for products $8$ through $15$ in units of $10^{-4}$.}\label{tab:twelve_heights_grade_one_products_eight_to_fifteen}
\scriptsize\setlength{\arraycolsep}{2.5pt}
$%
$
\end{table}

\begin{table}[p]
\centering
\caption{Grade $1$ heights for products $16$ through $23$ in units of $10^{-4}$.}\label{tab:twelve_heights_grade_one_products_sixteen_to_twenty_three}
\scriptsize\setlength{\arraycolsep}{2.5pt}
$%
$
\end{table}

\begin{table}[p]
\centering
\caption{Grade $2$ heights for products $0$ through $7$ in units of $10^{-4}$.}\label{tab:twelve_heights_grade_two_products_zero_to_seven}
\scriptsize\setlength{\arraycolsep}{2.5pt}
$%
$
\end{table}

\begin{table}[p]
\centering
\caption{Grade $2$ heights for products $8$ through $15$ in units of $10^{-4}$.}\label{tab:twelve_heights_grade_two_products_eight_to_fifteen}
\scriptsize\setlength{\arraycolsep}{2.5pt}
$%
$
\end{table}

\begin{table}[p]
\centering
\caption{Grade $2$ heights for products $16$ through $23$ in units of $10^{-4}$.}\label{tab:twelve_heights_grade_two_products_sixteen_to_twenty_three}
\scriptsize\setlength{\arraycolsep}{2.5pt}
$%
$
\end{table}

\begin{table}[p]
\centering
\caption{Price endpoints for groups $0$ through $2$.}\label{tab:twelve_price_groups_zero_to_two}
\scriptsize\setlength{\arraycolsep}{2.5pt}
$%
$
\end{table}

\begin{table}[p]
\centering
\caption{Price endpoints for groups $3$ through $5$.}\label{tab:twelve_price_groups_three_to_five}
\scriptsize\setlength{\arraycolsep}{2.5pt}
$%
$
\end{table}

\begin{table}[p]
\centering
\caption{Price endpoints for groups $6$ through $8$.}\label{tab:twelve_price_groups_six_to_eight}
\scriptsize\setlength{\arraycolsep}{2.5pt}
$%
$
\end{table}

\clearpage
\begin{lemma}[Refitted mass]\label{lem:twelve_mass}
For Definition~\ref{def:twelve_profile}, $I>1$, $m_*>.73435188682007581$ and $1.02868997330553055<G<1.02868997330553056$.
\end{lemma}
\begin{proof}
Use Definitions~\ref{def:angular_grade_weights}--\ref{def:angular_marked_face_sum} on the new heights, still taking $su_0<10^{-6}$. The only changed inputs to the ordinary and erased sums of Lemma~\ref{lem:angular_grade_masses} are the radial sequences. Their absolute values are below $4478$ by the endpoint tables and the slope rounding. The same error bounds and outward roundings give $|I-1.00000615582322|<10^{-14}$. Summing the three normalized grade masses through $e$ and through $N$ gives integer endpoints in units of $10^{-17}$
\[
\begin{array}{c|rr}
 e&73435188682007581&73435188682007582\\
 N&102868997330553055&102868997330553056
\end{array}
\]
\end{proof}

\begin{definition}[Cumulative marked masses]\label{def:twelve_markedmass}
Use Definitions~\ref{def:angular_single_slot_marks}--\ref{def:angular_third_cumulative_mass} with the new heights. At each degree let $V_0=a_i$. For $1\le j\le5$ let $V_j$ be the expression for $b_i$ with $.210$ replaced by $\beta_j$ of Definition~\ref{def:twelve_sub}.
\end{definition}

\begin{definition}[Remaining cumulative masses]\label{def:twelve_unmass}
Put $R=X-U_{A,.2073}$ and $s_R=\max(V_0,[R]_0)+([R]_1)_++([R]_2)_+$. Put $V_6=\max(V_5,s_R)$. Set $V_7=\max(V_6,f_i)$, $V_8=v_i$ and $V_{-1}=0$.
\end{definition}

\begin{lemma}[Refitted payment]\label{lem:twelve_payment}
For Definitions~\ref{def:twelve_profile} and~\ref{def:twelve_prices}, $Q\ge .99436383462148384$.
\end{lemma}
\begin{proof}
Use the prefix, tail and count bounds as in Lemma~\ref{lem:angular_net_payment}. The tests $M_j$ are nested, so the union through group $j$ contains the roots passing $\mathsf D$ or $M_j$. In grade zero take the larger lower bound and then add the grade-one bound. For $Y$ take the larger grade-zero bound from $\mathsf D,Y$ and add the other two grades of $Y$. Both this sum and $V_5$ bound the mass through group $6$ from below. Including $H$ gives the bound $V_7$ by the same union argument. The bounds are nondecreasing and $V_8$ is the full mass.

In each degree replace the payments $q_i,-c_i$ by their successive minima $p_r$ from group zero through $r$. Summation by parts bounds the degree contribution below by $\sum_{r=0}^8p_r(V_r-V_{r-1})$ since $p_r-p_{r+1}\ge0$. Use the lower endpoint of $V_8$ through $k_0$ and the upper thereafter. For each exterior group $s$ in degree $j$, take $A_j$ as the maximum over groups $r$ of their price at degree
\[
 \max\{e+1,1+\lfloor (C_b)_{rs}/h\rfloor-j\},
\]
using zero past the short endpoint. This suffices by monotonicity of each row. Use $C_p$ for $B_j$.

With the outward roundings of Lemma~\ref{lem:angular_net_payment}, use units $10^{-42}$ for the masses, rounding each signed product down in those units. Sum over $i>e$ and round the rewards down and charges up in units $10^{-17}$. The entries are
\[
\begin{array}{c|rr}
 r&\text{reward}&\text{charge}\\\hline
 0&26358242382565795&531071486780130\\
 1&253021114914641&923449770472\\
 2&51058753421287&47237646367477\\
 3&11308634503737&56057241591148\\
 4&241181744049&13180780988452\\
 5&1744824974&2285289709978\\
 6&7974577212684&24654717109348\\
 7&4094369725918&5023619877840\\
 8&27021514&4313773598951
\end{array}
\]
Add the lower endpoint for $m_*$ in Lemma~\ref{lem:twelve_mass} to the middle column sum and subtract the last column sum.
\end{proof}

\begin{lemma}[Full ratio for nine groups]\label{lem:twelve_ratio}
The trial of Definition~\ref{def:twelve_profile} satisfies $L/B<1.19645070138249$.
\end{lemma}
\begin{proof}
Normalize by its ordinary square. The support has $\sum j_i\le N$ and $2s<1$, so Lemmas~\ref{lem:pre_coefficients} and~\ref{lem:pre_pairing} give $B=G-1$ and $L=G-P$. Lemmas~\ref{lem:twelve_compare} and~\ref{lem:twelve_payment} give $P\ge Q\ge .99436383462148384$. Thus Lemma~\ref{lem:twelve_mass} gives
\[
 B>.02868997330553055,\qquad L<.03432613868404672.
\]
It follows that $1.19645070138249 B-L>2216140479300695/10^{31}>0$.
\end{proof}

\begin{lemma}[Unequal weights on the ten prime pairs]\label{lem:twelve_pair_weights}
In the notation of Lemma~\ref{lem:twelve_tags}, for every price $v>0$ one has
\[
 \sum_{H_i\ge v}|(S_i,Z_v)_p|^2\le .000034675\sum_{A_j<v\le B_j}m_j.
\]
\end{lemma}
\begin{proof}
Define $\delta:=a-.4=.013685$. For a detected integer $m\in E_a$ write its five prime exponents as $.2+\delta t_i$. Then $\sum_i t_i=\log_x(m/x)/\delta=o(1)$ uniformly. All $t_i$ lie in $[-2,4/3]$ by the complementary pair bound and the four pairs containing a given factor.

Divide this interval into $24$ equal parts from left to right, assigning shared endpoints to the right. Define $F$ to be constant on each part with successive values of $10F$ given by
\[
\begin{array}{rrrrrrrrrrrr}
 -341&211&4&57&75&74&63&49&35&21&8&-2\\
 -10&-14&-4&6&16&25&34&45&58&71&86&116.
\end{array}
\]
For a pair define
\[
 D(u,w):=1+F(u)(w+u/4)+F(w)(u+w/4).
\]
Each exponent occurs in four pairs. Collecting the coefficient of each $F(t_i)$ gives the exact identity
\[
 \sum_{i<j}D(t_i,t_j)=10+\sum_i F(t_i)\sum_j t_j=10+o(1).
\]
Thus the positive parts have sum at least $10-o(1)$ on every such integer. This permits small weights on some pairs without any distribution hypothesis on the other three factors.

Use the polygon and the two divisibility conditions of Lemma~\ref{lem:twelve_tags}, with coordinates $y=.2+\delta u$, $z=.2+\delta w$. In each cell use the supremum of $D_+$ there in place of the unit weight, dividing by $10-o(1)$ in place of $10$ in the majorization. The weights are bounded and constant on the cells before taking the limit, so the discrepancy estimates of that lemma apply unchanged. Refine within the parts defining $F$. The finitely many boundary segments have zero area. By the same short compression and Cauchy--Schwarz argument the coefficient is at most
\[
 .00009635\frac{24}{10}\delta^2\iint_{\mathcal P} D_+(u,w)J(u,w)\d u\d w,
\]
where $\mathcal P$ is given by $u\le w$, $-3/2\le u+w\le1$, $2w-u\le3$, and
\[
 J(u,w):=\frac{1}{(.2+\delta u)(.2+\delta w)(.04128-\delta(u+w)/2)}.
\]

Here are rational bounds for the integral. Number the parts from zero, with endpoints $-2+5i/36$. For each pair of parts $i\le j$ intersect their closed rectangle with $\mathcal P$ and the half-plane $D\ge0$ using the two constant values on that rectangle. Retain the distinct intersections of pairs of nonparallel boundary lines satisfying all inequalities. Join the lexicographically least vertex to consecutive vertices in cyclic order, omitting zero areas. On each resulting triangle of area $A$ write $D_k,J_k$ for the three vertex values. The function $J$ is log convex since all three denominator factors are positive affine functions. Bound it above by its affine interpolant and integrate against the nonnegative affine function $D$. The barycentric squares and mixed products integrate to $A/6$ and $A/12$, respectively. Thus the triangle contributes at most
\[
 \frac{A}{12}((\sum_k D_k)(\sum_k J_k)+\sum_k D_kJ_k).
\]
For the $196$ triangles, summing this expression by first index $i$ in the ranges $0$--$5$, $6$--$11$, $12$--$17$, $18$--$23$ and rounding each sum up in units of $10^{-5}$ gives
\[
 5018,\qquad 23666037,\qquad 56395967,\qquad 0.
\]
Hence the integral is at most $.05018+236.66037+563.95967<800.68$. Substitution proves the bound.
\end{proof}

\begin{lemma}[Nine-group ratio with unequal pair weights]\label{lem:twelve_weighted_ratio}
The trial of Definition~\ref{def:twelve_profile} satisfies $L/B<1.19528050843528$.
\end{lemma}
\begin{proof}
Define $\eta:=.00405293$ and $f:=.995097057$. In Lemma~\ref{lem:twelve_compare} combine the two vectors by $(u+w)^2\le(1+\eta)u^2+(1+1/\eta)w^2$. Apply Lemma~\ref{lem:twelve_pair_weights} to the second. Since
\[
 1+\eta\le 1.009f,\qquad
 (1+1/\eta).000034675\le f(1+1/.009).000077,
\]
integration in the price gives $P\ge m_*+\sum_i q_i m_i-f\sum_j c_jm_j$ with the original $q_i,c_j$ of Definition~\ref{def:twelve_payment}.

At each degree the short groups precede the exterior groups by Definition~\ref{def:twelve_short}. The former payments are nonnegative and the latter nonpositive. Taking successive minima as in Lemma~\ref{lem:twelve_payment} therefore preserves the short minima and multiplies each exterior minimum by $f$. The same cumulative mass bounds and choices of endpoints apply. Summing the two columns of that lemma with factors $1$ and $-f$ gives
\[
 P>.73435188682007581+\frac{26685942785934599-f\cdot684748005793796}{10^{17}}.
\]
Use $B=G-1$ and $L=G-P$ as in Lemma~\ref{lem:twelve_ratio}. The endpoints of Lemma~\ref{lem:twelve_mass} give
\[
 1.19528050843528B-L>1531093670178040/10^{31}>0.
\]
\end{proof}

\subsection{Selberg levels adapted to the price}

\begin{lemma}[Level of a marked exterior restriction]\label{lem:twelve_price_lift}
Use the prices of Definition~\ref{def:twelve_prices}. At $v>0$ retain the short rows with $H_i\ge v$ and the exterior columns with $A_j\ge v$. Define $t_v$ as the largest cap of a retained marked short row, or zero for the empty set. Define
\[
 W_v:=\max\{1.25182,\min\{1.2699,2.08492-3.5t_v\}\}.
\]
In Lemma~\ref{lem:twelve_ordinary} one may replace the level on each retained marked exterior column of cap $y$ by
\[
 z_j(v):=\min\{.83328-2y,W_v-3.5y\},
\]
keeping all other levels unchanged.
\end{lemma}
\begin{proof}
Only $W_v>1.25182$ needs consideration. A column whose level increases has $1.5y>1.25182-.83328$, hence $y>.279$ and $g(y)=.00007$ in Definition~\ref{def:twelve_marked}. In a pair without a marked short, both levels still satisfy the bounds $.83328-2t$ at their respective caps $t$. Thus the small-gap marked exterior argument of Lemma~\ref{lem:twelve_ordinary} applies.

Against a marked short of cap $t$ choose the divisor using the exterior leg. Its gap after deletion is at most $.00007+T-u+o(1)$ in the notation of Lemma~\ref{lem:angular_ordinary_comparison}. The marked short level is at most $.4149$, so
\[
 z_i+z_j(v)+3.5(t+y)+2(.00007)
 \le .4149+3.5t_v+W_v+.00014\le2.49996.
\]
This gives the single smooth factor estimate for $\nu\le .5$ by the same lemma. Above $.5$ the completion bounds there apply since $t+y\le .555$ and the gap is $.00007$. The auxiliary divisors have the same local kernels as before. This proves the diagonal comparison at the asserted levels.
\end{proof}

\begin{lemma}[Two signal primes at the individual exterior levels]\label{lem:twelve_variable_tags}
Use Definition~\ref{def:twelve_soft} with the prices of Definition~\ref{def:twelve_prices}. For a column of degree $j$ define
\[
 r:=1-3a/2,\qquad d_j:=\frac{.24128-r/2}{.83328-2jh-r/2}.
\]
Then
\[
 \sum_{H_i\ge v}|(S_i,Z_v)_p|^2\le .000034675\sum_{A_j<v\le B_j}d_j m_j.
\]
\end{lemma}
\begin{proof}
A column in $Z_v$ has $B_j>A_j$. Its group is at most $6$. In a marked column some short price beyond $C_p$ must come from a raised entry of $C_b$, since an unchanged entry would also contribute to $A_j$. Such an entry has prime cutoff at least $.52130$ and short degree at most $7168$. Thus $j\ge14427-7168+1=7260$ and $jh>.262$. For group $6$ the only raised entry is against group $0$. Here too the prime cutoff is $.52130$. In this column the group $0$ price beyond the prime cutoff must exceed every price contributing to $A_j$. Reading the nine rows of Definition~\ref{def:twelve_prices} as in Lemma~\ref{lem:twelve_payment} gives $B_j=A_j$ on this column for $6919\le j\le7586$. Hence $jh>.274$ in group $6$.

In a polygon cell of Lemma~\ref{lem:twelve_tags} with upper sum $\xi$ use the auxiliary level $w(t):=.83328-2t-\xi/2$ separately on each piece of cap $t=jh$ inside the same square. These levels are positive and below $.12<1-2a$. All lifts equal one on the signal. For two pieces of caps $t,y$ the product of the two tagged primes and the auxiliary least common multiple has exponent at most $\xi+w(t)+w(y)=1.66656-2T$ with $T=t+y$. Consequently $\nu\ge 2T-.66656-o(1)$ in the completion argument of Lemma~\ref{lem:twelve_tags}.

If either leg is marked, it has gap $.00007$ and the same divisor choice as in Lemma~\ref{lem:twelve_ordinary} is available. With two legs of group $6$, $T>.548$ gives $\nu>.4294$ for large $x$. The surviving primes through $A$ have total exponent at least $u-.4146-o(1)$ by the two tests $Y$. Unless direct decay applies, this exceeds $b_0+.00002$. The prefix tests give order one on this product with gap $.00007+T-u+o(1)$. Thus in both cases choose the divisor exponent between $b_0+.00002$ and $b_0+.00009+T-u+o(1)$, allowing a sufficiently small retreat. The three completion exponents are at most
\[
 1.5(.66656)-1+.000045,\qquad 3(.66656)-4T+.00009,\qquad -.00002
\]
up to $8\epsilon+o(1)$. They are negative with fixed slack since $T>.524$.

The two tagged primes exceed every retained prime and every auxiliary divisor. The ordinary diagonal therefore contributes $m_j/w(jh)$ on each piece, with zero mixed main terms. Use the same pair weights as in Lemma~\ref{lem:twelve_pair_weights}. Relative to the integrand there, the factor on piece $j$ is at most
\[
 \frac{.24128-\xi/2}{.83328-2jh-\xi/2}\le d_j,
\]
since $jh\le.296$ and $\xi\ge r$. Refinement and the same short compression prove the assertion.
\end{proof}

\begin{lemma}[Nine-group ratio with levels adapted to the price]\label{lem:twelve_price_ratio}
For the trial of Definition~\ref{def:twelve_profile} we have $L/B<1.19448737812714$.
\end{lemma}
\begin{proof}
Define $p_u:=10^{-10}\lfloor10^{10}(23/20)^u\rfloor$ for $-48\le u\le100$ and $p_{-49}:=0$. In the following array use the first endpoint $p_u\ge v$ to define $\eta(v)$ for $0<v\le p_{100}$.
\[
\begin{array}{c|rrrrrrrr}
 u&-16&-10&-5&0&5&10&15&20\\
 10^6\eta(v)&1930&2043&2661&3497&4462&6763&7021&5741\\ \hline
 u&25&30&35&40&45&50&55&100\\
 10^6\eta(v)&4709&4555&6479&15662&10715&3547&3393&10725
\end{array}
\]
For unmarked exterior columns define $z_j(v):=z_j$. At each price use the ordinary and prime Bessel inequalities of Lemma~\ref{lem:twelve_compare} with Lemma~\ref{lem:twelve_price_lift} on the columns $A_j\ge v$. The short levels are unchanged and all exterior lifts still equal one on primes. Thus the same mixed prime vector is bounded at each price. For the columns $A_j<v\le B_j$ use Lemma~\ref{lem:twelve_variable_tags}. Combining the two vectors by $(x+y)^2\le(1+\eta)x^2+(1+1/\eta)y^2$ and integrating proves $P\ge m_*+\sum_iq_i m_i-\sum_j c_j^*m_j$, where
\[
 c_j^*:=\int_0^{A_j}\frac{1+\eta(v)}{z_j(v)}\d v+
 \frac{.000034675d_j}{.5851}\int_{A_j}^{B_j}(1+1/\eta(v))\d v.
\]

At each degree and exterior group take the maximum charge over the exterior groups through that group, separately for $c_j^*$ and for the original $c_j$ of Definition~\ref{def:twelve_payment}. Zero original maxima stay zero. The following integers bound the ratios of the new maxima to the original maxima, rounded up in units of $10^{-8}$.
\[
\begin{array}{c|r|r}
 \text{Groups}&\text{Upper bound in units of }10^{-8}&\text{First maximizing degree}\\ \hline
 0,1,2,3&99145556&7884\\
 4&99314285&7355\\
 5&99548277&7689\\
 6&99514343&8086\\
 7,8&100169959&\text{respectively }7969,7886
\end{array}
\]
For the rational comparison use degrees $6919$ through $8192$, starting the marked columns at $7169$. Compute $A_j,B_j$ by the row maxima of Lemma~\ref{lem:twelve_payment} with cutoff indices $14623,14525,14427,14344,13837$ in decreasing order. On $(p_{u-1},p_u]$ take the largest qualifying marked short degree at price $p_u$, or zero if none qualifies, and multiply by $h$ to get $t_v$. Both integrands are constant on this interval. Multiply their values by $p_u-p_{u-1}$ on the indicated ranges and accumulate the two sums. Compare the successive maxima by cross multiplication.

The short rewards are unchanged. The maxima above are precisely the magnitudes of the successive exterior minima in Lemma~\ref{lem:twelve_payment}. Multiply the nine charge bounds there by the corresponding ratios in the table, using the nonnegative cumulative mass differences. Their sum is at most $67911523661518228589871/10^{25}$. Therefore
\[
 P>.73435188682007581+\frac{26685942785934599}{10^{17}}
 -\frac{67911523661518228589871}{10^{25}}.
\]
The two endpoints for $G$ in Lemma~\ref{lem:twelve_mass} now give
\[
 1.19448737812714B-L>2399154759541270/10^{31}>0
\]
by $B=G-1$ and $L=G-P$.
\end{proof}

\input{40_proof}

%% file: 40_proof.tex
\begin{definition}[Secondary pairing ranges]\label{def:twelve_secondary}
Start with $C_b$ in Definition~\ref{def:twelve_cuts}. In its first eight rows and first eight columns replace $.51830$ by $T_1:=.52087$ and $.52130$ by $T_2:=.523265$. Denote the result by $C^+$. Keep $C_p$, the signal $b$ and the levels $z$ unchanged.
\end{definition}

\begin{lemma}[One signal at both secondary ranges]\label{lem:twelve_secondary}
For groups $0$ through $7$ the mixed prime entry equals the $b$ entry through the corresponding cutoff of $C^+$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:twelve_pair} handles the unchanged range. For $r=1,2$ put $g_1:=.00030$ and $g_2:=.00019$. In a changed entry the two original groups, identifying $Y$ with $H$ and each $M_j$ with $M$, have the order-$r$ pivot tests of Lemma~\ref{lem:angular_prime_pairings}. Indeed $Y$ passes $H$. Through $A$ the same lower prefix bounds hold. Above $A$ the inclusive upper mass plus $rp$ at pivot $p$ is at most $.5183$ and $.5212$, respectively. Both are less than $T_r+g_r$. At compatible modulus exponent $\ell$ the deleted mass is at most $T_r-\ell+o(1)$, counting repeated factors. Thus Lemma~\ref{lem:pre_dense} gives order $r$ at gap $g_r+T_r-\ell+o(1)$.

Below $\lambda$ use the classical comparison of Lemma~\ref{lem:twelve_pair}. Otherwise take fixed scale intervals of width at most $10^{-8}$ starting at $v\in[\lambda,T_r]$, allowing $o(1)$ at the last endpoint. Set
\[
 \omega:=(v-.5)_+/2+.00000025,\qquad
 \delta:=g_r+T_r-v+.000005 .
\]
The level $.5+2\omega$ and gap $\delta$ have fixed slack. Take $a,I_0,c$ from Definition~\ref{def:twelve_signal}. With $\sigma:=.086316$ one has $68\omega+14\delta<.8$ and, in the respective orders,
\[
 54\omega+15\delta+5\sigma<.99966,\qquad
 56\omega+16\delta+4\sigma<.99982 .
\]
Lemma~\ref{lem:pre_bilinear} therefore covers all shorter exponents from $a-.0000005$ through $.5$. This includes the first eligible pair and the positive boundary boxes of Lemma~\ref{lem:twelve_minor}, with the same coefficient conditions by Lemmas~\ref{lem:pre_prime_interval_factor} and~\ref{lem:pre_ordered}.

For one smooth factor $.25+7\omega+2\delta<I_0$. Apply Lemma~\ref{lem:pre_single_smooth} up to the square root and the complementary argument of Lemma~\ref{lem:angular_second_five_prime_comparison} above it. For three smooth factors take $\sigma_3:=.08631<.5-c$. Through $.51855$ one has $1/18+28\omega/9+2\delta/9<.08551$. Thereafter $108\omega+2\delta>1$ and $1/30+56\omega/15+4\delta/15<.07682$. These checks use the endpoints $\lambda,.5,.51855,T_r$ of the respective affine pieces. Lemmas~\ref{lem:pre_three_smooth} and~\ref{lem:pre_three_smooth_angular} apply. The remaining scale conditions are those verified in Lemma~\ref{lem:twelve_minor}. Lemma~\ref{lem:pre_angular_switch} gives distribution of the same $\mathbf1_{\mathbb P}-b$ throughout. The mixed geometric entry vanishes by disjointness, so Lemma~\ref{lem:pre_pairing} gives the claim.
\end{proof}

\begin{definition}[Levels for two marked primes]\label{def:twelve_secondary_levels}
Use short prices $H_i\ge0$, zero in group $8$. Write $A_j^+$ for the column maximum with $C^+$ and keep $B_j$ for $C_p$. For an exterior cap $t:=jh$ put $b_j:=.83327-2t$ on marked columns with $t>.26065$ and $b_j:=\min(.2702,.83327-2t)$ otherwise. Set
\[
 D_j:=\max_{\xi\in\{1-3a/2,a\}}\frac{.24128-\xi/2}{b_j-\xi/2}.
\]
\end{definition}

\begin{lemma}[Two tags under the weaker prefix test]\label{lem:twelve_secondary_tags}
For $v>0$ put $Z_v^+:=\sum_{A_j^+<v\le B_j}Y_j$. The unit short vectors satisfy
\[
 \sum_{H_i\ge v}|(S_i,Z_v^+)_p|^2
 \le .000034675\sum_{A_j^+<v\le B_j}D_jm_j.
\]
\end{lemma}
\begin{proof}
Column $8$ cannot occur since its two cutoffs coincide in every row. On each selected row the prime entry against $Z_v^+$ equals its $b$ entry by Lemma~\ref{lem:twelve_secondary}. Every contributing exterior root passes $T(1,.00030)$ and has $U(A)\le .2297$.

In each polygon cell of Lemma~\ref{lem:twelve_variable_tags} of upper pair sum $\xi$ take auxiliary level $b_j-\xi/2$ on column $j$. Intersect the cell with the polygon before taking the upper sum. All levels lie between $.03442$ and $.123<1-2a$. Thus each lift is one on the signal. For two caps $t,y$ with $T:=t+y$, the complementary length exponent satisfies $\nu\ge 2T-.66654-o(1)$ since the two levels together with the pair sum cost at most $1.66654-2T$.

If either leg is marked with cap above $.26065$, its gap is $.00007$ by Definition~\ref{def:twelve_marked}. Use that leg for the divisor as in Lemma~\ref{lem:twelve_ordinary}. Otherwise both $b_j$ are at most $.2702$, giving $\nu\ge .4596-o(1)$. At retained modulus exponent $u$ the surviving primes through $A$ have total exponent at least $u-.4594-o(1)$. Outside direct decay this exceeds $b_0+.00002$, where $b_0:=(u-\nu)_+$, since $u\ge\nu-2\epsilon$ with $\epsilon:=10^{-8}$. At pivots through $A$ the two prefix bounds supply mass at least $p-.00030$ before deletion for $p>.00030$. Thus this product has order one at gap $.00031+T-u$ by Lemma~\ref{lem:pre_dense}.

In either case the divisor exponent can be taken between $b_0+.00002$ and $b_0+.00033+T-u$ with arbitrarily small fixed retreat. As in Lemma~\ref{lem:twelve_variable_tags}, the three upper bounds before $8\epsilon+o(1)$ are
\[
 1.5(.66654)-1+.000165,\qquad
 3(.66654)-4T+.00033,\qquad -.00002 .
\]
The first is $-.000025$ and the second is below $-.000073$ since $T\ge2(6919)h$. Hence the ordinary comparison holds also for the added group $H$.

Use the nonnegative pair weights of Lemma~\ref{lem:twelve_pair_weights}. Only the reciprocal level changes in the limiting integral on each column. The ratio of the two reciprocal levels is a quotient of affine functions with positive denominator, so its maximum occurs at an endpoint of the pair-sum interval. This gives $D_j$. Short compression as in Lemma~\ref{lem:twelve_variable_tags} proves the claim.
\end{proof}

\begin{definition}[Price intervals]\label{def:twelve_secondary_split}
Put $p_u:=10^{-10}\lfloor10^{10}(23/20)^u\rfloor$ for $-48\le u\le100$, and $p_{-49}:=0$. For $0<v\le p_{100}$ take $\eta(v)$ from the first indicated $u$ with $p_u\ge v$.
\[
\begin{array}{c|rrrrrrrr}
u&-16&-10&-5&0&5&10&15&20\\
10^6\eta(v)&2705&2967&3353&3955&4955&5995&7943&10887\\ \hline
u&25&30&35&40&45&50&55&100\\
10^6\eta(v)&14013&16221&16480&13469&10756&9054&6273&3453
\end{array}
\]
\end{definition}

\begin{lemma}[Joint price comparison]\label{lem:twelve_secondary_cost}
For $0\le H_i\le p_{100}$ as in Definition~\ref{def:twelve_secondary_levels}, use $q_i:=H_i/(1-z_i+H_i)$ and
\[
 c_j^+:=\int_0^{A_j^+}\frac{1+\eta(v)}{z_j(v)}\d v+
 \frac{.000034675D_j}{.5851}\int_{A_j^+}^{B_j}(1+1/\eta(v))\d v .
\]
Here $z_j(v)$ uses Lemma~\ref{lem:twelve_price_lift} with the current selection on marked columns and equals $z_j$ otherwise. Then $P\ge m_*+\sum_i q_i m_i-\sum_j c_j^+m_j$.
\end{lemma}
\begin{proof}
At each $v$ select $H_i\ge v$ and $A_j^+\ge v$. The proof of Lemma~\ref{lem:twelve_price_lift} uses the row selection only through its largest marked short cap $t_v$ and allows any subset of exterior columns. Its conclusion thus holds for these selections. Apply the two Bessel inequalities of Lemma~\ref{lem:twelve_compare} at these levels. For $A_j^+<v\le B_j$ use Lemma~\ref{lem:twelve_secondary_tags} with $1-z_i\ge .5851$. The other entries vanish on the selected rows by Lemma~\ref{lem:twelve_pair}. Apply weighted Cauchy--Schwarz with factors $1+\eta(v)$ and $1+1/\eta(v)$ to the two vectors. Integrating over $v$ and completing the short squares as in Lemma~\ref{lem:twelve_compare} gives the stated costs.
\end{proof}

\begin{definition}[Degree offsets]\label{def:twelve_secondary_offsets}
For $-48\le u\le100$ let $n_r(u)$ be the entry at exponent $u$ in group $r$ of Definition~\ref{def:twelve_prices}. Put $m(u):=n_0(u)+1+(12-|u-41|)_+$. Take $b(u):=0$ for $u\le6$, $b(u):=507$ for $u\ge28$, and otherwise
\[
 b(u):=\min\{208,\lfloor3(n_0(u)-n_1(u))/4\rfloor\}.
\]
\end{definition}

\begin{definition}[Short price endpoints]\label{def:twelve_secondary_ends}
At exponent $u$ write $b':=b(u)$, $d:=\max(b',142)$ and $f:=\max(b',208)$. Put
\[
 (d_0,\ldots,d_7):=(0,b',b',\max(b',142\mathbf1_{u>-9}),d,d,f,f).
\]
In short group $r<8$ take the largest $10^{-10}\lfloor10^{10}(23/20)^u\rfloor$ with $i-e\le m(u)-d_r$, or zero for an empty set. Take zero in group $8$.
\end{definition}

\begin{lemma}[Precision for the refitted profile]\label{lem:twelve_secondary_precision}
In evaluating the ordinary and marked masses for Definition~\ref{def:twelve_profile}, with the rounding below, an allowance of $10^{-42}$ on either side of each normalized face sum suffices before the second differences of Lemma~\ref{lem:angular_two_counted_fragments}.
\end{lemma}
\begin{proof}
For the finite evaluation of Lemma~\ref{lem:angular_grade_masses} keep the specified slot and height rounding. For the cumulative Dickman probabilities retain degree $156$ at $352$ binary places and use their lower endpoints at $232$ places. Floor the erasures and the polynomial products at $232$ places. For a power of even degree square the half power, and for odd degree above one multiply the preceding power by the base. Multiply the nonconstant powers in the order $q,u,v,w$.

Use Lemma~\ref{lem:angular_net_payment} with exponential multipliers restricted to exponents at most $39$ in both minima. Omitting choices can only increase a failure bound. In a slot use the upper grade difference obtained by adding one unit to the upper cumulative index before differencing the two floors, with no addition when that cumulative probability is exactly one. For exponential marks use $168$ places for these floors, $216$ for the upper recurrence and $168$ for its final weight rounded up. For count marks use $232$ places for the constant grade differences and round the two nonconstant coefficients up at $168$ places. Use the same three coefficients at arguments $0,1,2$. Allow four additional units at $168$ places per exponential slot weight and one per nonconstant count coefficient. To check a proposed upper root $r>0$ for inputs $D,V$ it suffices to verify $D(V/r)^{j-1}\le r$ by upward powering.

In units of $2^{-232}$ the input polynomial errors are at most $2(N+1)$ in absolute sum. Each polynomial has coefficient sum below $1.1$ by the slot norms and the bound $1.06$ on the cumulative weights, checked at the $8192$ indices. In a product of at most $37$ slots, telescoping the leaf and convolution errors gives fewer than $2^{28}$ units since there are at most $73$ nodes and each error is multiplied by at most $1.1^{36}$. The erasures have magnitude below $2^{14}$ by Cauchy--Schwarz and error below $2^{30}$ units as in Lemma~\ref{lem:angular_grade_masses}. The normalized intersection counts sum to one over the overlap and erased flags by counting all pairs of replacement sets. Hence the product error rule of that lemma gives fewer than $2^{72}$ units before division, including $24^2$ pairs, six signed grade terms and the factor $37s$. The denominator has the same error bound. For the division use $I>1$. For each of the $26$ weight choices the sum over degrees of the absolute computed normalized masses in each grade is below $1.028$ by direct addition. The resulting error is below $10^{-42}$.
\end{proof}

\begin{lemma}[Nine-group payment with two longer ranges]\label{lem:twelve_secondary_payment}
For the prices of Definition~\ref{def:twelve_secondary_ends} the full prime score satisfies $P>.99459397190126081$.
\end{lemma}
\begin{proof}
Use the cumulative masses $V_r$ of Definitions~\ref{def:twelve_markedmass} and~\ref{def:twelve_unmass}. At each degree take the successive minima $p_r$ of $q_i,-c_i^+$ on the short and exterior groups in order. The degree payment is at least $\sum_{r=0}^8p_r(V_r-V_{r-1})$ by the summation by parts of Lemma~\ref{lem:twelve_payment}. The positive parts and the negative parts with their signs retained are separately nonincreasing in $r$, so the same bounds apply to each sum separately.

Use the precision of Lemma~\ref{lem:twelve_secondary_precision}. Round normalized lower and upper endpoints outwards in units of $10^{-42}$, using the lower total through $6918$ and the upper total thereafter. For each column read each price row at $\max(e+1,n-j+1)$, with zero beyond its short range, as in Lemma~\ref{lem:twelve_payment}. The distinct cutoff indices $n$ for the two matrices together are
\[
 13837,\quad14344,\quad14415,\quad14427,\quad14481,\quad14525,\quad14623 .
\]
For all $9966$ exterior entries, sum both integrals over the intervals $(p_{u-1},p_u]$, evaluating the integrands at $p_u$ and multiplying by $p_u-p_{u-1}$. At each price take $t_v$ to be $h$ times the largest selected degree among groups $0$ through $5$, or zero if none. Round each signed product down in the same units. For successive degree intervals starting at $5646$, the right endpoints, lower rewards and upper charges in units of $10^{-15}$ are
\[
\begin{array}{r|rr}
 6500&209843873463413&0\\
 6918&50596289750478&0\\
 7168&6573486676859&32506673\\
 7500&0&221917941887\\
 7800&0&4995918556016\\
 8192&0&1553695804989
\end{array}
\]
Lemma~\ref{lem:twelve_secondary_cost} and the early endpoint of Lemma~\ref{lem:twelve_mass} give
\[
 P>.73435188682007581+10^{-15}(267013649890750-6771564809565)
 =.99459397190126081 .
\]
\end{proof}

\begin{lemma}[Full ratio with the secondary ranges]\label{lem:twelve_secondary_ratio}
The trial of Definition~\ref{def:twelve_profile} satisfies $L/B<1.188429178417$.
\end{lemma}
\begin{proof}
In the normalization of Lemma~\ref{lem:twelve_ratio}, Lemmas~\ref{lem:twelve_mass} and~\ref{lem:twelve_secondary_payment} give $B>.02868997330553055$ and $L<.03409600140426975$. Multiplying the budget floor by $1.188429178417$ and subtracting the loss ceiling gives $2758325879413935/10^{29}>0$.
\end{proof}

\begin{definition}[Difference of the two scores]\label{def:twelve_comparison_loss}
Use the exact masses of Definition~\ref{def:twelve_profile}. For $C\ge C_p$, let $Q(C)$ denote the right side of Lemma~\ref{lem:twelve_secondary_cost} with $C$ replacing $C^+$ in the column maximum. Define $\mathcal L(C):=G-Q(C)$. This expression is defined independently of the arithmetic validity of the cutoffs.
\end{definition}

\begin{lemma}[Lower bound uniform in the short prices]\label{lem:twelve_price_limit}
For all prices of Lemma~\ref{lem:twelve_secondary_cost} we have $\mathcal L(C^+)/B>1.16807785$. For every $C\ge C_p$ whose cutoff indices are at most $14648$, we have $\mathcal L(C)/B>1.10078990$. These bounds concern the loss charged by the comparison only.
\end{lemma}
\begin{proof}
Take $n:=14623$ for $C^+$ and $n:=14648$ for the second assertion. Write $v_i$ for the total face mass at degree $i$. Every degree above $7168$ is entirely exterior. For $n+1-N\le i\le7168$ put
\[
 j:=n+1-i,\qquad
 a_i:=1-\min(.4149,1.248-3.5ih),\qquad b_j^*:=.83328-2jh .
\]
All the paired degrees $j$ are distinct and above $7168$. The short levels at $i$ are at most $1-a_i$ by Definitions~\ref{def:twelve_marked} and~\ref{def:twelve_unmarked}. Indeed $i\ge6432$, and the unmarked level is at most $.66664-1.5ih$ there. All exterior levels at $j$, at every price, are at most $b_j^*$ by the same definitions and Lemma~\ref{lem:twelve_price_lift}.

Let $x_i$ be the largest short price at $i$. The uncredited mass there is at least $v_i a_i/(a_i+x_i)$, including any exterior fraction. In every group at $j$ the column maximum is at least $x_i$ since $i+j>n$. The first integral in Lemma~\ref{lem:twelve_secondary_cost} thus charges at least $v_jx_i/b_j^*$ in total. Drop the other nonnegative charges. For $A,D\ge0$ put $\Phi(A,D):=A-(\sqrt A-\sqrt D)_+^2$. Then
\[
 \mathcal L(C)\ge \sum_{j=7169}^N v_j+
 \sum_{i=n+1-N}^{7168}\Phi(v_i,a_iv_{n+1-i}/b_{n+1-i}^*),
\]
where the paired bound follows by minimizing $A/(1+t)+Dt$ for $t:=x_i/a_i\ge0$. For $D>0$ the minimum is at $(\sqrt{A/D}-1)_+$, and for $D=0$ the infimum is zero.

The function $\Phi$ is nondecreasing in each input by its infimum formula. Use the lower total with no moment marks at each degree from Lemma~\ref{lem:twelve_secondary_precision}, clipped at zero. For $A>D$ evaluate $2\sqrt{AD}-D$ from below using $10^{-42}\lfloor\sqrt{\lfloor10^{84}AD\rfloor}\rfloor$ for the root. For $A\le D$ take $A$. In units of $10^{-15}$ the first sum exceeds $12986524471603$. Lower integers for the second sum, split at successive upper endpoints $6599,6799,6999,7168$, are
\[
\begin{array}{r|rrrr}
14623&96363744890&2341270488600&8916641572412&9171322089278\\
14648&60969237395&1700480958187&7951551933705&8882106364937
\end{array}
\]
The totals exceed $.033512122366783$ and $.031581632965827$, respectively. Divide by the budget ceiling $.02868997330553056$ of Lemma~\ref{lem:twelve_mass}.
\end{proof}

\begin{lemma}[Limit of the two distribution inequalities]\label{lem:twelve_level_limit}
The incidence and three-smooth-factor inequalities used at the upper endpoint in Lemmas~\ref{lem:twelve_inc} and~\ref{lem:twelve_minor} force $1/2+2\omega<93/176$. With $\delta\ge .00006$ they force $\lfloor(1/2+2\omega)/h\rfloor\le14623$.
\end{lemma}
\begin{proof}
The incidence test at the shorter exponent $a$ and the condition on the three smooth lengths require
\[
 .3+8\omega+3.2\delta<a<c<\frac12-\sigma_3
 <\frac12-\frac1{30}-\frac{56}{15}\omega-\frac4{15}\delta,
\]
where the first inequality is the last lower bound on the shorter exponent in Lemma~\ref{lem:twelve_inc}, the middle inequalities are the two scale restrictions of Lemma~\ref{lem:twelve_minor}, and the final inequality is the second smooth range in Lemma~\ref{lem:pre_three_smooth_angular}. Rearranging gives $1/2+2\omega<1/2+(5/2-52\delta)/88$. At $\delta=0$ this upper endpoint is $93/176$. At $\delta=.00006$ it is $581211/1100000<14624h$. The first index left open by Lemma~\ref{lem:twelve_price_limit} is $14649$, and $14649h=.5293095703125>93/176$.
\end{proof}

\begin{definition}[Pairing matrix at degree $14643$]\label{def:widened_pairing_matrix}
In $C^+$ of Definition~\ref{def:twelve_secondary} replace $.52837012$ by $T_*=.529093$ to form $C'$. Use Definitions~\ref{def:twelve_signal} and~\ref{def:twelve_scale} with this $T_*$ and $(a,I_0,c)=(.41657,.3525,.4165705)$ on the entries of $C'$ exceeding $C_p$.
\end{definition}

\begin{lemma}[Bilinear range]\label{lem:widened_bilinear_range}
On these entries the bilinear estimate of Definition~\ref{def:pre_angular_switch_inputs} holds for $a-10^{-10}\le\gamma\le1/2$.
\end{lemma}
\begin{proof}
Use the compatible moduli through the respective cutoffs and the coefficient hypotheses of the cited lemma. Below $\lambda$ use Lemma~\ref{lem:pre_bilinear}. Otherwise take the fixed subdivision of Lemma~\ref{lem:twelve_inc}, also split at $.524625,T_1,T_2$. At cutoff $T_*$ the inclusive upper mass plus three times the pivot on the retained product is bounded above $A$ by $.5246,.357+3(.057),.3646+3(.054)$ in the three cases there. All are below $T_*$. The prefix and deletion arguments thus give order three on that product at gap $d'$ and order two on the whole modulus at gap
\[
 d_2=\max\{.00006,g/2,.52130-v\}+10^{-6}\le d.
\]
For $v\le .52075$ take $(\delta,\sigma)=(d_2,.08344)$ and above it take $(d,.04001)$ for $\gamma\ge .46$. At the endpoints and at $.5$ the tests $(68\omega+14\delta,56\omega+16\delta+4\sigma)$ are bounded by $(.765,.983)$ and $(.991,.976)$, by convexity on each range. Apply Lemma~\ref{lem:pre_bilinear}.

For $v\ge .52075$, $\gamma\le .46$ use the partition and divisor targets of Lemma~\ref{lem:twelve_inc}. With $0<\epsilon<10^{-8}$ one has $\gamma-3\epsilon-L>.0519$, $U>.0109$, and
\[
 V>\gamma+2-4\ell-2d-58\epsilon>.30007,
 \qquad V>.309\quad(\ell\le .524625).
\]
Thus $V>D'$ in both cases, and $E'\le4\ell-2$ still gives the other endpoint. The three strict windows follow with the same retreat. At $.52075,T_*$ and hence between them,
\[
 \max\{12\omega+6d,16\omega+7d,.3+8\omega+3.2d\}\le .4165676,
 \quad .92+4\omega+2d\le .9783082.
\]
Since $.46<.5-2\omega$, apply Lemma~\ref{lem:pre_incidence_windows}.

At $T_1,T_2$ use the respective orders, gaps and level parameters of Lemma~\ref{lem:twelve_secondary}. Its two bilinear tests remain valid since $.08344<.086316$. The gap in each case is below $d$. In particular every family here has order one at gap $d$.
\end{proof}

\begin{lemma}[Three smooth factors]\label{lem:widened_three_smooth_factors}
The families in Lemma~\ref{lem:widened_bilinear_range} satisfy the three-smooth-factor estimate of Definition~\ref{def:pre_angular_switch_inputs}.
\end{lemma}
\begin{proof}
Below $\lambda$ group one smooth factor against the rest and use Lemma~\ref{lem:pre_bilinear}. Otherwise write $q$ for the exponent of the modulus scale and $t$ for that of the residual coefficient. Multiplying the three pair bounds $N_iN_j\gg x^{1-c}$ gives
\[
 t\le (3c-1)/2+o(1)<.124856.
\]
Each smooth factor has exponent at most $c+o(1)<\lambda$. Use the reduction in Definition~\ref{def:pre_fourier_divisors} with the fourth moment in Definition~\ref{def:pre_moment_factors}. Choose a divisor on each original modulus at target $x^{.265}$ using order one. Its exponent $s$ lies in $[.265-d,.265]$ up to $o(1)$. On removing the Fourier radical the divisor loses at most that radical. The two central powers are
\[
 (t+3q+.265)/2-1,\qquad t+3q/2-1,
\]
both below $-.0114$. For the other powers put $u=q-s$, $l=u-s$, $k=1+u-2q-t$. With $j\in\{t,2t-u/2\}$ form
\[
 \mathcal D=\{2t-k-2l,2t-s-2l,2t-k-l\}
 \cup\bigcup_j\{j+s/2-k,\ j+(k+u-s)/2\}.
\]
Indeed the counts for the two cases of Definition~\ref{def:pre_exceptional_rows} are bounded up to $x^{o(1)}$ by $M^2(1+C/W)/(C_0H^2)$ and $M^2(1+H)/(C_0H^2)$. At $e=1,C=K$ these give the first three powers. Expanding the fourth moment gives the last four. The frequency and divisor sums of Lemma~\ref{lem:pre_moment_sums} therefore give the normalized exponents
\[
 q-1/2-s/4+(2t+z+r)/12,\qquad z\in\{0,2t-s\},\quad r\in\mathcal D.
\]
For $v=\lambda,T_*$ take $q=v,v+10^{-9}$, $s=.265-d,.265$, $t=0,.124856$. Substitution gives maxima below $-.01961,-.00164$, respectively. Each expression is affine in these coordinates and the endpoints for $q,s$ are affine in $v$. Hence the bounds leave room for the smooth retreat throughout. The weighted estimate follows by the divisor moment argument of Lemma~\ref{lem:pre_divisor_weights}.
\end{proof}

\begin{lemma}[Pairings through $C'$]\label{lem:widened_prime_pairings}
The mixed $\varrho$ entries vanish through $C'$. The short $b$ form is scalar in geometric units.
\end{lemma}
\begin{proof}
On the enlarged entries the single smooth factor estimate follows as in Lemma~\ref{lem:twelve_minor}, since $.25+7\omega+2d\le .35194785<I_0$ and $a+.5+2\omega<1$ by checking $\lambda,.5,T_*$. Here $1-2a=.16686$, $1-I_0-a=.23093$, $2/5<a<5/12$ and
\[
 (2I_0+3a,3I_0+7a,2I_0+a)=(1.95471,3.97349,1.12157).
\]
Thus the parameter inequalities of Definition~\ref{def:pre_angular_switch} hold. The first eligible pair of Definition~\ref{def:pre_first_pair} and its positive boundary boxes have exponents between $a-o(1)$ and $.49942+o(1)$. Apply Lemmas~\ref{lem:widened_bilinear_range} and~\ref{lem:widened_three_smooth_factors} with the coefficient conditions of Lemma~\ref{lem:twelve_minor}. Lemma~\ref{lem:pre_angular_switch} gives the discrepancy estimate for $\varrho$. Below $\lambda$ and on the unchanged entries use the largest pair in $[.4,a]+o(1)$ as in Lemma~\ref{lem:twelve_pair}. That argument also gives short discrepancy for $b$ with any fixed bounded mark constant on ordered prime boxes.

Use the retained arrays after taking the marginal on primes. For a signal factor $p$ the other four factors split into two pairs, so $p>x^{1-2a}$. For any compatible $Q\le x^{.53}$, replacing the coprime sum by the total in the mean costs before division by $\varphi(Q)$ at most
\[
 x^{o(1)}\sum_{p\mid Q,\ p>x^{.16686}}(2x/p+1)\le x^{1-.16686+o(1)}.
\]
The divisor weights and $1/\varphi(Q)$ sum to $x^{o(1)}$ by the harmonic divisor bound. Thus the main term calculation of Lemma~\ref{lem:pre_pairing} applies even when the signal can contain allowed retained primes, as in Definition~\ref{def:pre_weighted_discrepancy}. The short scalar is the ordered integral of Lemma~\ref{lem:pre_ordered}, with the mark included. Mixed geometric entries vanish by disjointness. For boundedness in passing to limits use the lift of level $.16<1-2a$ since $2(.296+.16)<1$.
\end{proof}

\begin{definition}[Weights of prime pairs]\label{def:widened_prime_pair_weights}
Put $r=(a-.4)/4$, $e_i=.2+ir$. In bins $[e_i,e_{i+1})$ assign symmetric weights $w_{ij}$ by listing $j\ge i$ from $i$ for rows $i=-2,-1,0,1$ in order. Use $(49,208,272)$, $(488,472,15)$, $(656,171)$ and $(656,815)$, with zeros elsewhere.
\end{definition}

\begin{lemma}[Weighted projection]\label{lem:widened_weighted_projection}
Use $C'$ in Definition~\ref{def:twelve_soft}. For $v>0$ we have\newline
$\sum_{H_i\ge v}|(S_i,Z_v)_p|^2\le .000082\sum_{A_j<v\le B_j}m_j$.
\end{lemma}
\begin{proof}
Use $A_j,B_j$ for the column maxima at $C',C_p$. Column 8 has equal maxima. Each selected column therefore passes $T(1,.00030)$ and has $U(A)\le .2297$. By Lemma~\ref{lem:widened_prime_pairings} the selected rectangle has prime entries equal to the $b$ entries. Write $W_I$ for the sum of the ten pair weights on a sorted five-tuple of bin indices $I$. Apply Cauchy--Schwarz against a unit combination of the selected shorts with multipliers $W_I^{-1/2}$ on the short side and $W_I^{1/2}$ on the exterior. We verify positivity off null sets below. Null sets have zero short norm by the scalar formula, so their mixed contribution vanishes by the $.16$ lift.

For the short factor take $-8\le i_1\le\cdots\le i_5\le5$, $k=-\sum i_j\in\{1,2,3,4\}$, $i_4+i_5\le3$. These restrictions follow up to null sets from the total and pair sums. Put $D_I=\prod_i(\#\{j:i_j=i\})!$. In fractional bin coordinates the ordered four-volume for $i_4+i_5<3$ is $V_I=(1,11,11,1)_k/(24D_I)$ by inclusion--exclusion on the slice of sum $k$. At equality the last bin is unique. For $m$ occurrences of $i_4$, fix the top fraction $t$ and cap those $m$ fractions at $1-t$. Inclusion--exclusion gives
\[
 V_I=\frac1{6D_I}\sum_{p=0}^m\sum_{q=0}^{4-m}(-1)^{p+q}\binom{m}{p}\binom{4-m}{q}
 \int_0^1(k-p-q+(p-1)t)_+^3\,dt.
\]
Put $p_*=(1-2a)(a/2)^4$. The five vertex products of Lemma~\ref{lem:angular_four_group_comparison} have minimum $p_*$ by substitution. Moving the fractional mass to the largest $k$ coordinates decreases the product by concavity of the logarithm. Hence a lower bound on it is $p_I=\max\{p_*,\prod_{j=1}^5 e_{i_j+\mathbf1_{j>5-k}}\}$.

For the exterior use the polygon of Lemma~\ref{lem:twelve_tags}. Any pair of positive weight has both exponents at least $.191715>.1705$. On a cell of upper sum $\xi$ take auxiliary level $.24127-\xi/2$, between $.03298$ and $.05371$. Thus $\nu\ge .51746-o(1)$. In the notation of Lemma~\ref{lem:twelve_secondary_tags}, outside direct decay the mass through $A$ exceeds $b_0+.00002$ since it is at least $u-.4594-o(1)$. The same divisor choice with gap $.00031+T-u$ gives the three upper powers, before $8\epsilon+o(1)$, at most
\[
 3(.592)-1.5(.51746)-1+.000165,\quad
 2(.592)-3(.51746)+.00033,\quad -.00002.
\]
All are negative. Sum the tagged squares with weights $24w_{ij}$ and refine. Intersect each pair rectangle $i\le j$ with the polygon. Join its vertex mean to successive vertices and let $J_{ij}$ sum the triangle areas times the mean vertex values of $1/[yz(.24127-(y+z)/2)]$, an upper integral by convexity.

With $D=10^{22}$, summing over the indicated indices gives $148$ positive volumes with minimum $W_I=294$, and
\[
 \begin{aligned}
 \sum_{V_I>0}\lceil\frac{D V_Ip_*}{W_Ip_I}\rceil&=56818575388141084005,\\
 \sum_{i\le j}w_{ij}\lceil24D J_{ij}\rceil&=6383132048062445148169704.
 \end{aligned}
\]
Multiplying these integers by each other and by $24r^4/(p_*D^2)$ gives a coefficient below $.000082$. Taking the supremum over the short unit sphere proves the assertion.
\end{proof}

\begin{definition}[Row lengths]\label{def:widened_row_lengths}
With $n_i=n_i(u)$ from Definition~\ref{def:twelve_secondary_offsets} put $m=\min\{1523,n_0+\min(16,\max(1,57-u))\}$. Take $b'=0$ through $u=6$, $b'=507$ from $u=28$, and $b'=\min\{228,\lfloor3(n_0-n_1)/4\rfloor\}$ otherwise.
\end{definition}

\begin{definition}[Prices at degree $14643$]\label{def:widened_prices}
Use Definition~\ref{def:twelve_secondary_ends} with $m,b'$ from Definition~\ref{def:widened_row_lengths}, replacing $142,208$ by $162,228$, respectively. Use the levels of Definitions~\ref{def:twelve_marked} and~\ref{def:twelve_unmarked}.
\end{definition}

\begin{lemma}[Prime score]\label{lem:widened_prime_score}
In Definition~\ref{def:twelve_profile}, $P>.99599773194531270$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:twelve_ordinary} and the geometric short prime Gram of Lemma~\ref{lem:twelve_pair}. In the proof of Lemma~\ref{lem:twelve_compare} use Lemma~\ref{lem:widened_weighted_projection} on $A_j<v\le B_j$ and split the two vectors with $\eta=.012$. The columns with $B_j<v$ vanish on the selected rows by the original prime cutoffs. Integration gives the lower bound $m_*+\sum_i q_i m_i-\sum_j c_jm_j$ with
\[
 q_i=\frac{H_i}{1-z_i+H_i},\qquad
 c_j=\frac{1.012 A_j}{z_j}+\frac{(1+1/.012)\,.000082}{.5851}(B_j-A_j).
\]
Use the cumulative masses and rounding of Lemma~\ref{lem:twelve_payment}. For $-48\le u\le100$ the row lengths clipped to the short ranges are nonincreasing by substitution. Compute each column maximum by taking the largest row price at $\max(e+1,n-j+1)$, zero beyond the row, for the corresponding cutoff index $n$. The combined index list is
\[
 13837,14344,14415,14427,14481,14525,14643.
\]
At each degree take the successive minima of the signed payments in group order, multiply by $V_r-V_{r-1}$, and round down in units of $10^{-42}$. Use the lower total through $6918$ and the upper thereafter. Summing over the degrees above $e$ and rounding outwards in units of $10^{-17}$ gives
\[
\begin{array}{c|rr}
 r&\text{lower reward}&\text{upper charge}\\\hline
0&26475675846957499&507007680898475\\
1&259135892129433&823189193292\\
2&53553175099363&45217528557643\\
3&12569016972497&53663302507892\\
4&321691451287&12411671652736\\
5&2668409787&2168709121193\\
6&9075695548097&20676736544609\\
7&4224625684586&3017620606042\\
8&0&4987660646978
\end{array}
\]
The early mass of Lemma~\ref{lem:twelve_mass} gives
\[
 P>.73435188682007581+10^{-17}(26814558612252549-649974099728860).
\]
\end{proof}

\begin{lemma}[Full ratio at degree $14643$]\label{lem:widened_full_ratio}
The trial of Definition~\ref{def:twelve_profile} satisfies $L/B<1.13950058482334$.
\end{lemma}
\begin{proof}
Lemmas~\ref{lem:twelve_mass} and~\ref{lem:widened_prime_score} give $B=G-1>.02868997330553055$ and $L=G-P<.03269224136021786$. Hence
\[
 1.13950058482334B-L>2147762167230370/10^{31}>0.
\]
\end{proof}

\subsection{Discrepancies on enlarged moduli}

\begin{definition}[Two five-prime signals]\label{def:enlarged_signals}
Keep the trial of Definition~\ref{def:twelve_profile} and the groups of Definition~\ref{def:twelve_groups}. Define $a_1:=.41657$, $a_2:=.4064$ and, using Definition~\ref{def:angular_five_prime_correction}, define
\[
 b_d:=24\mathbf1_{E_{a_d}},\qquad \varrho_d:=\mathbf1_{\mathbb P}-b_d\qquad (d=1,2).
\]
For group indices $r\le s$ define $C_2$ to be $.5264$ if $r+s\le6$ and $(C_p)_{rs}$ otherwise. Use symmetry below the diagonal.
\end{definition}

\begin{definition}[Outer cutoffs]\label{def:enlarged_cuts}
Define $C_1$ by the following entries and symmetry. In the last row and column retain $C_p$ of Definition~\ref{def:twelve_cuts}.
\[
\begin{array}{c|c}
 (r,s),\quad 0\le r\le s\le 7 &(C_1)_{rs}\\\hline
 r+s\le6\text{ or }(r,s)=(2,5)&.529093\\
 (1,6),(2,6)&.52888\\
 (3,4),(3,5)&.52689\\
 (4,4),(4,5),(5,5)&.5233478\\
 (0,7)&.52325\\
 (3,6),(4,6),(5,6),\ (r,7)\text{ for }1\le r\le5&.521\\
 (6,6),(6,7),(7,7)&.52086
\end{array}
\]
\end{definition}

\begin{lemma}[Recovery of the original coprime means]\label{lem:enlarged_mean}
Let $.52086\le T\le .529093$ and let $f$ on $[x,2x)$ vanish on multiples of primes at most $x^{.00006}$. For a family of squarefree $q$ with $\lambda\le u:=\log_x q\le T+o(1)$ the discrepancy bound of Definition~\ref{def:angular_range_discrepancy} follows from the same bound for the enlarged moduli
\[
 Q=qm,\qquad |\log_x Q-T|<2\cdot10^{-9},
\]
where $m$ is squarefree, coprime to $q$ and supported on primes of exponents in $(10^{-10},.000051)$, allowing $m=1$. The bound on the enlarged family is required uniformly in coherent primitive classes.
\end{lemma}
\begin{proof}
Take $m=1$ when $T-u\le10^{-9}$. Otherwise partition the range of $T-u$ into a fixed number of intervals of length at most $10^{-10}$. For an interval of midpoint $b$ define $k:=\lceil b/.00005\rceil$. Use products of $k$ distinct primes of exponents in $(b/k,(b+10^{-10})/k)$. This interval is inside the required band and every product gives the required size of $Q$.

Independently color the primes of this interval red or blue with equal probabilities. Retain $q$ with only blue factors in the interval and use red factors for $m$. For fixed colors the red part of $Q$ determines $m$, so the products in this sum are distinct. Keep the given classes off the red primes, and at each red prime choose one uniform unit independently, using that choice throughout the sum. These are coherent classes by the Chinese remainder theorem. Since the support of $f$ is coprime to $m$, averaging over these units gives
\[
 \E[\Delta_J(f;qm,\cdot)]=\frac{\Delta_J(f;q,\cdot)}{\varphi(m)}.
\]
Indeed the class count acquires the factor $1/\varphi(m)$ and the coprime sum itself is unchanged. Take absolute values after averaging, use $\tau(q)^K\le\tau(qm)^K$ and sum.

For any $q$ there are at most $10^{10}$ prime divisors in the band. Omitting them from the prime reciprocal sum changes it by $o(1)$. The remaining sum tends to the positive logarithm of the ratio of the exponent endpoints by partial summation. Repetitions in its $k$th power cost $o(1)$, and division by $k!$ counts the distinct products. Each coprime pair survives the coloring with probability at least $2^{-10^{10}-k}$. Thus after averaging the colors the coefficient of every original weighted absolute discrepancy is bounded below by a fixed positive constant. This gives every requested logarithmic saving.
\end{proof}

\begin{lemma}[Incidence witnesses after enlargement]\label{lem:enlarged_incidence}
Consider an entry $T=(C_d)_{rs}\ge .5264$, omitting $d=1$, $r+s\le6$. Take the compatible moduli for cap sum at most $T$ and enlarge them as in Lemma~\ref{lem:enlarged_mean}. With
\[
 \omega:=(T-.5)/2+5\cdot10^{-8},\qquad \delta:=.000061,
\]
the enlarged moduli have order one at gap $\delta$ and satisfy the bilinear estimate of Definition~\ref{def:pre_angular_switch_inputs} for shorter exponents $a_d-10^{-10}\le\gamma\le .5$.
\end{lemma}
\begin{proof}
Define $\ell:=\log_x Q$. At a pivot of exponent $p$ with $.0000604<p\le A$, the two strong tests give mass at least $3p-.00006$ below it. At most $T-u+o(1)$ is lost in forming $q$, including all repetitions. The added primes are below the pivot and restore $\ell-u$. Hence the surviving lower mass is at least $3p-.00006+\ell-T-o(1)$. Above $A$ the inclusive upper mass plus $p$ is at most $.5183$ by the pivot table in Lemma~\ref{lem:angular_prime_pairings}. This proves order one by Lemma~\ref{lem:pre_dense}.

Remove from $Q$ the primes of exponent above $p_0$ in the following table, writing $Q_0$ for the rest. The last column bounds the inclusive upper mass plus $3p$ for $A<p\le p_0$.
\[
\begin{array}{c|c|c|c}
 d&\text{groups}&p_0&\text{bound}\\\hline
 2&\mathsf D\mathsf D,\mathsf DM_j&1&.5246\\
 2&\mathsf DY&.0538&.1573+.2073+3(.0538)\\
 2&M_iM_j,\ i+j\le6&.05645&.357+3(.05645)\\
 1&M_2M_5&.0527&.370+3(.0527)\\
 1&M_1Y,M_2Y&.0535&.3673+3(.0535)\\
 1&M_3M_4,M_3M_5&.0518&.1785+.1909+3(.0518)
\end{array}
\]
The first row uses the same pivot table, the next four use $U(A)$, and the last uses $U(.0505)$ on the second root. Each bound is below $T$. Removing larger primes preserves the lower mass at every retained pivot. Thus $Q_0$ has order three at gap $.0000604$.

Split $Q/Q_0=D_0E_0$ with respective exponents $D',E'$ so that
\[
 D'<V_*:=a_d+2-4T-.000123,\qquad E'<4\ell-2.
\]
Assign a shared prime once. Unless specified take $E_0=1$. In the first row there is nothing to remove. For $\mathsf DY$ assign the largest removed prime from $\mathsf D$ to $E_0$ if present. At most two come from that root, so $E'\le.0985$ and $D'\le .0588+.2073$. In the third row, if the removed mass exceeds $.30067$, take for $E_0$ one removed prime of exponent at most $.0809$. If no such prime existed, at most two primes could account for this mass, of sum at most $.2606$, since each root has at most one larger prime. The remaining mass is then at most $.357-.05645=.30055$. Here $V_*=.300677$.

In row four, if two primes are removed from $M_2$, take the larger for $E_0$, of exponent at most $.160-.0527$. If three, take the two smallest, of sum at most $.320/3$. In either case $D'\le.080+.210$. Four are impossible. With at most one from $M_2$, take the smallest from $M_5$ if at least two come from there. Its exponent is at most $.105$, leaving at most $.1303+.210-.0527$. With at most one from each root the sum is at most $.2606$. Here $V_*>.30007$.

In row five at most two come from the first root. For two take the larger, of exponent at most $.160-.0535$, leaving at most $.080+.2073$. Otherwise take the smallest from $Y$ if at least two occur there, of exponent at most $.10365$. This leaves at most $.1303+.2073-.0535$. With at most one from each root the sum is at most $.1303+.1705=.3008<V_*$. In the last row at most three come from the second root. For two take the smaller, of exponent at most $.09545$. For three take the largest, of exponent at most $.1909-2(.0518)$. At most $.1303$ remains from this root since $2(.1909)/3<.1303$. Thus $D'\le .3088<V_*$.

For $\gamma\le.46$ use Lemma~\ref{lem:pre_incidence_windows}. For sufficiently small $0<\epsilon<10^{-8}$ take $r'\mid Q_0$ with both factors singly dense at target exponent $\gamma-3\epsilon-D'-E'$, and define $r:=D_0E_0r'$, $\beta:=\log_x r$. This target is interior since $D'+E'\le .370$ and $\ell-\gamma>.066$. For a divisor of $Q/r$ and a divisor of $r$ of the form $D_0w$, $w\mid r'$, the upper endpoints are
\[
 U:=1-\gamma-6\epsilon-\ell,\qquad V:=2\beta+2-\gamma-4\ell-52\epsilon.
\]
Aim $\epsilon/10$ below each upper endpoint, including the first one, using $.0000604+\epsilon/10<\delta$. We have $U>.0109$, $\ell-\beta-U>2\ell-1$ and
\[
 V>\gamma+2-4\ell-2\delta-58\epsilon>V_*,\qquad
 \log_x r'-(V-D')>4\ell-2+55\epsilon-E'.
\]
Thus all three strict windows hold. Substitution gives
\[
 \max\{12\omega+6\delta,16\omega+7\delta,.3+8\omega+3.2\delta\}<a_d-.000002,
 \qquad .92+4\omega+2\delta<.979.
\]
Also $.46<.5-2\omega$. For $\gamma\ge.46$ use order one in Lemma~\ref{lem:pre_bilinear} with $\sigma=.04001$, since $54\omega+15\delta+5\sigma<.987$ and $68\omega+14\delta<.991$. The level $.5+2\omega$ exceeds $\ell$ by more than $9\cdot10^{-8}$.
\end{proof}

\begin{lemma}[Two mixed comparisons]\label{lem:enlarged_pairings}
At cap sum through $C_d$ the mixed prime entry equals the $b_d$ entry. On the short span the $b_d$ form is scalar in geometric units for each $d$.
\end{lemma}
\begin{proof}
For $d=1$ use Lemma~\ref{lem:widened_prime_pairings} on the short span, on unchanged entries and when $r+s\le6$. This includes scalar compression with every fixed bounded mark constant on ordered prime boxes. For $d=2$ use the short calculation of Lemma~\ref{lem:twelve_pair}. Each prime exponent exceeds $1-2a_2=.1872$ and the largest pair has exponent in $[.4,a_2]$. Thus the same grouping, including boundary boxes, applies to the short span and to unchanged entries. For the other raised entries work below $\lambda$ by the classical estimates in those proofs. Above it apply Lemma~\ref{lem:enlarged_mean} to $\varrho_d$ itself. Its support is coprime to every added prime. We need distribution of the minorant on the enlarged family only.

At $T\ge .5264$ use Lemma~\ref{lem:enlarged_incidence}. At the lower endpoints use the following order and initial gap.
\[
\begin{array}{c|rrrr}
 T&.5233478&.52325&.521&.52086\\\hline
 r'&2&2&1&1\\
 g&.00006&.00019&.00006&.00030
\end{array}
\]
Through $A$ use the prefix tests of Lemma~\ref{lem:angular_prime_pairings}. Two strong tests give $3p-.00006$, and one alone gives $(3p-.00006)/2\ge p$ above $.00006$. For $\mathsf DH$ the strong test alone suffices through $.00030$, and then add the weak bound. For two weak tests add both. As in Lemma~\ref{lem:enlarged_incidence} the net loss at these pivots is at most $T-\ell+o(1)$. Above $A$ the inclusive upper mass plus $r'p$ is at most $.5212$ at order two and $.5183$ at order one. Thus take $\delta:=g+.000001$ and $\omega:=(T-.5)/2+5\cdot10^{-8}$. For $\sigma=.086316$ the relevant tests in Lemma~\ref{lem:pre_bilinear} give
\[
 56\omega+16\delta+4\sigma<.99999\quad(r'=2),\qquad
 54\omega+15\delta+5\sigma<.9996\quad(r'=1)
\]
and $68\omega+14\delta<.8$. These entries all use $a_1$.

Use $(I_0,c)=(.3525,.4165705)$ for $d=1$ and $(.35,.4064005)$ for $d=2$. In both cases $.25+7\omega+2\delta<I_0$, since the left side is at most $.35194785$ and $.34252235$, respectively. The full modulus has order one and $a_d+.5+2\omega<1$. Hence Lemma~\ref{lem:pre_long_smooth} applies using the bilinear range above for the complementary factor. For $d=2$ use Lemma~\ref{lem:pre_three_smooth_angular} with $\sigma_3:=.08631$, since $108\omega+2\delta>1.42$ and $1/30+56\omega/15+4\delta/15<.08264<\sigma_3<.5-c$.

For $d=1$ use the proof of Lemma~\ref{lem:widened_three_smooth_factors}. Here the modulus exponent $q$ lies between $.52086-2\cdot10^{-9}$ and $.529093+2\cdot10^{-9}$. Order one gives the divisor exponent $s$ in $[.265-.000301,.265]$, and the residual exponent $t$ is at most $.124856$ as there. The fourth moment estimate in that proof requires only this divisor choice on the original squarefree modulus with its coherent classes. Explicitly, take the two endpoints for each of $q,s,t$, using zero for the lower endpoint of $t$. With $u=q-s$, $l=u-s$, $k=1+u-2q-t$ and $\mathcal D$ as there, the two central powers are below $-.01143$ and $-.08150$. For the remaining powers the bounds are
\[
 \begin{array}{c|cc}
 z&0&2t-s\\\hline
 \max_{b\in\mathcal D}(q-1/2-s/4+(2t+z+b)/12)&<-.00161&<-.00286.
 \end{array}
\]
These follow by substitution at the eight corners, since each term is affine. This gives the three smooth factor estimate with fixed slack.

In both cases $1/10<1-2a_d<1-I_0-a_d<I_0<a_d<c<1/2$, $2/5<a_d<5/12$, $2I_0+3a_d<2$, $3I_0+7a_d<4$ and $2I_0+a_d>1$. The first eligible pair has exponent from $a_d$ through $1-3(1-2a_d)+o(1)\le .49942+o(1)$. Thus the same bilinear estimates include all positive boundary majorants, with the uniform coefficient conditions as in Lemma~\ref{lem:twelve_minor}. Lemma~\ref{lem:pre_angular_switch} gives the required discrepancy on the enlarged family. Recover the original estimates by Lemma~\ref{lem:enlarged_mean}. Apply Lemma~\ref{lem:pre_pairing} to the full compatible entries, using the coprime mean estimate of Lemma~\ref{lem:widened_prime_pairings} for $d=1$. Their mixed geometric term is zero by disjointness.
\end{proof}

\subsection{A comparison with two five-prime signals}

\begin{definition}[Two choices of ordinary levels]\label{def:enlarged_levels}
Use the gaps $g(t)$ of Definition~\ref{def:twelve_marked}. At cap $t$ and price $v>0$ define $z(v)$ by the following table, where $z_U$ is the level of Definition~\ref{def:twelve_unmarked}.
{\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{c|cc}
 &0<v\le1&v>1\\\hline
 \text{marked short}&\min\{.4149,1.25004-2g(t)-3.5t\}&\min\{.4149,1.24246-2g(t)-3.5t\}\\
 \text{marked exterior}&1.25004-2g(t)-3.5t&\min\{.83328-2t,1.2575-3.5t\}\\
 \text{unmarked}&\min\{z_U,1.24990-3.5t\}&z_U
\end{array}
\]
}
\end{definition}

\begin{lemma}[Ordinary comparison at either price]\label{lem:enlarged_ordinary}
For each choice in Definition~\ref{def:enlarged_levels} the ordinary Gram of the detected lifts is diagonal with entries $m_i/z_i(v)$.
\end{lemma}
\begin{proof}
Use $T=t+y$, $u,\nu,b_0$ and the divisor choice of Lemma~\ref{lem:twelve_ordinary}. The two unmarked bounds there are preserved by decreasing either level. In the remaining cases there is a marked leg. For $v\le1$ choose any marked leg of cap $t$. The partner satisfies $z_y+3.5y\le1.24990$ since $g(y)\ge.00007$ on marked legs. Hence
\[
 z_t+z_y+3.5T+2g(t)\le2.49994.
\]
For $v>1$ with a marked short choose that short, obtaining $2.49996$ instead by $1.24246+1.2575$. Without a marked short, a marked leg of gap above $.00007$ has $t<.26064$ and $z_t+3.5t+2g(t)<1.23$, which also suffices. In the remaining case choose the marked exterior of gap $.00007$. Both levels are bounded by $.83328$ minus twice the corresponding cap. This gives the small gap completion estimate of Lemma~\ref{lem:twelve_ordinary} directly.

Under the bound $2.49996$ the single smooth factor argument there covers $\nu\le .5$. For $\nu>.5$, up to $8\epsilon+o(1)$ the first two completion bounds are
\[
 3T-1.75+(g(t)+.00002)/2,\qquad 2T-1.5+g(t)+.00002.
\]
For $g(t)>.00007$ use $T\le.55664$ and $g(t)<.05666$. For $g(t)=.00007$ these bounds suffice through $T=.58$. Above $.58$ only the first price range needs consideration, and $\nu\ge3.5T-1.49980-o(1)>2T-.66656$. Thus the same small gap completion applies. The third bound has saving $.00002$ before allowances. This proves the claim with the same local factors.
\end{proof}

\begin{definition}[Exterior weights for two prime tags]\label{def:enlarged_tags}
For an exterior piece of cap $t=jh$ in groups $0$ through $7$ let $w_j$ be the minimum of $.83315-2t$ and the ceiling $.2896$ in groups $0$ through $6$, or $.2699$ in group $7$. Define
\[
 d_j:=\max_{\xi\in\{1-3a_1/2,a_1\}}\frac{.24128-\xi/2}{w_j-\xi/2},\qquad
 K_1:=.000082,\qquad K_2:=.000000441.
\]
Take $d_j=1$ in group $8$.
\end{definition}

\begin{lemma}[Projection on either signal]\label{lem:enlarged_tags}
Let $Z$ be a sum of exterior pieces in groups $0$ through $7$ and $S_i$ a selection of unit shorts. If all entries of this rectangle agree on primes and on $b_d$, then
\[
 \sum_i |(S_i,Z)_p|^2\le K_d\sum_{j\text{ in }Z}d_jm_j.
\]
\end{lemma}
\begin{proof}
Use the polygon of Lemma~\ref{lem:twelve_tags} with $a=a_d$. For $d=1$ use only pairs of positive weight in Definition~\ref{def:widened_prime_pair_weights}, so both tags have exponents at least $.191715$. For $d=2$ both exponents exceed $.1872$. In a cell of upper pair sum $\xi$ use auxiliary level $w_j-\xi/2$ on piece $j$, positive and less than $.11$. Each lift is one on the signal and the tags exceed the retained primes and the auxiliary divisors. In the square for two pieces of caps $t,y$ group the tags and the auxiliary least common multiple first, as in Lemma~\ref{lem:twelve_variable_tags}. With $T:=t+y$ this gives $\nu\ge 2T-.66630-o(1)$. Moreover the two bounds for $U(A)$ are $.210$ for groups through $6$ and $.2297$ for group $7$. If their sum is $S$, the two ceilings give $\nu\ge S+.0008-o(1)$, including the case of two weak legs.

Use the direct and classical ranges of Lemma~\ref{lem:angular_ordinary_comparison}. Otherwise $u\ge.499995$ and the surviving product through $A$ has exponent at least $u-S-o(1)>b_0+.00002$. Both legs pass $T(1,.00030)$, so this product has order one at gap $.00031+T-u$ by the prefix test. Choose the divisor exponent between $b_0+.00002$ and $b_0+.00033+T-u$ as in Lemma~\ref{lem:twelve_variable_tags}. The three bounds, up to $8\epsilon+o(1)$, are
\[
 1.5(.66630)-1+.000165,\qquad 3(.66630)-4T+.00033,\qquad -.00002.
\]
All are negative with fixed slack since $T\ge.499995-o(1)$. Thus the diagonal contribution on this cell uses $m_j/(w_j-\xi/2)$. Relative to level $.24128-\xi/2$ its factor is at most $d_j$ by monotonicity in $\xi$ and inclusion of the two sum intervals.

For $a_1$ apply the weighted Cauchy--Schwarz argument of Lemma~\ref{lem:widened_weighted_projection}. Its short factor is unchanged by Lemma~\ref{lem:enlarged_pairings}. In the exterior integral just bounded the comparison is valid also with numerator $.24127-\xi/2$, so the same triangle sums give $K_1$ with the indicated $d_j$ on each piece. For $a_2$ apply the pair weights of Lemma~\ref{lem:twelve_pair_weights}. The vertex comparison of Lemma~\ref{lem:twelve_tags} gives short scalar at most $(5a_2-2)^4/(720(1-2a_2)(a_2/2)^4)<.000004564$. In the scaled coordinates of Lemma~\ref{lem:twelve_pair_weights} the polygon and the weights are unchanged. The ratio of the new $J$ to the old one is at most
\[
 (\frac{.2+4(.013685)/3}{.2+4(.0064)/3})^2
 \frac{.04128+3(.013685)/4}{.04128+3(.0064)/4}<1.226,
\]
since each coordinate is at most $4/3$ and their sum at least $-3/2$. Hence the second coefficient is bounded by $.000004564(24/10)(.0064)^2(1.226)(800.68)<K_2$.
\end{proof}

\begin{definition}[Three price thresholds]\label{def:enlarged_payment}
Let $H_i\ge0$ be short prices with $H_i=0$ in group $8$. For each exterior column $j$ let $A_j,R_j,B_j$ be the respective maximum short prices strictly beyond the cutoffs $C_1,C_2,C_p$ in cap sum, using zero for an empty set. For positive step functions $\alpha,\beta$ with finitely many steps define $F:=1+\alpha+\beta$ and
\[
 \begin{aligned}
 U_i&:=\int_0^{H_i}\frac{\d v}{1-z_i(v)},\qquad q_i:=\frac{U_i}{1+U_i},\\
 c_j&:=\int_0^{A_j}\frac{F(v)}{z_j(v)}\d v+\frac{d_j}{.5851}
 (K_1\int_{A_j}^{R_j}\frac{F(v)}{\alpha(v)}\d v+K_2\int_{R_j}^{B_j}\frac{F(v)}{\beta(v)}\d v).
 \end{aligned}
\]
\end{definition}

\begin{lemma}[Integrated comparison]\label{lem:enlarged_payment}
For Definition~\ref{def:enlarged_payment} one has $P\ge m_*+\sum_iq_i m_i-\sum_jc_jm_j$.
\end{lemma}
\begin{proof}
Pass to limiting Gram matrices for the finite set of lifts as in Lemma~\ref{lem:twelve_compare}, using the preliminary level $.16$ as in Lemma~\ref{lem:widened_prime_pairings}. Write $w_i^*:=(S_i,\sum_jY_j)_p$ for the prime pairing against all original exterior pieces. At price $v>0$ take rows with $H_i\ge v$. Since $C_1\ge C_2\ge C_p$, split the exterior sum on these rows into
\[
 Y:=\sum_{v\le A_j}Y_j,\qquad Z_1:=\sum_{A_j<v\le R_j}Y_j,\qquad Z_2:=\sum_{R_j<v\le B_j}Y_j.
\]
The omitted columns vanish by Lemma~\ref{lem:twelve_pair}. Every selected entry against a piece of $Z_d$ agrees with its $b_d$ entry by Lemma~\ref{lem:enlarged_pairings}. Neither $Z_d$ uses group $8$, since there all three cutoffs coincide.

For $Y$, Bessel on primes and on the positive complement of Lemma~\ref{lem:enlarged_ordinary} gives
\[
 \sum_{H_i\ge v}\frac{|(S_i,Y)_p|^2}{1-z_i(v)}\le\sum_{v\le A_j}\frac{m_j}{z_j(v)}.
\]
Indeed on unit shorts the two diagonal entries are $1$ and $1/z_i(v)-1$, and the mixed vectors have opposite signs. On $Z_1,Z_2$ use Lemma~\ref{lem:enlarged_tags} and $1-z_i(v)\ge.5851$. Cauchy--Schwarz on the three summands with weights $1,\alpha(v),\beta(v)$ and integration now give $\sum_i U_i|w_i^*|^2\le\sum_j c_jm_j$. Finally the early contribution is classical and Bessel on the whole short span gives at least $\sum_i|\sqrt{m_i}+w_i^*|^2$ beyond it. Adding $U_i|w_i^*|^2$ to each square leaves a minimum $q_i m_i$. This proves the bound.
\end{proof}

\subsection{Evaluation of the two signals}

\begin{definition}[Short price grid]\label{def:enlarged_grid}
For $u=-192,\ldots,400$ let $p_u:=10^{-10}\lfloor10^{10}(23/20)^{u/4}\rfloor$ and $p_{-193}:=0$. For short degree $i$ in group $r$ use the greatest $p_u$ with
\[
 i-e\le\lfloor n_r(u/4+1/4)+1/2\rfloor,
\]
or zero if none. Interpolate $n_r$ linearly at consecutive integer nodes and use constant continuation. Take $n_2=n_1$, $n_7=n_6$, $n_8=0$. In the order $0,1,3,4,5,6$ take $(1523,1523,1523,1425,1425,1273)$ at nodes through $-30$.
\end{definition}

\begin{definition}[Intermediate offsets]\label{def:enlarged_middle}
For $-29\le k\le28$ take the following values of $n_r(k)$ in Definition~\ref{def:enlarged_grid}.
{\scriptsize\setlength{\arraycolsep}{2pt}
\[
\begin{array}{r|rrrrrr|r|rrrrrr}
 k&0&1&3&4&5&6&k&0&1&3&4&5&6\\\hline
-29&1523&1523&1523&1425&1425&1273&0&1325&1325&1107&1107&1107&1101\\
-28&1523&1523&1523&1425&1425&1273&1&1309&1309&1091&1091&1091&1085\\
-27&1523&1523&1523&1425&1425&1273&2&1293&1293&1075&1075&1075&1069\\
-26&1523&1523&1523&1425&1425&1273&3&1277&1277&1059&1059&1059&1053\\
-25&1523&1523&1523&1425&1425&1273&4&1262&1262&1044&1044&1044&1038\\
-24&1523&1523&1523&1425&1425&1273&5&1246&1246&1028&1028&1028&1022\\
-23&1523&1523&1462&1364&1364&1273&6&1231&1231&1013&1013&1013&1007\\
-22&1521&1521&1460&1362&1362&1273&7&1217&1217&999&999&999&993\\
-21&1518&1518&1457&1359&1359&1273&8&1202&1202&984&984&984&978\\
-20&1515&1515&1454&1356&1356&1273&9&1189&1189&971&971&971&965\\
-19&1512&1512&1451&1353&1353&1273&10&1176&1176&958&958&958&952\\
-18&1508&1508&1447&1349&1349&1273&11&1163&1163&945&945&945&939\\
-17&1503&1503&1442&1344&1344&1273&12&1151&1151&933&933&927&927\\
-16&1498&1498&1437&1339&1339&1273&13&1139&1139&921&921&915&915\\
-15&1493&1493&1432&1334&1334&1269&14&1128&1128&910&910&904&904\\
-14&1487&1487&1426&1328&1328&1263&15&1117&1117&899&899&893&893\\
-13&1480&1480&1419&1321&1321&1256&16&1107&1107&889&889&883&883\\
-12&1473&1473&1412&1314&1314&1249&17&1098&1096&878&878&874&874\\
-11&1464&1464&1403&1305&1305&1240&18&1088&1082&864&864&860&860\\
-10&1455&1455&1394&1296&1296&1231&19&1080&1074&856&856&852&852\\
-9&1445&1445&1384&1286&1286&1221&20&1071&1065&847&847&843&843\\
-8&1435&1435&1351&1276&1276&1211&21&1063&1025&839&839&835&835\\
-7&1424&1424&1284&1265&1265&1200&22&1056&994&832&832&828&828\\
-6&1411&1411&1237&1237&1237&1187&23&1048&986&824&824&820&820\\
-5&1398&1398&1180&1180&1180&1174&24&1041&979&817&817&813&813\\
-4&1385&1385&1167&1167&1167&1161&25&1033&971&809&809&805&805\\
-3&1370&1370&1152&1152&1152&1146&26&1026&964&802&802&798&798\\
-2&1355&1355&1137&1137&1137&1131&27&1019&957&795&795&791&791\\
-1&1340&1340&1122&1122&1122&1116&28&1011&949&787&787&783&783
\end{array}
\]
}
\end{definition}

\begin{definition}[Last offsets]\label{def:enlarged_final}
For $29\le k\le100$ read $n_0(k)$ along successive rows below. For $1\le r\le7$ use $n_r(k):=n_0(k)-507$.
{\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{rrrrrrrrrrrr}
1002&994&986&978&969&960&950&939&928&917&905&892\\
879&865&853&842&833&821&805&791&778&766&755&745\\
734&723&712&700&688&676&664&650&634&619&604&590\\
578&568&560&553&548&544&541&538&536&535&533&532\\
531&530&529&528&528&527&527&527&526&526&525&525\\
525&525&525&525&525&525&525&525&525&525&525&525
\end{array}
\]
}
\end{definition}

\begin{definition}[Weights in the price integral]\label{def:enlarged_integral}
On $p_{u-1}<v\le p_u$ take the first column whose top entry is at least $u/4$, reading the first array before the second. Continue the last column above $p_{400}$.
{\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{c|rrrrrrrr}
 &-16&-9&-5&0&4&8&12&16\\\hline
 10^6\alpha&3662&3880&4261&4873&5855&7147&8937&11364\\
 10^6\beta&237&270&308&367&471&624&863&1228
\end{array}
\]
\[
\begin{array}{c|rrrrrrrr}
 &20&28&34&40&48&55&62&100\\\hline
 10^6\alpha&14293&17228&15475&11078&7168&2072&966&100\\
 10^6\beta&1704&1989&2210&1796&1155&761&387&100
\end{array}
\]
}
\end{definition}

\begin{lemma}[Payment with two signals]\label{lem:enlarged_numerical}
For Definitions~\ref{def:enlarged_grid}--\ref{def:enlarged_integral} the trial of Definition~\ref{def:twelve_profile} gives $P>.99636676577307581$.
\end{lemma}
\begin{proof}
Use the cumulative masses of Definitions~\ref{def:twelve_markedmass} and~\ref{def:twelve_unmass}. Here are details of the finite sums. The floors of the cutoffs divided by $h$ in descending order, including the prime cutoffs, are
\[
 14643,14637,14582,14568,14525,14484,14481,14427,14419,14415,14344,13837.
\]
In each short row run through $u=-192,\ldots,400$ in increasing order, overwriting the prices at offsets $1$ through the rounded offset by $p_u$. Thus every row is nonincreasing in the degree. The integer numerator of $p_u$ is the greatest integer whose fourth power is at most $10^{40}(23/20)^u$. For column $j$ and cutoff index $c$ look up the price at $\max\{e+1,c+1-j\}$, using zero beyond the short endpoint. Take the maximum over short groups separately for each matrix. These give $A_j,R_j,B_j$ in order. On the successive intervals multiply each integrand in Definition~\ref{def:enlarged_payment} by $p_u-p_{u-1}$ and sum between its endpoints, switching levels after $u=0$. This uses only rational operations.

For clarity, the following precision suffices for the masses. Use the sums of Lemma~\ref{lem:angular_grade_masses} with the refitted heights. In the quarter-interval expansions retain powers through $121$, enclosing the remainder by $4^{-121}/3$ at each step. Use outward intervals with at least $236$ significant binary digits for the slot and polynomial arithmetic. For the exponential weights of Lemma~\ref{lem:angular_net_payment} round the upper entries at $176$ binary places. For the counts round $D_l,uA_{l1},u^2A_{l2}$ up at the same precision once and use the same quadratic at arguments $1,2$, taking the lower endpoint at $1$ in the second difference.

At argument zero one may use $m_{il}+10^{-36}$ as an upper bound for the rounded constant term. Indeed the total weight per cell increases by at most $3\cdot2^{-176}$. Each slot factor has normalized quadratic mean at most $1+10^{-9}$ by Definition~\ref{def:angular_slot_functions}, and absolute value below $32$. For a fixed product, bound the erased factor by $32$ and sum the square over the remaining $36$ slots. The grade sum of the increase in product weights is at most $(1+3\cdot2^{-176})^{36}-1$ by expanding the increments, also on restriction to a given maximum grade. By convexity for the permutation averages and Cauchy--Schwarz for the $24$ products the increase is bounded by
\[
 37s(24\cdot4478\cdot32)^2(1+10^{-9})^{72}((1+3\cdot2^{-176})^{36}-1)<10^{-36},
\]
using $I>1$ and the height bound of Lemma~\ref{lem:twelve_mass}.

Enclose the normalized masses in units of $10^{-54}$. Round the positive exponential multipliers up in units of $10^{-72}$, using successive multiplication with upward rounding for the tail multipliers as the degree increases. Round each failure bound up in mass units. As in Lemma~\ref{lem:twelve_payment} replace $q_i,-c_i$ at a given degree by the successive minima from group zero. Multiply entry $r$ by $V_r-V_{r-1}$, with the lower endpoint for $V_8$ through degree $6918$ and the upper thereafter. Round each signed product down in mass units. Summing over degrees $5646$ through $8192$ gives the following lower bounds for the positive parts and upper bounds for the magnitudes of the negative parts in units of $10^{-12}$.
\[
\begin{array}{c|rr}
 r&\text{Reward}&\text{Charge}\\\hline
 0&265088757769&5227533731\\
 1&2670151849&7855356\\
 2&562829991&464986177\\
 3&110989111&555679616\\
 4&3122360&112395026\\
 5&27950&11149107\\
 6&92057591&78637683\\
 7&42409052&39719729\\
 8&0&57510295\\\hline
 \text{Total}&268570345673&6555466720
\end{array}
\]
Apply Lemma~\ref{lem:enlarged_payment} and add $m_*>.73435188682007581$ to the difference of the two totals in the indicated units.
\end{proof}

\begin{lemma}[Full ratio with two five-prime signals]\label{lem:enlarged_ratio}
The trial of Definition~\ref{def:twelve_profile} satisfies $L/B<1.12663777$.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:twelve_ratio},~\ref{lem:twelve_mass} and~\ref{lem:enlarged_numerical},
\[
 B=G-1>.02868997330553055,\qquad L=G-P<.03232320753245475.
\]
It follows that $1.12663777B-L>1.38477175188735\cdot10^{-11}>0$.
\end{proof}

\begin{definition}[Single replacements at intermediate lengths]\label{def:response_products}
Keep $V_0,\ldots,V_{23}$ of Definitions~\ref{def:angular_symmetric_products} and~\ref{def:angular_slot_replacements}. Put $\psi_\tau(j):=[2(\tau j/N)^2\exp(-\tau j/N)]^*$ for $0\le j\le N$. Take $V_{24},\ldots,V_{33}$ to be $(g_i,\psi_\tau,1)$ in lexicographic order of $(i,\tau)$ for $i=0,1$ and $\tau=4,8,16,32,64$. Set $V_{34}:=(g_1,f_4,1)$ and $V_{35}:=(g_1,f_{16},1)$.
\end{definition}

\begin{definition}[Profile with thirty-six products]\label{def:response_trial}
At node $m_u$ of Definition~\ref{def:angular_radial_nodes} set $F_{lr}(m_u)=[v_{lru}/10^4]_{168}$ using Tables~\ref{tab:response_grade_zero_products_zero_to_five}--\ref{tab:response_grade_two_products_thirty_to_thirty_five}. Interpolate as in Definition~\ref{def:angular_radial_heights}. On grade $l$ use $\sum_{r=0}^{35}F_{lr}(m)V_r(\mathbf j)$ for $m=\sum_i j_i\le N$ and zero otherwise. Keep Definitions~\ref{def:twelve_sub} and~\ref{def:twelve_short}.
\end{definition}

\begin{lemma}[Mass of the enlarged profile]\label{lem:response_mass}
For Definition~\ref{def:response_trial} we have $I>1$, $m_*>.73461397683286344$ and
\[
 1.02867631388285440<G<1.02867631388285441 .
\]
The allowance $10^{-42}$ of Lemma~\ref{lem:twelve_secondary_precision} still suffices for every normalized face sum.
\end{lemma}
\begin{proof}
Keep $su_0<10^{-6}$. The cell and grade boundaries remain null by Lemma~\ref{lem:angular_grade_masses}. The profile is bounded and symmetric. Each replacement set has at most two elements. Thus the same intersection counts, with $0\le r,r'\le35$, give the ordinary and erased sums. For $\psi_\tau$ bound $\exp(-\tau/N)$ by its Taylor sums through degrees $49,50$. Starting at one, multiply successively by these endpoints rounded outwards at $245$ binary places, rounding each product outwards at that precision. After multiplication by $2(\tau j/N)^2$ both endpoints give the same nearest multiple of $2^{-32}$ at every slot.

Use the arithmetic of Lemma~\ref{lem:twelve_secondary_precision}. In particular compute powers separately before multiplication by the radial factors, keeping the integer intersection counts exact. For the ordinary sum take the lower cumulative probabilities at $232$ places and difference the two products. For marked sums difference the products formed from the upper disjoint weights. In an erasure always use the ordinary probabilities. For the three count tests include the same upper constant term at each argument $0,1,2$.

For each slot function $g$ the sum $\sum_{j=1}^N g(j)^2$ is at most $N+2^{-17}$ and $0\le g(j)<32$ by direct squaring. The heights have magnitude below $4478$ since $\max |v_{lru}|=44773529$. Cauchy--Schwarz in Definition~\ref{def:angular_slot_erasure} bounds each erasure by $2^{14}$ in magnitude. Each input polynomial has coefficient sum below $1.1$ by direct addition. In units $2^{-232}$ the kernel error before the intersection counts is below $2^{28}$ and the erasure error below $2^{30}$ as in Lemma~\ref{lem:twelve_secondary_precision}. For the ordinary integral or a face numerator the error in these units is at most
\[
 36^2\cdot6\cdot37s
 [2^{28}(2^{14}+1)^2+1.1^{36}2^{30}(2^{15}+1)]<2^{74},
\]
where the factors count the ordered pairs, signed grades and face normalization, and the bracket uses the product error in Lemma~\ref{lem:angular_grade_masses}. The absolute sums of the computed normalized entries in each grade are below $1.028$ for all $26$ choices of weights.

For verification, the computed $I$ is within $10^{-17}$ of $1.00011935616958619$. In particular $I>1$ after the error allowance, so division costs less than $10^{-42}$. The three ordinary face totals in grade order, each within $10^{-17}$, are
\[
 1.02393530215899565,\qquad .00448890440144427,\qquad .00025210732241448 .
\]
Round each normalized entry down and up at $42$ decimal places, extend by one unit on each side and clip below at zero. Summing before shortening to $17$ places gives the endpoints for $G$ and, through degree $5645$, the asserted lower endpoint for $m_*$.
\end{proof}

\begin{definition}[Mass increments for the two signals]\label{def:response_increments}
Use Definitions~\ref{def:twelve_markedmass} and~\ref{def:twelve_unmass} on Definition~\ref{def:response_trial}. At degree $i>e$ take lower bounds $V_r$ through $r=7$ and the lower total $V_8$ for $i\le k_0$, the upper total otherwise. Set $d_{ir}:=V_r-V_{r-1}$ with $V_{-1}:=0$. Keep $C_1,C_2,C_p$ of Definitions~\ref{def:enlarged_signals} and~\ref{def:enlarged_cuts}. For exterior $(j,s)$ put $\kappa_{d,js}:=K_d d_j/.5851$ with $d_j,K_d$ of Definition~\ref{def:enlarged_tags}.
\end{definition}

\begin{definition}[Selections on disjoint price intervals]\label{def:response_layers}
On each interval $J=(u,v]$ of a finite partition of $(0,p_{100}]$ split at one, with $p_{100}$ from Definition~\ref{def:twelve_secondary_split}, choose $n_0\ge\cdots\ge n_7\ge e$ integral within the short ranges. Put $S_J:=\{(i,r):r<8,\ e<i\le n_r\}$. For a matrix $T$ let $E_J(T)$ consist of exterior $(j,s)$ with $(i+j)h>T_{rs}$ for some $(i,r)\in S_J$. Set $A_J:=E_J(C_1)$, $R_J:=E_J(C_2)$ and $B_J:=E_J(C_p)$.
\end{definition}

\begin{definition}[Reward on a price interval]\label{def:response_rewards}
Use $z_{ir}(t)$ of Definition~\ref{def:enlarged_levels}. For a short restriction set
\[
 U_{ir}(v):=\int_0^v\frac{\d t}{1-z_{ir}(t)},\qquad
 Q_{ir}(v):=\frac{U_{ir}(v)}{1+U_{ir}(v)},\qquad
 q_{ir}(J):=\frac{Q_{ir}(v)-Q_{ir}(u)}{v-u}.
\]
\end{definition}

\begin{definition}[Three charges on an interval]\label{def:response_cost}
For each $J=(u,v]$ put
\[
 X_J:=\sum_{A_J}\frac{d_{js}}{z_{js}(v)},\quad
 Y_J:=\sum_{R_J\setminus A_J}\kappa_{1,js}d_{js},\quad
 Z_J:=\sum_{B_J\setminus R_J}\kappa_{2,js}d_{js}.
\]
For $s_0,s_1,s_2>0$ with $10^4s_1\ge s_0$ and $100s_2\ge s_1$, set $C_J:=(s_0+s_1+s_2)(X_J/s_0+Y_J/s_1+Z_J/s_2)$. The three numbers may vary with $J$.
\end{definition}

\begin{lemma}[Independent choices on disjoint intervals]\label{lem:response_layers}
With nonnegative increments in Definition~\ref{def:response_increments}, the selections of Definition~\ref{def:response_layers} need not be nested across intervals. We have
\[
 P\ge m_*+\sum_J |J|[\sum_{(i,r)\in S_J}q_{ir}(J)d_{ir}-C_J].
\]
\end{lemma}
\begin{proof}
The comparisons of Lemmas~\ref{lem:enlarged_pairings},~\ref{lem:enlarged_ordinary} and~\ref{lem:enlarged_tags} apply to Definition~\ref{def:response_trial}. Indeed the support, fragment tests and degree restrictions are unchanged. The proof of the first uses the profile only through the compatible moduli and the bounded coefficients of the marginal, and the two Gram estimates use these same restrictions. The new profile is bounded and symmetric and its boundary and normalization were checked in Lemma~\ref{lem:response_mass}.

As in Lemma~\ref{lem:enlarged_payment} take a common limiting subsequence. Write $m_{ir}$ for the actual masses and $w_{ir}$ for the prime pairing of a unit short with the entire exterior sum. Use zero for a null short. For a single $J=(u,v]$ assign indicator prices to $S_J$ and apply the projection argument of that lemma with the ordinary levels at $v$. Then
\[
 \sum_{(i,r)\in S_J}|w_{ir}|^2/(1-z_{ir}(v))\le C_J(m),
\]
where $C_J(m)$ uses actual masses. Indeed only the three indicated sets of exterior columns contribute. Bessel on the prime and complementary forms gives the first charge, the two signal projections give the other two, and weighted Cauchy--Schwarz combines them with weights $s_0,s_1,s_2$.

Multiply by $|J|$ and add. Put $H_{ir}:=\sum_{J:(i,r)\in S_J}|J|/(1-z_{ir}(v))$ and $f(x):=x/(1+x)$. Completion of squares on the whole short span, as in Lemma~\ref{lem:enlarged_payment}, gives
\[
 P\ge m_*+\sum_{\rm short} f(H_{ir})m_{ir}-\sum_J |J| C_J(m).
\]
At fixed degree the coefficients of the masses are nonincreasing in group order. Indeed short membership is initial and the short levels are nonincreasing. Each of the first eight rows of all three cutoff matrices is nonincreasing across columns. Hence a column can move only from no charge to the third, second and first charges in that order, possibly skipping steps. Within either signal charge $d_j$ is nondecreasing in group order through group $7$. Group $8$ can incur only the first charge or none. The exterior levels are nonincreasing. Both level checks follow by substitution at $5646\le i\le8192$ in the corresponding ranges. For the transitions use
\[
 100K_2<K_1,\qquad 10^4K_1d_j/.5851<2<1/z_{js}(v),
\]
since $d_j<1.01$. The short to exterior transition preserves the order.

The last coefficient is zero through $k_0$ and nonpositive thereafter. Thus summation by parts as in Lemma~\ref{lem:twelve_payment} permits replacement of $m_{ir}$ by $d_{ir}$ before splitting the reward. For each short the selected intervals $(U_{ir}(u),U_{ir}(v)]$ are disjoint and have total length $H_{ir}$, since the levels are constant on each $J$. Therefore
\[
 f(H_{ir})=\int_0^{H_{ir}}\frac{\d t}{(1+t)^2}
 \ge\sum_{J:(i,r)\in S_J}|J|q_{ir}(J),
\]
where the equality follows by integration and the inequality follows from the decreasing integrand by moving the selected intervals to the origin without overlap. Multiply by $d_{ir}\ge0$ to conclude.
\end{proof}

\begin{definition}[Finite selections]\label{def:response_menu}
Subdivide each $(p_{t-1},p_t]$ of Definition~\ref{def:twelve_secondary_split} into eight equal intervals and round the endpoints down to multiples of $10^{-10}$. Independently on each resulting interval take $5646\le n\le7168$ integral and
\[
 b\in\{0,6,25,45,62,80,104,120,148,165,185,207,218,224,228,280,507\}.
\]
\end{definition}

\begin{definition}[Offsets of the eight selections]\label{def:response_ends}
For $(c,d,f)$ take one of
\[
 (61,159,159),\ (140,159,159),\ (174,174,174),\ (218,218,218),\ (218,218,224),\ (224,224,224).
\]
Put $g:=\max(b,224)$. Subtract $(0,b,b,\max(b,c),\max(b,d),\max(b,f),g,g)$ from $n$ entrywise. Clip to $[e,k]$ in groups $0$ through $5$ and $[e,k_0]$ in groups $6,7$ to obtain $n_0,\ldots,n_7$.
\end{definition}

\begin{lemma}[Payment for thirty-six products]\label{lem:response_payment}
For Definition~\ref{def:response_trial} the full prime score satisfies $P>.99654614564325564$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:response_mass} for the ordinary weights, the $18$ exponential choices of Definition~\ref{def:angular_tilt_parameters}, the upper constant term and the six nonzero count evaluations. Use the endpoints of Lemma~\ref{lem:twelve_secondary_precision}, taking the lower endpoint at argument one in each second difference and upper endpoints at zero and two. In both minima of Lemma~\ref{lem:angular_net_payment} keep exponents $x\le39$. For $\exp(x)$ evaluate the Taylor sum at $x/64$ through degree $67$ by successive terms, add $2\cdot2^{-232}$ and square six times, rounding upwards throughout at $232$ places. This suffices since $2/68!<2^{-232}$. Round the multiplier and each failure bound upwards at $42$ decimal places. Use the ordinary lower mass for the starting credit and its upper endpoint for capping failures. The resulting $d_{ir}$ are nonnegative at every degree. Their sums over degrees, rounded down in units of $10^{-12}$ in group order, are
\[
\begin{array}{r|rrrrr}
 r&0&1&2&3&4\\
 &288403504518&3432741560&1235762576&625297745&56322861\\ \hline
 r&5&6&7&8\\
 &2320462&259007076&47351529&28719
\end{array}
\]

Use the $73$ distinct offset vectors of Definition~\ref{def:response_ends} at each of the $1523$ values of $n$. For each of the three matrices $T$ keep in column $s$ exactly the exterior degrees
\[
 j>\min_{r<8:\,n_r>e}(\lfloor T_{rs}/h\rfloor-n_r).
\]
In units of $10^{-30}$ round down each short summand $q_{ir}(J)d_{ir}$ and round up each summand of the three charges $X_J,Y_J,Z_J$. For their respective integer totals $x,y,z$ set
\[
 s_0:=\max(1,\lceil\sqrt{x}\rceil),\quad
 s_1:=\max(\lceil s_0/10^4\rceil,\lceil\sqrt{y}\rceil),\quad
 s_2:=\max(\lceil s_1/100\rceil,\lceil\sqrt{z}\rceil).
\]
Charge $(s_0+s_1+s_2)^2$ in the same units. This dominates $C_J$ since $x/s_0\le s_0$, $y/s_1\le s_1$ and $z/s_2\le s_2$.

Maximize the rounded difference on each interval before multiplying by its exact length. Starting at $t=-48$, the sums through successive final indices in increasing order, each rounded down separately in units of $10^{-17}$, are
\[
\begin{array}{r|rr|r}
 -21&2265714692395277&-1&13796365015273008\\
 9&6681283509399634&19&2537389614679597\\
 29&692985062774163&39&168660147867214\\
 49&39243163745965&59&9018665447431\\
 79&2430428773153&100&126580683778
\end{array}
\]
The sum is $.26193216881039220$. Adding the early lower endpoint of Lemma~\ref{lem:response_mass} proves the claim.
\end{proof}

\begin{lemma}[Full ratio for thirty-six products]\label{lem:response_ratio}
The trial of Definition~\ref{def:response_trial} satisfies $L/B<1.120442758817$.
\end{lemma}
\begin{proof}
The support and normalization of Lemma~\ref{lem:twelve_ratio} give $B=G-1$ and $L=G-P$. Lemmas~\ref{lem:response_mass} and~\ref{lem:response_payment} yield
\[
 B>.02867631388285440,\qquad L<.03213016823959877 .
\]
The budget floor times $1.120442758817$ exceeds the loss ceiling by $885129072724480/10^{29}$.
\end{proof}

\begin{definition}[Difference in the interval comparison]\label{def:response_barrier}
On the profile of Definition~\ref{def:response_trial} let $\mathcal L$ denote $G$ minus the right side of Lemma~\ref{lem:response_layers} with exact group masses in place of the increments. Allow a matrix $T\ge C_2$ in place of $C_1$ in this numerical functional. Keep $C_2,C_p$, the two choices of levels and the three charges unchanged.
\end{definition}

\begin{lemma}[An obstruction for the two signals]\label{lem:response_barrier}
For every partition and every selection in Definition~\ref{def:response_barrier}, if all indices $\lfloor T_{rs}/h\rfloor$ are at most $n$, then
\[
 \mathcal L/B>1.11139449\quad(n=14643),\qquad
 \mathcal L/B>1.10094587\quad(n=14647).
\]
\end{lemma}
\begin{proof}
Use units $\epsilon:=10^{-42}$. Put $v_j$ equal to the sum of the three lower ordinary endpoints of Lemma~\ref{lem:response_mass} in integer units. For $j>7168$ put $y:=jh$ and
\[
 b_j^*:=\max(1.24990-3.5y,\min(.83328-2y,1.2575-3.5y)).
\]
This bounds every exterior level from above. Put $\kappa_{d,j}^*:=\min(\kappa_{d,j0},\kappa_{d,j8})$. These factors are lower bounds in all groups by Definition~\ref{def:enlarged_tags}. For $6333\le i\le7168$ put
\[
 \begin{aligned}
 x_i&:=\sum_{j>n-i}\lfloor v_j/b_j^*\rfloor,\qquad
 y_i:=\sum_{14568-i<j\le n-i}\lfloor v_j\kappa_{1,j}^*\rfloor,\\
 z_i&:=\sum_{14525-i<j\le14568-i}\lfloor v_j\kappa_{2,j}^*\rfloor,\qquad
 c_i:=(\lfloor\sqrt{x_i}\rfloor+\lfloor\sqrt{y_i}\rfloor+\lfloor\sqrt{z_i}\rfloor)^2 ,
 \end{aligned}
\]
where all degree sums stop at $N$. We have $c_{6333}=0$.

On an interval with largest selected degree $i\ge6334$ the three ranges force at least the first, second and third charges, respectively. Indeed the largest indices of $C_2,C_p$ are $14568,14525$ and all the indicated degrees are exterior. Earlier charges dominate later ones by the weight constraints in Lemma~\ref{lem:response_layers}, also in group $8$ since its factor $d_j$ equals one. Thus the rate is at least $\epsilon c_i$ by Cauchy--Schwarz with weights $s_0,s_1,s_2$. Direct subtraction gives $\Delta_i:=c_i-c_{i-1}\ge0$ for both $n$.

Let $H_i$ be the total length of intervals whose largest selected degree is at least $i$. Put $a_i^*:=1-\min(.4149,1.24990-3.5ih)$. At degrees $6334$ through $7168$ both short levels are at most $1-a_i^*$ by Definition~\ref{def:enlarged_levels}, since the unmarked level is at most $.66664-1.5ih$. The sum of the selected lengths in the $U_{ir}$ variable is at most $H_i/a_i^*$. Thus the fraction rewarded is at most $H_i/(a_i^*+H_i)$ by the decreasing integrand in Lemma~\ref{lem:response_layers}. The total charge is at least $\epsilon\sum_i\Delta_i H_i$ by telescoping. Consequently
\[
 \mathcal L/\epsilon\ge\sum_{j>7168}v_j+
 \sum_{i=6334}^{7168}\Phi(v_i,\lfloor a_i^*\Delta_i\rfloor),
\]
where $\Phi$ is the scalar minimum in Lemma~\ref{lem:twelve_price_limit}, here evaluated with variable $H_i/a_i^*$.

For $A>D$ replace $\Phi(A,D)$ by $2\lfloor\sqrt{AD}\rfloor-D$ and otherwise use $A$. In units of $10^{-18}$ the first sum after rescaling exceeds $12942945843870199$. For the second, lower integers through successive endpoints are
\[

\]
Division by the budget ceiling $.02867631388285441$ gives both inequalities.
\end{proof}

\clearpage
\begin{table}[p]
\centering
%
\caption{Radial integers $v_{lru}$ for grade $l=0$ and products $0\le r\le 5$.}
\label{tab:response_grade_zero_products_zero_to_five}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v_{lru}$ for grade $l=0$ and products $6\le r\le 11$.}
\label{tab:response_grade_zero_products_six_to_eleven}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v_{lru}$ for grade $l=0$ and products $12\le r\le 17$.}
\label{tab:response_grade_zero_products_twelve_to_seventeen}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v_{lru}$ for grade $l=0$ and products $18\le r\le 23$.}
\label{tab:response_grade_zero_products_eighteen_to_twenty_three}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v_{lru}$ for grade $l=0$ and products $24\le r\le 29$.}
\label{tab:response_grade_zero_products_twenty_four_to_twenty_nine}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v_{lru}$ for grade $l=0$ and products $30\le r\le 35$.}
\label{tab:response_grade_zero_products_thirty_to_thirty_five}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v_{lru}$ for grade $l=1$ and products $0\le r\le 5$.}
\label{tab:response_grade_one_products_zero_to_five}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v_{lru}$ for grade $l=1$ and products $6\le r\le 11$.}
\label{tab:response_grade_one_products_six_to_eleven}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v_{lru}$ for grade $l=1$ and products $12\le r\le 17$.}
\label{tab:response_grade_one_products_twelve_to_seventeen}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v_{lru}$ for grade $l=1$ and products $18\le r\le 23$.}
\label{tab:response_grade_one_products_eighteen_to_twenty_three}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v_{lru}$ for grade $l=1$ and products $24\le r\le 29$.}
\label{tab:response_grade_one_products_twenty_four_to_twenty_nine}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v_{lru}$ for grade $l=1$ and products $30\le r\le 35$.}
\label{tab:response_grade_one_products_thirty_to_thirty_five}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v_{lru}$ for grade $l=2$ and products $0\le r\le 5$.}
\label{tab:response_grade_two_products_zero_to_five}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v_{lru}$ for grade $l=2$ and products $6\le r\le 11$.}
\label{tab:response_grade_two_products_six_to_eleven}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v_{lru}$ for grade $l=2$ and products $12\le r\le 17$.}
\label{tab:response_grade_two_products_twelve_to_seventeen}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v_{lru}$ for grade $l=2$ and products $18\le r\le 23$.}
\label{tab:response_grade_two_products_eighteen_to_twenty_three}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v_{lru}$ for grade $l=2$ and products $24\le r\le 29$.}
\label{tab:response_grade_two_products_twenty_four_to_twenty_nine}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v_{lru}$ for grade $l=2$ and products $30\le r\le 35$.}
\label{tab:response_grade_two_products_thirty_to_thirty_five}
\end{table}
\clearpage

\subsection{An order-two estimate at degree 14664}

\begin{definition}[Third five-prime signal]\label{def:third_five_prime_signal}
Put $T=.529852$, $a=.41961$, $c=.4196105$, $I_0=.355$, $b_0=24\mathbf1_{E_a}$ and $\varrho_0=\mathbf1_{\mathbb P}-b_0$. In $C_1$ of Definition~\ref{def:enlarged_cuts} replace the entries with $r+s\le6$ by $T$ to obtain $C_0$.
\end{definition}

\begin{definition}[Enlarged family]\label{def:third_enlarged_family}
For $r+s\le6$ and cap sum at most $T$, enlarge the compatible moduli above $x^\lambda$ as in Lemma~\ref{lem:enlarged_mean} with endpoint $T$. Write $\ell$ for the enlarged exponent, $\omega=.01492605$ and $\delta=.000061$.
\end{definition}

\begin{lemma}[Bilinear range through the square root]\label{lem:third_bilinear_range}
On the enlarged family the bilinear estimate of Definition~\ref{def:pre_angular_switch_inputs} holds for $a-10^{-10}\le\gamma\le1/2$.
\end{lemma}
\begin{proof}
The added primes restore the lost prefix mass through $A$ as in Lemma~\ref{lem:enlarged_incidence}, since $|\ell-T|<2\cdot10^{-9}$. Above $A$ use the pivot bounds of Lemma~\ref{lem:twelve_inc}. Retain the full product on $\mathsf D\mathsf D,\mathsf DM_j$, and primes through $.057,.054$ on $M_iM_j,\mathsf DY$, respectively. The inclusive upper mass plus three times the pivot is at most $.5246,.528,.5266$, respectively, at the retained pivots. On the rest the corresponding order-two bounds are $.5212,.5115$. Thus Lemma~\ref{lem:pre_dense} gives order three on the retained product at gap $.0000604$ and order two on the whole modulus at gap $\delta$.

For $\gamma\le.465$ use the split $D_0E_0$ of Lemma~\ref{lem:twelve_inc} above $.524625$. Its exponents satisfy $D'\le.300$, $E'\le.0985<4\ell-2$ and $D'+E'\le.3646$. The targets there obey, for $0<\epsilon<10^{-8}$,
\[
 \gamma-3\epsilon-D'-E'>.055,
 \quad U>.00514,\quad V>\gamma+2-4\ell-2\delta-58\epsilon>.300079.
\]
The other ends follow from $\ell-\gamma>.064$, $\ell-\beta-U>2\ell-1$ and $\beta-V-E'>4\ell-2-E'$. Use the same $\epsilon/10$ retreats. The maximum of $12\omega+6\delta,16\omega+7\delta,.3+8\omega+3.2\delta$ is $.4196036$, and $.93+4\omega+2\delta=.9898262$. Since $.465<.5-2\omega$, apply Lemma~\ref{lem:pre_incidence_windows}.

For $.465\le\gamma\le.5$ write $N=x^\gamma$, $MN\asymp x$. Split the modulus as $rq$ at target $x^{\gamma-.00001}$ for $r$, leaving $q$ singly dense. For $r\asymp R,q\asymp Q$ put $H_*=RQ^2/M$. Choose $v_*=w_*$ equal to $q$ if $q\le x^{.031}$ and otherwise to a divisor at target $x^{.031}$. Up to constant factors,
\[
 N x^{-.000071}\le R\le N x^{-.00001},\quad Q\le x^{.064924},\quad RQ^2\le x^{.594776},\quad H_*\le x^{.059776}.
\]
Use the proof of Lemma~\ref{lem:pre_paired_divisor_dispersion} without the one-sided restriction $RQ\ll Mx^{-\eta}$. In the initial dispersion step of that proof, the small-prime transfer costs $x^{o(1)}$, the coprime mean uses $R\ll x^{1/2-3\epsilon}$, and the zero shift after squaring counts products in progressions using $RQ^2\ll x$ and $R\ll Nx^{-3\epsilon}$. The nonzero shifts use Poisson length $x^\epsilon H_*/q_0$ for common divisor $q_0$, with no restriction by $Q/q_0$. The first Cauchy--Schwarz factor in that proof uses $Q\le N$. After intersecting both divisors with the two reduced outer factors, their product is at least $v_*w_*/q_0^2$ up to $x^{o(1)}$. The two-sided split then bounds the normalized square, up to $x^{O(\epsilon)+o(1)}$, by
\[
 H_*^2(RQ^2x^{.062+\delta})^{1/6}N^{-1/2}+H_*^2/R+H_* /(v_*w_*).
\]
The first two powers are below $-.00347,-.345$. The last ratio is $\ll R/M\ll x^{-.00001}$ in the first case and $\ll x^{.059776-2(.031-\delta)}$ otherwise. Taking $\epsilon$ sufficiently small gives the required saving with the same divisor weights.
\end{proof}

\begin{lemma}[Sixth moment with a singly dense complement]\label{lem:third_sixth_moment_dense_complement}
The enlarged family satisfies the three-smooth-factor estimate of Definition~\ref{def:pre_angular_switch_inputs} for $c$ of Definition~\ref{def:third_five_prime_signal}.
\end{lemma}
\begin{proof}
Use the reduction of Lemma~\ref{lem:widened_three_smooth_factors}, now with the sixth moment in Definition~\ref{def:pre_moment_factors}. The pair conditions give residual exponent $0\le t\le(3c-1)/2+o(1)<.129416$. Each smooth exponent is at most $c+o(1)<\ell$. Choose a divisor of exponent $s\in[.26173-\delta,.26173]$ leaving a singly dense complement, by the order-two conclusion in the proof of Lemma~\ref{lem:third_bilinear_range}.

In the notation of the cited reduction, this complement has exponent at least $.268121998$, whereas $M^{6/7}\le x^{.110928}$ for the residual length $M$. Choose $d_0$ in the complement at target $M^{6/7}$. After removing the Fourier radical $b$, shared factor $g$ and frequency divisor $f$, use $D=d_0/(d_0,bgf)$ in the unique factor. Thus
\[
 D^{-1}+(D/M)^6\ll bgfx^\delta M^{-6/7}.
\]
This is the divisor requirement for the six-label bound. For each reduced modulus one such divisor suffices, independently of the labels. The first divisor loses at most a factor $b$ as in Definition~\ref{def:pre_fourier_divisors}.

Put $u=\ell-s$, $l=u-s$, $k=1+u-2\ell-t$. In the moving powers of Lemma~\ref{lem:widened_three_smooth_factors} replace its set of density exponents by
\[
 \begin{aligned}
 \mathcal D_6={}&\{2t-k-2l,2t-s-2l,t-k-l,2t-k-l+(k-u)/2\}\\
 &{}\cup\bigcup_{j\in\{t,\,2t-u/3+(\delta-6t/7)/3\}}
 \{j+(s-2k)/3,j+(k+u-s)/3\}.
 \end{aligned}
\]
The first two powers come from equal rows, the next two from the vanishing first determinant in Definition~\ref{def:pre_exceptional_rows}, and the last four from the sixth moment in Definition~\ref{def:pre_moment_factors}. Apply Lemma~\ref{lem:pre_moment_sums} to sum over divisors. For $\ell=T\pm2\cdot10^{-9}$, $s=.26173-\delta,.26173$ and $t=0,.129416$, substitution gives
\[
 \max_{z\in\{0,2t-s\},\,r\in\mathcal D_6}
 \left(\ell-\tfrac12-\tfrac{s}4+\tfrac{2t+z+r}{12}\right)\le-.0000795535.
\]
The central powers $(t+3\ell+.26173)/2-1,t+3\ell/2-1$ are at most $-.009648997,-.075805997$. All powers are affine at fixed choices. The strict savings absorb the smooth retreats and permit the divisor weights by Lemma~\ref{lem:pre_divisor_weights}.
\end{proof}

\begin{definition}[Rough convolution]\label{def:third_rough_convolution}
Put $b=.1606$, $R(n)=\mathbf1_{P^-(n)>x^b}$ with $R(1)=1$, $D=R-\mathbf1_{n=1}$, and $Z=\sum_{j=1}^4(-1)^{j-1}D^{*j}/j$, where $*$ denotes Dirichlet convolution.
\end{definition}

\begin{lemma}[Distribution of four convolution powers]\label{lem:third_convolution_power_distribution}
For $1\le j\le4$ the discrepancy estimate of Definition~\ref{def:angular_range_discrepancy} holds for $R^{*j}$ on the enlarged family.
\end{lemma}
\begin{proof}
Write $C(p^h)=-1/h$ for $p\le x^b$ and $h\ge1$, with $C$ zero elsewhere. The convolution exponential $\exp_* C=\sum_{k\ge0} C^{*k}/k!$ satisfies
\[
 R=\mathbf1*\exp_* C,\qquad \exp_*|C|=\mathbf1_{P^+\le x^b},
\]
by the two series for $1-z$ and $(1-z)^{-1}$ at each prime. Here $\mathbf1$ is constant. Discard labels $p^h>x^b$. Then the affected integers contain a first power $v=p^i>x^b$ with $i\ge2$ and $v\le x^{2b}$. There are $O(Y^{1/2}\log x)$ such powers on $[Y,2Y]$. Summing $2x/(qv)+1$ over these divisors and moduli $q$ costs at most $x^{o(1)}(x^{1-b/2}+x^{.529853+b})$, including the means and fixed divisor powers by the absolute exponential bound.

Split the remaining exponential at label size $x^{.08}$ by the addition formula. Keep the larger labels separately. In each ordered list of smaller labels close a block whenever the running product first reaches $x^{.08}$ and restart. Its size is at most $x^{.16}$. Keep the final piece below $x^{.08}$. For fixed block lengths $h_i$ summing to $k$, the conditions are internal to the blocks. Use $1/h_i!$ on each and scalar $\prod_i h_i!/k!\le1$ outside. Each coefficient is bounded by one. There are at most twelve closed blocks and larger labels together since $13(.08)>1$, at most four final pieces and at most four unrestricted factors. Thus the lengths give only $(\log x)^{O(1)}$ choices.

Each closed block or larger label at scale $N$ has the auxiliary Siegel--Walfisz property of Definition~\ref{def:pre_auxiliary_sw}. For moduli above an arbitrarily large logarithmic power use the coefficient bound. Put $w=\exp(\sqrt{\log x})$. With $\sigma=1-1/\log w$, all bases below $w$ contribute at most
\[
 O\left(N^\sigma\prod_{p<w}(1-p^{-\sigma})^{-1}\right)\ll N\exp(-.07\sqrt{\log x})
\]
by $p^{1-\sigma}\le e$ and the prime harmonic sum. Mark the first base $p\ge w$. Higher powers cost $O(N\sum_{p\ge w}p^{-2})$. For exponent one fix the other labels of product $u$. The crossing tests restrict $p$ to an interval. Apply prime Siegel--Walfisz there, since $\log p\ge\sqrt{\log x}$. Excluding divisors of an auxiliary integer $s$ costs $O(\tau(s))$, absorbed since $N/u\gg w$. Summing over the marked positions replaces $1/h!$ by $1/(h-1)!$, so at fixed $u$ the absolute coefficient is at most one. Summing $1/u$ costs a logarithm.

Use smooth dyadic partitions and subdivide on relative width $(\log x)^{-A}$ with $A$ sufficiently large. Smooth weights cost logarithmic powers by partial summation. Boxes meeting an interval endpoint cost arbitrarily little in logarithmic powers by Lemma~\ref{lem:pre_progression_moment}, using the absolute divisor majorant before summing the partitions. Normalize the scale exponents to sum to one, changing each by $O(1/\log x)$. A group of exponent at least $a-o(1)$ contains a closed block, a larger label or an unrestricted factor of exponent at least $.024$, since the final pieces total at most $.32$. In the last case use divisor inversion for auxiliary coprimality. Fixing the other factors and summing reciprocal divisor weights gives the grouped estimate as in Lemma~\ref{lem:pre_auxiliary_convolution}.

Apply Lemma~\ref{lem:third_bilinear_range} to any subset of exponent in $[a,1-a]$. For an unrestricted factor of exponent at least $.355001$ use Lemma~\ref{lem:pre_single_smooth} up to $1/2$, since $.25+7\omega+2\delta=.35460435<I_0$. Use the bilinear comparison from $1/2$ through $.531$ and direct progression counting above $.531$, costing at most $x^{1-.531+.529853+o(1)}$.

Otherwise call factors above $1-2a=.16078$ large. These are unrestricted. A sum below $a$ stays below $a$ on adjoining any remaining small factors one by one, since each increment is at most $1-2a$. Hence at least three large factors occur. For three, adjoining all small factors to any one shows that the opposite pair exceeds $1-a$. Apply Lemma~\ref{lem:third_sixth_moment_dense_complement}. For four, exactly one of each two complementary pairs exceeds $1-a$, by the same addition rule. The three such edges form a star or a triangle. In a star each leaf exceeds $1-a-.355001>a/2$, contradicting a small leaf pair. In a triangle each vertex is below $a-.16078$ by its edge to the fourth vertex, whereas $2(a-.16078)<1-a$.
\end{proof}

\begin{lemma}[Third mixed comparison]\label{lem:third_mixed_comparison}
Through $C_0$ the mixed prime entry equals the $b_0$ entry. On the short span $b_0$ is scalar in geometric units.
\end{lemma}
\begin{proof}
First take $r+s\le6$. On the enlarged family Lemma~\ref{lem:third_convolution_power_distribution} gives the estimate for $Z$ by expanding $D$. On a squarefree product of $k$ primes above $x^b$ the ordered nonempty factors count surjections. Thus, writing $S(k,j)$ for Stirling numbers of the second kind,
\[
 Z=\sum_{j=1}^4(-1)^{j-1}(j-1)!S(k,j)=(1,0,0,0,-24,-240)_k\qquad(1\le k\le6).
\]
Seven are impossible. Repeated primes through $x^{.32}$ cost $x^{o(1)}(x^{1-b}+x^{.32+.529853})$ by counting multiples of $p^2$. Above this write $n=mp^2$, $m\le2x^{.36}$. Each unit has at most $2^{\omega(q)}$ square roots modulo squarefree $q$, giving cost $x^{o(1)}(x^{.68}+x^{.36+.529853})$ including the means.

For six primes group complementary triples. For five with an eligible pair of product at least $x^a$, group the first eligible pair of positions against its complement. Both sides have exponent at least $a-o(1)$ since $3b=.4818$. Use Lemmas~\ref{lem:pre_prime_interval_factor} and~\ref{lem:third_bilinear_range} on labeled boxes, dividing by the factorial of the number of labels. For relative width $\eta=(\log x)^{-A}$ the straddling pair products $d$ lie within $O(x^a\eta)$ of $x^a$. Summing $O(x/(dq)+1)$ gives $O((x\eta+x^{1-a}+x^{a+.529853})(\log x)^{O(1)})$ by the fixed divisor bounds. Every remaining five-prime product has all factors above $x^{1-2a}>x^b$, and conversely this lower bound holds on $E_a$ by deleting two pairs. This gives the estimate for $\varrho_0$.

Apply the averaging proof of Lemma~\ref{lem:enlarged_mean} to $\varrho_0$. Its support is coprime to every auxiliary product, and $T-\lambda<.03$ still gives boundedly many auxiliary factors. Below $\lambda$ and on the short span use the largest pair in $[.4,a]+o(1)$ as in Lemma~\ref{lem:widened_prime_pairings}. That proof applies also to the ordered marks, since $.16<1-2a$ and $T<.53$.

On the other entries start with Lemma~\ref{lem:enlarged_pairings}. In $b_0-b_1$ a pair reaches $a_1$ and the complementary triple exceeds $3(1-2a)=.48234$. The same bilinear estimates used for $b_1$ apply after choosing the first such pair, including its boundary boxes. On enlarged moduli average back as above. On unchanged entries use the largest pair. Finally apply Lemma~\ref{lem:pre_pairing} with the nonunit estimate of Lemma~\ref{lem:widened_prime_pairings} at exponent $.16078$ and disjoint retained supports.
\end{proof}

\begin{definition}[Third projection coefficient]\label{def:third_projection_coefficient}
Use $w_j$ of Definition~\ref{def:enlarged_tags} and replace $a_1$ by $a$ in $d_j$ to obtain $D_j$. Keep $D_j=1$ in group $8$. Take $(K_0,K_1,K_2)=(.000227,.000082,.000000441)$.
\end{definition}

\begin{lemma}[Three projections]\label{lem:third_joint_projections}
Lemma~\ref{lem:enlarged_tags} holds with $D_j$ for $d=0,1,2$.
\end{lemma}
\begin{proof}
For $d=1,2$ enlarge the pair-sum interval. For $d=0$ use Definition~\ref{def:widened_prime_pair_weights} at $a=.41961$, with the same integer weights. The least exponent in a positive pair is $.2-2(a-.4)/4=.190195>.1705$. On $1-3a/2\le\xi\le a$ the auxiliary level $w_j-\xi/2$ is positive and at most $.1043075<1-2a$. Hence the completion bounds of Lemma~\ref{lem:enlarged_tags} are unchanged and the reciprocal level relative to $.24127-\xi/2$ is bounded by $D_j$.

Apply Lemma~\ref{lem:third_mixed_comparison} on the short side of the weighted inequality of Lemma~\ref{lem:widened_weighted_projection}. The scaled slice volumes and pair weights are unchanged, so the minimum positive-slice weight is $294$. With the new edges and $p_*=(1-2a)(a/2)^4$, the five vertex products still have minimum $p_*$. The two ceiling sums in that proof, with $D=10^{22}$, now give
\[
 \begin{aligned}
 \sum_{V_I>0}\Big\lceil\frac{D V_Ip_*}{W_Ip_I}\Big\rceil&=56489031006603362353,\\
  \sum_{i\le j}w_{ij}\lceil24D J_{ij}\rceil&=9019593147236515562228138.
 \end{aligned}
\]
Their product times $24((a-.4)/4)^4/(p_*D^2)$ is below $K_0$.
\end{proof}

\begin{definition}[Price lengths at degree 14664]\label{def:third_price_lengths}
For $-48\le u\le100$ and $n_0$ of Definition~\ref{def:twelve_secondary_offsets} put $m=\min(1523,n_0(u)+f)$, where $f=25$ for $u<-5$ and $f=\min(37,3(55-u)_+)$ otherwise. Put $j=\min(60,6(u-14)_+)$ and take $d=82$ for $u<-7$, $d=\min(245,218+j)$ otherwise.
\end{definition}

\begin{definition}[Short prices at degree 14664]\label{def:third_short_prices}
Use Definition~\ref{def:twelve_secondary_ends} with this $m$ and offsets $(0,j,j,d,l,l,245,245)$ where $l=\max(180,d)$. For $u\ge29$ use $(0,507,507,507,507,507,507,507)$ instead.
\end{definition}

\begin{definition}[Four thresholds]\label{def:third_price_thresholds}
Use the maxima $A_{0j},\ldots,A_{3j}$ of Definition~\ref{def:enlarged_payment} at $C_0,C_1,C_2,C_p$ in order. Take $z$ from Definitions~\ref{def:twelve_marked} and~\ref{def:twelve_unmarked}. Put $\eta_0=.0043$, $\eta_1=.0071$ and $\eta_2=.00067$.
\end{definition}

\begin{lemma}[Payment at degree 14664]\label{lem:third_payment}
In Definition~\ref{def:twelve_profile}, $P>.99775944017035728$.
\end{lemma}
\begin{proof}
At price $v>0$ use the rows $H_i\ge v$. Take exterior columns with $v\le A_{0j}$ first, then the three parts $A_{dj}<v\le A_{d+1,j}$, $0\le d\le2$. The remaining columns vanish by the prime cutoffs. On part $d$ use Lemmas~\ref{lem:third_mixed_comparison} and~\ref{lem:enlarged_pairings} for the corresponding signal. Group $8$ occurs only in the first sum or among the vanishing columns. Use Lemma~\ref{lem:twelve_ordinary} and Bessel on the first sum, then Lemma~\ref{lem:third_joint_projections} on the three parts. As in Lemma~\ref{lem:enlarged_payment}, apply Cauchy--Schwarz with weights $1,\eta_0,\eta_1,\eta_2$ and integrate. Completing the squares gives $P\ge m_*+\sum_i q_i m_i-\sum_j c_jm_j$, where
\[
 q_i=\frac{H_i}{1-z_i+H_i},\qquad
 c_j=\Big(1+\sum_{d=0}^2\eta_d\Big)\left(\frac{A_{0j}}{z_j}+\frac{D_j}{.5851}\sum_{d=0}^2\frac{K_d}{\eta_d}(A_{d+1,j}-A_{dj})\right).
\]
Use the cumulative masses and rounding of Lemma~\ref{lem:twelve_payment}. The clipped lengths are nonincreasing by substitution. Use the first degree beyond each cutoff as in Lemma~\ref{lem:widened_prime_score}, adding $14664$ to the list of Lemma~\ref{lem:enlarged_numerical}. At each degree above $5645$ take successive minima of the signed payments in group order. Multiply by $V_r-V_{r-1}$ and round down in units of $10^{-42}$, using the lower total through $6918$ and the upper thereafter. The sums rounded outwards in units of $10^{-17}$ are
\[
\begin{array}{r|rr}
 r&\text{lower reward}&\text{upper charge}\\\hline
0&26599561004816459&482958540933106\\
1&268991834733564&538298531200\\
2&57405607945523&43360122916470\\
3&10682798455362&52075381553518\\
4&283818718941&10509399518142\\
5&2268016936&1254225290549\\
6&9080977422298&8162663069383\\
7&4229583027697&4529060248522\\
8&0&6094866047743
\end{array}
\]
Add $.73435188682007581$ from Lemma~\ref{lem:twelve_mass} to $10^{-17}(26950237893136780-609482558108633)$.
\end{proof}

\begin{lemma}[Full ratio at degree 14664]\label{lem:third_full_ratio}
The trial of Definition~\ref{def:twelve_profile} satisfies $L/B<1.07809557038559$.
\end{lemma}
\begin{proof}
Lemmas~\ref{lem:twelve_mass} and~\ref{lem:third_payment} give $B=G-1>.02868997330553055$ and $L=G-P<.03093053313517328$. Thus
\[
 1.07809557038559B-L>292615430247745/10^{31}>0.
\]
\end{proof}

\subsection{Integrated prices for the three five-prime terms}

\begin{definition}[Variable weights for four intervals]\label{def:variable_four}
Use the nine groups of Definition~\ref{def:twelve_groups} and the profile of Definition~\ref{def:twelve_profile}. Use $C_0,C_1,C_2,C_p$ of Definitions~\ref{def:third_five_prime_signal}, \ref{def:enlarged_cuts}, \ref{def:enlarged_signals} and~\ref{def:twelve_cuts}. For short prices $H_i\ge0$, zero in group $8$, take the four column maxima $A_{dj}$ of Definition~\ref{def:third_price_thresholds}. Use $z_i(v),z_j(v)$ of Definition~\ref{def:enlarged_levels} and $D_j,K_d$ of Definition~\ref{def:third_projection_coefficient}. For positive step functions $\eta_0,\eta_1,\eta_2$ with finitely many steps define
\[
 F(v):=1+\sum_{d=0}^2\eta_d(v),\qquad
 U_i:=\int_0^{H_i}\frac{\d v}{1-z_i(v)},\qquad q_i:=\frac{U_i}{1+U_i},
\]
\[
 c_j:=\int_0^{A_{0j}}\frac{F(v)}{z_j(v)}\d v+
 \frac{D_j}{.5851}\sum_{d=0}^2 K_d\int_{A_{dj}}^{A_{d+1,j}}\frac{F(v)}{\eta_d(v)}\d v.
\]
\end{definition}

\begin{lemma}[A signed remainder in the price integral]\label{lem:variable_signed}
In Definition~\ref{def:variable_four} allow the first cutoff to increase entrywise to $C'_0$, keeping row and column $8$ unchanged. Write $A'_{0j},c'_j$ for the resulting first maximum and charge, with the other maxima fixed. Use unit shorts $S_i$ and original exterior pieces $Y_j$ in the limiting forms of Lemma~\ref{lem:enlarged_payment}. Define
\[
 E:=\sum_i\frac{\sqrt{m_i}}{1+U_i}\int_0^{H_i}
 \sum_{j:\ A'_{0j}<v\le A_{0j}}\frac{(S_i,Y_j)_{\varrho_0}}{1-z_i(v)}\d v,
\]
where the mixed entry is the prime entry minus the $b_0$ entry on the retained arrays. Then
\[
 P\ge m_*+\sum_i q_i m_i-\sum_j c'_jm_j+2E.
\]
In particular $C'_0=C_0$ gives the bound with the original $c_j$ and $E=0$.
\end{lemma}
\begin{proof}
Pass to limiting matrices as in Lemma~\ref{lem:enlarged_payment}, with the preliminary level $.16<1-2(.41961)$. Omit zero masses. At $v>0$ take the rows $H_i\ge v$. Start with $w_i:=(S_i,\sum_jY_j)_p$ and remove the sum of the $\varrho_0$ entries over $A'_{0j}<v\le A_{0j}$, leaving $w_i(v)$. Its first part is the prime entry against the sum over $v\le A'_{0j}$. By Lemma~\ref{lem:enlarged_ordinary}, Bessel on primes and on their positive complement bounds the sum of squares of this part with row weights $1/(1-z_i(v))$ by $\sum_{v\le A'_{0j}}m_j/z_j(v)$, as in Lemma~\ref{lem:enlarged_payment}.

The next part is exactly the $b_0$ entry on $A'_{0j}<v\le A_{1j}$. Indeed on the newly included columns this follows by subtraction and on the others by Lemma~\ref{lem:third_mixed_comparison}. On $A_{dj}<v\le A_{d+1,j}$ for $d=1,2$ use Lemma~\ref{lem:enlarged_pairings} to get the $b_d$ entry. Beyond $A_{3j}$ the prime entry vanishes by Lemma~\ref{lem:twelve_pair}. Column group $8$ occurs in none of the three signal sums. The weighted square of each signal vector is at most $K_d/.5851$ times the sum of $D_jm_j$ on its columns by Lemma~\ref{lem:third_joint_projections} and $1-z_i(v)\ge.5851$. Here the projection argument applies directly to the $b_d$ form, since the proof of Lemma~\ref{lem:enlarged_tags} uses agreement with primes only to replace the mixed entries. Cauchy--Schwarz with the four weights $1,\eta_0(v),\eta_1(v),\eta_2(v)$ and integration yield
\[
 \sum_i\int_0^{H_i}\frac{|w_i(v)|^2}{1-z_i(v)}\d v\le\sum_j c'_j m_j.
\]

Bessel on the whole short span gives $P\ge m_*+\sum_i(\sqrt{m_i}+w_i)^2$. Take the tangent of each square at $\sqrt{m_i}+w_i=q_i\sqrt{m_i}$. Its constant and linear terms in $w_i$ are $(2q_i-q_i^2)m_i$ and $2q_i\sqrt{m_i}w_i$. Write $q_i=U_i/(1+U_i)$ in the latter. The removed terms give $2E$. In the remaining integral use
\[
 2\sqrt{m_i}w_i(v)/(1+U_i)\ge-|w_i(v)|^2-m_i/(1+U_i)^2.
\]
Since $2q_i-q_i^2-U_i/(1+U_i)^2=q_i$, summing proves the claim.
\end{proof}

\begin{definition}[Common length at the price nodes]\label{def:variable_nodes}
Use $p_u$ of Definition~\ref{def:enlarged_grid}. At integer nodes $-48\le k\le100$ take $m(k):=1523$ through $-19$ and $m(k):=n_0(k)$ of Definition~\ref{def:enlarged_final} from $46$ onwards. For $-18\le k\le45$ use successive rows of
\[
\begin{array}{rrrrrrrr}
1521&1517&1512&1506&1500&1494&1486&1478\\
1469&1459&1449&1438&1426&1413&1400&1386\\
1371&1356&1341&1326&1310&1295&1279&1264\\
1249&1235&1221&1207&1194&1182&1170&1158\\
1147&1137&1127&1117&1108&1100&1091&1083\\
1075&1068&1061&1053&1046&1038&1030&1022\\
1013&1005&996&987&976&964&953&941\\
929&916&902&888&875&863&852&837
\end{array}
\]
\end{definition}

\begin{definition}[Group lengths and prices]\label{def:variable_deductions}
Take the five deductions from the first row with $k\le k_{\max}$.
\[
\begin{array}{r|rrrrr@{\qquad}r|rrrrr}
 k_{\max}&j&d&l&f&g& k_{\max}&j&d&l&f&g\\\hline
 -24&0&0&98&98&250&14&4&222&222&245&245\\
 -19&0&82&180&180&250&15&11&229&229&245&245\\
 -18&0&82&180&180&248&16&20&238&238&245&245\\
 -9&0&82&180&180&245&17&21&239&239&245&245\\
 -8&0&98&180&180&245&20&27&245&245&249&249\\
 -7&0&154&180&180&245&21&58&245&245&249&249\\
 -6&0&189&189&189&245&28&62&245&245&249&249\\
 13&0&218&218&218&245&100&507&507&507&507&507
\end{array}
\]
Read down the left half before the right. For $0\le r\le7$ define $n_r(k)$ by subtracting $(0,j,j,d,l,f,g,g)$ from $m(k)$ of Definition~\ref{def:variable_nodes}. Set $n_8(k):=0$. Use the interpolation, rounding and maximum of Definition~\ref{def:enlarged_grid} with argument $u/4+1/2$ in place of $u/4+1/4$.
\end{definition}

\begin{definition}[Three integration weights]\label{def:variable_eta}
Use the column rule of Definition~\ref{def:enlarged_integral} with the following values.
{\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{c|rrrrrrrr}
 &-16&-9&-5&0&4&8&12&16\\\hline
10^6\eta_0&3065&3241&3539&3958&4597&5340&6222&7184\\
10^6\eta_1&3952&4163&4615&5338&6535&8147&10474&13659\\
10^6\eta_2&255&288&331&398&519&697&981&1374\\[4pt]
 &20&28&34&40&48&55&62&100\\\hline
10^6\eta_0&8026&7946&6618&4487&1683&100&100&100\\
10^6\eta_1&17603&22062&20668&13270&7459&1967&922&100\\
10^6\eta_2&1861&2396&2761&2129&1216&749&371&100
\end{array}
\]
}
\end{definition}

\begin{lemma}[Three signals with variable levels]\label{lem:variable_prime}
Definitions~\ref{def:variable_nodes}--\ref{def:variable_eta} give $P>.99783602860407581$.
\end{lemma}
\begin{proof}
Take $C'_0=C_0$ in Lemma~\ref{lem:variable_signed}. Use the cumulative masses and the rounding of Lemma~\ref{lem:enlarged_numerical} without changing the profile. Compute $H_i$ by overwriting the indicated initial intervals in increasing order of $u$. For the four maxima use the first degree strictly beyond each cutoff, adding $14664$ to the list of that lemma. For each step of length $p_u-p_{u-1}$ in Definition~\ref{def:variable_four}, use the first levels through $u=0$ and the second levels thereafter. Multiply this length by $1/(1-z_i)$ on the short interval, by $F/z_j$ through $A_{0j}$ and by $FD_jK_d/(.5851\eta_d)$ on each successive interval. All these operations are rational.

At each degree use the successive minima of $q_i,-c_j$ in group order and multiply by the corresponding differences of cumulative masses as in Lemma~\ref{lem:twelve_payment}. Rounding the signed products down in units of $10^{-54}$ and summing over degrees $5646$ through $8192$ gives the following lower rewards and upper charges in units of $10^{-12}$.
\[
\begin{array}{r|rr}
 r&\text{Reward}&\text{Charge}\\\hline
0&266016407397&4785956354\\
1&2689067365&5920489\\
2&574240754&428766398\\
3&110596286&516170244\\
4&3075574&105334529\\
5&26791&12304590\\
6&90859070&82335710\\
7&42294719&45980083\\
8&0&59657775\\\hline
\text{Total}&269526567956&6042426172
\end{array}
\]
Add $m_*>.73435188682007581$ from Lemma~\ref{lem:twelve_mass} to $10^{-12}(269526567956-6042426172)$.
\end{proof}

\begin{lemma}[Full ratio with variable levels at degree 14664]\label{lem:variable_ratio}
The trial of Definition~\ref{def:twelve_profile} satisfies $L/B<1.07542606$.
\end{lemma}
\begin{proof}
Lemmas~\ref{lem:twelve_ratio}, \ref{lem:twelve_mass} and~\ref{lem:variable_prime} give $B=G-1>.02868997330553055$ and $L=G-P<.03085394470145475$. Hence
\[
 1.07542606B-L>2520171455961330/10^{25}>0.
\]
\end{proof}

\subsection{The complementary square on semiprimes}
\begin{definition}[Semiprime bands]\label{def:semivar_bands}
For $0\le k\le92$ put $g_k=(907+k)/2000$. Let $B_k$ be the limiting form in prime units on detected products $p q\in[x,2x)$ of primes with $x^{g_k}\le p<x^{g_k+1/2000}$. Put $\mu_k=\int_{g_k}^{g_k+1/2000}\d t/(t(1-t))$.
\end{definition}
\begin{definition}[Additional degrees]\label{def:semivar_cuts}
Use $C_0$ of Definition~\ref{def:third_five_prime_signal} and $h=.296/8192$. Set $n_k=\lfloor((5+3g_k-.00080)/12-.529852)/h\rfloor$. For exterior group $s$ put $T_{ks}=(C_0)_{0s}+n_k h$.
\end{definition}

\begin{lemma}[Semiprime pairings]\label{lem:semivar_pair}
On unit shorts $B_k=\mu_k I$. For a group $0$ short $S_i$ and a group $s$ exterior $Y_j$, $B_k(S_i,Y_j)=0$ if $(i+j)h\le T_{ks}$.
\end{lemma}
\begin{proof}
Use degrees for $i,j$ within their groups. The bands are disjoint since $q>x^{1/2}$. Both factors exceed every retained prime. Apply Lemmas~\ref{lem:pre_prime_interval_factor} and~\ref{lem:pre_ordered} with the short comparisons of Lemma~\ref{lem:twelve_pair}, since $g_k\ge .4535$. The density is $\mu_k\ge .002$. The same argument gives the mixed assertion through $\lambda$. For the rest it suffices to prove bilinear distribution, since the geometric mixed entries vanish. Subdivide the factors and the product interval as in Lemma~\ref{lem:third_convolution_power_distribution}.

Write $T=T_{ks}$, $g=g_k$. Use the averaging proof of Lemma~\ref{lem:enlarged_mean}. Indeed $3\le n_k\le321$, $T-\lambda<.042$, so at most $840$ auxiliary primes suffice and all are coprime to the signal. At enlarged exponent within $2\cdot10^{-9}$ of $T$, take the following orders, gaps $d$ and divisor targets $b$.
\[
\begin{array}{c|rccc}
 s&(C_0)_{0s}&\text{order}&d&b\\\hline
 0\text{--}6&.529852&2&.000061&T-.49980\\
 7&.52325&2&.000191&T-.49960\\
 8&.51830&1&.000061&\text{whole factor}
\end{array}
\]
The first row follows from Lemma~\ref{lem:third_bilinear_range} since enlargement restores the prefix and leaves the upper tails unchanged. In the second row use the strong and weak prefix tests of Lemma~\ref{lem:enlarged_pairings}. Above $A$ the upper mass plus twice the pivot is at most $.5212$ by Lemma~\ref{lem:angular_prime_pairings}. In the last row the strong prefix alone suffices. Above $A$ the upper mass plus the pivot is at most $\max(.1573+.296+.0588,.0985+.296+.0985,.296+.1705)=.5121$.

Take $N=x^\gamma$, $MN\asymp x$, $g-10^{-9}\le\gamma\le.5$. Split the modulus as $rq$ at target $Nx^{-.00001}$ for $r$, with scales $R,Q$. In the first two rows $q$ is singly dense. Take $v_*=w_*$ equal to $q$ in the last row or when $q\le x^b$, and otherwise at target $x^b$ in $q$. Put $e'=.00001+d$ and $H_*=RQ^2/M$. Then
\[
 R\gg x^{\gamma-e'},\qquad Q\ll x^{T-\gamma+e'+2\cdot10^{-9}},\qquad H_*\ll x^{2T-1+e'+4\cdot10^{-9}}.
\]
Thus $Q\ll x^{.09}$, $RQ^2\ll x^{.64}$, $H_*\ll x^{.084}$. Apply the balanced reduction of Lemma~\ref{lem:third_bilinear_range} and the split of Lemma~\ref{lem:pre_paired_divisor_dispersion}. Apply Lemma~\ref{lem:pre_two_phase_sum} to the phases of Definition~\ref{def:pre_two_phase_sum} with $d_1=rq_0[m_1,m'_1]$ and $d_2=[m_2,m'_2]$. The shift is a multiple of $r$, so its entire $r$ component has denominator $n$ modulo $r$. Thus $r\mid\delta'_1$ and the complete term retains the factor $(\Delta,r)/r$.

With $S$ the product of the two inner divisor scales, the first term per class is at most $x^{o(1)}\sqrt{RQ^2S}/q_0$ since $[d_1,d_2]\ll RQ^2S/q_0$. Here $q_0\mid[d_1,d_2]$ and $N\ll R^2$. The same summation over the duplicated factors gives the normalized square, up to $x^{O(\epsilon)+o(1)}$, at most
\[
 H_*^2\sqrt{RQ^2v_*w_*}/N+H_*^2/R+H_* /(v_*w_*).
\]
Twice the first exponent is bounded in row order by
\[
 12T-5-3g+.000755023,\qquad 12T-5-3g+.001805023,\qquad 12T-4-5g+.000497029.
\]
These are below $-.000044,-.077,-.045$, respectively, by substitution. The second exponent is below $-.30$. The last term is $R/M\ll x^{-.00001}$ for the whole factor and otherwise has exponent at most $2T-1+e'+4\cdot10^{-9}-2(b-d)<-.0002$. This gives the required savings with the same divisor weights.
\end{proof}

\begin{definition}[Complementary form]\label{def:semivar_form}
Use Definition~\ref{def:variable_four} and the prices of Definition~\ref{def:variable_deductions}. Write $p$ for the prime form, $J_v$ for the ordinary form on the lifts at price $v$, and $Q_v=J_v-p$. Set $d_i(v)=1-z_i(v)$ and $r_i=\sqrt{m_i}/(1+U_i)$.
\end{definition}
\begin{definition}[Selected sums]\label{def:semivar_sums}
Write $I_v=\{i:H_i\ge v\}$, $Y=\sum_jY_j$, $Y_v=\sum_{A_{0j}\ge v}Y_j$ and $Z_{a,v}=\sum_{A_{aj}<v\le A_{a+1,j}}Y_j$ for $0\le a\le2$. Put $T_v=Y_v-\sum_{i\in I_v}z_i(v)r_i S_i/(F(v)d_i(v))$.
\end{definition}
\begin{definition}[Semiprime reward]\label{def:semivar_gain}
Put $X(t)=\int_0^t F(v)\d v$ and $V_i=\int_0^{H_i} z_i(v)^2/(F(v)d_i(v)^2)\d v$. For group $0$ set $W_{ik}=H_{0,\max(5646,i-n_k)}$ and $b_i=.002\sum_{k=0}^{92}(V_i-(U_i-H_i)^2/X(W_{ik}))/(1+U_i)^2$. Set $b_i=0$ in other groups or for $H_i=0$.
\end{definition}

\begin{lemma}[Variance on the semiprime bands]\label{lem:semivar_gain}
With the preceding prices, $P\ge m_*+\sum_i(q_i+b_i)m_i-\sum_j c_j m_j$.
\end{lemma}
\begin{proof}
Take a common convergent subsequence at the lower limiting prime score and omit zero masses from unit vectors. Use the two choices of levels in Lemma~\ref{lem:enlarged_ordinary}. All lifts equal one on each semiprime band since their levels are below $.4535$. Thus $Q_v\succeq\sum_k B_k$ and the band forms are bounded. Write $p[Z]=p(Z,Z)$, and similarly for the other forms. Suppress $v$ in $F,z_i,d_i$. Put $R_v=Y_v+F^{-1}\sum_{i\in I_v}r_iS_i$. The prime and ordinary Gram identities of Lemmas~\ref{lem:twelve_pair} and~\ref{lem:enlarged_ordinary} give
\[
 F(p[R_v]+Q_v[T_v])=FJ_v[Y_v]+2\sum_{i\in I_v}\frac{r_i p(S_i,Y_v)}{d_i}
 +\frac1F\sum_{i\in I_v}\frac{r_i^2}{d_i}.
\]
By early orthogonality and $\sqrt{m_i}-r_i=U_ir_i$,
\[
 P=m_*+p\Big[Y+\sum_i r_iS_i\Big]+\sum_i(m_i-r_i^2)+2\sum_i U_i r_i p(S_i,Y).
\]
Write the last term as a price integral. On $I_v$ the mixed entry splits over $Y_v$ and $Z_{a,v}$ as in Lemma~\ref{lem:third_payment}. For $e_i=p(S_i,Z_{a,v})$ use
\[
 2r_i e_i\ge-\eta_a r_i^2/F-Fe_i^2/\eta_a,\qquad
 \sum_{i\in I_v} e_i^2/d_i\le(K_a/.5851)\sum_{j\in Z_{a,v}}D_jm_j
\]
by Lemma~\ref{lem:third_joint_projections}, with the last sum over the constituent columns. The four coefficients of $r_i^2/d_i$ sum to one. Since $m_i-(1+U_i)r_i^2=q_i m_i$, dropping the two prime squares yields
\[
 P\ge m_*+\sum_i q_i m_i-\sum_j c_jm_j+\int_0^{\max H} F(v)Q_v[T_v]\d v.
\]
For a group $0$ short with $H_i>0$, monotonicity gives $W_{ik}\ge H_i$. By Lemma~\ref{lem:semivar_pair}, a column with $B_k(S_i,Y_j)\ne0$ has $(i-n_k+j)h>(C_0)_{0s}$. Thus $A_{0j}\ge W_{ik}$ by the maximum rule, including the truncation at $5646$. Hence $B_k(S_i,Y_v)=B_k(S_i,Y)=:u_{ik}$ throughout $(0,W_{ik}]$.

Apply Bessel on each band to the group $0$ rows with $v\le W_{ik}$. All shorts are orthogonal there, even when inactive at $v$. Each such row and band contributes at least
\[
 \begin{aligned}
 &\int_0^{W_{ik}}\frac{F}{\mu_k}\left(u_{ik}-\frac{\mu_k z_i r_i}{F d_i}\mathbf1_{v\le H_i}\right)^2\d v\\
 &\qquad\ge \mu_k r_i^2\left(V_i-\frac{(U_i-H_i)^2}{X(W_{ik})}\right)
 \end{aligned}
\]
to the integral, by minimizing over $u_{ik}$ and using $\int_0^{H_i}z_i/d_i\d v=U_i-H_i$. The bracket is nonnegative by Cauchy--Schwarz. Sum and use $\mu_k\ge .002$.
\end{proof}

\begin{lemma}[Prime score with semiprimes]\label{lem:semivar_score}
The profile of Definition~\ref{def:twelve_profile} satisfies $P>.99800721788907581$.
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:variable_prime} increase only the group $0$ short payment by $b_i$ from Lemma~\ref{lem:semivar_gain}. All other successive minima can only increase, and the cumulative increments are nonnegative. Retain their previous lower bounds. In particular the terminal payment still uses the same side of the total mass enclosure.

For $t=p_u$ compute $X(t)$ by prefix sums of $F(p_v)(p_v-p_{v-1})$ through $v=u$, starting at $v=-192$. Use the same prefix rule with summands multiplied by $z_i(p_v)^2/(F(p_v)d_i(p_v))^2$ to evaluate $V_i$ at $H_i$. The integer in $10^{10}p_v$ is the largest $a$ with $a^4\le10^{40}(23/20)^v$. With $d_{i0}$ the group $0$ increment, exact rational summation gives
\[
 \left\lfloor 10^{-42}\sum_{i=5646}^{7168}\left\lfloor 10^{54}d_{i0}(q_i+b_i)\right\rfloor\right\rfloor=266187596682.
\]
Thus the first reward in units of $10^{-12}$ increases from $266016407397$ to $266187596682$. Add $171189285/10^{12}$ to $.99783602860407581$.
\end{proof}

\begin{lemma}[Full ratio with semiprimes]\label{lem:semivar_ratio}
The profile of Definition~\ref{def:twelve_profile} satisfies $L/B<1.06945918316836$.
\end{lemma}
\begin{proof}
Lemmas~\ref{lem:twelve_mass} and~\ref{lem:semivar_score} give $B=G-1>.02868997330553055$ and $L=G-P<.03068275541645475$. Hence
\[
 1.06945918316836B-L>52902597733980/10^{31}>0.
\]
\end{proof}

\subsection{Three five-prime corrections on the thirty-six products}

\begin{definition}[Four charges on a price interval]\label{def:four_response}
Use Definitions~\ref{def:response_trial}, \ref{def:response_increments}, \ref{def:response_layers} and~\ref{def:response_rewards}.
On $J=(u,v]$ define $E_0,E_1,E_2,E_3$ by applying $E_J$ to $C_0,C_1,C_2,C_p$, respectively, using Definition~\ref{def:third_five_prime_signal} for $C_0$.
With $D_j,K_d$ from Definition~\ref{def:third_projection_coefficient} define
\[
 X_J:=\sum_{(j,s)\in E_0}\frac{d_{js}}{z_{js}(v)},\qquad
 Y_{dJ}:=\sum_{(j,s)\in E_{d+1}\setminus E_d}\frac{K_d D_j d_{js}}{.5851}\quad(0\le d\le2).
\]
For positive $s_0,s_1,s_2,s_3$ depending on $J$, require $4000s_1\ge s_0$, $11s_2\ge4s_1$, $180s_3\ge s_2$. Define
\[
 C_J:= (s_0+s_1+s_2+s_3)(X_J/s_0+Y_{0J}/s_1+Y_{1J}/s_2+Y_{2J}/s_3).
\]
\end{definition}

\begin{lemma}[Independent intervals with three signals]\label{lem:four_response}
For nonnegative increments the prime score satisfies
\[
 P\ge m_*+\sum_J |J| (\sum_{(i,r)\in S_J} q_{ir}(J)d_{ir}-C_J).
\]
\end{lemma}
\begin{proof}
Use the limiting forms, true masses $m_{ir}$ and mixed entries $w_{ir}$ of Lemma~\ref{lem:response_layers}. The same support and degree conditions apply in Lemmas~\ref{lem:third_mixed_comparison} and~\ref{lem:third_joint_projections}. Indeed the new bounded radial coefficients and slot products change only the amplitudes, with unchanged tests on the fragments and moduli. Lemma~\ref{lem:response_mass} gives the boundary and normalization checks.

On $S_J$ split the exterior columns into $E_0$ and the three differences. The others vanish by the prime cutoff. On $E_0$ the ordinary comparison of Lemma~\ref{lem:enlarged_ordinary} and Bessel on primes and their complement bound the squared norm with row weights $1/(1-z_{ir}(v))$ by $X_J(m)$, using actual masses. On each difference the mixed entries are the $b_d$ entries by Lemmas~\ref{lem:third_mixed_comparison} and~\ref{lem:enlarged_pairings}. Group $8$ occurs in none of these differences. Lemma~\ref{lem:third_joint_projections} and $1-z_{ir}(v)\ge.5851$ bound the corresponding squared norm by $Y_{dJ}(m)$. Weighted Cauchy--Schwarz therefore gives
\[
 \sum_{(i,r)\in S_J}\frac{|w_{ir}|^2}{1-z_{ir}(v)}\le C_J(m).
\]
Multiplying by $|J|$ and adding gives the completion bound of Lemma~\ref{lem:response_layers} with these four charges. To check the replacement by increments, the rows of $C_0$ are nonincreasing since the increased entries form an initial segment. Also $D_j$ is nondecreasing through group $7$ at fixed exterior degree and $D_j<1.01$. The transitions in order of increasing charge follow from
\[
 180K_2<K_1,\qquad 11 K_1<4 K_0,\qquad 4000K_0(1.01)/.5851<2<1/z_{js}(v).
\]
Group $8$ incurs only the ordinary charge or zero. Thus the same summation by parts applies before splitting the reward. Integrate $(1+t)^{-2}$ over the disjoint selected intervals in the $U_{ir}$ variable as in Lemma~\ref{lem:response_layers} to conclude.
\end{proof}

\begin{lemma}[The ordinary charge alone]\label{lem:four_ceiling}
Write $m_i$ for the total true mass of degree $i$, $k:=7168$ and $N:=8192$. Allow any first cutoff indices at most $n$ with $14664\le n\le14685$. In the numerical comparison of Lemma~\ref{lem:four_response} use true masses and retain at least $\alpha X_J(m)$ on each interval, $0<\alpha\le1$. Denote the resulting right side by $R$. With $a_i^*,b_j^*$ as in Lemma~\ref{lem:response_barrier}, define $D_i':=\alpha a_i^*m_{n+1-i}/b_{n+1-i}^*$. Then for any radial coefficients with the same support and levels,
\[
 R\le\sum_{i\le n-N}m_i+\sum_{i=n-N+1}^{k}(\sqrt{m_i}-\sqrt{D_i'})_+^2.
\]
\end{lemma}
\begin{proof}
For each $n-N<i\le k$ let $H_i$ be the total length of intervals selecting any row of degree $i$. All groups of degree $j=n+1-i$ are exterior since $j>k$. On those intervals every such group belongs to $E_0$, so its degree costs at least $\alpha H_i m_j/b_j^*$. Distinct $i$ charge distinct degrees. Each short group at $i$ has total selected length at most $H_i/a_i^*$ in its own $U$ variable, by the level bounds of Lemma~\ref{lem:response_barrier}. Moving the selected intervals to the origin bounds the degree reward by $m_i H_i/(a_i^*+H_i)$. The supremum of $m_i t/(1+t)-D_i't$ for $t\ge0$ is the stated squared positive part, by differentiation or a limit if $D_i'=0$. Give full credit to smaller degrees and zero to degrees above $k$.
\end{proof}

\begin{lemma}[Necessary cutoffs for the fixed profile]\label{lem:four_obstruction}
For Definition~\ref{def:response_trial} put $\mathcal L:=G-R$. Under Lemma~\ref{lem:four_ceiling} the following strict lower bounds hold even with all three signal charges omitted.
\[
\begin{array}{c|r|c}
 n&\alpha&\mathcal L/B\text{ exceeds}\\\hline
14664&1&1.05442696\\
14665&1&1.05188807\\
14677&1&1.02179249\\
14685&1&1.00211250\\
14664&.76637&1.00000246
\end{array}
\]
In particular at the original cutoff and ordinary charge, $R<.998439236$.
\end{lemma}
\begin{proof}
Use $v_i$ in units $10^{-42}$ as in Lemma~\ref{lem:response_barrier}. Put $A:=v_i$, $D:=\lfloor\alpha a_i^* v_{n+1-i}/b_{n+1-i}^*\rfloor$. The loss in Lemma~\ref{lem:four_ceiling} at $i$ is nondecreasing in both masses, so use $A$ for $A\le D$ and $2\lfloor\sqrt{AD}\rfloor-D$ otherwise. The exterior sum over $j>k$ exceeds $.01294294584387$. Summing the remaining lower integers in consecutive blocks from $n-N+1$ through the indicated endpoints and rounding each block down to units $10^{-14}$ gives, in the same row order,
\[
\begin{array}{rrrr}
6599&6799&6999&7168\\\hline
4090597023&136319033448&731743022223&857260614808\\
4014531468&134327339389&727893297557&855897497903\\
3188058161&112000151619&681693060395&838948369859\\
2714086880&98693604119&650942305596&827044688354\\
3581335776&119719872572&653047104415&796995566645
\end{array}
\]
Use $B<.02867631388285441$ and $R=1+B-\mathcal L$. These bounds concern the comparison with the specified profile.
\end{proof}

\begin{definition}[Additional mixed ranges]\label{def:residue_mixed}
Use $C_0,a,c,b_0$ of Definition~\ref{def:third_five_prime_signal}. In both orders raise $M_2M_5$ to $.529852$, $M_1Y,M_2Y$ to $.52965$ and $M_3M_4,M_3M_5$ to $.52765$. Write $T$ for the new entry and $C$ for the resulting matrix. Use Definition~\ref{def:third_enlarged_family} at that $T$, keeping $\omega:=.01492605$ and $\delta:=.000061$.
\end{definition}

\begin{lemma}[Divisor remaining after one selection]\label{lem:residue_core}
For either new entry with $Y$, a divisor at any target $\sigma\in\{.26173\}\cup[.46499,.5]$ can be chosen with exponent in $[\sigma-\delta,\sigma]$ leaving a singly dense complement at gap $\delta$.
\end{lemma}
\begin{proof}
Write $\ell$ for the enlarged exponent. Keep the primes through exponent $.0809$ in $Q'$. At pivots through $A$ the restored lower mass of Lemma~\ref{lem:enlarged_incidence} applies. For $A<p\le.0809$ the inclusive upper mass plus $2p$ is at most
\[
 .160+.2073+2(.0809)=.5291<\ell.
\]
Removing primes above the last pivot preserves the lower mass. Hence $Q'$ has order two at gap $.0000604$ by Lemma~\ref{lem:pre_dense}.

Let $L$ be the exponent removed. Assign a common prime only once. There is at most one removed prime from the first root and at most two from $Y$, so $L\le.1303+.2073=.3376$. If $L\le\sigma$, include them all, completing the selection inside $Q'$ at target $\sigma-L$. Its complement is singly dense by order two.

Otherwise $\sigma=.26173$ and there are at least two removed primes. Reserve the smallest, of exponent $p$. For two, $p\le.1303$ since at most one can be larger. For three, $p\le.2073/2$. Include all others, and complete the selection inside $Q'$ at target $\sigma-L+p$. This target is positive since $.3376-.0809<.26173$. The remaining singly dense part has exponent at least
\[
 \ell-\sigma-p>.13761>p.
\]
Adjoining the reserved prime preserves single density since the divisor intervals before and after multiplication overlap. In either construction the extra width $\delta-.0000604$ permits a small retreat at a positive target. At target zero use the unit divisor.
\end{proof}

\begin{lemma}[Three further pairing thresholds]\label{lem:residue_cuts}
The mixed equality of Lemma~\ref{lem:third_mixed_comparison} holds through $C$.
\end{lemma}
\begin{proof}
Use the last three rows in the proof of Lemma~\ref{lem:enlarged_incidence} in order. For the retained pivots the upper tests are
\[
 .370+3(.0527)<.529852,\quad
 .3673+3(.0535)<.52965,\quad
 .1785+.1909+3(.0518)<.52765.
\]
Thus the same prefixes and splits give order three on the retained product at gap $.0000604$, with $D'\le.290,.3008,.3088$ respectively and $E'\le.1073<4\ell-2$. The respective values of $a+2-4T-.000123$ are $.300079,.300887,.308887$. For $a-10^{-10}\le\gamma\le.465$ we have $\gamma-3\epsilon-D'-E'>.0495$, $\ell-\gamma>.0626$ and $U>.00514$ for $0<\epsilon<10^{-8}$. These bounds and the strict lower windows for $V$ in Lemma~\ref{lem:third_bilinear_range} prove the same incidence comparison.

For the two marked roots the whole modulus has order two, since the upper test with twice the pivot is at most $.5212$ above the retained range by Lemma~\ref{lem:twelve_inc}. For the entries involving $Y$ use Lemma~\ref{lem:residue_core}. In particular the divisor at target $\gamma-.00001$ for $.465\le\gamma\le.5$ leaves a singly dense complement in all cases. The high range proof of Lemma~\ref{lem:third_bilinear_range} uses only upper bounds on $\ell$ in the size bounds for $Q,RQ^2,H_*$. Its two cases for $v_*,w_*$ therefore give the same savings.

At target $.26173$ the complement has exponent above $.26591>.110928$. Thus the divisor for $M^{6/7}$ in Lemma~\ref{lem:third_sixth_moment_dense_complement} exists. The moving powers there increase with $\ell$ at fixed $s,t$ for every listed choice, as seen by substituting $u=\ell-s$, $l=\ell-2s$ and $k=1-\ell-s-t$. Their maximum is still at most $-.0000795535$. Both central powers also increase with $\ell$. The enlarged family has order one by the restored prefix test and the upper test $.5183$ beyond $A$. These are the same inputs to Lemma~\ref{lem:third_convolution_power_distribution}, with $a,c$ and the roughness threshold unchanged. The averaging and disjointness argument of Lemma~\ref{lem:third_mixed_comparison} now applies to all five new entries.
\end{proof}

\begin{definition}[Radial coefficients for three corrections]\label{def:residue_radial}
In Definition~\ref{def:response_trial} replace $v_{lru}$ by $v'_{lru}$ from Tables~\ref{tab:residue_grade_zero_products_zero_to_five}--\ref{tab:residue_grade_two_products_thirty_to_thirty_five} at all $31$ nodes. Use $d_{ir}$ of Definition~\ref{def:response_increments} for these heights. Put $(T_0,T_1,T_2,T_3)=(C,C_1,C_2,C_p)$ and take $D_j,K_d$ from Definition~\ref{def:third_projection_coefficient}.
\end{definition}

\begin{definition}[Exterior costs]\label{def:residue_cost}
Take Definitions~\ref{def:response_layers} and~\ref{def:response_rewards}. For $J=(u,v]$ put $A_d:=E_J(T_d)$ and
\[
 X_0:=\sum_{(j,s)\in A_0}d_{js}/z_{js}(v),\qquad
 X_{d+1}:=\sum_{(j,s)\in A_{d+1}\setminus A_d} K_d D_j d_{js}/.5851
 \quad(0\le d\le2).
\]
\end{definition}

\begin{lemma}[Interval comparison for three corrections]\label{lem:residue_prices}
Independently on each interval choose $s_0,s_1,s_2,s_3>0$ with $s_0\le4000s_1$, $s_1\le2s_2$, $s_2\le100s_3$. For nonnegative increments,
\[
 P\ge m_*+\sum_J|J|[\sum_{(i,r)\in S_J}q_{ir}(J)d_{ir}
 -(\sum_{b=0}^3s_b)\sum_{b=0}^3 X_b/s_b].
\]
\end{lemma}
\begin{proof}
The products and support are those of Definition~\ref{def:response_trial}. The pairing and projection estimates use the radial coefficients only through boundedness, symmetry, null boundaries and normalization. On a limiting subsequence use the indicator of $S_J$ as in Lemma~\ref{lem:response_layers}. For columns outside $A_3$ the mixed entry vanishes. On the three differences use Lemmas~\ref{lem:residue_cuts} and~\ref{lem:enlarged_pairings}, then Lemma~\ref{lem:third_joint_projections}. On $A_0$ use the ordinary projection at $v$ of Lemma~\ref{lem:enlarged_ordinary}. Weighted Cauchy--Schwarz bounds the squared projection with factors $1/(1-z_{ir}(v))$ by the four costs combined as stated, initially with actual masses.

For each degree the row cutoffs decrease weakly in the group index in each matrix. Moreover $D_j$ increases weakly through group $7$ and is below $1.01$ by its two endpoint formulas. The inequalities
\[
 100K_2<K_1,\qquad 2K_1<K_0,\qquad 4000K_0(1.01)/.5851<2
\]
ensure that earlier charges dominate later ones, since $1/z_{js}(v)>2$ and group $8$ has only the ordinary charge or none. Thus the coefficient ordering in the proof of Lemma~\ref{lem:response_layers} persists. Summing the projection bounds with weights $|J|$, completing squares, replacing cumulative masses by their endpoints and moving the selected intervals in the $U_{ir}$ variable to the origin gives the displayed inequality exactly as there.
\end{proof}

\begin{definition}[Price sums for the complementary square]\label{def:residue_sum}
Use the bands and indices $\mu_k,n_k$ of Definitions~\ref{def:semivar_bands} and~\ref{def:semivar_cuts}. Write $F_J:=\sum_{a=0}^3 s_a/s_0$, $d_i(J):=1-z_i(v)$ for $J=(u,v]$ and $\mathcal A_i:=\{J:i\in S_J\}$, with $i$ including its group. Put
\[
 H_i:=\sum_{\mathcal A_i}|J|,\qquad U_i:=\sum_{\mathcal A_i}|J|/d_i(J),\qquad
 V_i:=\sum_{\mathcal A_i}\frac{|J|z_i(v)^2}{F_J d_i(J)^2}.
\]
\end{definition}

\begin{definition}[Band payments on independent selections]\label{def:residue_band}
For group zero write $i$ for the degree alone and put $X_i:=\sum_{J\in\mathcal A_i}|J|F_J$. For $H_i>0$ in this group set
\[
 b_i:=\sum_{k=0}^{92}\frac{\mu_k}{(1+U_i)^2}
 [V_i-(U_i-H_i)^2/X_{\max(e+1,i-n_k)}].
\]
Set $b_i:=0$ for all other rows.
\end{definition}

\begin{lemma}[Variance with independent interval choices]\label{lem:residue_variance}
The lower bound of Lemma~\ref{lem:residue_prices} increases by $\sum_{i=e+1}^{7168} b_i d_{i0}$.
\end{lemma}
\begin{proof}
Use the limiting forms in Lemma~\ref{lem:semivar_gain}, with $I_v:=S_J$, $Y_v$ the exterior sum on $A_0$, $F(v):=F_J$, $\eta_a:=s_{a+1}/s_0$ and $r_i:=\sqrt{m_i}/(1+U_i)$. The identity with $R_v,T_v$ in that proof holds on each interval since it uses only the two Gram identities at $v$. Each mixed entry with $Y$ has integrated coefficient $2U_ir_i$ by Definition~\ref{def:residue_sum}. The three elementary square bounds for the mixed differences have total coefficient $\sum_a\eta_a/F_J$ on $r_i^2/d_i(J)$, in addition to $1/F_J$ from $R_v,T_v$. They sum to one. Thus the bound before moving intervals to the origin retains
\[
 \sum_J|J| F_J Q_v[T_v],\qquad
 T_v:=Y_v-F_J^{-1}\sum_{i\in S_J}z_i(v)r_i S_i/d_i(J),
\]
with $S_i$ the unit shorts. All lifts still equal one on the bands.

Fix a group zero row $i$ and band $k$. Put $l:=\max(e+1,i-n_k)$. Within each interval the group zero degrees form a prefix, so $\mathcal A_i\subseteq\mathcal A_l$. For $J\in\mathcal A_l$, every column outside $A_0$ satisfies $(l+j)h\le C_{0s}$, writing $C_{0s}$ for the row zero entry of $C$. This row agrees with row zero of the original matrix $C_0$. Hence $(i+j)h\le C_{0s}+n_kh$ and Lemma~\ref{lem:semivar_pair} gives $B_k(S_i,Y_v)=B_k(S_i,Y)=:u_{ik}$. Bessel on the band supplies at least
\[
 \sum_{J\in\mathcal A_l}\frac{|J|F_J}{\mu_k}
 (u_{ik}-\mu_k r_i z_i(v)\mathbf1_{J\in\mathcal A_i}/(F_J d_i(J)))^2
 \ \ge\ \mu_k r_i^2[V_i-(U_i-H_i)^2/X_l],
\]
where the inequality minimizes the quadratic in $u_{ik}$. The minimum is nonnegative. These projections add over rows and disjoint bands. Finally $m_{i0}\ge d_{i0}$, so this extra payment survives both summation by parts and the interval rearrangement of Lemma~\ref{lem:residue_prices}.
\end{proof}

\begin{lemma}[Refitted mass]\label{lem:residue_mass}
Definition~\ref{def:residue_radial} gives $I>1$, $m_*>.73448679526031071$ and
\[
 1.02563314160039855<G<1.02563314160039856.
\]
\end{lemma}
\begin{proof}
Apply the finite products and erasures of Lemma~\ref{lem:response_mass}. The largest absolute radial integer is $44777000$, so the heights remain below $4478$ in magnitude, including slope rounding. The computed absolute sums per grade over the $26$ weight choices are below $1.025$. The same $10^{-42}$ enclosure applies since the computed $I$ is within $10^{-17}$ of $1.00120702201290123$. The normalized grade sums before shortening, each within $10^{-17}$, are
\[
 1.02083353850912945,\qquad .00449884644360088,\qquad .00030075664766820.
\]
Sum the ordinary endpoints through $5645$ and $8192$ as in that lemma. For the marked masses use the exponential and count evaluations in Lemma~\ref{lem:response_payment}, including the exponent cutoff $39$ in both minima. At each degree the nine increments are nonnegative. Their sums rounded down in units $10^{-12}$ are
\[
\begin{array}{r|rrrrr}
 r&0&1&2&3&4\\
 &285531013299&3525571709&1138869884&550196434&47408550\\ \hline
 r&5&6&7&8\\
 &1864472&306204988&45196755&20246
\end{array}
\]
\end{proof}

\begin{definition}[Candidate offsets for three corrections]\label{def:residue_menu}
Keep the subdivision and $n$ range of Definition~\ref{def:response_menu}. Take $b$ in
\[
 \{0,6,21,43,61,82,101,120,142,163,182,201,220,232,239,260,298,507\}.
\]
Use the offsets $(0,b,b,\max(b,c),\max(b,d),\max(b,f),\max(b,g),\max(b,g))$, with the clipping of Definition~\ref{def:response_ends}.
\end{definition}

\begin{definition}[Choices of four offsets]\label{def:residue_four}
Take $(c,d,f,g)$ in row order, with $b$ the outer index in increasing order. Number the distinct offset vectors by first occurrence.
\[
\begin{array}{cc}
 (61,180,180,249)&(118,180,180,249)\\
 (179,179,179,249)&(180,180,180,180)\\
 (227,227,227,249)&(239,239,239,239)\\
 (227,227,249,249)&(249,249,249,249)
\end{array}
\]
\end{definition}

\begin{lemma}[Payment before the complementary square]\label{lem:residue_base}
The right side in Lemma~\ref{lem:residue_prices} exceeds $.99837680021496594$ for the following finite selection.
\end{lemma}
\begin{proof}
For each of the $1192$ intervals test the $107$ distinct offset vectors at each of $1523$ degrees. Apply the column rule of Lemma~\ref{lem:response_payment} to $T_0,\ldots,T_3$, with the three new indices $14664,14658,14603$ in the order of Definition~\ref{def:residue_mixed}. Round each short summand down and each exterior summand up to units of $10^{-33}$. For integer totals $x_a$ of $X_a$, put $s_0:=\max(1,\lceil\sqrt{x_0}\rceil)$ and
\[
 s_a:=\max(\lceil s_{a-1}/h_a\rceil,\lceil\sqrt{x_a}\rceil),\qquad
 (h_1,h_2,h_3):=(4000,2,100).
\]
Subtract $(\sum_a s_a)^2$ in the same units, since $x_a/s_a\le s_a$. Maximize this difference separately on each interval, resolving ties by the largest vector number and then the largest $n$. Multiply by the exact interval lengths. The sums over consecutive blocks starting at $-48$, rounded down separately in units $10^{-17}$ through the indicated indices, are
\[
\begin{array}{r|rr|r}
 -21&2266482143437368&-1&13852745237676512\\
 9&6755038670736426&19&2578910503449528\\
 29&708339890082155&39&174386937938426\\
 49&40949884960010&59&9399236544895\\
 79&2617543943434&100&130446696769
\end{array}
\]
Their sum is $.26389000495465523$. Add $m_*$ from Lemma~\ref{lem:residue_mass}.
\end{proof}

\begin{lemma}[Full payment on the refitted trial]\label{lem:residue_ratio}
For Definition~\ref{def:residue_radial},
\[
 P>.99852913708933891,\qquad L/B<1.057381296979.
\]
\end{lemma}
\begin{proof}
Use the choices of Lemma~\ref{lem:residue_base} in Lemma~\ref{lem:residue_variance}. For each $J$ round $|J|F_J$ and $|J|/F_J$ down to multiples of $10^{-26}$ before computing $X_i,V_i$, respectively. Compute $H_i,U_i$ exactly. All required $X_i$ stay positive. For $t_k:=g_k+1/2000$ use $\mu_k\ge1/(2000t_k(1-t_k))$ by monotonicity of the density. Multiply each bracket of Definition~\ref{def:residue_band} by this lower bound, round down at $27$ decimal places and clip below at zero. Add over $k$, multiply by $d_{i0}/(1+U_i)^2$ and round down at $21$ places. This gives lower endpoints since $V_i$ and $X_l$ both enter increasingly and the true bracket is nonnegative.

Over the consecutive degree ranges starting at $5646$ and ending at the indicated degrees, the resulting subtotals shortened downwards to $17$ places are, in integer units,
\[
\begin{array}{r|rrr}
 &6299&6499&6699\\
 &783420342&17174929095&288557857174\\ \hline
 &6899&7099&7168\\
 &5099372845658&8370491971139&1457306413888
\end{array}
\]
Adding before shortening gives at least $.00015233687437297$. This proves the prime bound. Now $B=G-1>.02563314160039855$ and $L=G-P<.02710400451105965$ by Lemmas~\ref{lem:twelve_ratio} and~\ref{lem:residue_mass}. The excess of the scaled budget floor is $1612854231098045/10^{29}$.
\end{proof}

\begin{definition}[Relaxation including the band variance]\label{def:residue_relax}
Use the degree masses $m_i$, cutoff bound $n$, $a_i^*,b_j^*$ and charge fraction $\alpha$ in Lemma~\ref{lem:four_ceiling}. Allow the full reward $U_i/(1+U_i)$ on each short restriction, using its actual selected sum as in Definition~\ref{def:residue_sum}. Add the band payments of Definition~\ref{def:residue_band} on group zero. Use true masses and keep at least $\alpha X_0$ of Definition~\ref{def:residue_cost} on each interval. Denote the resulting numerical score by $R$.
\end{definition}

\begin{lemma}[Paired upper bound including the band variance]\label{lem:residue_upper}
Put $c_i:=.187(1-a_i^*)^2/a_i^*$, $D_i:=\alpha a_i^*m_{n+1-i}/b_{n+1-i}^*$. For every radial choice in Definition~\ref{def:residue_relax},
\[
 G-R\ge\sum_{j>7168}m_j+
 \sum_{i=n-N+1}^{7168}\inf_{0<t\le1}
 [m_i((1-c_i)t+c_i t^2)+D_i(1/t-1)].
\]
\end{lemma}
\begin{proof}
The left endpoint sum $\sum_{k=0}^{92}1/(2000g_k(1-g_k))$ is below $.187$ and bounds the total band density from above. Since $F_J\ge1$ and $z_i(v)\le1-a_i^*$, each summand of $V_i$ is at most $(1-a_i^*)^2/a_i^*$ times the corresponding summand of $U_i$. Drop the subtracted squares in $b_i$. With $t:=1/(1+U_i)$ the total reward per unit mass is at most
\[
 1-t+c_i t(1-t).
\]
This decreases in $t$ since $c_i<.056$. Below the paired range grant full mass, which also dominates this reward there by $z_i(v)\le.4149$.

Write $H$ for the total length selecting any restriction of degree $i$. Each restriction satisfies $U_i\le H/a_i^*$. Use the common $t:=1/(1+H/a_i^*)$. All groups at degree $j:=n+1-i$ belong to the ordinary charge whenever any row of degree $i$ is selected. Their cost is at least $\alpha Hm_j/b_j^*=D_i(1/t-1)$. The charged degrees are distinct and exterior. Summing and relaxing each $t$ separately proves the inequality.
\end{proof}

\begin{lemma}[Limits of the refitted comparison]\label{lem:residue_limits}
For Definition~\ref{def:residue_radial}, $R<.998985857$ at $(n,\alpha)=(14664,1)$. To obtain $(G-R)/B$ below $1.03,1.02,1.01,1$ respectively, one needs at least the indices
\[
 14668,\quad14672,\quad14676,\quad14680
\]
at full charge, or $\alpha$ strictly below $.9548,.9094,.8660,.8243$ respectively at index $14664$.
\end{lemma}
\begin{proof}
Use the three lower ordinary endpoints of Lemma~\ref{lem:residue_mass} in units $10^{-42}$, adding them at degree $i$ to obtain $v_i$. Both coefficients in each infimum are nonnegative, so use $A:=v_i$ and $D:=\lfloor\alpha a_i^*v_{n+1-i}/b_{n+1-i}^*\rfloor$. Let $y$ be the largest multiple of $10^{-7}$ in $[0,1]$ satisfying
\[
 A y^2(1-c_i+2c_i y)\le D.
\]
Put $W:=\lfloor A(1-c_i+2c_i y)\rfloor$. A lower integer for the infimum is
\[
 \max(0,\Phi_0(W,D)-\lceil A c_i y^2\rceil),\qquad
 \Phi_0(W,D):=
 \begin{cases}W&D\ge W,\\2\lfloor\sqrt{WD}\rfloor-D&D<W.\end{cases}
\]
Indeed $t^2\ge2yt-y^2$, and minimizing $Wt+D/t-D$ gives the two cases, including the limit at zero.

The exterior sum exceeds $.01165707510735769$. For each $(n,\alpha)$ the sums of the lower integers from $n-N+1$ through successive final degrees, rounded down separately after rescaling to $10^{-14}$, are
\[
\begin{array}{rr|rrrr}
 n&\alpha&6599&6799&6999&7168\\ \hline
14664&1&1488611067&89769399256&617870946140&789892084401\\
14667&1&1406105597&85295229668&606754354761&785336122560\\
14671&1&1301950305&79576796739&591978124574&779156577198\\
14675&1&1204015502&74135868003&577260108041&772857813808\\
14679&1&1111820771&68966885253&562606690424&766440682859\\
14664&.9548&1454588273&87755362048&605562096000&779770457501\\
14664&.9094&1419593690&85681958166&592813111065&768972135598\\
14664&.8660&1385313877&83649094859&580237459397&758013316527\\
14664&.8243&1351557420&81645518205&567769603565&746853311326
\end{array}
\]
Use $B<.02563314160039856$ and $R=1+B-(G-R)$. Each index tested is an upper bound on all first cutoffs, and retaining a larger charge only decreases the score. These are necessary conditions for this comparison.
\end{proof}

\begin{lemma}[Incidence and sixth moment constraints]\label{lem:residue_arithmetic}
The simultaneous exponent tests of Lemmas~\ref{lem:third_bilinear_range} and~\ref{lem:third_sixth_moment_dense_complement} at endpoint $q$ with $\omega\ge(q-.5)/2$, $c>a$ and gap $\delta$ require
\[
 61140q<32399-34744\delta.
\]
Thus at $\delta\ge.00006$ the largest possible index is at most $14664$.
\end{lemma}
\begin{proof}
The incidence requirement is $a>.3+8\omega+3.2\delta$. In the sixth moment test take $t:=(3c-1)/2$ and the branch $z=0$. For a divisor exponent $s$, one equal-row power and one power from the term with six labels, multiplied by twelve, are
\[
 A:=11q-7+2s+5t,\qquad
 D:=37q/3-20/3-5s/3+92t/21+\delta/3.
\]
These follow by inserting $u=q-s$, $l=q-2s$, $k=1-q-s-t$ in $2t-k-2l$ and $2t-u/3+(\delta-6t/7)/3+(s-2k)/3$ respectively, with the common outer power of Lemma~\ref{lem:third_sixth_moment_dense_complement}. The tests require
\[
 129q-75+359t/7+2\delta=5A+6D<0,
\]
where the equality cancels $s$ and the inequality uses both strict savings. Since $t>6q-3.05+4.8\delta$, substitution gives the assertion.

For $q=14680h=.5304296875$ and $\delta\ge.00006$, incidence requires $a>.42191075$, whereas the two moment powers require $c<.418795083$. Thus the two endpoints differ by more than $.003115667$. With the incidence test unchanged, $\max(A,D)/12\ge(5A+6D)/132>.0018157864$. Even if $\delta=0$, the index bound is $14665$. This calculation concerns the stated sufficient tests for distribution.
\end{proof}

\begin{lemma}[Stability under radial changes]\label{lem:residue_stability}
With $n=14664$ and $\alpha=1$ in Definition~\ref{def:residue_relax}, every profile at ordinary norm distance at most $.000079$ from Definition~\ref{def:residue_radial}, after normalizing both to $I=1$, satisfies $R<1$.
\end{lemma}
\begin{proof}
Let $W$ denote $G$ minus the right side of Lemma~\ref{lem:residue_upper}. The proof of Lemma~\ref{lem:residue_limits} bounds $W$ itself by $.998985857$ on the reference profile. For a paired term write $x:=\sqrt{m_i}$, $y:=\sqrt{D_i}$ and $c:=c_i$. Its contribution to $W$ is the square of the nonnegative function $f$ defined by
\[
 f(x,y)^2:=\sup_{0<t\le1} [x^2(1-t)(1+ct)-y^2(1/t-1)].
\]
At a positive interior maximum, $y^2=x^2t^2(1-c+2ct)$ and $f=x(1-t)\sqrt{1+2ct}$. Differentiating the optimized expression gives
\[
 \partial_x f=(1+ct)/\sqrt{1+2ct},\qquad
 \partial_y f=-\sqrt{(1-c+2ct)/(1+2ct)}.
\]
The maximum vanishes for $y^2\ge x^2(1+c)$, and $f(x,0)=x$. Continuity across these boundaries and $0\le c<.056$ give squared derivative bounds $1.004,1$. Direct substitution gives $a_i^*/b_{n+1-i}^*<2.65$ throughout the paired range. In variables $\sqrt{m_i},\sqrt{m_{n+1-i}}$ the Lipschitz constant is therefore below $1.92$.

The paired indices are disjoint and the earlier terms use $\sqrt{m_i}$ directly. The reverse triangle inequality gives the same Lipschitz constant for $\sqrt W$ in the vector of square roots of degree masses. Erasure integrates a slot of total measure at most one. By Cauchy--Schwarz and Definition~\ref{def:angular_face_masses}, the distance between these vectors is at most $\sqrt{37s}$ times the ordinary norm distance, since restriction to disjoint degrees adds squared norms. Hence
\[
 \sqrt W<\sqrt{.998985857}+1.92\sqrt{37(.296)}(.000079)<1.
\]
\end{proof}

\begin{lemma}[Concentration of ordinary charges]\label{lem:residue_columns}
For the selections of Lemma~\ref{lem:residue_base}, the group zero columns $7500\le j\le7899$ account for more than $.7685$ of the ordinary charge $\sum_J |J|X_0$. The total rounded charge minus this full ordinary charge is less than $.000123204$.
\end{lemma}
\begin{proof}
Use the same column thresholds and lengths. For each retained exterior column sum its rounded ordinary cost over the intervals on which it is in $A_0$, weighting by interval length. On group zero, over consecutive blocks of $100$ degrees starting at $7500$, the subtotals rounded down to units $10^{-17}$ are
\[
 87458831668684,\qquad134208320584790,\qquad
 118470973454760,\qquad64562793477795.
\]
Adding before rounding gives $.00404700919186030$ to $17$ places downwards. The corresponding sums for all ordinary columns and for $10^{-33}(\sum_a s_a)^2$ over the same intervals are $.00526576720625458$ and $.00538897083638390$, respectively, to the same precision. Rounding individual ordinary summands up costs less than $9N p_{100}10^{-33}<10^{-21}$. Subtract this allowance from each lower sum and add $10^{-17}$ to each upper sum. Division and subtraction prove the claims.
\end{proof}

\clearpage
\begin{table}[p]
\centering

\caption{Radial integers $v'_{lru}$ for grade $l=0$ and products $0\le r\le 5$.}
\label{tab:residue_grade_zero_products_zero_to_five}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v'_{lru}$ for grade $l=0$ and products $6\le r\le 11$.}
\label{tab:residue_grade_zero_products_six_to_eleven}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v'_{lru}$ for grade $l=0$ and products $12\le r\le 17$.}
\label{tab:residue_grade_zero_products_twelve_to_seventeen}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v'_{lru}$ for grade $l=0$ and products $18\le r\le 23$.}
\label{tab:residue_grade_zero_products_eighteen_to_twenty_three}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v'_{lru}$ for grade $l=0$ and products $24\le r\le 29$.}
\label{tab:residue_grade_zero_products_twenty_four_to_twenty_nine}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v'_{lru}$ for grade $l=0$ and products $30\le r\le 35$.}
\label{tab:residue_grade_zero_products_thirty_to_thirty_five}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v'_{lru}$ for grade $l=1$ and products $0\le r\le 5$.}
\label{tab:residue_grade_one_products_zero_to_five}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v'_{lru}$ for grade $l=1$ and products $6\le r\le 11$.}
\label{tab:residue_grade_one_products_six_to_eleven}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v'_{lru}$ for grade $l=1$ and products $12\le r\le 17$.}
\label{tab:residue_grade_one_products_twelve_to_seventeen}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v'_{lru}$ for grade $l=1$ and products $18\le r\le 23$.}
\label{tab:residue_grade_one_products_eighteen_to_twenty_three}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v'_{lru}$ for grade $l=1$ and products $24\le r\le 29$.}
\label{tab:residue_grade_one_products_twenty_four_to_twenty_nine}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v'_{lru}$ for grade $l=1$ and products $30\le r\le 35$.}
\label{tab:residue_grade_one_products_thirty_to_thirty_five}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v'_{lru}$ for grade $l=2$ and products $0\le r\le 5$.}
\label{tab:residue_grade_two_products_zero_to_five}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v'_{lru}$ for grade $l=2$ and products $6\le r\le 11$.}
\label{tab:residue_grade_two_products_six_to_eleven}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v'_{lru}$ for grade $l=2$ and products $12\le r\le 17$.}
\label{tab:residue_grade_two_products_twelve_to_seventeen}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v'_{lru}$ for grade $l=2$ and products $18\le r\le 23$.}
\label{tab:residue_grade_two_products_eighteen_to_twenty_three}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v'_{lru}$ for grade $l=2$ and products $24\le r\le 29$.}
\label{tab:residue_grade_two_products_twenty_four_to_twenty_nine}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v'_{lru}$ for grade $l=2$ and products $30\le r\le 35$.}
\label{tab:residue_grade_two_products_thirty_to_thirty_five}
\end{table}
\clearpage

\begin{definition}[Signed exterior sum]\label{def:main_debit}
Keep the choices of Lemma~\ref{lem:residue_base}. Take $\mathcal W:=\{(j,s):7500\le j\le7899,\ 0\le s\le6\}$, $W_J:=\sum_{(j,s)\in A_0\cap\mathcal W}Y_{js}$ and $r_i:=\sqrt{m_i}/(1+U_i)$ on the short restrictions. Use the prime form $p$ on any common limiting subsequence at the lower prime score, with zero for null rows. Put
\[
 S:=\sum_J |J|\sum_{i\in S_J}r_i p(S_i,W_J)/d_i(J).
\]
\end{definition}

\begin{lemma}[Partial removal of the main columns]\label{lem:main_debit}
For every $0\le t\le3/4$, with $P_0:=.99852913708933891$ and $C_*:=.00502259617229204$,
\[
 P>P_0+(2t-t^2)C_*+2tS .
\]
\end{lemma}
\begin{proof}
In the projection proof of Lemma~\ref{lem:residue_variance} write $Y_v=(Y_v-tW_J)+tW_J$ on $J$. Keep the mixed term for $tW_J$ exactly. Use $Y_v-tW_J$ in both squares $R_v,T_v$. The first ordinary cost is now the original one with its terms on $\mathcal W$ multiplied by $(1-t)^2$, by the ordinary diagonal identity. The other three costs are unchanged. The mixed terms kept outside the squares total $2tS$.

The band payment is unchanged. In fact for $J\in\mathcal A_l$ of Lemma~\ref{lem:residue_variance}, all omitted columns pair to zero on the band. Thus the new constant in the square for row $i$ and band $k$ is
\[
 B_k(S_i,Y-t\sum_{(j,s)\in\mathcal W}Y_{js}).
\]
Minimization over this constant gives the same lower bound.

For the mass substitution, whenever $A_0\cap\mathcal W$ is nonempty, $s_0\le312s_1$. This follows by testing the integer pair $s_0,s_1$ in the selections of Lemma~\ref{lem:residue_base}, retaining an interval exactly when the minimum first charged degree through group $6$ is at most $7899$. For a reduced ordinary term,
\[
 312K_0(1.01)/.5851<1/8<(1-t)^2/z_{js}(v).
\]
Within the ordinary cost the affected groups form an initial segment at each affected degree. Therefore the charge still increases weakly in the group index, including the transition from the signal costs. The replacement by increments of Lemma~\ref{lem:residue_prices} remains valid.

The saving in the ordinary charge after this replacement is $(2t-t^2)$ times
\[
 \sum_J |J|F_J\sum_{(j,s)\in A_0\cap\mathcal W} d_{js}/z_{js}(v).
\]
Round each inner summand down to units of $10^{-30}$, sum, multiply by $|J|F_J$ and round down again. The sum in integer units is $5022596172292048386761242364$. Subtracting the original upper costs as in Lemma~\ref{lem:residue_base} and adding the band credit as in Lemma~\ref{lem:residue_ratio} proves the claim.
\end{proof}

\begin{lemma}[An unconditional estimate on the signed sum]\label{lem:main_debit_norm}
On every subsequence in Definition~\ref{def:main_debit}, $|S|<.00512380924664133$.
\end{lemma}
\begin{proof}
Omit intervals with $A_0\cap\mathcal W$ empty. For a row $i$ of $S_J$ put $a_i:=1/(d_i(J)(1+U_i)^2)$. Replace $a_i$ by zero if the degree is at most $6528$ in group zero or $6445$ in the other groups. Indeed the minimum prime index against groups $0$ through $6$ is $14427$ or $14344$, respectively, and $j\le7899$. The mixed prime pairing vanishes there by Lemma~\ref{lem:twelve_pair}. Put $a_i:=0$ also off $S_J$. Then
\[
 |S|\le\sum_J |J|
 \sqrt{(\sum_i a_i m_i)(\sum_{(j,s)\in A_0\cap\mathcal W}m_{js}/z_{js}(v))},
\]
where the bound follows by weighted Cauchy--Schwarz and the ordinary projection inequality in the proof of Lemma~\ref{lem:four_response} on $W_J$.

For the first factor round each $a_i$ up at $30$ places, and at fixed degree replace the coefficients through group $8$ by their successive maxima. Use the upper total ordinary mass in every degree and the same lower cumulative bounds through group $7$ as in Lemma~\ref{lem:residue_mass}. Summation by parts bounds the factor above since the new coefficients are nondecreasing. Round this upper sum up at $30$ places.

For the second factor include groups $7,8$ in the same band whenever in $A_0$. The coefficients are now nondecreasing so use the same endpoints. Round each increment divided by its level down at $30$ places, sum and add $9N$ units of the last place. For integer upper factors $b,c$ count $\lceil\sqrt{bc}\rceil$ units before multiplying by $|J|$. The sum over intervals, with lengths expressed in units of $10^{-16}$, is
\[
 51238092466413204251854517228857362824000000
\]
in units of $10^{-46}$. This gives the stated bound.
\end{proof}

\begin{lemma}[Four signed margins]\label{lem:main_debit_margins}
For $\beta$ equal to $.03$, $.02$, $.01$, $0$ take $1000t$ equal to $374$, $437$, $492$, $541$ and $10^9u$ equal to $3145043$, $2828820$, $2552757$, $2304591$, respectively. Then
\[
 (1+\beta)B-L>2t(S+u)+10^{-10}.
\]
\end{lemma}
\begin{proof}
Since $B-L=P-1$, Lemmas~\ref{lem:residue_mass} and~\ref{lem:main_debit} give the lower bound $2t(S+u)$ plus
\[
 P_0-1+.02563314160039855\beta+(2t-t^2)C_*-2tu.
\]
Multiplication by $10^{23}$ gives respectively $44802979103296$, $12750368537324$, $53102856248944$ and $21545629072076$, each above $10^{13}$.
\end{proof}

\begin{lemma}[The diagonal term in the sixth moment]\label{lem:main_debit_diagonal}
Even omitting the oscillatory term with six labels, the remaining exponent tests of Lemma~\ref{lem:residue_arithmetic} require $227q<120.3-124.8\delta$. The index is at most $14666$ for any nonnegative $\delta$.
\end{lemma}
\begin{proof}
Retain the equal-row power $A$ in the proof of Lemma~\ref{lem:residue_arithmetic}. With $z=0$ and $j=t$ the branch $j+(s-2k)/3$ of Lemma~\ref{lem:third_sixth_moment_dense_complement} gives the power
\[
 D_0:=38q/3-20/3-2s+11t/3
\]
after multiplication by twelve. Then $3(A+D_0)=71q-41+26t<0$ by the two strict tests. Substituting $t>6q-3.05+4.8\delta$ gives the bound. In particular $120.3/227<14667h$.
\end{proof}

\begin{definition}[Separate exterior intervals]\label{def:separate_debits}
Use Definition~\ref{def:main_debit}. For $a=0,1,2,3$ restrict $\mathcal W$ to degrees $7500+100a\le j<7600+100a$, writing $S_a$ for its signed sum. In this order put
\[
 \begin{aligned}
 10^{20}(C_0',C_1')&:=(103705128908356578,163633180441149308),\\
 10^{20}(C_2',C_3')&:=(149694225981764209,85227081897934742).
 \end{aligned}
\]
\end{definition}

\begin{lemma}[Independent removal in four intervals]\label{lem:separate_debits}
With $P_0$ from Lemma~\ref{lem:main_debit},
\[
 P>P_0+\sum_{a=0}^3\max_{0\le t\le3/4}
 [(2t-t^2)C_a'+2tS_a].
\]
The maximizing arguments are $\min(3/4,\max(0,1+S_a/C_a'))$.
\end{lemma}
\begin{proof}
Write $W_{a,J}$ for the four disjoint parts of $W_J$. For arbitrary $t_a\in[0,3/4]$ replace $Y_v$ inside both squares in Lemma~\ref{lem:main_debit} by $Y_v-\sum_a t_a W_{a,J}$. Ordinary orthogonality eliminates all cross terms between the four parts. Each affected degree has only one multiplier, so the same group ordering and the bound $s_0\le312s_1$ suffice. Each $t_a$ is fixed as $J$ varies. The band projection still minimizes over a constant, obtained by subtracting the four weighted full column sums from $Y$ before pairing. Thus the variance payment is unchanged. The remaining mixed terms sum to $2\sum_a t_a S_a$.

Use the two downward roundings of Lemma~\ref{lem:main_debit} separately in each degree interval. In units $10^{-30}$ the four lower integers are
\[
\begin{array}{r}
 1037051289083565785053476049\\
 1636331804411493081581300702\\
 1496942259817642092610043361\\
 852270818979347427516421640
\end{array}
\]
Division by $10^{10}$ and truncation give the integers in Definition~\ref{def:separate_debits}. Each saving is therefore at least $(2t_a-t_a^2)C_a'$. Completing each scalar square separately proves the claim.
\end{proof}

\subsection{Incidence estimates on additional semiprime intervals}

\begin{definition}[A partition of the smaller prime]\label{def:incidence_bands}
Use $C$ of Definition~\ref{def:residue_mixed} and $h:=.296/8192$. For $840\le k\le999$ define $g_k:=k/2000$ and use the form $B_k$ and density $\mu_k$ of Definition~\ref{def:semivar_bands} at this endpoint. For $k\ge928$ use the index $n_{k-907}$ of Definition~\ref{def:semivar_cuts} as $N_k$. For $840\le k\le927$ define
\[
 N_k:=\lfloor h^{-1}\min\{(g_k+1.69975)/4-.529852,\ .00075+(g_k-.420)/7,\ .006\}\rfloor .
\]
Define $T_{ks}:=C_{0s}+N_kh$ for $0\le s\le8$.
\end{definition}

\begin{lemma}[Mixed vanishing on the enlarged partition]\label{lem:incidence_bands}
For the trial of Definition~\ref{def:residue_radial}, the unit shorts have Gram matrix $\mu_k I$ in $B_k$. A group zero short $S_i$ and an exterior piece $Y_{js}$ in group $s$ satisfy $B_k(S_i,Y_{js})=0$ if $(i+j)h\le T_{ks}$.
\end{lemma}
\begin{proof}
The prime factors exceed all retained primes and their smaller member is uniquely determined. Lemma~\ref{lem:semivar_pair} gives the conclusions for $k\ge928$, since the radial change affects only the amplitudes. For the other bands write $g:=g_k$, $T:=T_{ks}$. Use the ordered prime boxes of Lemmas~\ref{lem:pre_prime_interval_factor} and~\ref{lem:pre_ordered} with the boundary subdivision of Lemma~\ref{lem:third_convolution_power_distribution}. This gives the density $\mu_k$ and the short factor condition on each box. The short comparisons of Lemma~\ref{lem:twelve_pair} apply with $\sigma=.08001$, since $g\ge .42$. The classical part of Lemma~\ref{lem:pre_bilinear} also covers mixed entries through $\lambda$.

For larger moduli use the averaging proof of Lemma~\ref{lem:enlarged_mean}. Indeed $2\le N_k\le166$ and $T-\lambda<.036$, so $720$ auxiliary primes suffice. All are coprime to both factors. For the enlarged modulus $Q$ write $\ell:=\log_x Q$, $|\ell-T|<2\cdot10^{-9}$. Define $\omega:=(T-.5)/2+10^{-7}$. The smaller prime has scale exponent $\gamma$ with
\[
 g-10^{-9}\le\gamma\le g+.0005+10^{-9}.
\]
For $s=7,8$ the orders and gaps $(r,d)$ are respectively $(2,.000191)$ and $(1,.000061)$ as in Lemma~\ref{lem:semivar_pair}. Indeed the added primes restore the lower mass through $A$ as in Lemma~\ref{lem:enlarged_pairings}, while the upper mass including the pivot plus $r$ times its exponent is at most $.5212,.5121$ above $A$, respectively. With $\sigma:=.50001-g$, substitution of $N_kh\le\min\{.00075+(g-.420)/7,.006\}$ gives
\[
\begin{array}{c|cc}
 s&68\omega+14d&\text{second test}\\\hline
 7&<.998&56\omega+16d+4\sigma<.996\\
 8&<.828&54\omega+15d+5\sigma<.916 .
\end{array}
\]
Thus Lemma~\ref{lem:pre_bilinear} applies with a fixed level retreat.

For $s\le6$ use the retained product $Q_0$ of Lemma~\ref{lem:third_bilinear_range}. The prefix argument is unchanged, since the loss at a pivot is at most $T-\log_x q+o(1)$ before adjoining the auxiliary primes to $q$. Above $A$ the upper tests on $\mathsf D\mathsf D,\mathsf DM_j$ and $\mathsf DY$ are bounded by $.5246,.5246,.5266$, respectively, retaining primes through $.054$ in the last case. Hence $Q_0$ has order three at gap $.0000604$ by Lemma~\ref{lem:pre_dense}. Write $Q=Q_0D_0E_0$ with exponents $D',E'$ of the last two factors as in Lemma~\ref{lem:twelve_inc}. We have $D'\le.300$, $E'\le.0985$, $D'+E'\le.3646$.

Take $d:=.000061$. Since $4T\le g+1.69975$, $T\le.535851$ and $\gamma\le.464000001$,
\[
 \max\{12\omega+6d,16\omega+7d,.3+8\omega+3.2d\}<\gamma-.00005,
 \qquad 2\gamma+4\omega+2d<.9999 .
\]
For sufficiently small $0<\epsilon<10^{-8}$ choose $r'\mid Q_0$ with both parts singly dense at target $\gamma-3\epsilon-D'-E'$. This is interior by $\gamma-3\epsilon-D'-E'>.055$ and $\ell-\gamma>.065$. Define $r:=D_0E_0r'$ and $\beta:=\log_x r$. For divisors of $Q/r$ and divisors $D_0w$ of $r$ with $w\mid r'$ use upper targets
\[
 U:=1-\gamma-6\epsilon-\ell>.00014,\qquad V:=2\beta+2-\gamma-4\ell-52\epsilon>.30012 .
\]
Indeed $V>\gamma+2-4\ell-2d-58\epsilon$, $\ell-\beta-U>2\ell-1$ and $\log_x r'-(V-D')>4\ell-2-E'>0$. Aiming $\epsilon/10$ below all three upper targets leaves the gaps strictly below $d$. These are the witnesses of Definition~\ref{def:pre_incidence_windows}. Lemma~\ref{lem:pre_incidence_windows} gives the required weighted discrepancy estimate. Averaging back and using Lemma~\ref{lem:pre_ordered} proves the result, since the two retained supports in each mixed entry are disjoint.
\end{proof}

\begin{definition}[Variance before optimizing the short coefficient]\label{def:incidence_variance}
Use $H_i,U_i,V_i$ of Definition~\ref{def:residue_sum} and $X_i$ of Definition~\ref{def:residue_band}. On group zero rows with $H_i>0$ define
\[
 G_i':=\sum_{k=840}^{999}\mu_k(V_i-(U_i-H_i)^2/X_{\max(e+1,i-N_k)}),\qquad
 b_i':=\frac{U_iG_i'}{(1+U_i)(U_i(1+U_i)-G_i')} .
\]
Define both quantities to be zero on the other rows.
\end{definition}

\begin{lemma}[Short coefficients after the band projection]\label{lem:incidence_variance}
The lower bound of Lemma~\ref{lem:residue_prices} increases by $\sum_{i=e+1}^{7168}b_i'd_{i0}$.
\end{lemma}
\begin{proof}
Use the limiting forms in Lemma~\ref{lem:residue_variance}. Every lift equals one on each of the disjoint bands, since $.4149<.420$. For each short row, including its group, choose a real number $r_i$ and define $a_i:=\sqrt{m_i}-U_i r_i$. With $Y$ the full exterior sum, the short Gram identity gives
\[
 P=m_*+p[Y+\sum_i a_i S_i]+\sum_i(m_i-a_i^2)+2\sum_i U_i r_i p(S_i,Y).
\]
On each interval use $r_i$ in both squares $R_v,T_v$ of Lemma~\ref{lem:semivar_gain}. These identities hold for arbitrary coefficients by expansion. The four parts of the mixed estimate together subtract $U_i r_i^2$ and the same exterior charges as in Lemma~\ref{lem:residue_prices}. For group zero apply Lemma~\ref{lem:incidence_bands} on the intervals selecting $l:=\max(e+1,i-N_k)$. The prefix argument of Lemma~\ref{lem:residue_variance} makes $B_k(S_i,Y_v)$ constant there. Its weighted square therefore contributes at least $\mu_k r_i^2(V_i-(U_i-H_i)^2/X_l)$, with a nonnegative bracket. The remaining prime squares are nonnegative.

The density sum is at most $\sum_{k=840}^{999}2000/(k(2000-k))<.323$. Since $F_J\ge1$ and $z_i(v)\le.4149$, we have $0\le G_i'\le .323(.4149)^2 U_i/.5851<.096U_i$. For $U_i>0$ the reward before replacing the true mass is thus maximized at
\[
 r_i:=\frac{U_i\sqrt{m_i}}{U_i(1+U_i)-G_i'},\qquad
 m_i-a_i^2-(U_i-G_i')r_i^2=m_i(\frac{U_i}{1+U_i}+b_i').
\]
For $U_i=0$ take $r_i=0$. Use $m_{i0}\ge d_{i0}$ on the added nonnegative part, and the original summation by parts and interval rearrangement on all remaining terms.
\end{proof}

\begin{lemma}[Upper bound with optimized short coefficients]\label{lem:incidence_ceiling}
In Definition~\ref{def:residue_relax} replace the band payments by those of Definition~\ref{def:incidence_variance}, writing $R'$ for the resulting score. Define
\[
 A_i:=a_i^*-.323(1-a_i^*)^2,\qquad D_i':=\alpha A_i m_{n+1-i}/b_{n+1-i}^*.
\]
For every radial choice,
\[
 G-R'\ge\sum_{j>7168}m_j+\sum_{i=n-N+1}^{7168}
 (m_i-(\sqrt{m_i}-\sqrt{D_i'})_+^2).
\]
For Definition~\ref{def:residue_radial} at $(n,\alpha)=(14664,1)$ this gives $R'<.999153984$ and $(G-R')/B>1.03300477$. At full charge, ratios below $1.02$ and $1$ require respectively $n\ge14670$ and $n\ge14677$. At $n=14664$ they require respectively $\alpha<.9387$ and $\alpha<.8507$.
\end{lemma}
\begin{proof}
For a degree $i$ let $H$ be the length of the union of intervals selecting any restriction there. For one such restriction write $U$ for its selected sum and $g$ for its $G_i'$. As in Lemma~\ref{lem:residue_upper},
\[
 U\le H/a_i^*,\qquad 0\le g\le.323(1-a_i^*)^2 U/a_i^* .
\]
Thus for $U>0$ the optimized reward per unit mass is $U^2/(U(1+U)-g)\le H/(H+A_i)$. The bound holds also at zero. The distinct exterior partners $j=n+1-i$ cost at least $\alpha Hm_j/b_j^*$. Maximizing the difference over $H\ge0$ gives $(\sqrt{m_i}-\sqrt{D_i'})_+^2$ as in Lemma~\ref{lem:four_ceiling}. Grant full mass to the earlier rows.

For the numerical bounds use $v_i$ and $\Phi_0$ from Lemma~\ref{lem:residue_limits}. The summands in the second sum are nondecreasing in both masses. In units of $10^{-42}$ sum $\Phi_0(v_i,\lfloor\alpha A_i v_{n+1-i}/b_{n+1-i}^*\rfloor)$ in successive blocks starting at $n-N+1$ and ending at the indicated degrees. Rounding each block down in units of $10^{-14}$ gives
\[
\begin{array}{rr|rrrr}
 n&\alpha&6599&6799&6999&7168\\\hline
 14664&1&1456761774&88113270070&609050253144&783587976532\\
 14669&1&1324266226&80880277017&590772882785&775917043732\\
 14676&1&1155190028&71473835447&565334148571&764872079700\\
 14664&.9387&1411417401&85419718564&592465748290&769614965677\\
 14664&.8507&1343648086&81388190152&567395019341&747483262105
\end{array}
\]
Add $.01165707510735769$ for the exterior and use $B<.02563314160039856$. Each tested $n$ bounds all smaller cutoffs as well, and each tested $\alpha$ bounds all larger ordinary charge fractions. The conclusions concern the comparison with the specified radial coefficients.
\end{proof}

\subsection{A joint projection on semiprimes and triples}

\begin{definition}[Triple marks]\label{def:prime_triple_marks}
Use Definition~\ref{def:incidence_bands} with $g=g_k$, $b=1/2000$. Let $C_k$ be the form in prime units on distinct prime triples of exponents $u<v<w$ with $u\ge a_*=.1706$ and $w\in[g,g+b)\cup[1-g-b,1-g)$. Lift both legs as in Definition~\ref{def:enlarged_levels}.
\end{definition}
\begin{definition}[Lower mass of a lifted triple]\label{def:lifted_triple_lower_mass}
For a group zero short level $z$ and $s\in\{g,1-g-b\}$ put $q_s=\min(s/2,\max(a_*,s-z))$ and set
\[
 M_k(z)=\sum_{s\in\{g,1-g-b\}}\frac{4b\big((q_s^3-a_*^3)/3+(s/2-q_s)(s-z)^2\big)}{z^2(s+b)^2(1-s)}.
\]
\end{definition}
\begin{lemma}[Lifted triples]\label{lem:lifted_prime_triples}
On unit shorts $C_k$ is diagonal, with group zero entry at least $M_k(z)$. Its mixed entries vanish in the ranges of Lemma~\ref{lem:incidence_bands}.
\end{lemma}
\begin{proof}
The factors exceed every retained prime. On the limiting simplex $u+v\ge.42>.4149$, $v\le.4094<.42\le w$, and $u\le.29$. Thus for primes $p,q,r$ in this order the lift of level $z$ is $1+\lambda_p^{x^z}+\lambda_q^{x^z}$. For $p\le Z=x^z$ the prime coefficient is
\[
 -\frac{p}{(p-1)G_Z}\sum_{m\le Z/p,\ (m,pW)=1}\frac{\mu^2(m)}{\varphi(m)} .
\]
Removing $(m,p)=1$ and replacing $p/(p-1)$ by one costs $O(1/p)$ by extracting $p$ from the omitted sum. With the divisor weights this costs $O(x^{1-a_*+o(1)})$ in the discrepancies and means by Lemma~\ref{lem:pre_progression_moment}. The resulting bounded monotone function of $p$ has bounded variation, including the cutoff. The same holds for $q$ and for products of a bounded number of these factors.

Group $r$ against $pq$. The smaller group exponent is between $g-10^{-9}$ and $\min(.5,g+b+10^{-9})$ after localization. The restrictions on $r$ are prime intervals. In the pair, fixing $p$ leaves intervals in $q$ with the preceding variation bound. Lemmas~\ref{lem:pre_prime_interval_factor} and~\ref{lem:pre_ordered} apply by partial summation. Use the product subdivision of Lemma~\ref{lem:third_convolution_power_distribution} and the estimates in Lemma~\ref{lem:incidence_bands}, using the balanced argument of Lemma~\ref{lem:semivar_pair} for $k\ge928$. The auxiliary primes are coprime to the detected triples. This proves the mixed vanishing and short diagonality as for $B_k$.

For the main term $G_{x^t}/G_{x^z}\to t/z$ for fixed $0<t\le z$. Monotonicity and subdivision give the limiting multiplier $1-(1-u/z)_+-(1-v/z)_+$. On group zero $z>.335$, so this is $\min(u,1-w-z)/z$. The diagonal is the integral of its square against $\d u\,\d w/(uvw)$. For each $s$ in Definition~\ref{def:lifted_triple_lower_mass} restrict to $s\le1-w\le s+b$ and $a_*\le u\le s/2$. Here $uv\le(s+b)^2/4$, $w\le1-s$ and $s>z$. Integrating $\min(u,s-z)^2$ gives the stated lower bound.
\end{proof}

\begin{definition}[Price sets for the marks]\label{def:triple_mark_price_sets}
Use Definition~\ref{def:residue_sum} in group zero with $H_i>0$. Set $l_k=\max(e+1,i-N_k)$. Split $\mathcal A_i$ at price one into $\mathcal A_{i0},\mathcal A_{i1}$. Denote the corresponding levels by $z_{ir}$ and put $p_{ir}=z_{ir}/(1-z_{ir})$.
\end{definition}
\begin{definition}[Price moments]\label{def:triple_mark_price_moments}
Write $\int_I f=\sum_{J\in I}|J|F_J f(J)$, with no subscript for all intervals. Put $X_i=\int_{\mathcal A_i}1$. Write $H_{ir},X_{ir},Y_{ir}$ for the sums of $|J|,|J|F_J,|J|/F_J$ over $\mathcal A_{ir}$. Set $t_i(J)=p_{ir}\mathbf1_{J\in\mathcal A_i}/F_J$ in range $r$.
\end{definition}
\begin{definition}[Mark weights]\label{def:triple_mark_weights}
For each $k$ take the semiprime mark on $I=\mathcal A_{l_k}$ with weight $b/((g_k+b)(1-g_k-b))$. In each range $r$ with $H_{ir}>0$ take the triple mark on $I=\mathcal A_{l_k r}$ with weight $M_k(z_{ir})$. Index these choices by $a$, with weights $m_a$ and sets $I_a$.
\end{definition}
\begin{definition}[Centered tests]\label{def:triple_mark_centered_tests}
Put $f_a=\mathbf1_{I_a}((\int_{I_a}t_i)/(\int_{I_a}1)-t_i)$, $A=\sum_a m_af_a$ on row $i$. Set
\[
 D_i=\sum_a m_a\int f_a^2,\qquad E_i=\int z_i(v) A^2 .
\]
\end{definition}
\begin{lemma}[Joint projection on the short vectors]\label{lem:semiprime_triple_joint_projection}
In Lemma~\ref{lem:incidence_variance} one may use any $0\le G_i'\le (2c_i-c_i^2)D_i+c_i^2E_i$ with $G_i'<U_i/5$ for $H_i>0$ and $0\le c_i\le2$.
\end{lemma}
\begin{proof}
Retain both squares $\sum_J|J|F_J(p[R_v]+Q_v[T_v])$ in the proof of Lemma~\ref{lem:incidence_variance}, where $p$ is the prime form and $Q_v$ the complementary form. Work in their orthogonal sum, with the second component represented by the lifted vectors on composites. On each interval set $W=(R_v,T_v)$ and $\sigma_i=(S_i,S_i)$, using the lift on the second component. Then
\[
 (W,\sigma_i)=0,\qquad (\sigma_i,\sigma_j)=\mathbf1_{i=j}/z_i(v).
\]
Indeed the mixed terms cancel by the ordinary Gram identity. On an active row the short terms are $r_i/F_J$ and $-r_i/F_J$ for arbitrary $r_i$, and otherwise both vanish.

Fix a group zero row $i$ of positive mass with $H_i>0$ and use Definition~\ref{def:triple_mark_weights}. On $I_a$ let $\tau_a$ be the second component of $\sigma_i$ restricted to the mark, with zero first component. Its squared norm $\nu_a$ is constant there, bounded below by $m_a$ by monotonicity of $1/(t(1-t))$ up to $1/2$ and the triple estimate. All the active $\tau_a$ are orthogonal over rows and marks by disjointness and Lemmas~\ref{lem:incidence_bands} and~\ref{lem:lifted_prime_triples}. Moreover $(\sigma_j,\tau_a)=\mathbf1_{i=j}\nu_a$.

On $I_a$, $(W,\tau_a)=u_a-\nu_a r_i t_i$ with constant $u_a$. Indeed $\mathcal A_i\subseteq\mathcal A_{l_k}$ by the prefix rule. For $J\in I_a$ every exterior column outside $A_0$ satisfies $(i+j)h\le T_{ks}$ as in Lemma~\ref{lem:residue_variance}. Thus the mixed entry is that of the full exterior, constant on each triple price range and on both ranges for semiprimes.

Form the vector
\[
 Z_i=r_i\sum_a (m_a/\nu_a)f_a\tau_a-r_i z_i(v)A\sigma_i
\]
with inactive terms zero. These vectors are mutually orthogonal. Since $\int f_a=0$ and $-\int t_i f_a=\int f_a^2$, expansion gives
\[
 \int(W,Z_i)=r_i^2D_i,\qquad \int\|Z_i\|^2\le r_i^2\left(D_i-E_i\right).
\]
The last inequality uses $m_a^2/\nu_a\le m_a$. Expanding $\int\|W-\sum_i c_i Z_i\|^2\ge0$ gives at least $r_i^2 G_i'$ per row. The restriction $G_i'<U_i/5$ makes $U_i(1+U_i)-G_i'$ positive. Optimize in $r_i$ and use $m_i\ge d_{i0}$ on the added term as in Lemma~\ref{lem:incidence_variance}.
\end{proof}

\begin{lemma}[Payment with the joint projection]\label{lem:semiprime_triple_payment}
For Definition~\ref{def:residue_radial}, $P>.99871601579243008$ and $L/B<1.05009078588908$.
\end{lemma}
\begin{proof}
Keep the maximizing choices of Lemma~\ref{lem:residue_base}. For each $i$ put $T_r=p_{ir}H_{ir}$, $T=T_0+T_1=U_i-H_i$. Write $u_k$ for the semiprime weight and $v_{kr}$ for the triple weight, setting the latter to zero when $H_{ir}=0$. Omit all terms with zero weight. Expanding the centered squares gives
\[
 D_i=\sum_k u_k\left(V_i-\frac{T^2}{X_{l_k}}\right)
 +\sum_{k,r}v_{kr}\left(p_{ir}^2Y_{ir}-\frac{T_r^2}{X_{l_k r}}\right).
\]
Enclose $X,Y$ by rounding $|J|F_J,|J|/F_J$ down and up at $26$ decimal places before summing. Keep the $H$ sums exact. Use lower endpoints for $X,Y$ in both brackets, with $V_i=\sum_r p_{ir}^2Y_{ir}$. Round each weighted term down in units of $10^{-27}$, clipping below at zero since each exact bracket is a variance. Let $d$ be the integer sum.

Sort the $160$ bands by increasing $N_k$, breaking ties by $k$. In this order put $X_{jr}'=X_{l_{k_j}r}$, $1\le j\le160$, and $X_{0r}'=X_{ir}$. Let $L_{jr},R_{jr}$ enclose the suffix sum from position $j$ of
\[
 u_k T/X_{l_k}+v_{kr}T_r/X_{l_k r} .
\]
Use upper denominators for lower bounds and lower denominators for upper bounds, rounding each quotient out at $33$ places. Put $N_r=\sum_k(u_k+v_{kr})$. For each $r$ sum the following terms in units of $10^{-27}$, rounding each down and clipping below at zero,
\[
 \begin{split}
 &z_{ir}((X_{jr}')^--(X_{j-1,r}')^+)L_{jr}^2\qquad(1\le j\le160),\\
 &z_{ir}\left(X_{ir}^- L_{1r}^2-2N_r T_r R_{1r}+N_r^2 p_{ir}^2 Y_{ir}^-\right).
 \end{split}
\]
The resulting integer sum $e'$ bounds $10^{27}E_i$ below. Indeed the sets $\mathcal A_{l_{k_j}r}$ are nested by the prefix rule. On each successive difference starting from $\mathcal A_{ir}$ the function $A$ is the corresponding suffix sum. On $\mathcal A_{ir}$ it is the full sum minus $N_r p_{ir}/F_J$.

Set $c_i=d/(d-e')$ and $G_i'=10^{-27}d^2/(d-e')$. All $1523$ rows give $2e'<d$ and $G_i'<U_i/5$. Thus $1\le c_i<2$ and substituting the two lower endpoints into $(2c_i-c_i^2)D_i+c_i^2E_i$ gives $G_i'$. Apply Lemma~\ref{lem:semiprime_triple_joint_projection}. Round
\[
 \frac{d_{i0}U_iG_i'}{(1+U_i)(U_i(1+U_i)-G_i')}
\]
down at $21$ places. Consecutive subtotals from degree $5646$, rounded down at $17$ places through the indicated endpoints, give
\[
\begin{array}{rrr}
 6299&6499&6699\\
 1724554283&36998711110&634378407341\\
 6899&7099&7168\\
 11545966269181&17917327354750&3785162449747
\end{array}
\]
in integer units. Adding before shortening gives at least $.00033921557746414$. Add this once to $.99837680021496594$ from Lemma~\ref{lem:residue_base}. By Lemma~\ref{lem:residue_mass}, $B>.02563314160039855$ and $L<.02691712580796848$. Thus $1.05009078588908B-L>1032164440928340/10^{31}$.
\end{proof}

\begin{definition}[Ordered products with a prescribed split]\label{def:poly_split}
Use $H:=2000$, $840\le k\le999$ and $m\in\{k,1999-k\}$. Measure prime exponents in units of $1/H$. In an ordered triple $a<b<c$ take $s:=a+b$. In an ordered quadruple $a<b<c<d$ take $s:=a+d$. Require $a>10$ and $m<s<m+1$. Use the two products of primes given by this split and its complement. Take the limit on finite interior boxes of exponents first, then exhaust each region.
\end{definition}

\begin{lemma}[Pairings allowing primes below the retained cap]\label{lem:poly_split}
On either region of Definition~\ref{def:poly_split}, the pairing on shorts with a bounded continuous mark equals the geometric pairing times the ordered density of the mark. The mixed entries vanish in the ranges of Lemma~\ref{lem:incidence_bands}. Both conclusions hold on open polyhedral subregions and with the two Selberg lifts at the assigned levels.
\end{lemma}
\begin{proof}
For the lifted version include the limiting multipliers in the density of the mark. We first work without lifts, on separated boxes of prime exponents compactly inside the region. The smaller product has exponent strictly between $g_k$ and $g_k+1/H$ on the limiting simplex. This remains true on sufficiently small boxes. In the quadruple the products need not consist of consecutive primes. The intervals fixing the four factors are independent, so each product of two primes has a convolution coefficient. Lemma~\ref{lem:pre_prime_interval_factor} gives the auxiliary Siegel--Walfisz estimate on either side. There is no multiplicity from ordering.

Apply the short and mixed estimates of Lemma~\ref{lem:incidence_bands}, including Lemma~\ref{lem:semivar_pair} for $k\ge928$. These use the two scales, the divisor bounds and the short coefficient estimate. Every prime exceeds $x^{.005}$, so averaging over the added primes in Lemma~\ref{lem:enlarged_mean} still recovers the original coprime mean. For the product endpoints one can partition each dyadic prime interval into relative widths at most $(\log x)^{-C}$. Boxes crossing an endpoint then meet only a strip of length $O(x(\log x)^{-C})$ there. The product coefficients are bounded, so summing the elementary progression and mean bounds costs
\[
 O(x(\log x)^{O(1)-C}+x^{.55+o(1)}).
\]
Here $C$ is arbitrarily large and the number of boxes is polylogarithmic for fixed $C$.

It remains to remove the coprimality restriction in the mean for a retained modulus $q$. For a detected product to share a prime with $q$ it must be a multiple of some $p\mid q$ with $p>x^{.005}$. There are at most $200$ such primes. Thus the difference in the mean is $O(x^{.995}/\varphi(q))$. With the divisor bounds of Lemma~\ref{lem:pre_coefficients}, its sum is $O(x^{.995+o(1)})$. The classes in the actual progression sums remain primitive since the shifts are distinct and the small primes are presieved. The remaining main term factors as in Lemma~\ref{lem:pre_pairing}, with the scalar density of Lemma~\ref{lem:pre_ordered}. The short and exterior restrictions have disjoint support.

For a squarefree divisor with exponent $u$ in our units, the Selberg coefficient at level $z$ tends uniformly to $\mu(d)(1-u/(Hz))_+$, writing $d$ here for the divisor. Indeed extracting $d$ from the harmonic sum costs $O(x^{-.005})$ after normalization for the coprimality and $d/\varphi(d)$ corrections. Lemma~\ref{lem:pre_selberg} and monotonicity give uniform convergence of the remaining harmonic ratio by subdivision, including at zero. Summing over the at most sixteen subsets gives the limiting lift.

Exhaust each open region by finite unions of disjoint interior boxes. On these boxes uniform approximation of the marks is valid by Cauchy--Schwarz. The unlifted square of each leg on all these products is bounded by its ordinary square with an auxiliary Selberg level $.002$, since that lift is one here. Direct counting applies since $2(.296+.002)<1$, with the diagonal given by Lemmas~\ref{lem:pre_selberg} and~\ref{lem:pre_kernels}. For the exhaustion one may take the limit in $x$ first and then increase the finite unions. The densities converge since the boundaries have measure zero. Only these inner approximations are needed for the nonnegative squares below.
\end{proof}

\begin{definition}[Cells on the ordered simplex]\label{def:poly_grid}
Use the units of Definition~\ref{def:poly_split} and integer $i\ge10$ with $i<a<i+1$. For triples require $2(i+1)\le m$ and $m+1-i\le1999-m$. For quadruples also take an integer $j\ge i+1$ with $j<b<j+1$. Require $2(j+1)\le1999-m$ and $m-i-1\ge2000-m-j$.
\end{definition}

\begin{definition}[Cell endpoints for the lifts]\label{def:poly_cut}
For a group zero short level $z$ put $Z:=\lfloor Hz\rfloor$. On triples set $D:=(i+1)(m+1-i)(2000-m)$ and $w:=\min(i,m-Z-1)$. On quadruples set $C:=2000-m-j$, $D':=m+1-i$, $D:=(i+1)(j+1)CD'$ and
\[
 h(t,u,v,l,q):=(t+u-l)_+-\min(q,(l-v)_+).
\]
\end{definition}

\begin{definition}[Lower weights for the two products]\label{def:poly_mass}
On quadruples put
\[
 \begin{aligned}
 w_-&:=h(i,j,C-2,Z+1,i+1)-(Z+3-D')_+,\\
 w_+&:=h(i+1,j+1,C,Z,i)-(Z-D')_+,\qquad w:=\max(0,w_-,-w_+).
\end{aligned}
\]
For each $k$ let $M_k^*(z)$ be the sum of $H w^2/(D(Z+1)^2)$ rounded down at $14$ places on each cell of both types and both choices of $m$.
\end{definition}

\begin{lemma}[A projection using three and four factors]\label{lem:poly_mass}
Lemma~\ref{lem:semiprime_triple_joint_projection} holds with $M_k^*(z_{ir})$ replacing $M_k(z_{ir})$ in the price ranges of Definition~\ref{def:triple_mark_weights}.
\end{lemma}
\begin{proof}
Write $y:=Hz$, so $670\le Z\le829$. The cell inequalities enforce the ordering on the simplex. In a triple, $a\le580<y$, $c>y$ and $a+b>y$. Thus $y$ times the limiting lift equals $\min(a,s-y)$, at least $w$.

For a quadruple put $f(t):=t_+-(t-a)_+-(t-b)_++(t-a-b)_+$. Then $y$ times the limiting lift is
\[
 f(y)-f(y-c)-f(y-d)=(a+b-y)_+-\min(a,(y-c)_+)-(y-d)_+,
\]
where the expansion follows by grouping subsets of the first two factors, and the simplification uses $b\le H/3<y$, $c+d\ge H/2$, $b+c>y$ and $a+d>y$. Here $C-2\le c\le C$ and $D'-2\le d\le D'$. Bound the positive term below using $i,j,Z+1$ and the two subtracted terms above using $i+1,C-2,D'-2,Z+1$. For the reverse bound use $i+1,j+1,Z$ in the positive term and $i,C,D',Z$ in the other two. Hence the absolute value is at least $w$.

The free coordinates are $(s,a)$ or $(s,a,b)$ with unit absolute Jacobian in scaled units. The density in these coordinates is $H$ divided by the product of the scaled prime exponents, hence at least $H/D$. Each cell has volume one. Consequently the lifted diagonal on the union is at least $M_k^*(z)$.

Use this union as a single mark for each $k$ in each price range, retaining the separate semiprime marks. They are disjoint at a fixed price by unique factorization and the single prescribed split. Lemma~\ref{lem:poly_split} gives diagonal short pairings and vanishing for the omitted exterior columns. Within one price range both lifts are fixed, so the mixed term on the selecting intervals is constant as required in Lemma~\ref{lem:semiprime_triple_joint_projection}. For interior approximations use their actual diagonal truncated above at $M_k^*(z)$ as the lower weight. Pass to the limit in the finite quadratic expressions. This gives the claimed substitution.
\end{proof}

\begin{lemma}[Payment with the enlarged ordered regions]\label{lem:poly_ratio}
For the weight of Definition~\ref{def:residue_radial},
\[
 P>.99879067466464928,\qquad L/B<1.047178194316.
\]
\end{lemma}
\begin{proof}
Use the intervals and prices of Lemma~\ref{lem:residue_base}. For each $840\le k\le999$ and $670\le Z\le829$ enumerate the two choices of $m$ in Definition~\ref{def:poly_split}. For each $10\le i\le579$ test the two triple inequalities and, separately, take
\[
 \max(i+1,2001-2m+i)\le j\le\lfloor(1999-m)/2\rfloor-1
\]
for the quadruples. There are $132460$ triple and $27388640$ quadruple cells across the bands at each $Z$. Add $\lfloor 10^{14}H w^2/(D(Z+1)^2)\rfloor$ on each. At $Z=740$ the two sums over all bands are respectively $12138778314016$ and $4065571180682$.

Use Lemma~\ref{lem:poly_mass} in the computation of Lemma~\ref{lem:semiprime_triple_payment}, replacing the triple weight by the cell sum for that band divided by $10^{14}$. Keep the same $26$ places for the interval sums, $33$ for the quotients, $27$ for the two quadratic forms and $21$ for the final payments. For all $1523$ rows the two integers satisfy $0\le e'<.193d$ and $10^{-27}d^2/(d-e')<.145U_i$. Hence the projection parameters are admissible. Starting at $5646$, the consecutive payment totals rounded down in units of $10^{-17}$ are
\[
\begin{array}{r|rrr}
 &6299&6499&6699\\
 &2442835113&52437448227&875066589053\\ \hline
 &6899&7099&7168\\
 &14826539874206&20685794249575&4945163972158
\end{array}
\]
The sum before shortening is at least $.00041387444968334$. Add it once to $.99837680021496594$ from Lemma~\ref{lem:residue_base}. Lemma~\ref{lem:residue_mass} gives $B>.02563314160039855$ and $L<.02684246693574928$. The scaled budget floor exceeds this loss ceiling by $241601494464180/10^{29}$.
\end{proof}

\subsection{Divisor ranges near the transition between the bilinear estimates}

\begin{definition}[An additional incidence range]\label{def:edge_incidence}
Use $g:=g_k$, $N_k$ and $C$ of Definition~\ref{def:incidence_bands}. Define
\[
 D_k:=\min\{(g+1.69979)/4-.529852,\ .00090+(g-.420)/7,\ .006065,\ .469573-g\}.
\]
For $840\le k\le932$ define $N_k^+:=\max(N_k,\lfloor D_k/h\rfloor)$ and for $933\le k\le999$ define $N_k^+:=N_k$.
\end{definition}

\begin{lemma}[Enlargement for the three ordered products]\label{lem:edge_incidence}
Lemmas~\ref{lem:incidence_bands}, \ref{lem:poly_split} and~\ref{lem:poly_mass} hold with $N_k^+$ in place of $N_k$ in all the mixed ranges and selection sets.
\end{lemma}
\begin{proof}
Only the increased indices require verification. There are $84$ of them by the two floor tests. Write $T_s:=C_{0s}+N_k^+h$ and take $\omega_s:=(T_s-.5)/2+10^{-7}$. In the proof of Lemma~\ref{lem:incidence_bands} take $T=T_s$ and $|\ell-T_s|<2\cdot10^{-9}$. Since $N_k^+\le167$ on these indices, $T_s-\lambda<.036$. The same averaging and lower prefix estimates apply, and all upper pivot tests remain valid as $T_s$ increases.

For $s=7,8$ keep the orders and gaps of that proof. Use $T_7\le .529315$, $T_7\le.52415+(g-.420)/7$ and $T_8=T_7-.00495$. For $\sigma:=.50001-g$ the tests are
\[
\begin{array}{c|cc}
 s&68\omega_s+14d&\text{second test}\\\hline
 7&<.9995&56\omega_s+16d+4\sigma<.9995\\
 8&<.830&54\omega_s+15d+5\sigma<.921 .
\end{array}
\]
For $s\le6$ we have $4T_s\le g+1.69979$ and $T_s+g\le.999425$. The latter bound permits the incidence estimate also on the five intervals beginning with $k=928$. In fact for $g-10^{-9}\le\gamma\le g+.0005+10^{-9}$ and $d=.000061$,
\[
 \max\{12\omega_s+6d,16\omega_s+7d,.3+8\omega_s+3.2d\}<\gamma-.000013,
 \qquad 2\gamma+4\omega_s+2d<.99998 .
\]
In the same three divisor windows we have $\gamma-3\epsilon-D'-E'>.055$, $\ell-\gamma>.062$ and
\[
 U=1-\gamma-6\epsilon-\ell>.000074,\qquad
 V>\gamma+2-4\ell-2d-58\epsilon>.300087
\]
for $0<\epsilon<10^{-8}$. These inequalities give the same interior choices and strict retreats as in Lemma~\ref{lem:incidence_bands}. Thus the incidence estimate applies for sufficiently small $\epsilon$.

This only changes the mixed vanishing range. In Lemma~\ref{lem:poly_split} the smaller product has exactly the exponent range used above, and the coprime mean and lift estimates are unchanged. Use $l_k:=\max(e+1,i-N_k^+)$ for each mark in Lemma~\ref{lem:poly_mass}. The required constancy on each selecting set follows from the new vanishing range. All three types of products retain the same disjoint regions.
\end{proof}

\begin{lemma}[A necessary size of the recovered square]\label{lem:edge_necessary}
Take the coefficients of Definition~\ref{def:residue_radial} and the relaxation of Definition~\ref{def:residue_relax} at $n=14664$ and $\alpha=1$. Allow any further marks whose optimized short reward per unit mass is $U_i^2/(U_i(1+U_i)-G_i')$ for $U_i>0$, and zero for $U_i=0$. If $0\le G_i'\le .20855U_i$ for every restriction, the resulting numerical score is below $.999999948$. In particular the constraint $G_i'<U_i/5$ on positive rows in Lemma~\ref{lem:semiprime_triple_joint_projection} excludes a score above one within this relaxation.
\end{lemma}
\begin{proof}
The reward is at most $U_i/(U_i+1-.20855)$. Thus in Lemma~\ref{lem:incidence_ceiling} one may take $A_i:=(1-.20855)a_i^*$. With the same $v_i$ and $\Phi_0$, the four block totals rounded down in units of $10^{-14}$ are
\[
 1362355483,\quad82010369938,\quad568314382616,\quad745924764504.
\]
Adding $.01165707510735769$ and subtracting this total from $1.02563314160039856$ proves the claim. This calculation places no restriction on comparisons using a different radial profile or a smaller ordinary charge.
\end{proof}

\begin{lemma}[Full payment at the extended band indices]\label{lem:edge_payment}
For Definition~\ref{def:residue_radial},
\[
 P>.99879669361232410,\qquad L/B<1.046943383158 .
\]
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:edge_incidence} on the selections of Lemma~\ref{lem:residue_base}. Retain all the cell weights $M_k^*(z_{ir})$ of Lemma~\ref{lem:poly_ratio}. In the finite sums of Lemma~\ref{lem:semiprime_triple_payment} sort by increasing $N_k^+$ and then by $k$. Compute the two suffix bounds with $l_k=\max(e+1,i-N_k^+)$, using the same outward roundings at $26$ places for $X,Y$ and $33$ places for the summands of the suffixes. Apply the downward roundings at $27$ places there for $d,e'$. For all $1523$ degrees, $0\le 2e'<d$ and
\[
 G_i':=10^{-27}d^2/(d-e')<U_i/5.
\]
Thus $c_i=d/(d-e')$ is admissible. Rounding the added payment $d_{i0}b_i'$ down at $21$ places as in Lemma~\ref{lem:semiprime_triple_payment}, the successive sums from $5646$ through the indicated degrees, rounded down in units of $10^{-17}$, are
\[
\begin{array}{rrr}
 6299&6499&6699\\
 2476037380&53142196016&884693895704\\
 6899&7099&7168\\
 15037889864740&21003426523764&5007711218210
\end{array}
\]
Summing before shortening gives at least $.00041989339735816$. Add this once to $.99837680021496594$ from Lemma~\ref{lem:residue_base}. Lemma~\ref{lem:residue_mass} gives $L<.02683644798807446$ and $B>.02563314160039855$. Multiplying the budget floor by $1.046943383158$ and subtracting the loss ceiling gives $1486845815762090/10^{29}$.
\end{proof}

\begin{lemma}[Signed exterior sums with the optimized coefficients]\label{lem:edge_signed}
In Definition~\ref{def:main_debit} define $S^+$ by replacing the coefficients on group zero rows with $U_i>0$ by
\[
 r_i:=U_i\sqrt{m_i}/(U_i(1+U_i)-G_i'),
\]
using the $G_i'$ of Lemma~\ref{lem:edge_payment}. In the following rows,
\[
\begin{array}{c|rrrrr}
 \beta&.04&.03&.02&.01&0\\
 1000t&188&294&371&434&489\\
 10^9u&4077119&3545648&3160118&2841707&2564196
\end{array}
\]
we have $(1+\beta)B-L>2t(S^++u)+5\cdot10^{-11}$.
\end{lemma}
\begin{proof}
Apply the subtraction of Lemma~\ref{lem:main_debit} before projecting on the marks in Lemma~\ref{lem:edge_payment}. The same diagonal ordinary identity gives $(W,\sigma_i)=0$ in Lemma~\ref{lem:semiprime_triple_joint_projection} after replacing $Y_v$ by $Y_v-tW_J$. For each mark and each of its price sets the replaced mixed entry is now that with the full exterior minus $t$ times the fixed sum over $\mathcal W$. This follows from Lemma~\ref{lem:edge_incidence} on every omitted column. Thus the constant still drops out of the centered test. The payment and the coefficients $r_i$ are unchanged. The only mixed term kept outside the squares is $2tS^+$. All five choices have $t\le3/4$, so the same mass substitution as in Lemma~\ref{lem:main_debit} gives the saving $(2t-t^2)C_*$ with $C_*:=.00502259617229204$.

Since $B-L=P-1$, it suffices to evaluate
\[
 10^{23}(.99879669361232410-1+\beta(.02563314160039855)+(2t-t^2)C_*-2tu).
\]
The five integers in order are
\[
\begin{array}{rrr}
5400835917824&26289554125056&8842231600236\\
70524933673376&76151107022316&
\end{array}
\]
Each exceeds $5\cdot10^{12}$.
\end{proof}

\subsection{A finer prefix test and products of at most seven primes}
\begin{definition}[Refined prefix]\label{def:fh_prefix}
Keep the weight of Definition~\ref{def:residue_radial}. In groups $0$ through $6$ replace $T(3,.00006)$ by $T(3,.000010)$ before assigning each root to its first passing group. Keep the tests of groups $7,8$ and all ordinary levels.
\end{definition}
\begin{definition}[Refined first signal]\label{def:fh_signal}
Use Definitions~\ref{def:third_five_prime_signal} and~\ref{def:third_projection_coefficient} with $T=.529906$, $a=.419664$, $c=.4196645$ and $K_0=.000231$. In $C$ of Definition~\ref{def:residue_mixed} change only entries with $r+s\le6$ to $T$, obtaining $C^*$.
\end{definition}
\begin{lemma}[First comparison at the refined prefix]\label{lem:fh_signal}
Through $C^*$ the mixed prime and $b_0$ entries agree. Lemma~\ref{lem:third_joint_projections} holds with the new $D_j,K_0$.
\end{lemma}
\begin{proof}
On $r+s\le6$ use the proof of Lemma~\ref{lem:enlarged_mean} with the number of auxiliary primes equal to the ceiling of the midpoint divided by $.000009$. At most $3334$ primes suffice, all below exponent $.000010$. For enlarged exponent $|\ell-T|<2\cdot10^{-9}$ the restored mass below a pivot $p$ of exponent in $(.0000104,A]$, writing $p$ for its exponent, is at least $3p-.000010+\ell-T-o(1)$. Above $A$ retain the same primes as in Lemma~\ref{lem:third_bilinear_range}. The three upper bounds $.5246,.528,.5266$ and the two bounds $.5212,.5115$ on the remaining pivots still apply. Thus the retained part has order three at gap $.0000104$ and the full product order two at $\delta=.000011$.

Take $\omega=.01495305$. In the incidence test of Lemma~\ref{lem:third_bilinear_range} the maximum of the three lower thresholds is $.4196596<a-10^{-10}$ and $.93+4\omega+2\delta=.9898342$. The level exceeds $\ell$ by at least $9.8\cdot10^{-8}$. For $a-10^{-10}\le\gamma\le.465$ the first target exceeds $.05506$, $U>.00509$ and $V>.300017$, with $D'\le.300$, $E'\le.0985$. This gives the same three divisor windows. In the balanced range substitute $R\ge N x^{-.000021}$ up to constant factors. The upper exponents for $Q,RQ^2,H_*$ are $.064928,.594834,.059834$. The first two powers are below $-.00335,-.345$ and the last is below $-.00214$ for a split divisor, or at most $-.00001$ for the whole factor.

In Lemma~\ref{lem:third_sixth_moment_dense_complement} extract at $.26174$, leaving exponent at least $.268165998>6(.129497)/7$. At both endpoints in each of
\[
 \ell=T\pm2\cdot10^{-9},\qquad .26174-\delta\le s\le.26174,\qquad 0\le t\le.129497
\]
substitution in the sixteen moving powers gives maximum below $-.0000042$. The two central powers are at most $-.009522497,-.075643997$. This suffices by affinity since $(3c-1)/2=.12949675$. Also $.25+7\omega+2\delta=.35469335<.355$. Thus Lemma~\ref{lem:third_convolution_power_distribution} applies with upper modulus exponent $.529907$, since $1-2a=.160672>.1606$, $2(a-.160672)<1-a$ and $1-a-.355001>a/2$.

The squarefree expansion and boundary estimates of Lemma~\ref{lem:third_mixed_comparison} now give the comparison with nonunit saving $.160672$. On unchanged entries use Lemma~\ref{lem:residue_cuts}. The difference between the two first signals has an eligible pair at the old $.41961$ and complementary triple above $.482016$ up to boundary sets. Use the old bilinear estimates on the raised entries and the largest pair on the other entries as in Lemma~\ref{lem:third_mixed_comparison}. Every new group still supplies its required tests. The short scalar comparison uses the same largest pair in $[.4,a]$.

In Lemma~\ref{lem:third_joint_projections} the least positive pair exponent is $.190168$, the auxiliary level is at most $.104348<1-2a$ and the minimum slice weight remains $294$. The two ceiling sums at $10^{22}$ are $56482570065738871943$ and $9070833110031272086158803$. Their product times $24((a-.4)/4)^4/((1-2a)(a/2)^4 10^{44})$ is below $.000230565<K_0$. The other two signals use the enlarged pair interval in $D_j$.
\end{proof}

\begin{definition}[Half of an exterior degree]\label{def:fh_half}
In exterior group zero split degree $j$ at $(j-1/2)h$. Write $t_{js}=(j-1/2)h$ on the lower part, $jh$ elsewhere. Use $t_{js}$ only in the first mixed comparison and its marked extensions.
\end{definition}
\begin{lemma}[Payment with the lower halves]\label{lem:fh_price}
Before using the two remaining squares the refined prefix gives $P>.99846539985598414$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:residue_mass} for the unchanged ordinary sums. In Lemma~\ref{lem:response_payment} keep $su_0<10^{-6}$. For the order-three minimum at gap $.000010$ add $(c,y)=(.000010,4)$ to the eighteen choices of Definition~\ref{def:angular_tilt_parameters}, keeping exponents $x<65$ in this minimum only. Use the same Taylor sum and six squarings since $3(65/64)^{68}/68!<2^{-232}$. Direct summation gives coefficient sum below $1.1$ for each added input polynomial. Thus the product error proof of Lemma~\ref{lem:response_mass} still gives the allowance $10^{-42}$. All nine increments are nonnegative. In group order their totals rounded down in units of $10^{-12}$ are
\[
\begin{array}{rrrrr}
285530815966&3525537516&1138869884&550196434&47408550\\
1864472&306194825&45438443&20246&
\end{array}
\]
Apply Lemma~\ref{lem:residue_prices} with $C^*$ and the new $D_j,K_0$ by Lemma~\ref{lem:fh_signal}. The entries still decrease weakly along rows and columns, $D_j<1.01$ and $4000K_0(1.01)/.5851<2$. First ignore the split. In Lemma~\ref{lem:residue_base} use $14665$ at $r+s\le6$ and keep every other index, including the five raised entries of Definition~\ref{def:residue_mixed}. Use the same $107$ choices, $10^{-33}$ rounding, prices and tie rule. Starting at $-48$, the block floors in units $10^{-17}$ are
\[
\begin{array}{r|r@{\qquad}r|r}
-21&2266752310551881&-1&13855325521095925\\
9&6757127144299845&19&2580009593867765\\
29&708692149455842&39&174469334594198\\
49&40961339793051&59&9400423030769\\
79&2617538288374&100&130446607688
\end{array}
\]
Adding $m_*$ gives more than $.99844165327616409$.

Keep these selections. On each lower part replace $14665$ in column zero by $14666$ since $14665.5h=.52990576171875<T$. This adds only a null boundary and preserves the ordinary lift bounds. For each $J$ let $\Delta_J$ be the exterior degrees $j>7168$ removed from $A_0$ on this part by the column rule of Lemma~\ref{lem:response_payment}. They now lie in $A_1\setminus A_0$. For an upper bound $W_j$ on the upper part of all of grade zero use the ordinary upper calculation of Lemma~\ref{lem:angular_grade_masses}. For nominal degree $j+t$, $0\le t<36$, the sum of downward offsets lies in $[t,t+1/2)$ there. Thus replace the slab factor by
\[
 \frac{\sum_{b=0}^t(-1)^b\binom{36}b((2t+1-2b)^{36}-(2t-2b)^{36})}{2^{36}36!}.
\]
Round up at $42$ places including the error allowance. The true mass removed is at least $(d_{j0}-W_j)_+$. Separate the saving before summation by parts and use the unsplit charges in that summation. Since the original charge dominates, add
\[
 |J|\Big(\sum_{b=0}^3s_b\Big)\sum_{j\in\Delta_J}(d_{j0}-W_j)_+
 \left(\frac1{s_0z_{j0}(v)}-\frac{K_0D_j}{.5851s_1}\right).
\]
There are $839$ nonempty differences. Rounding down at $27$ places per interval gives at least $.00002374657982005$ in total. The squares of Lemma~\ref{lem:semiprime_triple_joint_projection} remain available on the split exterior.
\end{proof}

\begin{definition}[Shifts for the refined prefix]\label{def:fh_shift}
For $840\le k<1000$ write $g=k/2000$, $b=1/2000$. For $k\ge929$ subtract two from the index in Definition~\ref{def:semivar_cuts} to obtain $n_k$. Otherwise put
\[
n_k=\left\lfloor\min\{(g+1.6998)/4-.529906,(g-.42)/7+.00085,.006,.46895-g\}/h\right\rfloor .
\]
\end{definition}
\begin{definition}[Splitting detected primes]\label{def:fh_split}
Use distinct ordered primes with exponents $\alpha_1<\cdots<\alpha_p$ above $.0009$, $2\le p\le7$. On the limiting simplex $\sum\alpha_i=1$ take an open polyhedral region admitting a fixed split into two products with smaller exponent in $(g,g+b)$. Use interior boxes as in Definition~\ref{def:poly_split}.
\end{definition}
\begin{lemma}[Mixed entries for a split]\label{lem:fh_split}
Lemma~\ref{lem:poly_split} holds for Definition~\ref{def:fh_split} with mixed vanishing for group zero through $ih+t_{js}\le C^*_{0s}+n_kh$.
\end{lemma}
\begin{proof}
On interior boxes each product has a convolution coefficient. Apply Lemma~\ref{lem:pre_prime_interval_factor} with the other primes in the shorter product fixed, and Lemma~\ref{lem:twelve_pair} with $\sigma=.08001$ on the shorts. For the mixed comparison the classical estimate suffices through $\lambda$. For $k\ge929$ the new cap sum is below the original one of Lemma~\ref{lem:semivar_pair}, since $.529906-.529852<2h$. In applying that proof use the physical upper endpoint $t_{js}$, and the original enlargement endpoint for the band. The stronger prefix implies the original test.

For $k<929$ put $T_s=C^*_{0s}+n_kh$, $\omega=(T_s-.5)/2+5\cdot10^{-8}$, $|\ell-T_s|<2\cdot10^{-9}$. Here $1\le n_k\le166$ and $T_s<.536$. In Lemma~\ref{lem:incidence_bands} use the auxiliary divisor $.000009$ of Lemma~\ref{lem:fh_signal} for $s\le6$. At most $4000$ primes suffice. The lower pivot proof uses $T_s$ at both occurrences of the enlargement endpoint and the upper tests still hold. Thus the retained part has order three with gap $.0000104$ and we take $d=.000011$. With the same $D',E'$ and $g-10^{-9}\le\gamma\le g+b+10^{-9}$ substitution at the $89$ indices gives
\[
 \max\{12\omega+6d,16\omega+7d,.3+8\omega+3.2d\}<\gamma-.000172,
 \qquad 2\gamma+4\omega+2d<.998686 .
\]
For sufficiently small $0<\epsilon<10^{-8}$ the first target $\gamma-3\epsilon-D'-E'$ exceeds $.055$, $\ell-\gamma>.065$, $U>.000668$ and $V>\gamma+2-4\ell-2d-58\epsilon>.30018$. Thus all three interior choices and the retreats of that proof apply. For $s=7,8$ keep its orders and gaps. With $\sigma=.50001-g$ the corresponding tests are
\[
\begin{array}{c|cc}
 s&68\omega+14d&\text{second test}\\\hline
 7&<.99712&56\omega+16d+4\sigma<.99789\\
 8&<.827&54\omega+15d+5\sigma<.90928 .
\end{array}
\]
All enlargement primes have exponents below $.0009$. Use the relative subdivisions of Lemma~\ref{lem:poly_split} for product endpoints. A retained modulus has at most $1112$ prime divisors above $x^{.0009}$, so removing nonunits from the mean costs $O(x^{1-.0009+o(1)})$ after summation. This gives the geometric identities by the same factorization. For either lift the coprimality correction to each of at most $128$ coefficients costs $O(x^{-.0009})$ after normalization. Uniform convergence as in that proof gives the multiplier
\[
 L_z(\alpha)=\sum_{A\subseteq\{1,\ldots,p\}}(-1)^{|A|}\left(1-\sum_{i\in A}\alpha_i/z\right)_+ .
\]
Use auxiliary level $.0004$ to bound the unlifted squares, since $2(.296+.0004)<1$. This justifies approximation on the boxes and passage to the ordered densities from within.
\end{proof}

\begin{definition}[Cells of the prime simplex]\label{def:fh_cell}
For $3\le p\le7$ take $N=1000,800,400,200,160$, respectively. Write $N\alpha_i=a_i+\xi_i$ with positive integers $a_1\le\cdots\le a_p$, $0<\xi_i<1$, $l:=\sum\xi_i=N-\sum a_i$. Put $d_a=\prod_j(\#\{i:a_i=j\})!$.
\end{definition}
\begin{definition}[Subset endpoints]\label{def:fh_end}
For a subset $A$ of size $r$ put $s=\sum_{i\in A}a_i$, $x=s+\max(0,l-p+r)$, $m=s+lr/p$, $v=s+\min(l,r)$. Put $c_A=\min(x,N-v)/N$, $e_A=\min(v,N-x,N/2)/N$.
\end{definition}
\begin{definition}[Shift of a cell]\label{def:fh_pick}
Among proper nonempty $A$ with $c_A\ge.42$ take the largest value of $\min\{n_k:\lfloor2000c_A\rfloor\le k<\lceil2000e_A\rceil\}$. Discard cells without such a subset. Assign each remaining cell to the least index with this shift.
\end{definition}
\begin{lemma}[Lower mass on a cell]\label{lem:fh_cell}
For a chosen cell the shifted comparison holds and its lifted diagonal at level $z$ is at least $10^{-18}y(W(Q)/Q)^2$ with the quantities below.
\end{lemma}
\begin{proof}
For a maximizing subset the shorter sum lies in $[c_A,e_A]$, since $x\le N\sum_{i\in A}\alpha_i\le v$. Cut at the band boundaries and at equality of the two sums. Lemma~\ref{lem:fh_split} applies on each open piece with at least the assigned shift. Only the shift is used from its representative index. The discarded boundaries are null. Thus products are used once even if several subsets or bands give the same shift.

Use the whole slice $\sum\xi_i=l$ before ordering within tied bins. Its measure in the first $p-1$ coordinates is $V=\sum_{j=0}^l(-1)^j\binom pj(l-j)^{p-1}/(p-1)!$ by inclusion and exclusion. The lift and the density are symmetric, so divide by $d_a$ for the ordered integral. Under uniform expectation on this slice the coordinates are exchangeable. For $r$ distinct coordinates the expected product is at most $(l/p)^r$ by averaging over subsets and applying Maclaurin's inequality. Expansion gives $\mathbb E\prod_i(a_i+\xi_i)\le\prod_i(a_i+l/p)$. Hence by Cauchy--Schwarz the diagonal is at least
\[
 \frac{NV}{d_a}\mathbb E\frac{L_z^2}{\prod_i(a_i+\xi_i)}
 \ge 10^{-18}y(\mathbb E L_z)^2,\qquad
 y=\left\lfloor\frac{10^{18}NV}{d_a\prod_i(a_i+l/p)}\right\rfloor .
\]
Put $Q=pNz$ and $F_Q(t)=(Q-t)_+$. For each subset the mean of $F_Q(pN\sum_{i\in A}\alpha_i)$ lies between
\[
 F_Q(pm),\qquad ((v-m)F_Q(px)+(m-x)F_Q(pv))/(v-x)
\]
by convexity and the mean, using the first value twice for $v=x$. Sum with signs $(-1)^r$, interchanging the two endpoints for negative signs. This encloses $Q\mathbb E L_z$ by functions affine between consecutive integers since $px,pm,pv$ are integers. At $q=\lfloor Q\rfloor$ and $q+1$ use the two lower values if both are nonnegative, otherwise the negatives of the two upper values if both are nonpositive, and zero twice in all other cases. Their linear interpolation $W(Q)$ is at most $|Q\mathbb E L_z|$.
\end{proof}

\begin{lemma}[Full payment with seven prime factors]\label{lem:fh_total}
For Definition~\ref{def:fh_prefix} one has $P>.99905025650228591$ and $L/B<1.03705138888241$.
\end{lemma}
\begin{proof}
Keep the selections in Lemma~\ref{lem:fh_price}. In Definition~\ref{def:triple_mark_weights} use the shifts $n_k$ of Definition~\ref{def:fh_shift} and $l_k=\max(5646,i-n_k)$. Keep the semiprime weights. Replace the triples by the disjoint assigned cells of Lemma~\ref{lem:fh_cell}. For each $p,k$ sum the lower masses there at $z=z_{ir}$ and round down at $27$ places. For $p=3,4,5,6,7$ the counts of assigned cells are respectively
\[
 67199,\quad7109828,\quad29744163,\quad17698157,\quad30118405.
\]
These sums use only $1\le l<p$ and the nondecreasing lists with $\sum a_i=N-l$. For each $q$ one can sum the three coefficients of $yW(Q)^2$ before evaluating at $Q$. Sum over $p$ to obtain $v_{kr}$, setting it to zero when $H_{ir}=0$.

For $J\in\mathcal A_{l_k}$ every exterior part outside the refined $A_0$ satisfies $l_kh+t_{js}\le C^*_{0s}$ by the column rule. Hence $ih+t_{js}\le C^*_{0s}+n_kh$. By Lemma~\ref{lem:fh_split} the marked mixed entries are constant on each active price range, and across both for the semiprimes. The marked short Gram entries are diagonal. Use the joint projection of Lemma~\ref{lem:semiprime_triple_joint_projection} on interior boxes and pass to the mass bounds by exhaustion. Indeed with $m_a$ reduced to the minimum of its stated lower bound and the interior mass, the same inequalities hold and converge by continuity.

The expansion there gives $(2c_i-c_i^2)D_i+c_i^2 E_i$ before imposing the one-fifth restriction. For any lower bound $0\le G_i'<U_i$ on this expression with $U_i>0$ one still has $U_i(1+U_i)-G_i'>0$. Thus maximizing
\[
 m_i-(\sqrt{m_i}-U_i r_i)^2-(U_i-G_i')r_i^2
\]
gives the same $r_i$ and nonnegative additional term as in Lemma~\ref{lem:incidence_variance}. Use $m_{i0}\ge d_{i0}$ only on that term. This leaves the unsplit summation and separate saving of Lemma~\ref{lem:fh_price} unchanged.

Compute $d,e'$ by the variance and suffix sums of Lemma~\ref{lem:semiprime_triple_payment} with the replaced weights, keeping its directed rounding at $26,33,27$ places. All $1523$ rows give $0\le2e'<d$ and
\[
 c_i=d/(d-e'),\qquad G_i'=10^{-27}d^2/(d-e')<.204U_i .
\]
Here $1\le c_i<2$, so both lower bounds enter with nonnegative coefficients. Round $d_{i0}U_iG_i'/((1+U_i)(U_i(1+U_i)-G_i'))$ down at $21$ places. The consecutive sums starting at $5646$ rounded down in units of $10^{-17}$ are
\[
\begin{array}{r|r@{\qquad}r|r}
6299&3502977181&6499&75609865922\\
6699&1273280989359&6899&21808660511329\\
7099&27297143449854&7168&8027466836529
\end{array}
\]
Adding before the block rounding gives at least $.00058485664630177$. Add this once to the bound of Lemma~\ref{lem:fh_price}. By Lemma~\ref{lem:residue_mass}, $L=G-P<.02658288509811265$ and $B=G-1>.02563314160039855$. The scaled budget floor exceeds the loss ceiling by $1481102950845055/10^{31}$.
\end{proof}

\begin{definition}[Subdividing the ordered simplex]\label{def:ladder_simplex}
For $n=5,6,7,8,9$ respectively set $M:=250,200,125,100,80$. In increasing order write the prime exponents as $(a_j+u_j)/M$, where $1\le a_1\le\cdots\le a_n$ are integers and $0<u_j<1$. Set $r:=M-\sum_j a_j$ and take $1\le r<n$. Write $b_t:=\#\{j:a_j=t\}$ and $H:=2000$.
\end{definition}

\begin{definition}[Possible bands of a split]\label{def:ladder_range}
For a nonempty proper subset $S$ put $p:=|S|$, $s:=\sum_{j\in S}a_j$ and $d:=H/M$. Define
\[
 l_S:=d(s+\max(0,r+p-n)),\qquad h_S:=d(s+\min(r,p)).
\]
Keep the split when $840\le l_S<h_S\le1160$. Its indices are $\min(j,1999-j)$ for integers $l_S\le j<h_S$.
\end{definition}

\begin{definition}[One index per cell]\label{def:ladder_pick}
Take $N_k^+$ from Definition~\ref{def:edge_incidence}. For each kept split take an index minimizing $N_k^+$ over its indices. Among these minima assign the cell one index maximizing $N_k^+$. Break both ties by smaller index. Omit a cell with no kept split.
\end{definition}

\begin{lemma}[Split moments]\label{lem:ladder_moments}
For each assigned index $k$, Lemma~\ref{lem:poly_split} holds on its cells with $N_k^+$ in the mixed cutoff.
\end{lemma}
\begin{proof}
Fix a split realizing the assigned index, taking the first in lexicographic order if necessary. The sum of its offsets lies between $\max(0,r+p-n)$ and $\min(r,p)$ because all offsets sum to $r$. Thus $H$ times its exponent lies in $(l_S,h_S)$. Cut at the integer points of this interval. In each resulting piece the smaller product lies in a band with index $k'$ satisfying $N_{k'}^+\ge N_k^+$. The mixed range in Lemma~\ref{lem:edge_incidence} therefore contains the requested one.

On interior boxes the factors on either side are independent prime intervals. Each side satisfies Lemma~\ref{lem:pre_prime_interval_factor}, since one interval supplies a prime and the remaining product has divisor-bounded multiplicity. For a singleton use the prime assertion. The arithmetic argument of Lemma~\ref{lem:poly_split} applies unchanged to these two coefficients. The primes now exceed $x^{.004}$, still above the added primes and the auxiliary level $.002$. At most $250$ prime factors per modulus can interfere with the coprime mean. Their total error is $O(x^{.996+o(1)})$ by the same summation. There are at most $2^9$ terms in a lift, and the harmonic extraction error is $O(x^{-.004})$ per term. The interior exhaustion is valid since the cut planes and ties have zero simplex measure. Each ordered product has just one cell and is used once, irrespective of how many splits qualify.
\end{proof}

\begin{definition}[Bounds on a subset contribution]\label{def:ladder_hinge}
For every subset $S$, including the empty and full sets, use $p,s,d$ of Definition~\ref{def:ladder_range}. For real $y$ put
\[
 A_S(y):=n(y-\lceil d(s+pr/n)\rceil)_+,\qquad
 B_S(y):=(n-r)(y-ds)_++r(y-d(s+p))_+ .
\]
\end{definition}

\begin{definition}[A squared lift on a cell]\label{def:ladder_lift}
Let $L(y)$ sum $A_S(y)$ on even subsets minus $B_S(y)$ on odd subsets. Let $U(y)$ use $B_S$ on even and $A_S$ on odd subsets with the same signs. For $Z:=\lfloor Hz\rfloor$ put
\[
 w:=\max\{0,\min(L(Z),L(Z+1)),-\max(U(Z),U(Z+1))\}.
\]
\end{definition}

\begin{definition}[Cell weight]\label{def:ladder_weight}
Set $V_{nr}:=\sum_{j=0}^r(-1)^j\binom nj(r-j)^{n-1}/(n-1)!$. At each assigned cell use the weight
\[
 \frac{M V_{nr} n^{n-2}w^2}{(Z+1)^2\prod_t b_t!\prod_{j=1}^n(na_j+r)}
\]
rounded down at $14$ decimal places. Denote its sum for index $k$ by $W_k(z)$.
\end{definition}

\begin{lemma}[Lower bound for the lifted diagonal]\label{lem:ladder_weight}
For a group zero unit short at level $z$, the assigned cells at index $k$ contribute at least $W_k(z)$ to the ordinary lifted diagonal in prime units.
\end{lemma}
\begin{proof}
On the slice $\sum u_j=r$ of the unit cube use the first $n-1$ coordinates for volume. Its volume is $V_{nr}$ by inclusion and exclusion on the upper faces of the simplex. The density and the full lift are symmetric in indices with equal $a_j$. Thus integrate over the entire slice and divide by $\prod_t b_t!$. The assignment depends only on the ordered integer list.

Take uniform probability on the slice. Each offset has mean $r/n$. Write $T_S:=d(s+\sum_{j\in S}u_j)$. Then
\[
 A_S(y)\le n(y-\E[T_S])_+\le n\E[(y-T_S)_+]\le B_S(y),
\]
where the first step rounds the mean upwards, the second follows from convexity, and the third uses the chord between $ds$ and $d(s+p)$. For $p=0$ the bounds agree. The limiting lift $\Lambda_z$ satisfies
\[
 ny\E[\Lambda_z]=n\sum_S(-1)^{|S|}\E[(y-T_S)_+],\qquad y:=Hz,
\]
by harmonic extraction in Lemma~\ref{lem:ladder_moments}. All breakpoints of the two bounding sums are integral. Thus $|\E[\Lambda_z]|\ge w/(n(Z+1))$.

Put $D:=\prod_j(a_j+u_j)$. By symmetry the mean of any product of $l$ distinct offsets is at most $(r/n)^l$. Indeed its mean equals that of the average over all $l$-subsets. Replacing two offsets by their average can only increase this symmetric average, since the terms containing both have nonnegative coefficients. Repeatedly averaging the extreme entries gives the constant vector in the limit, as the sum of squared deviations decreases by half the squared range at each step. Expanding $D$ now gives $\E[D]\le\prod_j(a_j+r/n)$. Consequently
\[
 \frac{M V_{nr}}{\prod_t b_t!}\E[\Lambda_z^2/D]
 \ge \frac{M V_{nr}}{\prod_t b_t!}\frac{\E[\Lambda_z]^2}{\E[D]}
 \ge \frac{M V_{nr}n^{n-2}w^2}{(Z+1)^2\prod_t b_t!\prod_j(na_j+r)},
\]
where the first step is Cauchy--Schwarz and the second inserts the two bounds. The left side is the cell integral by the ordered density in Lemma~\ref{lem:pre_ordered} after rescaling. Summing the rounded lower bounds proves the claim.
\end{proof}

\begin{lemma}[Finite cell totals]\label{lem:ladder_counts}
The sum of $10^{14}W_k(z)$ over $840\le k\le999$ and $670\le Z\le829$, counting each integer $Z$ once, is $2336716845578119$.
\end{lemma}
\begin{proof}
For each $r=1,\ldots,n-1$ start at $j=1$ with remaining sum $M-r$ and $a_0:=1$. For remaining sum $R$ try each integer
\[
 a_{j-1}\le a_j\le\lfloor R/(n-j+1)\rfloor
\]
and subtract it before advancing. At $j=n$ take $a_n:=R$ if $R\ge a_{n-1}$. To assign the index it suffices to test the nonempty subsets omitting $n$, since complementary splits reflect the same interval. For the lift use all subsets. Start the empty sum at zero and form each subset sum by adding its last entry to the preceding subset sum. At each $Z$ take the integer part of $10^{14}$ times the fraction in Definition~\ref{def:ladder_weight}. The counts before and after assignment, the integer contributions at $Z=740$ and the integer contributions over the full range are respectively
\[
\begin{array}{r|rr|r|r}
5&5423611&4550602&9942737835746&1517508440064867\\
6&19196978&17698157&2601276177074&419986793525051\\
7&7384946&7083058&1833788971271&296875914817982\\
8&5054427&4951007&646489327574&94314253535024\\
9&2014336&1988250&38307723887&8031443635195
\end{array}
\]
Summing the last entries gives the stated integer.
\end{proof}

\begin{definition}[A common level on all intervals]\label{def:ladder_level}
Use the selections and costs of Definition~\ref{def:residue_cost} with one positive length $q_J$ per interval. On every interval and every leg use the level for $v\le1$ in Definition~\ref{def:enlarged_levels}. Retain $F_J$ and $\mathcal A_i$ of Definition~\ref{def:residue_sum}. Set
\[
 H_i:=\sum_{\mathcal A_i}q_J,\quad U_i:=H_i/(1-z_i),\quad
 X_i:=\sum_{\mathcal A_i}q_J F_J,\quad Y_i':=\sum_{\mathcal A_i}q_J/F_J .
\]
\end{definition}

\begin{definition}[Combined weights on a group zero row]\label{def:ladder_marks}
In increasing order of $(N_k^+,k)$ write the indices as $k_1,\ldots,k_{160}$. For $H_i>0$ in group zero put $l_a:=\max(e+1,i-N_{k_a}^+)$, $g:=k_a/2000$ and $b:=1/2000$. Define
\[
 m_a':=b/((g+b)(1-g-b))+M_{k_a}^*(z_i)+W_{k_a}(z_i).
\]
\end{definition}

\begin{definition}[Payment on nested sets]\label{def:ladder_pay}
Put $w_a:=\sum_{b=a}^{160}m_b'$, $A_a:=w_a/(1-z_iw_a)$, $A_{161}:=0$ and
\[
 G_i':=\frac{z_i^2}{(1-z_i)^2}\sum_{a=1}^{160}(A_a-A_{a+1})(Y_i'-H_i^2/X_{l_a}).
\]
Use zero on the other rows. For $U_i>0$ put $b_i':=U_iG_i'/((1+U_i)(U_i(1+U_i)-G_i'))$ and put $b_i':=0$ otherwise.
\end{definition}

\begin{lemma}[Projection on successive differences]\label{lem:ladder_projection}
On a group zero row with $H_i>0$ and $z_iw_1<1$, the two price squares in Lemma~\ref{lem:semiprime_triple_joint_projection} supply at least $r_i^2G_i'$ for every real short coefficient $r_i$. These bounds add over the rows.
\end{lemma}
\begin{proof}
Use the two components $W:=(R_v,T_v)$ and the short vectors $\sigma_i$ in Lemma~\ref{lem:semiprime_triple_joint_projection}. Denote summation with weights $q_JF_J$ by $\int$. Keep one mark per index, consisting of the disjoint union of the semiprimes, the two regions in Lemma~\ref{lem:poly_mass} and the assigned cells of Lemma~\ref{lem:ladder_moments}. For mark $a$ let $\tau_a$ be the lifted short $S_i$ on this part of the second component. Its squared norm $\nu_a$ is at least $m_a'$ by Lemmas~\ref{lem:edge_incidence} and~\ref{lem:ladder_weight}. The semiprime term uses the minimum of the density on that band. As in Lemma~\ref{lem:poly_mass} one may first use interior approximations with truncated lower weights and then take limits.

On $I_a:=\mathcal A_{l_a}$ the omitted exterior terms pair to zero. Indeed if $J\in I_a$ then the row $l_a$ is selected, and for each omitted exterior degree $j$ of group $s$ one has $(l_a+j)h\le C_{0s}$. Therefore $(i+j)h\le C_{0s}+N_{k_a}^+h$. The mixed entry with the selected exterior equals that with the full exterior. Since both levels are fixed across prices, for a constant $u_a$ we obtain
\[
 (W,\tau_a)=u_a-\nu_a r_i t(J),\qquad
 t(J):=\frac{z_i\mathbf1_{J\in\mathcal A_i}}{(1-z_i)F_J}.
\]
Also $(W,\sigma_i)=0$ on every interval by the ordinary diagonal identity.

In the weighted interval space let $P_a$ project onto functions supported on $I_a$ with integral zero. Put $P_0:=0$ and $v_a:=(P_a-P_{a-1})t$. The sets $I_a$ increase by the prefix property. Thus the $v_a$ are orthogonal and $\int tv_a=\int v_a^2$. Set
\[
 f_a:=-\sum_{j\le a}\frac{v_j}{1-z_iw_j},\qquad
 D:=\sum_a m_a'f_a,\qquad
 Z_i:=r_i(\sum_a (m_a'/\nu_a)f_a\tau_a-z_iD\sigma_i).
\]
Each $f_a$ has integral zero on $I_a$ and vanishes outside it. From the short Gram identities, $(\sigma_i,\tau_a)=\nu_a$, $\|\sigma_i\|^2=1/z_i$, and the $Z_i$ for different rows are orthogonal. Hence
\[
 \begin{aligned}
 \int(W,Z_i)&=r_i^2\sum_j A_j\int v_j^2,\\
 \int\|Z_i\|^2&\le r_i^2\int(\sum_a m_a'f_a^2-z_iD^2)
 =r_i^2\sum_j\frac{w_j-z_iw_j^2}{(1-z_iw_j)^2}\int v_j^2 ,
 \end{aligned}
\]
where the first identity cancels $u_a$ by centering, the inequality uses $(m_a')^2/\nu_a\le m_a'$, and the final identity collects each orthogonal difference. Both right sides agree. Expand $\int\|W-\sum_i Z_i\|^2\ge0$. The contribution of row $i$ is at least $r_i^2\sum_a A_a\int v_a^2$. Since
\[
 \int(P_at)^2=\frac{z_i^2}{(1-z_i)^2}(Y_i'-H_i^2/X_{l_a}),
\]
by subtracting the mean on $I_a$, summation by parts gives $r_i^2G_i'$.
\end{proof}

\begin{lemma}[Comparison with a common level]\label{lem:ladder_compare}
Use Lemma~\ref{lem:residue_prices} with nonnegative increments and $z_iw_1<1$ on selected group zero rows. In $b_i'$ use any $0\le g_i\le G_i'$ in place of $G_i'$ with $g_i<U_i$ for $U_i>0$. Then
\[
 P\ge m_*+\sum_i d_i( U_i/(1+U_i)+b_i')-
 \sum_J q_J(\sum_{a=0}^3s_a)\sum_{a=0}^3 X_a(J)/s_a ,
\]
where $d_i$ denotes the mass increment including the group, and $X_a(J)$ the exterior cost of Definition~\ref{def:residue_cost}.
\end{lemma}
\begin{proof}
For each interval use the four projection bounds in Lemma~\ref{lem:residue_prices} at the first choice of levels. There is no restriction on $q_J$ since each interval identity is multiplied by its own positive coefficient. With actual row mass $m_i$ and arbitrary $r_i$, take the coefficient $\sqrt{m_i}-U_i r_i$ in the global prime square as in Lemma~\ref{lem:incidence_variance}. Include Lemma~\ref{lem:ladder_projection} once. Any reduction of $G_i'$ discards a nonnegative multiple of $r_i^2$. Zero mass rows may be omitted. The available reward is then
\[
 m_i-(\sqrt{m_i}-U_i r_i)^2-(U_i-g_i)r_i^2.
\]
For $U_i>0$ take $r_i:=U_i\sqrt{m_i}/(U_i(1+U_i)-g_i)$. Substitution gives $m_i(U_i/(1+U_i)+b_i')$. This optimization needs only $g_i<U_i$. For $U_i=0$ use $r_i:=0$. Each $b_i'$ is nonnegative by the variance identity. On group zero use $m_i\ge d_i$ for this extra part. The other short coefficients decrease in group order since selection is initial and the levels decrease. The exterior coefficients have the order proved in Lemma~\ref{lem:residue_prices}. Summation by parts therefore gives the claim directly with the actual selected lengths.
\end{proof}

\begin{definition}[Two radial choices for the common level]\label{def:ladder_radial}
Let $A$ be the profile of Definition~\ref{def:residue_radial}. For $B'$ replace $v'_{lru}$ by $v''_{lru}$ from Tables~\ref{tab:ladder_grade_zero_products_zero_to_five}--\ref{tab:ladder_grade_two_products_thirty_to_thirty_five} at the same nodes. Keep the products, groups, corrections and matrices $T_0,\ldots,T_3$. Apply Definition~\ref{def:response_increments} separately to each profile.
\end{definition}

\begin{lemma}[New radial mass]\label{lem:ladder_norm}
Profile $B'$ satisfies $I>1$, $m_* > .73130237437428204$ and
\[
 1.02629533892624188<G<1.02629533892624189.
\]
\end{lemma}
\begin{proof}
Use the integer products of Lemma~\ref{lem:response_mass} with the new radial integers. The largest magnitude is $44777000$. Hence the height bound $4478$ and the same erasure bound apply. The computed $I$ differs from $1.00139738557651454$ by less than $10^{-17}$. The sum of absolute normalized entries in each grade for each of the $26$ choices is less than $1.025$, so the allowance $10^{-42}$ in that lemma suffices. The ordinary grade sums before shortening are within $10^{-17}$ of
\[
 1.02149574488966371,\qquad .00448907699222316,\qquad .00031051704435500 .
\]
Sum the lower and upper entries through $8192$ and the lower entries through $5645$. For the nine increments repeat the two minima and count tests of Lemma~\ref{lem:residue_mass} with the same cutoff $39$. They are nonnegative at every degree. Their sums from degree $5646$, rounded down in units of $10^{-12}$ in group order, are
\[
\begin{array}{rrrrr}
289380698742&3531669915&1131164671&541955868&46147945\\
1765786&315850211&43692011&19397&
\end{array}
\]
This proves the bounds with the same normalization throughout.
\end{proof}

\begin{definition}[Lengths for the first radial choice]\label{def:ladder_first}
For $A$ use the selections of Lemma~\ref{lem:residue_base}. Put $j:=\min(15,\lfloor(7168-n_0)/60\rfloor)$ on each interval and $q_J:=|J|c_j/10^4$. Starting at zero, use
\[
\begin{array}{rrrrrrrr}
10416&8777&9773&9353&9264&9319&9345&9473\\
9650&9582&9856&9876&9759&10311&7152&21048
\end{array}
\]
for the successive $c_j$.
\end{definition}

\begin{definition}[Lengths for the second radial choice]\label{def:ladder_second}
For $B'$ repeat the maximization in Lemma~\ref{lem:residue_base} with its original two levels, tie rule and subdivision, using the new increments. Keep the resulting selections. Use the preceding length rule with
\[
\begin{array}{rrrrrrrr}
10384&8818&9801&9331&9290&9294&9408&9473\\
9660&9599&9885&9860&9820&10042&7980&22968 .
\end{array}
\]
\end{definition}

\begin{lemma}[Costs at the fixed levels]\label{lem:ladder_base}
Recompute the four prices $s_a$ by the square root rule of Lemma~\ref{lem:residue_base} at the common levels of Definition~\ref{def:ladder_level}. Before adding the $b_i'$ terms, the bound in Lemma~\ref{lem:ladder_compare} exceeds $.99835627115285102$ for $A$ and $.99836388910493362$ for $B'$.
\end{lemma}
\begin{proof}
In the selection for $B'$ use the $107$ vectors and $1523$ choices of $n_0$. Before changing any lengths or levels, the block sums of Lemma~\ref{lem:residue_base}, in the same order and units after rounding down, are
\[
\begin{array}{rr}
2294001795475034&14019822421161308\\
6835419051658998&2610538057850939\\
717546835771891&176866628279289\\
41591314095150&9543931171946\\
2652085872173&128840391465
\end{array}
\]
For both profiles evaluate the exterior costs again at the levels for $v\le1$, rounding each summand up at $33$ places. Use their integer totals in the rule for $s_a$, including the successive lower constraints. Since $10^{33}X_a(J)\le s_a^2$, an upper charge is $10^{-33}q_J(\sum_a s_a)^2$. The new lengths are exact. For each short row compute $H_i$ by adding the new lengths at its selected endpoints and taking suffix sums in the degree. Round $d_i H_i/(1-z_i+H_i)$ down at $27$ places. In units of $10^{-17}$ the total rewards rounded down and total charges rounded up are
\[
\begin{array}{c|rr}
 A&26910566712744306&523619123490275\\
 B'&27238968141977232&532816668912074
\end{array}
\]
Add the corresponding early bounds of Lemmas~\ref{lem:residue_mass} and~\ref{lem:ladder_norm} and subtract the charges.
\end{proof}

\begin{lemma}[Full comparison on the nested sets]\label{lem:ladder_ratio}
The two profiles of Definition~\ref{def:ladder_radial} satisfy
\[
\begin{array}{c|cc}
 &P>& L/B<\\ \hline
 A&.99910523619648504&1.034906521310\\
 B'&.99912777424042565&1.033170356238
\end{array}
\]
\end{lemma}
\begin{proof}
Use the selections, lengths and recomputed prices of Lemma~\ref{lem:ladder_base}. At each group zero degree use $Z:=\lfloor2000 z_i\rfloor$. Add the weights in Lemmas~\ref{lem:poly_ratio} and~\ref{lem:ladder_counts} separately for each $k$, retaining their $14$ decimal places. Include the semiprime weights exactly. Use the suffix sums of Definition~\ref{def:ladder_pay} in the order given by Definition~\ref{def:ladder_marks}. On all $1523$ rows of either profile one finds $w_1<.694$, so $z_iw_1<1$.

Round $q_JF_J$ and $q_J/F_J$ down at $26$ places before summing for $X_i$ and $Y_i'$, respectively. Keep $H_i,U_i$ exact. All the required lower endpoints of $X_i$ are positive. For each $a$ round
\[
 (A_a-A_{a+1})(z_i/(1-z_i))^2(Y_i'-H_i^2/X_{l_a})
\]
down at $27$ places and clip below at zero. This is a lower bound since $A_a\ge A_{a+1}$, both rounded sums enter increasingly and the true variance is nonnegative. Write $g_i$ for the sum of the resulting terms. The exact payment formula may use $g_i$ in place of $G_i'$ since Lemma~\ref{lem:ladder_projection} then supplies at least this much in the coefficient of $r_i^2$. The checks $g_i<.200U_i$ for $A$ and $g_i<.206U_i$ for $B'$ suffice for the optimization in Lemma~\ref{lem:ladder_compare}.

Round each $d_{i0}U_i g_i/((1+U_i)(U_i(1+U_i)-g_i))$ down at $21$ places. Consecutive totals starting at $5646$, shortened down to $17$ places through the given endpoints, are
\[

\]
Summing before shortening gives at least $.00074896504363402$ and $.00076388513549203$. Adding to Lemma~\ref{lem:ladder_base} gives the two prime bounds. The budget floors are $.02563314160039855$ and $.02629533892624188$. The loss ceilings are $.02652790540391352$ and $.02716756468581624$ by $L=G-P$. Multiplying each budget floor by the asserted ratio bound and subtracting its loss ceiling gives respectively $158949006810050$ and $803156615484744$ in units of $10^{-29}$.
\end{proof}

\clearpage
\begin{table}[p]
\centering
%
\caption{Radial integers $v''_{lru}$ for grade $l=0$ and products $0\le r\le 5$.}
\label{tab:ladder_grade_zero_products_zero_to_five}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v''_{lru}$ for grade $l=0$ and products $6\le r\le 11$.}
\label{tab:ladder_grade_zero_products_six_to_eleven}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v''_{lru}$ for grade $l=0$ and products $12\le r\le 17$.}
\label{tab:ladder_grade_zero_products_twelve_to_seventeen}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v''_{lru}$ for grade $l=0$ and products $18\le r\le 23$.}
\label{tab:ladder_grade_zero_products_eighteen_to_twenty_three}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v''_{lru}$ for grade $l=0$ and products $24\le r\le 29$.}
\label{tab:ladder_grade_zero_products_twenty_four_to_twenty_nine}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v''_{lru}$ for grade $l=0$ and products $30\le r\le 35$.}
\label{tab:ladder_grade_zero_products_thirty_to_thirty_five}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v''_{lru}$ for grade $l=1$ and products $0\le r\le 5$.}
\label{tab:ladder_grade_one_products_zero_to_five}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v''_{lru}$ for grade $l=1$ and products $6\le r\le 11$.}
\label{tab:ladder_grade_one_products_six_to_eleven}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v''_{lru}$ for grade $l=1$ and products $12\le r\le 17$.}
\label{tab:ladder_grade_one_products_twelve_to_seventeen}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v''_{lru}$ for grade $l=1$ and products $18\le r\le 23$.}
\label{tab:ladder_grade_one_products_eighteen_to_twenty_three}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v''_{lru}$ for grade $l=1$ and products $24\le r\le 29$.}
\label{tab:ladder_grade_one_products_twenty_four_to_twenty_nine}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v''_{lru}$ for grade $l=1$ and products $30\le r\le 35$.}
\label{tab:ladder_grade_one_products_thirty_to_thirty_five}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v''_{lru}$ for grade $l=2$ and products $0\le r\le 5$.}
\label{tab:ladder_grade_two_products_zero_to_five}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v''_{lru}$ for grade $l=2$ and products $6\le r\le 11$.}
\label{tab:ladder_grade_two_products_six_to_eleven}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v''_{lru}$ for grade $l=2$ and products $12\le r\le 17$.}
\label{tab:ladder_grade_two_products_twelve_to_seventeen}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v''_{lru}$ for grade $l=2$ and products $18\le r\le 23$.}
\label{tab:ladder_grade_two_products_eighteen_to_twenty_three}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v''_{lru}$ for grade $l=2$ and products $24\le r\le 29$.}
\label{tab:ladder_grade_two_products_twenty_four_to_twenty_nine}
\end{table}

\begin{table}[p]
\centering
%
\caption{Radial integers $v''_{lru}$ for grade $l=2$ and products $30\le r\le 35$.}
\label{tab:ladder_grade_two_products_thirty_to_thirty_five}
\end{table}
\clearpage

\subsection{A common level with the refined prefix}
\begin{definition}[Levels and lengths for the refined groups]\label{def:common_fine}
Use profile $A$ of Definition~\ref{def:ladder_radial} with the groups, first signal and lower halves of Definitions~\ref{def:fh_prefix}, \ref{def:fh_signal} and~\ref{def:fh_half}. Use the common levels of Definition~\ref{def:ladder_level} throughout, including the choice of selections. Before splitting the exterior repeat the maximization of Lemma~\ref{lem:fh_price} at these levels, with $Q_i(v):=v/(1-z_i+v)$ in Definition~\ref{def:response_rewards} and the interval rewards of Lemma~\ref{lem:residue_prices}. Keep the maximizing selections and prices $s_a$.

Number the $1192$ intervals in increasing order starting at zero. For interval $J$ of number $u$ put
\[
 q_J:=10^{-10}\lfloor 10^{10}|J|c_{\lfloor u/128\rfloor}/100\rfloor,
 \qquad (c_0,\ldots,c_9):=(104,124,92,95,96,97,98,96,149,165).
\]
Use these lengths in $H_i,U_i,X_i,Y_i'$ of Definition~\ref{def:ladder_level}, retaining the group in the short index $i$.
\end{definition}

\begin{lemma}[Comparison before the marked terms]\label{lem:common_fine_base}
Before adding the marked terms, the short rewards less exterior costs, including the early mass and the lower-half saving, exceed $.99844218865031071$. The two squares of Lemma~\ref{lem:semiprime_triple_joint_projection} remain available on the split exterior.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:fh_signal} and the first choice of ordinary levels in Lemma~\ref{lem:enlarged_ordinary}. For each interval apply the square identity in Lemma~\ref{lem:ladder_compare} with coefficient $q_J$. No ordering of lengths is required. Use the unsplit charges for summation by parts. Separate the saving on $\Delta_J$ exactly as in Lemma~\ref{lem:fh_price}, multiplying by $q_J$ instead of $|J|$. The saving has positive coefficient by $s_0\le4000s_1$, $4000K_0D_j/.5851<2$ and $1/z_{j0}>2$. This argument applies before optimizing the short coefficients, so the two squares remain available.

Use the increments of Lemma~\ref{lem:fh_price}. For selection use the $107$ vectors, the $1523$ choices of $n_0$, the $33$ decimal places and tie rule of Lemma~\ref{lem:residue_base} with first index $14665$ on $r+s\le6$. Evaluate the four charges on the unsplit columns. Sum $d_iH_i/(1-z_i+H_i)$ rounded down at $27$ places over the shorts in each group. For the charges sum $10^{-33}q_J(\sum_{a=0}^3s_a)^2$ in the ten length blocks. This dominates the unsplit costs by the four square root inequalities of Lemma~\ref{lem:ladder_base}. In units of $10^{-12}$ the rewards rounded down and charges rounded up are respectively
\[
 \begin{array}{rrrr}
 265447300228&2938894276&543521341&69413574\\
 1493502&6839&106027403&39393681
 \end{array}
\]
\[
 \begin{array}{rrrr}
 73914568&735652474&2468417667&1702275604\\
 197768117&30860687&4080621&444771\\
 64914&260&&
 \end{array}
\]
The $839$ nonempty differences $\Delta_J$ give at least $.000022822229$ by the upper slab formula and the $27$-place rounding of Lemma~\ref{lem:fh_price} with the new lengths. Add $.73448679526031071$ from Lemma~\ref{lem:residue_mass} and use the two totals $.269146050844$ and $.005213479683$.
\end{proof}

\begin{definition}[Weights through nine primes]\label{def:common_fine_cell}
Keep the cells of Definitions~\ref{def:fh_cell}--\ref{def:fh_pick} and add $(p,N)=(8,140),(9,112)$. For row $i$ in group zero and index $k$, take the semiprime weight $2000/((k+1)(1999-k))$ and the seven separate sums of Lemma~\ref{lem:fh_cell} at $z_i$ on cells assigned to $k$. Round each of the eight quantities down at $27$ decimal places and add. Use this sum as $m_a'$ in Definitions~\ref{def:ladder_marks} and~\ref{def:ladder_pay}, ordering by $(n_k,k)$ and using $l_a:=\max(5646,i-n_{k_a})$ with the shifts of Definition~\ref{def:fh_shift}.
\end{definition}

\begin{lemma}[Successive differences on the refined groups]\label{lem:common_fine_marks}
With Definition~\ref{def:common_fine_cell} the payment $\sum_i d_{i0}b_i'$ of Lemma~\ref{lem:ladder_compare} may be added to Lemma~\ref{lem:common_fine_base} whenever the same bounds on $z_iw_1$ and $g_i$ hold.
\end{lemma}
\begin{proof}
For the two additional orders use the proof of Lemma~\ref{lem:fh_split}. The exponents exceed $1/140>.0009$. Each side of a fixed split is a convolution on interior boxes, with one prime interval giving the short coefficient estimate used there and the remaining factors having bounded multiplicity. The same nonunit and auxiliary prime estimates apply, and at most $512$ subset terms enter the lift. The slice volume, symmetric averaging, and interpolation between $\lfloor pNz_i\rfloor$ and its successor in Lemma~\ref{lem:fh_cell} apply for both new values of $p$. Products of different orders are disjoint. At each order take only one assignment per cell and use interior approximations as in Lemma~\ref{lem:fh_total}.

On $\mathcal A_{l_a}$ an omitted part of degree $j$ and group $s$ satisfies $l_a h+t_{js}\le C^*_{0s}$. Hence $ih+t_{js}\le C^*_{0s}+n_{k_a}h$. Thus the marked mixed entry equals the one with the full exterior. Both lifts are fixed across all prices, so one constant suffices on the whole of $\mathcal A_{l_a}$, including for products of three or more primes. The marked short diagonal dominates $m_a'$ and the sets increase in $a$. Lemma~\ref{lem:ladder_projection} therefore applies with these weights. Use its orthogonal differences once, then optimize the short coefficients as in Lemma~\ref{lem:ladder_compare}. The lower-half saving is unchanged since it uses only the exterior costs. This proves the claim.
\end{proof}

\begin{lemma}[Full ratio at the refined common levels]\label{lem:common_fine_total}
For Definition~\ref{def:common_fine},
\[
 P>.99927283887431071,\qquad L/B<1.028368007.
\]
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:common_fine_marks}. Enumerating the nondecreasing integer lists by Lemma~\ref{lem:ladder_counts} with the sizes and assignment of Definition~\ref{def:common_fine_cell} gives the five counts of Lemma~\ref{lem:fh_total} followed by $47095448$ and $23925589$. As a check, at $z=.37$ the sum of the seven rounded cell weights over all indices, excluding the semiprimes, is
\[
 365658189987623238829968301\cdot10^{-27}.
\]
For a group zero row put $p_i:=z_i/(1-z_i)$. In the increasing order of the marks define
\[
 V_a:=p_i^2(Y_i'-H_i^2/X_{l_a}),\qquad V_0:=0 .
\]
Then $G_i'=\sum_{a=1}^{160} A_a(V_a-V_{a-1})$ by summation by parts. Use exact $H_i$ and round each $q_J F_J,q_J/F_J$ outwards at $26$ places before summing. For the first difference take the lower endpoints of $Y_i',X_{l_1}$. For $a>1$ take
\[
 p_i^2H_i^2(1/X_{l_{a-1}}^+-1/X_{l_a}^-).
\]
Clip the differences below at zero by nesting and the variance identity. Multiply by the exact $A_a$, round down at $27$ places and sum to obtain $g_i$. The $1523$ rows satisfy $z_iw_1<.258$ and $0\le g_i<.213U_i$. Round $d_{i0}b_i'$ down at $21$ places using $g_i$. Consecutive block totals beginning at $5646$, rounded down in units of $10^{-12}$, are
\[
\begin{array}{r|r@{\qquad}r|r}
 6299&34471&6499&795327\\
 6699&14080009&6899&272478738\\
 7099&454384435&7168&88877244
\end{array}
\]
Add $.000830650224$ to Lemma~\ref{lem:common_fine_base}. By Lemma~\ref{lem:residue_mass}, $L<.02636030272608785$ and $B>.02563314160039855$. Multiplication of this budget floor by $1.028368007$ and subtraction of the loss ceiling gives $1466279726918985/10^{26}$.
\end{proof}

\begin{definition}[Refined tests on the second profile]\label{def:frame_profile}
Use $B'$ of Definition~\ref{def:ladder_radial} with the tests of Definition~\ref{def:fh_prefix} and the signals of Definition~\ref{def:fh_signal}. Keep the selections of Definition~\ref{def:ladder_second}, computed before changing the tests. Use the common levels of Definition~\ref{def:ladder_level}. Write $d_{js}$ for the new increments of Definition~\ref{def:response_increments}.
\end{definition}

\begin{definition}[Exterior split at the first signal]\label{def:frame_split}
Form $A_0$ with $C^*$ and keep $A_1,A_2,A_3$ as in Definition~\ref{def:residue_cost}. Put $j:=14666-n_0$. If $7168<j\le8192$ and either $n_7=e$ or $(n_7+j)h\le C^*_{70}$, remove the lower half of $(j,0)$ from $A_0$ only, as in Definition~\ref{def:fh_half}. Use $W_j$ of Lemma~\ref{lem:fh_price} computed for $B'$ and set $a_j:=(d_{j0}-W_j)_+$ on this split.
\end{definition}

\begin{lemma}[Charging the split before choosing the prices]\label{lem:frame_charge}
On each split, in the unsplit costs for $C^*$ one may replace $d_{j0}$ by $d_{j0}-a_j$ in $X_0$ and add $K_0D_ja_j/.5851$ to $X_1$. The two price squares remain available for the reduced $A_0$.
\end{lemma}
\begin{proof}
The index of the first comparison for group zero against groups $0$ through $6$ is $14665$. The whole degree $j$ was charged since $n_0+j=14666$. Its lower part satisfies $(n_r+j-1/2)h\le14665.5h=.52990576171875<.529906$ for each active $r\le6$. Group $7$ satisfies the unsplit test when active. Lemma~\ref{lem:fh_signal} therefore applies on this lower part. Both halves are in $A_1$ since the group zero cutoff there is $14643$. The three differences are still disjoint.

For fixed allowable prices the charge per unit mass on the unsplit degree minus that on the moved part, before multiplication by $\sum_b s_b$, is
\[
 \frac{1}{s_0z_{j0}}-\frac{K_0D_j}{.5851s_1}>0
\]
since $1/z_{j0}>2$, $s_0\le4000s_1$ and $4000(.000231)(1.01)<2(.5851)$. The actual group zero mass is at least $d_{j0}$. The entire upper half of grade zero has mass at most $W_j$. Thus the difference can be credited on $a_j$ before applying summation by parts to the unsplit charges. This gives the two replacements. The ordinary Gram identity applies to the split since the added boundary is null. The short and exterior squares are formed with precisely this new selection, as in Lemma~\ref{lem:fh_price}. The proof holds for each choice of prices satisfying the three inequalities of Lemma~\ref{lem:residue_prices}, so they may be chosen after the replacements.
\end{proof}

\begin{definition}[One rule for three through nine factors]\label{def:frame_products}
Use Definitions~\ref{def:ladder_simplex} through~\ref{def:ladder_weight} also for $n=3,4$, taking $M:=2000$ and $a_1\ge5$ for triples, $M:=1000$ and $a_1\ge3$ for quadruples. Retain the assignments by $N_k^+$ for every $n$. Write $\widehat W_k$ for the total over $3\le n\le9$ and $\widehat N_k:=N_k^+-2$.
\end{definition}

\begin{lemma}[Transfer across two indices]\label{lem:frame_transfer}
In Lemmas~\ref{lem:ladder_projection} and~\ref{lem:ladder_compare} use the costs of Lemma~\ref{lem:frame_charge}, $\widehat N_k$ in $l_a$, and $\widehat W_k$ in place of the entire sum $M_k^*+W_k$. The same bounds hold on the refined groups.
\end{lemma}
\begin{proof}
The refined prefix implies the original prefix, since decreasing the gap strengthens the pivot test. Groups $0$ through $6$ satisfy their corresponding old tests. Groups $7,8$ retain the tests used for their estimates. The ordinary and prime identities on shorts are unchanged under these restrictions by the same pairing arguments. All the estimates of Lemma~\ref{lem:fh_signal} depend on the tests and support, and apply to the bounded radial coefficients of $B'$.

Use the split of Lemma~\ref{lem:ladder_moments} on every assigned cell. For $n=3,4$ all primes exceed $x^{.0025}$. The auxiliary level $.002$ still suffices. At most $400$ primes in a modulus affect the mean, giving total error $O(x^{.9975+o(1)})$ as in Lemma~\ref{lem:poly_split}. The lift has at most sixteen terms with extraction error $O(x^{-.0025})$ per term. The slice proof of Lemma~\ref{lem:ladder_weight} uses only the sum of offsets, symmetry and positivity of the integer parts. It applies with the stated lower endpoints. These cells replace both former regions in full. Different numbers of prime factors are disjoint and a cell with several admissible splits has only one assigned index.

The smallest $N_k^+$ is $2$. For a selected group zero degree $l:=\max(e+1,i-\widehat N_k)$ every omitted exterior piece of degree $j$ in group $s$ satisfies
\[
 (l+j)h\le C_{0s}+2h,\qquad (i+j)h\le C_{0s}+N_k^+h .
\]
For the first inequality, the unsplit thresholds with $s\le6$ increase from $.529852$ to $.529906$, by less than $2h$. On a removed half the whole degree satisfies $l+j\le14666$ and $14664h\le.529852$. The other thresholds are unchanged. The second inequality follows from $i-l\le N_k^+-2$. Thus even the whole degree endpoint lies in the old mixed range of Lemma~\ref{lem:edge_incidence}. In particular the marked pairing with the selected exterior equals that with the full exterior. Subtracting two from all the indices preserves the order of the nested sets. The orthogonal differences and the short optimization now apply with the new weights and costs.
\end{proof}

\begin{definition}[Block lengths]\label{def:frame_lengths}
Set $q_J:=|J|c_b/10^4$ for $b:=\min(45,\lfloor(7168-n_0)/20\rfloor)$. Starting at $b=0$, use the successive integers
\[
\begin{array}{rrrrrrrrrr}
11492&8127&9555&9118&9278&9461&9479&9540&10176&9361\\
9381&9382&9406&9392&9500&9298&9469&9546&9558&9688\\
9597&9781&9697&9669&10029&9318&9922&9283&9837&9773\\
9846&9857&10036&9879&9575&9875&9844&9914&9761&9932\\
9771&9998&9416&12312&800&23451&&&&
\end{array}
\]
\end{definition}

\begin{lemma}[Mass and charges after the split]\label{lem:frame_base}
For Definitions~\ref{def:frame_profile}, \ref{def:frame_split} and~\ref{def:frame_lengths}, the lower bound before the contribution of the nested sets exceeds $.99845397920079510$.
\end{lemma}
\begin{proof}
The ordinary mass and early reward are those of Lemma~\ref{lem:ladder_norm}. Use the added pair $(.000010,4)$ and the exponent cutoff $65$ only in the order-three minimum as in Lemma~\ref{lem:fh_price}. For the added input each kernel has coefficient sum below $1.1$ by summing the $8192$ nonnegative entries. The absolute normalized sum in each grade for this input is below $10^{-26}$. Thus the same $10^{-42}$ allowance suffices by Lemma~\ref{lem:response_mass}. The increments are all nonnegative. Their respective totals over $5646$ through $8192$, rounded down in units of $10^{-12}$, are
\[
\begin{array}{rrrrr}
289380507808&3531637076&1131164671&541955868&46147945\\
1765786&315840311&43925686&19397&
\end{array}
\]
In the ordinary grade zero product use the half slab in Lemma~\ref{lem:fh_price} for $W_j$. Its coefficients are nonnegative and bounded by the full slab coefficients. The sum of these upper bounds over $7169\le j\le8192$ lies between $.00563705400668534$ and $.00563705400668535$.

Of the $1192$ intervals, $845$ meet the split test and $839$ have $a_j>0$. Apply Lemma~\ref{lem:frame_charge} before rounding, with $K_0=.000231$ and $D_j$ evaluated at $.419664$. Round each exterior summand up at $33$ places, including the two pieces separately. Apply the successive square root rule of Lemma~\ref{lem:residue_base} to the four totals. Sum $10^{-33}q_J(\sum_b s_b)^2$ over the intervals. The ceilings in units of $10^{-17}$, grouped by $n_0$ with endpoints $6299,6499,6699,6899,7099,7168$, are
\[
\begin{array}{rrr}
8739454153&184960097240&3983633090096\\
70349119311559&249400105389290&205831107412257 .
\end{array}
\]
The ceiling before grouping is $529757664754593$. The short reward computed as in Lemma~\ref{lem:ladder_base} has floor $27244918147405899$ in these units. Adding the early reward and subtracting the charge proves the bound.
\end{proof}

\begin{lemma}[Full comparison with the refined prefix]\label{lem:frame_ratio}
The profile of Definition~\ref{def:frame_profile} satisfies
\[
 P>.99926543787823505,\qquad L/B<1.027935069551 .
\]
\end{lemma}
\begin{proof}
Apply the recursion of Lemma~\ref{lem:ladder_counts} with $a_0:=5$ for triples and $a_0:=3$ for quadruples. The counts before and after assignment, the integer contributions at $Z=740$ and the totals over $670\le Z\le829$ are
\[
\begin{array}{r|rr|r|r}
3&657697&267505&12270917444597&1893197910501272\\
4&20275736&13683467&7185519371002&1205385832975476 .
\end{array}
\]
The sum of $10^{14}\widehat W_k$ over all $160$ indices and $160$ levels is $5435300589054867$. Keep the semiprime term of Definition~\ref{def:ladder_marks} separately.

For each group zero degree form the suffix weights and the rounded sums of Lemma~\ref{lem:ladder_ratio} with the replacements of Lemma~\ref{lem:frame_transfer}. All needed lower endpoints of $X_l$ exceed $.10$. The checks on the $1523$ rows give $w_1<.730$ and $0\le g_i<.214U_i$. Thus the reduced payments are valid. In the same six degree blocks as in Lemma~\ref{lem:frame_base}, the floors in units of $10^{-17}$ after rounding each payment down at $21$ places are
\[
\begin{array}{rrr}
4399859010&66557745318&1151692596231\\
25704539778088&45234822570808&8983855194538 .
\end{array}
\]
Before grouping the floor is $81145867743995$. Adding this contribution once to Lemma~\ref{lem:frame_base} gives the stated score. We obtain
\[
 B>.02629533892624188,\qquad L<.02702990104800684,
\]
where the first bound follows from Lemma~\ref{lem:ladder_norm} and the second from $L=G-P$ with its upper endpoint for $G$. Multiplying the budget floor by $1.027935069551$ and subtracting the loss ceiling gives $672457684899588/10^{29}$.
\end{proof}

\begin{definition}[Choice of a mixed range]\label{def:bell_switch}
Keep the profile and prices of Lemma~\ref{lem:frame_base}. For $840\le k<1000$ set
\[
 D_k^*:=\max(\widehat N_k,n_k)
\]
with $\widehat N_k$ from Definition~\ref{def:frame_products} and $n_k$ from Definition~\ref{def:fh_shift}. Order the indices by $(D_k^*,k)$ and use $l_a:=\max(5646,i-D_{k_a}^*)$.
\end{definition}

\begin{definition}[Ordered cells through twelve factors]\label{def:bell_cells}
Use the cells of Definition~\ref{def:fh_cell} with $(p,N):=(n,M)$ and $3\le n\le12$. In increasing order of $n$ set
\[
 M:=2000,1000,400,250,160,140,112,92,78,68,
\]
respectively. Require $a_1\ge5$ for $n=3$ and $a_1\ge3$ for $n=4$. Use Definition~\ref{def:fh_pick} with $D_k^*$ for $n_k$. For each split keep its least minimizing band index. Assign the cell the least such index among the maximizing splits.
\end{definition}

\begin{definition}[Weights from adjacent integers]\label{def:bell_lift}
For each assigned cell use $Q:=nMz$, $W(Q)$ of Lemma~\ref{lem:fh_cell} and
\[
 y:=\lfloor 10^{15}M V_{nr} n^n/(\prod_t b_t!\prod_j(na_j+r))\rfloor,
 \qquad r:=M-\sum_j a_j,
\]
with $V_{nr},b_t$ as in Definitions~\ref{def:ladder_weight} and~\ref{def:ladder_simplex}. For each $(n,k)$ sum $10^{-15}y(W(Q)/Q)^2$ over its cells and round down at $18$ places.
\end{definition}

\begin{lemma}[Combining the two mixed ranges]\label{lem:bell_switch}
Lemma~\ref{lem:frame_transfer} holds using Definition~\ref{def:bell_switch} and taking $m_a'$ to be the exact semiprime weight of Definition~\ref{def:ladder_marks} plus the ten rounded sums of Definition~\ref{def:bell_lift} at $k_a$.
\end{lemma}
\begin{proof}
For an actual band $k$ and a selected group zero degree $l$, consider a piece of the exterior outside the reduced $A_0$. If $D_k^*=\widehat N_k$ and $i-l\le D_k^*$, the whole degree argument of Lemma~\ref{lem:frame_transfer} applies. Otherwise the physical endpoint satisfies $lh+t_{js}\le C^*_{0s}$. This includes every removed lower half by Lemma~\ref{lem:frame_charge}. Hence $ih+t_{js}\le C^*_{0s}+n_kh$ for $i-l\le D_k^*=n_k$. Apply Lemma~\ref{lem:fh_split} in this case.

For the larger orders, all factors exceed $x^{.0025}$. Both sides on an interior box are convolutions as in Lemma~\ref{lem:ladder_moments}. The estimate of the coprime mean in Lemma~\ref{lem:frame_transfer} still applies, and at most $4096$ terms now enter the lift. The auxiliary level $.002$ is smaller than every factor exponent. Thus both mixed comparisons extend to each such box by the same estimates. On each assigned cell take one maximizing split and cut at the band endpoints. The actual band on each open piece has shift at least the assigned one. The two arguments may be chosen separately on these pieces since both give the same vanishing identity. The short diagonal is the integral with the full squared lift in either case.

For a subset of size $p$ the sum of its offsets has mean $pr/n$ and lies between $\max(0,r+p-n)$ and $\min(r,p)$. The chord and convexity bounds of Lemma~\ref{lem:fh_cell} therefore apply with no restriction on $n$ in the stated range. The symmetric product inequality of Lemma~\ref{lem:ladder_weight} gives the factor before rounding in $y$. Rounding down and integrating over the ordered cell gives the asserted lower weight. The semiprimes are disjoint from all ten orders. Since each cell is assigned only once, the nested projections add as in Lemma~\ref{lem:ladder_projection}.
\end{proof}

\begin{lemma}[Evaluation of the ten sums]\label{lem:bell_count}
At $z=.37$ the sum in Definition~\ref{def:bell_lift} over all orders and indices is $.366449719826006589$. There are $212112902$ assigned cells.
\end{lemma}
\begin{proof}
Apply the recursion of Lemma~\ref{lem:ladder_counts} with the stated lower endpoints for $a_1$ and with $1\le r<n$. To test a subset of size $p$ with sum $s$ of integer parts, form
\[
 x:=s+\max(0,r+p-n),\qquad v:=s+\min(r,p).
\]
Discard this split if $2000x<840M$ or $2000v>1160M$. Otherwise minimize $D^*_{\min(j,1999-j)}$ for $\lfloor2000x/M\rfloor\le j<\lceil2000v/M\rceil$. These indices are precisely those met by the shorter exponent, by reflection about $1/2$. Maximize over the splits, keeping only one representative for the resulting shift. One may omit the last factor from the subsets in this test.

For evaluation at any $z$ put $q:=\lfloor Q\rfloor$ and $\theta:=Q-q$. Use all subsets in the lift. At $t=q,q+1$ bound the positive part for this subset below by $(t-ns-pr)_+$ and above by the chord between $nx$ and $nv$ at $ns+pr$, using equality for $x=v$. Sum with the signs of Lemma~\ref{lem:fh_cell}, reversing the endpoints for a negative sign. Denote the two selected nonnegative endpoint values for $W$ by $a,b$, using zero for both if no common sign is certified. Accumulate
\[
 (A,B,C):=\sum y(a^2,ab,b^2)
\]
separately for each $(n,k,q)$. The integer in units of $10^{-18}$ is the floor of $1000((1-\theta)^2A+2\theta(1-\theta)B+\theta^2C)/Q^2$. For the successive orders the counts before assignment, the counts after assignment and the sums of the integers at $.37$ are
\[
\begin{array}{r|rr|r}
3&657697&267505&123641876806914067\\
4&20275736&13683467&72700492883340876\\
5&35551111&29744163&103358935255894983\\
6&58178449&53595500&28445601920081326\\
7&31431100&30118405&24830866787516848\\
8&48088044&47095448&11080458915055035\\
9&24244313&23925589&1981302704582982\\
10&9328135&9258270&398546687191827\\
11&3288273&3271952&11589245811261\\
12&1157015&1152603&48619617384
\end{array}
\]
Summing over $n$ gives both claims.
\end{proof}

\begin{lemma}[Comparison through twelve factors]\label{lem:bell_ratio}
Definition~\ref{def:frame_profile} gives
\[
 P>.99930825632849010,\qquad L/B<1.026306703004 .
\]
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:bell_switch} with the selections, prices and lengths of Lemma~\ref{lem:frame_base}. The shifts increase over $\widehat N_k$ at $55$ indices and over $n_k$ at seven. Their minimum and maximum are $1$ and $319$. Evaluate the ten sums as in Lemma~\ref{lem:bell_count} at each exact $z_i$ in group zero. Use the weights of Lemma~\ref{lem:bell_switch} in the rounding procedure of Lemma~\ref{lem:ladder_ratio}. The lower endpoints for $X_{l_a}$ exceed $.10$, and $w_1<.752$ and $0\le g_i<.224 U_i$ on all $1523$ rows. Hence the optimization in Lemma~\ref{lem:ladder_compare} applies.

The floors in units of $10^{-17}$ after rounding each payment down at $21$ places, in the six successive blocks of Lemma~\ref{lem:frame_base}, are
\[
\begin{array}{rrr}
4605579944&69827333177&1208373012448\\
26967850392077&47703786316383&9473270135468 .
\end{array}
\]
Summing before the block rounding gives at least $.00085427712769500$. Stopping at nine factors gives the smaller floor $.00085360187665709$. Add the full payment once to the bound of Lemma~\ref{lem:frame_base}. This gives the stated score and
\[
 B>.02629533892624188,\qquad L<.02698708259775179,
\]
where the first bound uses the lower endpoint for $G$ in Lemma~\ref{lem:ladder_norm} and the second uses its upper endpoint in $L=G-P$. The margin after cross multiplication is $1225539902660752/10^{29}$.
\end{proof}

\begin{definition}[Score from varying only the ranges]\label{def:bell_ceiling}
Fix $P_0:=.99845397920079510$ and all data of Lemma~\ref{lem:bell_ratio} except the mixed ranges. For each group zero row keep the same total mark weight $w_i:=\sum_a m_a'$. Allow any nonnegative division of this weight and any nested selections containing $\mathcal A_i$. Write $S:=P_0+\sum_i d_{i0}b_i'$ for the resulting numerical expression of Definition~\ref{def:ladder_pay}.
\end{definition}

\begin{lemma}[Limit of varying the mixed ranges]\label{lem:bell_ceiling}
Every expression of Definition~\ref{def:bell_ceiling} satisfies
\[
 S\le .99958845958362405,\qquad 1+(1-S)/B>1.015650698305 .
\]
\end{lemma}
\begin{proof}
Write $Y_i^+$ for the sum of $q_J/F_J$ over $\mathcal A_i$ with each term rounded up at $26$ places. Set
\[
 R_i:=\frac{w_i}{1-z_iw_i}\frac{z_i^2}{(1-z_i)^2}Y_i^+ .
\]
In Definition~\ref{def:ladder_pay} the coefficients $A_a-A_{a+1}$ are nonnegative and sum to $w_i/(1-z_iw_i)$. Each subtracted mean term is nonnegative, independently of the range. Hence $G_i'\le R_i$. This uses only the total weight on the row.

For a quantitative bound, replace $w_i$ in $R_i$ by $cw_i$ and denote the result by $R_i(c)$. Compute $w_i$ by Lemma~\ref{lem:bell_count} including the separate exact semiprime sum of Lemma~\ref{lem:bell_switch}. For $c\in\{1,1.010,1.087,1.158,1.225\}$ direct substitution gives $cz_iw_i<1$ and $R_i(c)<.319U_i$. The payment $b_i'$ increases in its argument below $U_i$ since the numerator increases and the positive denominator decreases. Replace $G_i'$ in $b_i'$ by $R_i(c)$, round $d_{i0}b_i'$ up at $21$ places and the sum up at $17$ places. At $c=1$ the six separate ceilings in units of $10^{-17}$ are
\[
\begin{array}{rrr}
5979293212&84289270687&1442079606765\\
32140065157128&66699404355361&13076220599745 .
\end{array}
\]
Adding $P_0$ after rounding the ungrouped sum gives the following upper bounds for the expression with total weights at most $cw_i$ on each row.
\[
\begin{array}{c|ccccc}
c&1&1.010&1.087&1.158&1.225\\ \hline
 &.9995884596&.9996049102&.9997367035&.9998668903&.9999982027
\end{array}
\]
At $c=1$ the ungrouped ceiling before adding $P_0$ is $.00113448038282895$. This proves the first assertion. The second follows by division using $B<.02629533892624189$ from Lemma~\ref{lem:ladder_norm}. The restriction concerns the specified numerical expression. It gives no upper bound on the actual prime score.
\end{proof}

\subsection{Rough integers in the two price squares}
\begin{definition}[Fixed comparison]\label{def:rough_prices}
Use Definition~\ref{def:fh_prefix} and the unsplit selections and $s_a$ of Lemma~\ref{lem:fh_price}. Use Definition~\ref{def:ladder_level} with $q_J=|J|$. Write $z_i$ for a short level and $y$ for an exterior level.
\end{definition}
\begin{definition}[Exterior divisors]\label{def:rough_divisors}
Put $\eta=1/4$, $\mathcal D_y=\{d\le x^y:\mu^2(d)=1,\ (d,W)=1,\ P^+(d)\le x^\eta\}$, with $P^+(1)=1$. Write $G_y^*=\sum_{d\in\mathcal D_y}1/\phi(d)$ and $g_-(y)=y-2(y-\eta)_+^2$.
\end{definition}
\begin{definition}[Exterior lift]\label{def:rough_lift}
On an exterior piece of level $y$ use $L_y^*(m)=\sum_{d\mid m}\lambda_d^*$ on the detected integer $m$, where $\lambda_d^*=\mu(d)d\sum_{a\in\mathcal D_y,\ d\mid a}1/(G_y^*\phi(a))$. Keep the original short lifts and the auxiliary lifts of the three correction estimates.
\end{definition}
\begin{lemma}[Ordinary cost of the exterior lift]\label{lem:rough_lift}
The ordinary Gram remains diagonal. An exterior mass $m_j$ costs at most $m_j/g_-(y)$.
\end{lemma}
\begin{proof}
The exterior levels lie in $[.2139,.344]$ by Definition~\ref{def:enlarged_levels}. Since $y<2\eta$, each omitted squarefree integer has a unique prime above $x^\eta$. Its cofactor is smaller than this prime. Writing $G^0(t)$ for the unrestricted sum at exponent $t$ in Lemma~\ref{lem:pre_selberg}, we have
\[
 G_y^*=G^0(y)-\sum_{x^\eta<p\le x^y}\frac{G^0(y-\log_x p)}{p-1},\qquad
 \lim_{x\to\infty}\frac{G_y^*}{B_x}=g(y):=y-\int_{\min(y,\eta)}^y\frac{y-u}{u}\,du\ge g_-(y).
\]
Indeed the convergence for $G^0(t)/B_x$ is uniform on this compact interval by monotonicity and subdivision, including zero. Apply partial summation to the prime reciprocal sum and use $1/u\le4$ in the deduction.

The set is divisor closed. Thus $\lambda_1^*=1$, $|\lambda_d^*|\le d/\phi(d)$ and the lift equals one on primes of size $\asymp x$. Summing $\mu(d)$ over $r\mid d\mid a$ gives
\[
 \mu(r)\phi(r)\sum_{r\mid d}\lambda_d^*/d=\mathbf1_{r\in\mathcal D_y}/G_y^*.
\]
Consequently the independent auxiliary factor for two divisor sets $A,B$ is $G_{A\cap B}/(G_A G_B)$, where $G_A=\sum_{a\in A}1/\phi(a)$. This follows by expanding $(d,e)=\sum_{r\mid d,e}\phi(r)$ in the sum with denominator $[d,e]$. It applies also with an unrestricted short set. On the diagonal the factor is $1/G_A$.

In the counting estimate of Lemma~\ref{lem:enlarged_ordinary} the coefficient of an auxiliary least common multiple is still common to all retained assignments, divisor bounded and supported through the sum of the original levels in exponent units. Thus the smooth and completion estimates there apply unchanged. In the main term the two harmonic arrays are bounded by $1/G_A,1/G_B$. By Lemma~\ref{lem:pre_kernels}, telescoping the local errors costs
\[
 O\left(B_R^{-72}B_x^{-2}B_R^{37}\sum_{p>w_0}p^{-2}\right)=o(B_R^{-36}/B_x).
\]
The remaining independent factor is bounded after multiplication by $B_x$, so disjoint profiles stay orthogonal. The exterior diagonal is $m_j/g(y)$. Since $g_-$ increases on this interval and $1/g_->2$, the order of costs in Lemma~\ref{lem:residue_prices} is preserved.
\end{proof}

\begin{definition}[Five shifts]\label{def:rough_five}
Use $N=19,36,54,64,75$ in order. Take $1000b_N$ equal to $155$, $150$, $145$, $140$, $135$, respectively. In the same order take $2000u_N$ from $846$, $851$, $856$, $861$, $867$ and $100\nu_N$ from $141$, $145$, $149$, $154$, $159$.
\end{definition}
\begin{definition}[Mixed ranges]\label{def:rough_range}
Set $T=C^*_{0s}+Nh$, $a=\max(.419664+4Nh,.413520+7Nh)$, $I_0=.365$, $\lambda_0=1-2a$. Take $(r,d)=(2,.000011)$ for $s\le6$, $(2,.000191)$ for $s=7$ and $(1,.000061)$ for $s=8$.
\end{definition}
\begin{definition}[Short ranges]\label{def:rough_short}
Use $(r,T,g)$ from Lemma~\ref{lem:twelve_pair}, either $(1,.508995,.01066)$ or $(2,.52130,.00019)$. At modulus exponent $v$ above the classical range put $d=g+T-v+.000001$, $a=.4$, $\lambda_0=.2$ and $I_0=.35$.
\end{definition}

\begin{lemma}[Distribution on the five ranges]\label{lem:rough_ranges}
On the boxes below the bilinear range is $[a-10^{-9},1/2]$ and the smooth threshold is $I_0$.
\end{lemma}
\begin{proof}
Use the coefficient hypotheses of Lemmas~\ref{lem:pre_bilinear} and~\ref{lem:pre_single_smooth}, including auxiliary coprimality on the shorter coefficient. In the mixed comparison use the averaging construction of Lemmas~\ref{lem:enlarged_mean} and~\ref{lem:fh_split} with endpoint $T$. Here $T-.49999<.033$, so the subdivision with divisor $.000009$ needs at most $4000$ primes. Take $|\ell-T|<2\cdot10^{-9}$ and $\omega=(T-.5)/2+5\cdot10^{-8}$. For the lower pivots the mass removed is at most $T-\log_x q+o(1)$ and the new primes restore it to within $2\cdot10^{-9}+o(1)$. The upper tests of Lemmas~\ref{lem:fh_signal} and~\ref{lem:incidence_bands} still hold, since $T$ only increases. Thus the full modulus has order $r$ with gap $d$ and for $s\le6$ the retained part has order three with gap $.0000104$.

For $s=7,8$ use $\sigma=.5000005-a$. Direct substitution gives $68\omega+14d<.886$ and the two respective tests $56\omega+16d+4\sigma$, $54\omega+15d+5\sigma$ below $.999981$. For $s\le6$ and $a-10^{-9}\le\gamma\le.466$ we have
\[
 \max(12\omega+6d,16\omega+7d,.3+8\omega+3.2d)<\gamma-.000004,
 \qquad 2\gamma+4\omega+2d<.997255.
\]
In the three divisor choices of Lemma~\ref{lem:incidence_bands}, for $0<\epsilon<10^{-8}$ the first target exceeds $.055$, $\ell-\gamma>.063$, $U>.00138$ and $V>\gamma+2-4\ell-2d-58\epsilon>.300017$. The other ends use $2\ell-1>0$ and $4\ell-2-E'>.021$. The same interior retreats give the witnesses of Definition~\ref{def:pre_incidence_windows}.

For $.466\le\gamma\le.5$ use the first row of Lemma~\ref{lem:semivar_pair} at the weaker gap $.000061$ and target $T-.49980$. There $Q\ll x^{.067}$, $RQ^2\ll x^{.600}$ and $H_*\ll x^{.066}$. The doubled first power is at most $12T-5-3(.466)+.000755023<-.00585$. The next is below $-.335$ and the last below $-.000206$ for a split, or at most $-.00001$ for the whole factor.

For shorts take $\omega=(v-.5)_+/2+5\cdot10^{-8}$ and $\sigma=.10001$. At $v=.49999,.5,T$ the first and second tests are below $.727,.999502$, respectively. Affinity and fine fixed subdivision give the strict retreats. In all mixed and short cases $.25+7\omega+2d<I_0$ with margin above $.0008$. Use Lemma~\ref{lem:pre_single_smooth} through $1/2$, the bilinear estimate on the complementary factor through $.54$ when it has the auxiliary estimate, and direct counting above $.54$, costing $x^{1-.54+.534+o(1)}$. In the intermediate range with a smooth long factor the grouped coefficients used below have the required auxiliary estimate.
\end{proof}

\begin{lemma}[Three smooth factors on the five ranges]\label{lem:rough_three}
On the same families the three smooth factor estimate holds for pair sums at least $1-a-o(1)$ and residual exponent $t\le.116$.
\end{lemma}
\begin{proof}
Each smooth exponent is at most $a+o(1)<.433$ and at least $1-2a-o(1)$. Use the fourth moment in Definition~\ref{def:pre_moment_factors} as in the proof of Lemma~\ref{lem:widened_three_smooth_factors}. The extraction uses only order one on the original squarefree modulus, at target $.265$, with the same loss of at most the Fourier radical on reduction. For exponent $q$ test $s'=.265-d,.265$ and $t=0,.116$. Put $u=q-s'$, $l=u-s'$, $k=1+u-2q-t$ and
\[
 \mathcal D=\{2t-k-2l,2t-s'-2l,2t-k-l\}
 \cup\bigcup_{j\in\{t,2t-u/2\}}\{j+s'/2-k,j+(k+u-s')/2\}.
\]
For mixed rows at $q=T\pm2\cdot10^{-9}$ the maximum of
\[
 \frac{t+3q+.265}2-1,\quad t+3q/2-1,\quad
 q-\tfrac12-s'/4+(2t+z+r')/12\quad(z=0,2t-s',\ r'\in\mathcal D)
\]
is below $-.00078$. For shorts one needs only $t\le.10001$ when the pair bounds hold, by adding them. At $v=.49999,.5,T$, $q=v\pm2\cdot10^{-9}$ and $t=0,.10001$ the maximum is below $-.0155$. These tests suffice by affinity for each term. The margins allow the smooth retreats and fixed divisor powers as in that proof.
\end{proof}

\begin{definition}[Divisor weights]\label{def:rough_test}
Write $R_b(m)=\mathbf1_{P^-(m)>x^b}$, $R_b(1)=1$, $b=b_N$. For a fixed piecewise affine $f$ supported in $[b,.419]$ put $D_f(m)=R_b(m)(1-\sum_{d\mid m} f(\log_x d))$.
\end{definition}
\begin{definition}[Ordered measure]\label{def:rough_measure}
Write $\langle H\rangle$ for the value at the prime plus the integrals of $H$ on the ordered simplexes of Lemma~\ref{lem:pre_ordered} with density $d\alpha_1\cdots d\alpha_{p-1}/\prod\alpha_j$, $2\le p\le7$. Interpret divisors as subsets and lifts by their limiting multipliers.
\end{definition}

\begin{lemma}[Products before the convolution expansion]\label{lem:rough_open}
In the mixed pairing $D_f L_y^*$ reduces to at most four rough factors. In the short Gram $D_f D_{f'}$ and $D_f L_{x^z}$ reduce to at most five.
\end{lemma}
\begin{proof}
The reduction is for discrepancies on the compatible families, with independent product cutoffs and bounded total variation in their endpoints. Work first on squarefree detected integers. For either lift the coefficient of a divisor $e'$ on this support is, in the exterior case,
\[
 \mu(e')\mathbf1_{P^+(e')\le x^\eta}\frac{G^*_{y-\log_x e'}}{G_y^*}+O(x^{-b}),
\]
with zero numerator at negative exponents. For a short use the unrestricted sums at $z$ without the indicator. Indeed $e'/\phi(e')=1+O(x^{-b})$ and excluding the primes dividing $e'$ costs at most $G_y^*\sum_{p\mid e'}1/(p-1)$. Keep the exact monotone ratio, using partial summation on $e'$ and on the divisor $d$ of $D_f$. The error is negligible by the progression bound $2x/Q+1$ and the harmonic divisor sum for $Q\le x^{.534}$.

For the mixed case $3b>.344$, so $e'$ has zero, one or two prime factors. Sum over $j=0,1,2$ ordered labels in $(x^b,x^\eta]$ with coefficient $(-1)^j/j!$ and product $e'\le x^y$. Each label is exactly $R_b$ on that interval since $2b>\eta$. Choose the labels belonging to $d$ and write $d$ as their product times $u$, $m=e'uw$. This leaves $R_b(u)R_b(w)$. The constant term takes no selected label and $u=1$.

For two divisor tests take the larger threshold and set $A=(d,e')$, $d=AC$, $e'=AB$, $m=ABCD$. Each of $A,B,C,D$ carries $R_b$, now at the common threshold. For a test against a short lift the first two factors carry $\mu R_b$. With $\delta=\mathbf1_{\{1\}}$, complete multiplicativity gives
\[
 (\mu R_b)*R_b=\delta,\qquad \mu R_b=\sum_{j\ge0}(-1)^j(R_b-\delta)^{*j}.
\]
Across $A,B$ there are at most three nonunit factors since $z\le.4149$. If three occur each has exponent at most $.4149-2b<.2$.

In extending these convolutions to nonsquarefree integers the difference is bounded by a divisor power on multiples of $p^2$, $p>x^b$. Up to $x^{.32}$ sum $2x/(Qp^2)+1$. Above it write $m=vp^2$, $v\le2x^{.36}$, using at most $2^{\omega(Q)}$ square roots per unit and the interval bound for each root. Including the means, the cost is at most
\[
 x^{o(1)}(x^{1-b}+x^{.534+.32}+x^{.68}+x^{.534+.36}).
\]
This also permits dropping coprimalities between the new factors.
\end{proof}

\begin{lemma}[Rough mixed and short moments]\label{lem:rough_moments}
For group zero $(D_f S_i,L_y^*Y_{js})=0$ when $(i+j)h\le T$. On shorts the Gram factors through the ordered means.
\end{lemma}
\begin{proof}
Use the full detected pairing, including primes. For mixed moduli above $.49999$ first apply the averaging in Lemma~\ref{lem:rough_ranges} to the original signal, coprime to the added primes. Use the expansion of Lemma~\ref{lem:rough_open} on the resulting family. For the short pairs and for smaller mixed moduli use the expansion directly.

For each rough factor use the exact convolution exponential of Lemma~\ref{lem:third_convolution_power_distribution} with threshold $b$ and block cutoff $.06$. The discarded powers cost $x^{o(1)}(x^{1-b/2}+x^{.534+b})$. There are at most sixteen closed blocks and separate large labels, and at most five terminal pieces of total exponent below $.30$. Closed blocks have exponent at most $.12$ and separate labels at most $b$. The factorial weights, internal first crossing tests and auxiliary Siegel--Walfisz argument of that lemma apply with $-.05\sqrt{\log x}$ in the Rankin bound. A group of exponent at least $a-o(1)$ contains such a block or label or an unrestricted smooth factor of exponent at least $.019$. Thus the grouped coefficient has the required auxiliary estimate.

Use relative subdivisions of width $\xi=(\log x)^{-A}$ for arbitrarily large fixed $A$. At a cut on a product of exponent $v\in[b,.419]$ there are $O(x^v\xi+1)$ boundary divisors. Fixing one leaves at most one residue class for the other factor in a primitive progression. Summing as in Lemma~\ref{lem:poly_split} costs at most
\[
 (x\xi+x^{1-v}+x^{.534+v}+x^{.534})(\log x)^{O(1)}
\]
before higher divisor weights. Apply Cauchy--Schwarz with the progression divisor moment of Lemma~\ref{lem:pre_progression_moment}. For the full product use $x\xi+x^{.534}$. The absolute exponential majorants apply before counting boxes.

Normalize the scale exponents to sum to one, changing each by $O(1/\log x)$. Through modulus exponent $.49999$, count directly if a smooth factor exceeds exponent $.54$. Otherwise choose one closed block, separate label or smooth factor of exponent at least $.019$. Such a choice exists since the terminal pieces total at most $.30$ and there are at most five smooth factors. Both sides have polynomial length, so apply Lemma~\ref{lem:pre_bilinear} with the chosen factor carrying the auxiliary estimate. For larger moduli apply Lemma~\ref{lem:rough_ranges} to any subset in $[a,1-a]$ or any unrestricted smooth singleton above $I_0$. Otherwise only smooth singletons can exceed $\lambda_0$, since $b_N+2a\le.999979454$ on the mixed rows. Call them large. A sum below $a$ stays below $a$ on adjoining any unused small factors, since $a+\lambda_0=1-a$. There must be at least three large factors. The five-factor short case has at most two by Lemma~\ref{lem:rough_open}.

With three large factors and residual $t$, each large exponent $m'$ satisfies $m'+t<a$, each opposite pair exceeds $1-a$ and $m'>\lambda_0+t$. On shorts $t<.1$. In the mixed case at least one large factor comes from a lift label, so $t<\eta-\lambda_0+o(1)<.116$. Apply Lemma~\ref{lem:rough_three}.

With four large factors exactly one of each two complementary pairs exceeds $1-a$, by the small addition rule. These three edges form a star or triangle. In a star the center exceeds $1-3a/2$ by adding the three inequalities on the edges through the center. On shorts each leaf exceeds $1-a-I_0>a/2$. In the mixed case both lift labels must be leaves since $\eta<1-3a/2$, yet their sum exceeds $2(1-a-I_0)>.404$ while $y\le.344$. In a triangle each vertex is below $a-\lambda_0$, hence above $2\lambda_0$ by its other edges. This is impossible on shorts and excludes both lift labels in the mixed case. This exhausts the boxes.

Removing nonunits from the mean costs $x^{1-b+o(1)}$ by summing over the boundedly many primes above $x^b$ in each retained modulus as in Lemma~\ref{lem:fh_split}. Apply Lemma~\ref{lem:pre_pairing} and disjointness in the mixed entry. For the short means the coefficient limits follow by monotone subdivision as in Lemma~\ref{lem:rough_lift}. The prime term has mass one and $8b>1$, so Lemma~\ref{lem:pre_ordered} gives exactly Definition~\ref{def:rough_measure}.
\end{proof}

\begin{definition}[Knots]\label{def:rough_knots}
For each $N$ in Table~\ref{tab:rough_knots} interpolate $f_N$ linearly at the six indicated knots, dividing the entries by $1000$. Set $f_N=0$ outside $[b_N,.419]$.
\end{definition}
\begin{table}[htbp]
\centering
\caption{Values of $1000f_N$ at the six interpolation knots.}\label{tab:rough_knots}
$\begin{array}{r|rrrrrr}
 N&b_N&.20&.24&2b_N&.36&.419\\ \hline
19&535&628&811&706&421&136\\
36&513&608&781&733&406&133\\
54&493&591&749&752&395&129\\
64&474&575&717&759&389&127\\
75&453&557&688&745&389&120
\end{array}$
\end{table}

\begin{definition}[Removal of balanced products]\label{def:rough_removed}
On the ordered simplex let $\chi_N$ equal $D_{f_N}$ except that it vanishes if a proper nonempty subset has sum in $[u_N,1-u_N]$. Keep $\chi_N=1$ at the prime.
\end{definition}
\begin{lemma}[Five bounds for squared norms]\label{lem:rough_mass}
For the functions of Definition~\ref{def:rough_knots}, $\langle\chi_N^2\rangle<\nu_N$ for all five $N$.
\end{lemma}
\begin{proof}
With the values in Table~\ref{tab:rough_knots}, the contributions to $\langle\chi_N^2\rangle$ from $p=2,\ldots,7$ have the following upper bounds in millionths.
\[
\begin{array}{r|rrrrrr}
 N&2&3&4&5&6&7\\ \hline
19&286374&92971&23751&796&0&0\\
36&321939&91492&28893&1074&0&0\\
54&359227&89874&34598&1413&0&0\\
64&398062&88262&41290&1845&1&1\\
75&444318&84025&53078&2494&6&1
\end{array}
\]
For $p=2,\ldots,7$ use mesh denominators $4000$, $4000$, $1600$, $800$, $400$, $400$, respectively, in Definitions~\ref{def:fh_cell} and~\ref{def:fh_end} and denote the denominator by $M$. For each $1\le l<p$ enumerate nondecreasing integers $a_j\ge Mb_N$ of sum $M-l$ by choosing each next integer through the floor of the remaining average. Omit a cell if some $c_A\ge u_N$. On each other cell bound $f_N$ on $(x/M,v/M)$ for each proper nonempty subset $A$ using the inward limits at the two ends, intervening knots and zero on the part outside the support. Round both bounds outwards at nine places. Subtract the sum of the intervals from one and let $C$ be the larger absolute endpoint.

Use the volume $V$ and tie divisor $d_a$ of Lemma~\ref{lem:fh_cell}. The contribution is at most
\[
 \frac{M V C^2}{d_a\prod_{j=1}^p(a_j+\mathbf1_{j>p-l})}.
\]
Indeed the minimum of $\sum_j\log(a_j+\xi_j)$ on the closed slice occurs at a vertex by concavity. A vertex has $l$ ones. Since $(a+1)/a$ decreases, putting the ones on the last $l$ entries minimizes the product. The numerator bound is symmetric within ties. Round each quotient up at $24$ places, sum and round up at six places. The row sums of the last six columns are $403892,443398,485112,529461,583922$. Adding the prime atom proves the bounds.
\end{proof}

\begin{lemma}[Short vectors]\label{lem:rough_vectors}
In group zero put $\tau_{iN}:=\chi_N S_i$. Then $\|\tau_{iN}\|^2\le\nu_N$ and $(\tau_{iN},L_y^*Y_{js})=0$ for $(i+j)h\le T$.
\end{lemma}
\begin{proof}
Interpret the vectors in the orthogonal sum of prime and composite components as in Lemma~\ref{lem:semiprime_triple_joint_projection}. On the prime component $\tau_{iN}$ is $S_i$. For $D_{f_N}$ the conclusions before deleting products follow from Lemma~\ref{lem:rough_moments}. The mixed zero uses the sum of the two components.

For $k\ge2000u_N$ through $999$, Definition~\ref{def:fh_shift} gives $n_k\ge N$ in each of the five cases. Partition the deleted region by the first eligible subset in a fixed order and by the band of the shorter sum. Subdivide at the prime ceiling $\eta$ and at the subset knots. The interiors are covered by Lemma~\ref{lem:fh_split}. For the modified lift on such a box use the coefficient formula in Lemma~\ref{lem:rough_open} with the prime ceiling tested separately on each label, and the bounded monotone harmonic ratio on the product. Its limit at subset sum $v$ is $g((y-v)_+)/g(y)$ when all selected labels pass. The same argument works on every assigned cell of Lemma~\ref{lem:fh_cell}, with error $O(x^{-.0009})$ per divisor there. Thus those mixed zeros also hold with $L_y^*$.

First delete finitely many disjoint closed boxes in the interiors. The mixed entry still vanishes. The squared norm equals the original norm less the integrals on the deleted boxes. The short Gram against any other test, short lift or restricted short lift is diagonal in the row labels by Lemmas~\ref{lem:rough_moments} and~\ref{lem:fh_split}, subdividing intersections for the restricted terms. Exhaust the interiors. The boundaries are null, and the limiting omitted norm is controlled by the ordered integrals, using the auxiliary level $.0004$ of Lemma~\ref{lem:fh_split}. Hence the vectors converge in norm in the limiting Gram space. The exterior norms are bounded by Lemma~\ref{lem:rough_lift}. This proves the assertions by continuity and Lemma~\ref{lem:rough_mass}.
\end{proof}

\begin{definition}[Later products]\label{def:rough_later}
For $76\le n\le319$ let $M_n(z)$ sum the weights in Lemma~\ref{lem:fh_total} with $n_k\ge n$, at the single short level $z$. Round each semiprime weight and each sum for one $p,k$ down at $27$ places before addition.
\end{definition}
\begin{definition}[Price differences]\label{def:rough_diffs}
On a group zero row with $H_i>0$ set $z=z_i$, $l_n=\max(5646,i-n)$ and $V_n=(z/(1-z))^2(Y_i'-H_i^2/X_{l_n})$. Let $\Delta_n$ denote successive differences starting from zero at the indices $19,36,54,64,75,76,\ldots,319$.
\end{definition}
\begin{definition}[Recovered square]\label{def:rough_recovered_square}
Use $K_N=1/(\nu_N z^2)-1/z$ for the five shifts and $K_n=M_n(z)/(1-zM_n(z))$ thereafter. Put $G_i'=\sum_n K_n\Delta_n$ on these rows, zero elsewhere. Use $b_i'$ of Definition~\ref{def:ladder_pay}.
\end{definition}
\begin{lemma}[Joint recovery on the two components]\label{lem:rough_projection}
If $zM_{76}(z)<1$, the two price squares supply at least $r_i^2 G_i'$ on each such row. These bounds add across rows.
\end{lemma}
\begin{proof}
Use $W=(R_v,T_v)$ and $\sigma_i$ of Lemma~\ref{lem:semiprime_triple_joint_projection}, with $L_y^*$ on the exterior. The ordinary identity of Lemma~\ref{lem:rough_lift} gives $(W,\sigma_i)=0$, $\|\sigma_i\|^2=1/z$. In the interval space with weights $|J|F_J$ put
\[
 t=\frac{z\mathbf1_{\mathcal A_i}}{(1-z)F_J},\qquad I_n=\mathcal A_{l_n}.
\]
Let $v_n$ be the successive differences of the projections of $t$ onto the mean-zero functions supported on $I_n$, with initial projection zero. These spaces are nested by the prefix rule. Subtracting the mean gives squared projection norm $V_n$. Thus the $v_n$ are orthogonal with $\int t v_n=\int v_n^2=\Delta_n$.

For $J\in I_n$ an omitted column satisfies $(l_n+j)h\le C^*_{0s}$. Therefore $(i+j)h\le C^*_{0s}+nh$. For $n=N$ one of the five shifts, write $\tau=\tau_{iN}$ and $m=(\sigma_i,\tau)$. Lemma~\ref{lem:rough_vectors} permits replacing the selected exterior by the full exterior in its entry against $\tau$. All lifts are fixed over the intervals. Thus for a constant $u$,
\[
 (W,\tau)=u+r_i\mathbf1_{\mathcal A_i}/F_J-r_it(m-1)=u+r_it(1/z-m).
\]
Here the first short term comes from primes and the second uses the composite part of the short Gram. Put $Z_n=r_iv_n(\tau/(\nu_N z)-\sigma_i)$. The mean-zero condition removes $u$. Consequently
\[
 2\int(W,Z_n)-\int\|Z_n\|^2\ge r_i^2\Delta_n
 \left(\frac{2(1/z-m)}{\nu_Nz}-\frac1{\nu_N z^2}+\frac{2m}{\nu_N z}-\frac1z\right)=r_i^2\Delta_n K_N .
\]
For $n>75$ take $\tau$ to be $\sigma_i$ restricted to the union in Definition~\ref{def:rough_later} on composites. Then $m=(\sigma_i,\tau)=\|\tau\|^2\ge M=M_n(z)$ by disjointness. The mixed zeros on the assigned cells give $(W,\tau)=u-r_itm$. Use $Z_n=r_iv_n(zM\sigma_i-\tau)/(1-zM)$. The corresponding difference is $r_i^2\Delta_n(m-zM^2)/(1-zM)^2\ge r_i^2\Delta_n K_n$.

Within a row the test vectors multiplying $v_n$ are fixed, so orthogonality follows from the interval space alone. Across rows use the short Gram in Lemma~\ref{lem:rough_vectors}. Expand the integrated square of $W$ minus the sum of all $Z_n$ over all rows. This proves the bound, also when the later terms are omitted.
\end{proof}

\begin{lemma}[Payment before the five tests]\label{lem:rough_base}
Before recovering the two squares the fixed comparison gives $P>.99839587014872031$.
\end{lemma}
\begin{proof}
Keep the four matrices and increments $d_i$ of Lemma~\ref{lem:fh_price}, including the refined prefix, without splitting a degree. Apply Lemma~\ref{lem:ladder_compare} with Lemma~\ref{lem:rough_lift} in its ordinary square. Explicitly, use the first levels on all $1192$ intervals, with their original lengths. The secondary estimates of Lemma~\ref{lem:fh_signal} use the unchanged auxiliary lifts. For true mass $m_i$ and any short coefficient $r_i$ the row contribution before the two squares is
\[
 m_i-(\sqrt{m_i}-U_ir_i)^2-U_ir_i^2.
\]
Maximization gives $m_iU_i/(1+U_i)$. The short rewards decrease in group order and exterior charges increase in that order by Lemma~\ref{lem:rough_lift}. Thus the cumulative substitutions of Lemma~\ref{lem:residue_prices} give the short sum $\sum_i d_iH_i/(1-z_i+H_i)$. In Definition~\ref{def:residue_cost} use $g_-(y)$ instead of $y$ only in $X_0$. Deduct
\[
 \sum_J |J|\left(\sum_{a=0}^3 s_a\right)\sum_{a=0}^3 X_a(J)/s_a.
\]
Use the maximizing vectors of Lemma~\ref{lem:fh_price} before the change of levels, with its tie rule. Keep $H_i$ exact. Round each short summand down at $54$ places. For each interval and exterior group round each summand of $X_a$ up at $54$ places, then round up at the same precision after multiplying the group subtotal by $|J|(\sum s_b)/s_a$. In units of $10^{-17}$ the short floors by group and cost ceilings by index are
\[
 \begin{array}{rrrr}
 26564119397243261&294433628032406&54552013721788&6969588259958\\
 149507898050&680154564&10646386163573&3944176153679
 \end{array}
\]
\[
 \begin{array}{rrrr}
 537618070082382&2373669824500&3616268189219&299880690223 .
 \end{array}
\]
Before grouping, the floor and ceiling are $26934815377627282$ and $543907888786322$. Add $m_*>.73448679526031071$ from Lemma~\ref{lem:residue_mass}.
\end{proof}

\begin{lemma}[Full ratio]\label{lem:rough_ratio}
The trial in Definition~\ref{def:fh_prefix} satisfies $P>1.00028015252753465$ and $L/B<.98907069090859$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:rough_projection} before maximizing in Lemma~\ref{lem:rough_base}. For any reduced $0\le g_i\le G_i'$ with $g_i<U_i$ on positive rows, maximize with $r_i=U_i\sqrt{m_i}/(U_i(1+U_i)-g_i)$. Put $r_i=0$ on zero rows. The original reward remains and the new payment on group zero is at least
\[
 d_{i0}\frac{U_ig_i}{(1+U_i)(U_i(1+U_i)-g_i)}
\]
by $m_{i0}\ge d_{i0}$, with zero payment when $H_i=0$.

For each interval enclose $|J|F_J$ and $|J|/F_J$ at $26$ decimal places before summation. Put $T_i=z_iU_i$ and $p_i=z_i/(1-z_i)$. Use lower bounds for the differences given by the positive parts of
\[
 p_i^2(Y_i')^--T_i^2/X_{l_{19}}^-,\qquad
 T_i^2\left(1/X_{l_{n'}}^+-1/X_{l_n}^-\right)
\]
for the first and subsequent indices, respectively, with $n'$ the preceding index. Multiply by $K_n$, round down at $27$ places and sum for $g_i$. For the later indices use the assigned cells and the $27$-place sums of Lemma~\ref{lem:fh_total} at $z_i$, with the semiprime terms of Definition~\ref{def:rough_later}. On the $1523$ rows, $X_i^->.086$, $z_iM_{76}(z_i)<.221$ and $0\le g_i<.436U_i$.

Round each payment down at $21$ places. In the six consecutive degree blocks starting at $5646$ the floors at $17$ places are
\[
 \begin{array}{r|rr}
 \text{through}& n\le75& n\le319\\ \hline
 6299&5853423665&6530500169\\
 6499&122948177254&139181540413\\
 6699&2321113900362&2559553678823\\
 6899&47779315153384&54065805151750\\
 7099&87447172033760&104125538954904\\
 7168&24535145781439&27531628055371
 \end{array}
\]
The floors before grouping are $162211548469867$ and $188428237881434$. The first alone gives $P>1.00001798563341898$. Use the second in its place to obtain the stated score. The support and normalization in Lemmas~\ref{lem:residue_mass} and~\ref{lem:residue_ratio} give
\[
 B=G-1>.02563314160039855,\qquad L=G-P<.02535298907286391.
\]
The budget floor times $.98907069090859$ exceeds the loss ceiling by $42502056185445/10^{31}$.
\end{proof}

\subsection{Uniform rescaling of the two price squares}
\begin{lemma}[Rescaling after the choice of the tests]\label{lem:rough_dilate}
Keep the selections and prices of Definition~\ref{def:rough_prices}. Use the original lengths in $H_i,U_i,X_i,Y_i'$ and in the differences of Definition~\ref{def:rough_diffs}. Write $C$ for the exterior charge in Lemma~\ref{lem:rough_base}. One may retain any nonempty increasing sublist of the five rough indices, followed by any increasing list of distinct shifts $n_k$ larger than the last retained index, starting the differences from zero on the new list. For the latter indices use Definition~\ref{def:rough_later} with the corresponding lower limit, optionally including the two additional orders of Definition~\ref{def:common_fine_cell}. At a rough index any positive upper bound on $\langle\chi_N^2\rangle$ may replace $\nu_N$.

For $c>0$, use $0\le g_i\le G_i'$ from this list with $g_i<U_i$ on selected group zero rows and $z_iM_n(z_i)<1$ at the later indices. Define $g_i:=0$ elsewhere. Then
\[
 P\ge m_*+\sum_i d_i\frac{cU_i}{1+cU_i}-cC
 +\sum_{i:g_i>0}d_{i0}\frac{cU_i g_i}{(1+cU_i)(U_i(1+cU_i)-g_i)}.
\]
\end{lemma}
\begin{proof}
For the retained rough indices the proof of Lemma~\ref{lem:rough_projection} uses only the upper bounds on the squared norms. For every subsequent $n$ the union consists of the assigned products with $n_k\ge n$, so the required mixed entries vanish on $\mathcal A_{l_n}$ by Lemma~\ref{lem:rough_vectors}. For eight or nine factors use the interior boxes of Lemma~\ref{lem:common_fine_marks}. Subdivide at exponent $1/4$ for each prime. On a box use the exterior multiplier of Lemma~\ref{lem:rough_vectors} on each subset passing that ceiling, zero on the others. The divisor expansion has at most $512$ terms and each prime exponent exceeds $.0009$, so the discarded coprimality errors are $O(x^{-.0009})$ per term as in Lemma~\ref{lem:rough_open}. The split estimate and passage to the interior limit are unchanged. The short lift is unchanged as well. The two additional orders are disjoint from the rough tests since $8b_N>1$, and from the other orders by unique factorization. The short Gram identities on their intersections follow from the same box calculation. Thus the proof by orthogonal differences applies on the new list, with each difference taken just once.

Give each interval weight $c|J|$. The mean-zero projections are unchanged, and each of $H_i,U_i,X_i,Y_i',V_n$ and $G_i'$ is multiplied by $c$. Use $cg_i$ as the reduced recovery. Before replacing masses, the row expression is
\[
 m_i-(\sqrt{m_i}-cU_ir_i)^2-c(U_i-g_i)r_i^2.
\]
For $U_i>0$ its maximum occurs at $r_i=U_i\sqrt{m_i}/(U_i(1+cU_i)-g_i)$. For $U_i=0$ take $r_i=0$. The ordinary reward keeps the group ordering in Lemma~\ref{lem:rough_base}, and the additional reward is nonnegative and confined to group zero. The same cumulative substitution, with $m_{i0}\ge d_{i0}$ for the additional reward, proves the inequality.
\end{proof}

\begin{lemma}[One rough test and five rough tests]\label{lem:rough_dilate_ratio}
The trial of Definition~\ref{def:fh_prefix} gives the following bounds with the indicated rough indices. The later products are included in both rows.
\[
\begin{array}{c|c|c|c}
N&c&P\text{ exceeds}&L/B\text{ is below}\\ \hline
54&.92&1.00001332227330261&.99948027153636\\
19,36,54,64,75&.90&1.00034487926566818&.98654557170384
\end{array}
\]
\end{lemma}
\begin{proof}
In the first row use $\nu_{54}=1.49$ and the products through seven primes at all distinct shifts $n_k>54$. In the second use the products through nine primes at all distinct shifts $n_k>75$. In this row take the five norm ceilings directly from the prime atom and the six columns of Lemma~\ref{lem:rough_mass}, namely
\[
 10^{-6}(1403892,1443398,1485112,1529461,1583922).
\]
Use the inward limits in that calculation since the boundary hyperplanes have zero measure.

Apply Lemma~\ref{lem:rough_dilate}. In the original lengths form the bounds for $X_i,Y_i'$ and the reduced $g_i$ by the $26$- and $27$-place rules of Lemma~\ref{lem:rough_ratio}, using the previous retained index in each successive difference. The bounds on $z_iM_n$ follow from the full sum in Lemma~\ref{lem:common_fine_total}. The maximum of $g_i/U_i$ on positive group zero rows is below $.398$ and $.440$, respectively. Round each ordinary reward $d_i cU_i/(1+cU_i)$ down at $27$ places and each additional reward down at $21$ places. Over the same six blocks as in Lemma~\ref{lem:rough_ratio} the floors of the additional rewards in units of $10^{-17}$ are
\[
 \begin{array}{r|rr}
 \text{through}&c=.92&c=.90\\ \hline
 6299&6197088232&7345686029\\
 6499&132584304215&156611881771\\
 6699&2450293888304&2876020199013\\
 6899&49673111762265&59662093887381\\
 7099&89396539831807&108514565589227\\
 7168&21823248433027&26652002565254
 \end{array}
\]
In the same units, summing before grouping gives the following lower integers for the two rewards.
\[
 \begin{array}{c|rr}
 c&\text{ordinary}&\text{additional}\\ \hline
 .92&26889565983674756&163481975307851\\
 .90&26877456860634759&197868639808678
 \end{array}
\]
Add $m_*>.73448679526031071$ and subtract $c(.00543907888786322)$ by Lemma~\ref{lem:rough_base}. This proves the two score bounds. Using $G<1.02563314160039856$ and $B>.02563314160039855$ from Lemma~\ref{lem:residue_mass}, the loss ceilings are $.02561981932709595$ and $.02528826233473038$. Multiplying the budget floor by the two stated ratio bounds and subtracting the corresponding loss ceilings gives $358290796816278$ and $291721346565432$ in units of $10^{-30}$.
\end{proof}

\begin{definition}[Split comparison for the second profile]\label{def:surge_cost}
Use $B'$ and the selections of Definition~\ref{def:frame_profile} with the split of Definition~\ref{def:frame_split}. Keep the five rough tests and exterior lift of Lemma~\ref{lem:rough_vectors}. For $t:=(y-1/4)_+$ put
\[
 g_4(y):=y-2t^2+8t^3/3-16t^4/3.
\]
Use $g_4(y)$ in place of $y$ in the ordinary charge $X_0$ only.
\end{definition}

\begin{lemma}[Exterior cost on the split]\label{lem:surge_cost}
Lemma~\ref{lem:frame_charge} holds with the lift and charge of Definition~\ref{def:surge_cost}. The mixed zeros of Lemma~\ref{lem:rough_vectors} hold through $ih+t_{js}\le C^*_{0s}+Nh$ with $t_{js}$ the physical upper endpoint of the exterior piece.
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:rough_lift} write $u=1/4+v$. The bound
\[
 1/u\le4(1-4v+16v^2)
\]
follows on multiplication by $u$ since $v\ge0$. Integrating against $t-v$ on $[0,t]$ gives $g(y)\ge g_4(y)$. On $0\le t\le.094$ the derivative of $g_4$ is at least $1-4t-64t^3/3>0$. Thus the ordering of the ordinary costs is preserved. Also $g_4(y)\le y$, so the saving per unit of moved mass in Lemma~\ref{lem:frame_charge} remains positive. Replace $d_{j0}$ by $d_{j0}-a_j$ in $X_0$ on the split and add $K_0D_ja_j/.5851$ to $X_1$. The auxiliary lifts in the other charges do not change.

The change to $B'$ preserves the support, fragment tests and boundedness by Lemmas~\ref{lem:ladder_norm} and~\ref{lem:frame_transfer}. A restriction to either half preserves those tests. Indeed every contributing divisor still divides a root in that piece. For an omitted lower half one has $t_{j0}=(j-1/2)h$. The exponent of the retained modulus is at most $ih+t_{j0}+o(1)$, by bounding its least common multiple by the product of the two roots and including the presieving factor. Thus the lost mass at a lower pivot is at most $C^*_{00}+Nh-\log_x q+o(1)$ for the original modulus $q$. The upper pivot bounds are inherited from the unsplit root. This is exactly the enlargement used in Lemma~\ref{lem:rough_ranges}. All subsequent factor tests in Lemma~\ref{lem:rough_moments} depend only on the enlarged range or the classical range. The restricted exterior profile is still disjoint from the short, and the deletion in Lemma~\ref{lem:rough_vectors} uses the physical version of Lemma~\ref{lem:fh_split}. This proves the mixed assertion.
\end{proof}

\begin{definition}[Interval prices]\label{def:surge_prices}
Round each summand of the four costs of Definition~\ref{def:residue_cost} after Lemma~\ref{lem:surge_cost} upwards at $54$ places, treating moved mass separately. Write $C_a:=10^{54}$ times each resulting sum. Put
\[
 s_0:=\max(1,\lceil\sqrt{C_0}\rceil),\quad
 s_a:=\max(\lceil s_{a-1}/h_a\rceil,\lceil\sqrt{C_a}\rceil)
\]
for $1\le a\le3$, with $(h_1,h_2,h_3):=(4000,2,100)$.
\end{definition}

\begin{definition}[Interval lengths]\label{def:surge_lengths}
For $b:=\min(91,\lfloor(7168-n_0)/10\rfloor)$ use $q_J:=10^{-4}c_b|J|$ in Definition~\ref{def:ladder_level}. The integers $c_0,\ldots,c_{47}$ in order are
\[
\begin{array}{rrrrrrrr}
9573&6021&7377&7207&7327&7980&7330&12631\\
8544&8709&9433&8935&9166&9311&9631&9359\\
10212&9877&9207&9396&8983&9392&9400&9107\\
9338&9374&9151&9390&9343&9407&9196&9094\\
9565&9180&9498&9424&9594&9507&9170&10002\\
9590&9263&9790&9856&9504&9580&9881&9250
\end{array}
\]
\end{definition}

\begin{definition}[Remaining lengths]\label{def:surge_rest}
The integers $c_{48},\ldots,c_{91}$ in order are
\[
\begin{array}{rrrrrrrr}
10261&10215&8731&9799&9568&10172&8907&9751\\
9533&9861&9570&9731&9675&9630&9723&9769\\
9655&10096&10058&9378&9530&9610&9840&9713\\
9696&9794&9982&9718&9519&10014&9546&10049\\
9578&9793&9674&10021&9650&9659&10240&6753\\
600&600&600&23802&&&&
\end{array}
\]
\end{definition}

\begin{definition}[Product weights on the split]\label{def:surge_marks}
Use the five ceilings of Lemma~\ref{lem:rough_dilate_ratio} in millionths. After the five rough indices use all distinct $n>75$ among $D_k^*$ in Definition~\ref{def:bell_switch}. For these indices put
\[
 M_n(z):=\sum_{k:D_k^*\ge n}m_k'(z),
\]
where $m_k'$ is the semiprime weight plus the ten sums in Lemma~\ref{lem:bell_switch}, indexed by the band $k$.
\end{definition}

\begin{lemma}[Recovery with individual lengths]\label{lem:surge_recovery}
Lemma~\ref{lem:rough_projection} applies to Definition~\ref{def:surge_cost} with arbitrary positive lengths $q_J$ and the indices of Definition~\ref{def:surge_marks}, provided $z_i M_{76}(z_i)<1$. Compute all differences with these lengths. The five rough terms may also be used alone.
\end{lemma}
\begin{proof}
Work with weights $q_JF_J$. For a group zero row $i$, let $l_n:=\max(5646,i-n)$. If $J\in\mathcal A_{l_n}$, each omitted exterior piece satisfies $l_nh+t_{js}\le C^*_{0s}$ by the column rule and Lemma~\ref{lem:frame_charge}. On a removed half this uses $14665.5h<.529906$. Since $i-l_n\le n$, Lemma~\ref{lem:surge_cost} gives the mixed zeros for the first five indices.

For a later index restrict the lifted short on composites to the union of all cells and semiprime bands used in $M_n$. On each interior box of Lemma~\ref{lem:bell_switch}, cut further at prime exponent $1/4$. In the exterior multiplier retain only subsets all of whose prime exponents are at most $1/4$. For such a subset of sum $v$ the unsigned limiting coefficient is $g((y-v)_+)/g(y)$ by Lemma~\ref{lem:rough_lift}. The coprimality correction in Lemma~\ref{lem:rough_open} costs $O(x^{-.0025})$ per term, since each prime exceeds $x^{.0025}$ and there are at most $4096$ subsets. The two mixed estimates of Lemma~\ref{lem:bell_switch} therefore still give zero on these boxes, by monotone subdivision and passage to the limit. The short lift is unchanged, so the squared norm is at least $M_n(z_i)$. Intersections with the rough tests have the same diagonal short pairing by subdivision as in Lemma~\ref{lem:rough_vectors}. Orders above seven do not meet a rough test since $8b_N>1$.

The full exterior in each mixed entry is fixed across $J$. With $t:=z_i\mathbf1_{\mathcal A_i}/((1-z_i)F_J)$, its constant contribution disappears on each mean-zero difference. The squared norm of the projection of $t$ on the mean-zero space supported on $\mathcal A_{l_n}$ is
\[
 (z_i/(1-z_i))^2(Y_i'-H_i^2/X_{l_n}),
\]
by subtraction of the weighted mean. These spaces are nested for any positive lengths. Their successive differences are orthogonal even when the product supports overlap. Thus the two choices of test vector in Lemma~\ref{lem:rough_projection} give the same coefficients $K_n$ on these differences. The short Gram makes distinct rows orthogonal, proving the claim.
\end{proof}

\subsection{Prime shifts from the unsplit comparison}

\begin{lemma}[Prime shifts of the fixed trial]\label{lem:rough_prime_count}
For each fixed admissible $37$-tuple and all sufficiently large $x$, some $n\in[x,2x)$ has at least two prime shifts.
\end{lemma}
\begin{proof}
Write $h_1,\ldots,h_{37}$ for the shifts. Choose a class modulo $W$ on which all $n+h_i$ are coprime to $W$. Write $\sum_n'$ for summation in this class on $[x,2x)$. Take $R=x^{.296}$ and let $F$ be the profile of Definition~\ref{def:residue_radial}, with heights $v'_{lru}$ from Tables~\ref{tab:residue_grade_zero_products_zero_to_five}--\ref{tab:residue_grade_two_products_thirty_to_thirty_five}. For its sampled array $y$ use the coefficients of Definition~\ref{def:pre_sampled_divisor_coefficients} on all $37$ coordinates. Thus
\[
 A_x(n)=\sum_{\substack{\boldsymbol d\\d_j\mid n+h_j\ (1\le j\le37)}}\lambda_{\boldsymbol d}(y).
\]
Definition~\ref{def:fh_prefix} changes only the partition of each exact marginal. The outer sum $A_x$ is the same before and after the refinement. The support has total size at most one, so $2(.296)<1$ and Lemmas~\ref{lem:pre_pairing} and~\ref{lem:residue_mass} give
\[
 D_x:=\sum_n' A_x(n)^2\sim\frac{xI}{WB_R^{37}},\qquad I>1.
\]
For $n+h_i$ prime we have $n+h_i>R$ for all large $x$. By Lemma~\ref{lem:pre_coefficients} the exact marginal at $i$ gives $A_x(n)$ there. Its restrictions partition the marginal, and every auxiliary lift used on primes equals one there. Thus the score in Lemma~\ref{lem:rough_ratio} is
\[
 P=\liminf_{x\to\infty}\frac{1}{D_x}\sum_n' A_x(n)^2
 \sum_{i=1}^{37}\mathbf1_{\mathbb P}(n+h_i)>1.
\]
In particular the first column alone gives the strict lower bound
\[
 .99839587014872031+\frac{162211548469867}{10^{17}}
 =1.00001798563341898 .
\]
Here the numerator of the fraction is the floor before grouping. Even summing the six separately rounded entries gives $162211548469864$ and hence $P>1.00001798563341895$. Both calculations use the same $D_x$. Hence the numerator exceeds $D_x$ for all sufficiently large $x$. If every inner sum were at most one, nonnegativity of $A_x(n)^2$ would give the reverse inequality.
\end{proof}

\begin{theorem}[Bounded gaps between primes]\label{thm:hereditary_two_primes}
Let $p_m$ be the $m$th prime. Then $H_1:=\liminf_{m\to\infty}(p_{m+1}-p_m)\le168$.
\end{theorem}
\begin{proof}
Take the following $37$ shifts.
\[
\begin{aligned}
\mathcal H:=\{&0,2,6,8,12,18,20,26,30,32,36,42,48,50,56,\\
 &62,68,72,78,86,90,96,98,102,110,116,120,\\
 &128,132,138,140,146,152,156,158,162,168\}.
\end{aligned}
\]
For each prime $p\le37$, none of the shifts is congruent to the indicated residue $r_p$ modulo $p$.
\[
\begin{array}{c|rrrrrrrrrrrr}
 p&2&3&5&7&11&13&17&19&23&29&31&37\\ \hline
 r_p&1&1&4&3&5&1&7&9&11&5&15&1
\end{array}
\]
For $p>37$ the shifts occupy at most $37<p$ residue classes. Thus $\mathcal H$ is admissible.
By Lemma~\ref{lem:rough_prime_count}, for every sufficiently large $x$ there is an integer $n\in[x,2x)$ such that $n+\mathcal H$ contains two primes $p_i<p_j$. Hence
\[
 x\le n\le p_i<p_{i+1}\le p_j\le n+168.
\]
It follows that $p_{i+1}-p_i\le168$ for arbitrarily large $i$, which gives $H_1\le168$.
\end{proof}

\section{Prime score for the second profile}\label{sec:loss_budget_bound}

\begin{lemma}[Prime score on the split second profile]\label{lem:loss_budget}
The split profile $B'$ of Definition~\ref{def:surge_cost} satisfies $P>1.00043690624622275$ and $L/B<.98338465050981$.
\end{lemma}
\begin{proof}
Use Definitions~\ref{def:surge_prices} through~\ref{def:surge_rest}. Multiply each interval identity of Lemma~\ref{lem:ladder_compare} by its own length, using Lemma~\ref{lem:surge_cost} on the exterior. The contribution of the two remaining squares on row $i$ is at least $g_i r_i^2$ for any $0\le g_i\le G_i'$ from Lemma~\ref{lem:surge_recovery}, with zero on the other groups. Maximizing the row quadratic as in Lemma~\ref{lem:rough_ratio} retains the ordinary reward $d_iU_i/(1+U_i)$ and adds $d_{i0}b_i'$ on group zero, with $g_i$ in place of $G_i'$. The short ordering holds since the row selections are initial on each interval. The prices obey the three inequalities of Lemma~\ref{lem:residue_prices}. Thus its cumulative substitution applies after the split, and the nonnegative additional reward uses only $m_{i0}\ge d_{i0}$.

Use the increments and upper halves of Lemma~\ref{lem:frame_base}. Keep $H_i$ exact. Round each ordinary reward down and each $10^{-54}q_J(\sum_b s_b)C_a/s_a$ up at $54$ places. In units of $10^{-17}$ the eight short floors in group order and four cost ceilings in price order are
\[
\begin{array}{rrrr}
26835082884336177&292388813299161&53296968950183&6585970417079\\
136124260172&599987968&10524254736656&3798520061562\\ \hline
486423921932836&2214762648627&3401829641031&281848677025
\end{array}
\]
Before grouping the floor and ceiling are $27201814136048961$ and $492322362899518$. The eight floors sum to $27201814136048958$ and the four ceilings sum to $492322362899519$. For the sharper comparison sum before grouping. With $m_*>.73130237437428204$ from Lemma~\ref{lem:ladder_norm} the score before recovery exceeds
\[
 .73130237437428204+\frac{27201814136048961-492322362899518}{10^{17}}
 =.99839729210577647.
\]

Evaluate $m_k'$ at the exact $z_i$ as in Lemma~\ref{lem:bell_count}. There are $107$ indices including the five rough indices, and the first later one is $76$. Use the difference bounds of Lemma~\ref{lem:rough_ratio}, enclosing $q_JF_J$ and $q_J/F_J$ at $26$ places per interval. Round each nonnegative lower contribution to $g_i$ down at $27$ places. The $1523$ rows give $X_i^->.085$, $z_iM_{76}(z_i)<.227$ and $0\le g_i<.474U_i$. Round each additional reward down at $21$ places. Starting at $5646$, the block floors in units of $10^{-17}$ are
\[
\begin{array}{r|rr}
\text{through}&\text{five indices}&\text{all indices}\\ \hline
6299&8214644059&9058951618\\
6499&112896166290&128084848707\\
6699&2108604864786&2342261001302\\
6899&51749430505276&58522516077494\\
7099&96152282518062&114966360408684\\
7168&24748234605073&27993132756820
\end{array}
\]
The floors before grouping are $174879663303548$ and $203961414044628$, respectively. Summing the six displayed rows instead gives $174879663303546$ and $203961414044625$. Each column is a separate recovery from the same starting score. Using the floors before grouping, the five rough tests alone give
\[
 P>.99839729210577647+\frac{174879663303548}{10^{17}}
 =1.00014608873881195.
\]
With the products of Definition~\ref{def:surge_marks} we obtain
\[
 P>.99839729210577647+\frac{203961414044628}{10^{17}}
 =1.00043690624622275.
\] For the full comparison,
\[
 B>.02629533892624188,\qquad L<.02585843268001914,
\]
where the first bound follows from $B=G-1$ and the lower endpoint in Lemma~\ref{lem:ladder_norm}, and the second follows from $L=G-P$ and the upper endpoint there. The budget floor times $.98338465050981$ exceeds the loss ceiling by $2337171293728428/10^{31}$.
\end{proof}